\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{longtable,booktabs,array,calc}
\usepackage{newunicodechar}
\usepackage{etoolbox}
\AtBeginEnvironment{longtable}{\small}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\usepackage{xcolor}\usepackage{graphicx}\usepackage[section]{placeins}
\newunicodechar{−}{\ensuremath{-}}
\newunicodechar{σ}{\ensuremath{\sigma}}
\newunicodechar{½}{\ensuremath{\tfrac12}}
\newunicodechar{–}{--}
\newunicodechar{—}{---}
\newunicodechar{≤}{\ensuremath{\le}}
\newunicodechar{…}{\ldots}
\DeclareRobustCommand{\S}{\ensuremath{\mathsection}}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\title[The cross-energy of Dirichlet partial sums]{The Cross-Energy of Dirichlet Partial Sums and the Zeros of the Riemann Zeta Function}
\author{Pedro Caceres}
\address{Universidad Europea de Valencia, Valencia, Spain}
\email{pedrojesus.caceres@universidadeuropea.es}
\subjclass[2020]{Primary 11M26; Secondary 11M06, 11N05, 11Y35}
\keywords{Riemann hypothesis, cross-energy, mean square of the prime number theorem error, partial sums, explicit formula, Weil positivity, monotonicity of $\xi$, zero density, Davenport--Heilbronn function, Landau's formula}
\date{Version 3, \today. Version 1: \doi{10.5281/zenodo.23243641}; Hexagon, hexagon:2610.00161}
\begin{document}
\begin{abstract}
Let $X_n(s)=\sum_{k\le n}k^{-s}$ and let $C_2(n,s)=|X_n(s)|^2-|X_{n-1}(s)|^2-n^{-2\sigma}$ be the cross-energy of consecutive partial sums. At every point of the critical strip the limit of $C_2(n,s)$ is $1/(\frac14+t^2)$, $0$ or $+\infty$ according as $\sigma=\frac12$, $\sigma>\frac12$ or $\sigma<\frac12$; this trichotomy is the trace of the pole at $s=1$. On the critical line the associated helix has a natural orientation whose signed radius is Hardy's $Z(t)$, and the zeros of the truncated functions spiral into the zeros of $\zeta$ at the rate $n^{-\beta}$. We prove that the mean energy of the normalized error $E(u)$ in the prime number theorem equals $\sum_\rho\lim_nC_2(n,\rho)$ in $[0,\infty]$; it is at least $2+\gamma_0-\log4\pi$, with equality if and only if the Riemann hypothesis (RH) holds and all zeros are simple, and an unconditional local version expresses the energy in a Gaussian window as a double sum over zeros. We then study the pointwise inequality $S(\sigma,t)=\partial_\sigma\log|\xi(\sigma+it)|>0$, which is equivalent to RH: an off-line pair lowers $S$ exactly inside a disc, the failure set at abscissa $\sigma$ up to height $T$ has measure at most $N(\sigma,T+1)$, and $S$ is Weil's functional at a Poisson kernel, whose truncation is an exact finite expression in the primes up to $e^L$. Every criterion is tested against the Davenport--Heilbronn function, which has zeros off the critical line, and against its Euler-product twin $L(s,\chi)$ mod $5$: the former violates each criterion in the predicted way, the latter behaves like $\zeta$. For $\zeta$, the primes up to $10^8$ give mean energy $0.0453$ against $0.0462$. Under RH, simple zeros and a spacing condition we determine the next term of the energy, $\int_1^X(\psi(x)-x)^2x^{-2}dx=C_B\log X+K+\Phi(\log X)+o(1)$ with $K=2.5125\ldots$ and $\Phi$ the almost periodic interference of pairs of zeros, which the primes up to $10^7$ follow with correlation $0.999$; random models of the primes and of $\mu$ carry $20$ to $150$ times more energy. On the circle of the Euler factor of a prime $p$ the zeros lean toward the angle $\pi$, and toward $\pi+\arg\chi(p)$ for $L(s,\chi)$. With the endpoint term $\frac12N^{-s}$ restored, the zeros of the truncations converge to those of $\zeta$ along helices of radius $|\rho|N^{-\beta-1}/(12|\zeta'(\rho)|)$, which we prove with explicit constants; for the Davenport--Heilbronn function the two zeros of an off-line pair converge at rates that differ by $2(\beta-\frac12)$. Weil's form with two windows at the ends of its support detects an isolated zero with $\beta=\frac12+\delta$ at height $\gamma$ with the prime powers up to $(C\log\gamma)^{1/\delta}$; the corresponding positivity holds for $\zeta$ up to $3\cdot10^6$ but fails for a random multiplicative model. We do not prove the Riemann hypothesis.
\end{abstract}
\maketitle
\section{Introduction}

Let \(X_n(s)=\sum_{k\le n}k^{-s}\) be the partial sums of the Dirichlet series of \(\zeta\), with \(s=\sigma+it\). The \emph{cross-energy} of consecutive partial sums is
\[C_2(n,s)=|X_n(s)|^2-|X_{n-1}(s)|^2-n^{-2\sigma}=2\operatorname{Re}\big(X_{n-1}(s)\,\overline{n^{-s}}\big).\] It records how the newest term \(n^{-s}\) interacts with all previous ones. In a series of preprints \cite{C1}--\cite{C8} the author studied this
quantity at the zeros of \(\zeta\) and related it to several criteria for the Riemann hypothesis (RH). The present paper collects the results of that series which, in our view, add something to the existing literature, states them with complete
proofs, and tests every criterion against the Davenport--Heilbronn function \(f\), which satisfies a functional equation of the same type as \(\zeta\) but has zeros off the critical line.

Throughout, \(\rho=\beta+i\gamma\) denotes a nontrivial zero of \(\zeta\), \(\Theta=\sup\beta\), \(\xi(s)=\frac12s(s-1)\pi^{-s/2}\Gamma(\frac s2)\zeta(s)\), and \[C_B=\sum_\rho\frac1{\rho(1-\rho)}=2+\gamma_0-\log4\pi=0.0461914\ldots,\] where
\(\gamma_0\) is Euler's constant and the sum, unconditional, counts multiplicity and is taken in symmetric order \cite{Da,C4}. Under RH, \(\rho(1-\rho)=|\rho|^2=\frac14+\gamma^2\).

\textbf{Main results.}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \textbf{Theorem A (Section 2).} For \(0<\sigma<1\), \[X_{n-1}(s)\,\overline{n^{-s}}=\frac{n^{1-2\sigma}}{1-s}+\zeta(s)\,n^{-\sigma}e^{it\log n}-\tfrac12n^{-2\sigma}+O\big(|s|n^{-2\sigma-1}\big).\] Consequently \(\lim_nC_2(n,s)\) equals
  \(1/(\frac14+t^2)\), \(0\) or \(+\infty\) according as \(\sigma=\frac12\), \(\sigma>\frac12\) or \(\sigma<\frac12\), at every point of the strip; the zeros of \(\zeta\) appear only in the second term. The first term is the trace of the pole at
  \(s=1\). On the critical line the helix described by \(X_{n-1}(s)\overline{n^{-s}}\) has a natural orientation, and its signed radius is Hardy's function \(Z(t)\); each zero on the line is a crossing of the axis, and an off-line pair is a missing
  crossing (Turing's method). At every zero, uniformly, \(C_2(\cdot,\rho)\) changes sign exactly once beyond \(|\gamma|^{3/2}\), at \(n^*=\gamma^2+\frac13+\frac1{180\gamma^2}+O(\gamma^{-4})\) when \(\beta=\frac12\) and at distance
  \((2\beta-1)\gamma^2/(2(1-\beta))+O(1)\) from it otherwise (Proposition 2.2), and the zeros of the truncated function \(X_{n-1}(s)-n^{1-s}/(1-s)\) spiral into their limits at the rate \(n^{-\beta}\) (Proposition 2.3). As applications we give a zero
  detector on the critical line, and we show that the zeros, placed on the circle \(|p^{-s}|=p^{-1/2}\) of the Euler factor of a prime \(p\), are biased toward the angle \(\pi\), whereas on the circle of \(e\) used in \cite{E24} they are uniformly
  distributed; for a Dirichlet \(L\)-function the bias points toward \(\pi+\arg\chi(p)\). For the finite sums \(\sum_{k\le N}k^{-s}\), the real parts of the zeros are governed by a polygon condition in \(\pi(\sqrt N)\) angles (Proposition 2.6);
  adding a prime never moves their right edge to the left (Proposition 2.5), adding a power of \(2\) moves it to the left for \(2^k\le16\) (Proposition 2.7), and \(11^2\) is an exception to the corresponding rule for prime powers. At a zero on the
  line, \(C_2(n,\rho)=1/(\gamma^2+\frac14)-\frac1n-\frac1{12n^2}+O(|\gamma|^5n^{-5})\) increases monotonically to its limit, and RH is equivalent to the boundedness of \(C_2(\cdot,\rho)\) at every zero (Corollary 2.1).
\item
  \textbf{Theorem B (Section 3).} Let \(E(u)\) be the normalized error term of the prime number theorem. In \([0,\infty]\), \[\limsup_{U\to\infty}\frac1U\int_0^UE(u)^2\,du=\sum_\rho\lim_{n\to\infty}C_2(n,\rho)\] when all zeros are simple; in general
  both sides are finite or both are infinite, and RH holds if and only if they are finite. The exponential growth rate of the energy is \(2\Theta-1\) (Theorem 3.2). An unconditional local version expresses the energy in a Gaussian window as an
  absolutely convergent double sum over zeros (Theorem 3.4); under RH it stays in a band of explicit width around \(C_B\). The energy is at least \(C_B\) unconditionally, with equality if and only if RH holds and all zeros are simple (Corollary 3.7).
  Under RH, simple zeros and a spacing condition, the energy up to \(X\) is \(C_B\log X+K+\Phi(\log X)+o(1)\), with an explicit constant \(K=2.5125\ldots\) and an almost periodic interference term \(\Phi\) from pairs of zeros (Proposition 3.8); the
  Gram matrix of the zeros has the \(C_2\) limits on its diagonal and as its asymptotic spectrum, and random models of the primes carry far more energy (Remark 3.9). Each zero contributes an orbit of the prime signal, a closed ellipse if
  \(\beta=\frac12\) and an expanding spiral if \(\beta>\frac12\), whose phase also determines \(\beta\).
\item
  \textbf{Theorem C (Section 4).} Let \(S(\sigma,t)=\partial_\sigma\log|\xi(\sigma+it)|\), so that RH is equivalent to \(S>0\) for \(\sigma>\frac12\) \cite{La,SD}. An off-line pair \(\rho,1-\bar\rho\) contributes negatively to \(S(\sigma,t)\) exactly
  inside the disc \((\sigma-\frac12)^2+(t-\gamma)^2<(\beta-\frac12)^2\).
\item
  \textbf{Theorem D (Section 4).} For \(\frac12<\sigma<1\), the set of \(t\in[0,T]\) where \(S(\sigma,t)\le0\) has measure at most \(2\sqrt{\sigma(1-\sigma)}\,N(\sigma,T+1)\), so zero-density estimates make it sparse.
\item
  \textbf{Theorem E (Section 5).} \(S(\sigma,t)\) is Weil's functional evaluated at a Poisson kernel of width \(\sigma-\frac12\). Truncating the kernel to a window of length \(L\) gives an exact finite expression in the prime powers \(n\le e^L\),
  which under RH lies between \((1-e^{-\delta L})^2\) and \((1+e^{-\delta L})^2\) times \(2S(\sigma,t)\), \(\delta=\sigma-\frac12\). Consequently, under RH, primes up to \(P\) resolve \(S\) at distance \(\delta\) from the critical line once
  \(\delta\log P\gtrsim\log(1/\varepsilon)\) (Corollary 5.1); for the Davenport--Heilbronn function, an off-line zero at horizontal distance \(\beta-\sigma\) from the probe becomes visible in the truncated functional at
  \(L\approx4.5/(\beta-\sigma)\).
\end{enumerate}

Section 6 treats the Euler product inside the strip, identifies each partial Euler product with the \(C_2\) energy of the partial sums restricted to smooth integers, and shows that twisting by characters cannot remove the pole from linear positivity
arguments: a corrected partial product converges to \(\zeta\) in \(\frac12<\sigma<1\) exactly when RH holds, and at a zero on the line it decays like \(|\zeta'(\rho)|e^{-\gamma_0}/\log x\). On the critical line the corrected partial products, read
along \(u=\log x\), are a superposition of helices, one for each zero, whose mean energy at \(\frac12+it\) is the curvature \(-(\log|\xi|)''(t)\) (Remark 6.5). Computed with care, the helix built from the primes up to \(10^8\) fixes the real parts of
known zeros to within about \(4\cdot10^{-5}\), a precision that improves with \(x\); symmetric off-line pairs enter only at second order (Remark 6.6). The amplification that proves the analogue of RH for curves becomes over \(\mathbb Q\) a one-sided
upper bound for \(\psi(x)\); Selberg's sieve gives such bounds, and on short intervals near \(10^8\) it loses a factor close to \(2\) exactly along Liouville's function, the parity barrier (Remark 6.7). On the heat-flow deformation of \(\xi\), the
mean energy of the Euler helix, which is the first Laguerre expression, changes sign exactly at the first collision of zeros; its variance is the second Laguerre expression, and on the side of the primes the whole Laguerre hierarchy reduces to the
finiteness of the helix energy (Remark 6.8). In the square \(v=(\sigma-\frac12)^2\) of the distance to the line, RH is equivalent to the concavity of \(\log|\xi|\) in \(v\) at every height, a criterion that combines the functional equation, the
\(C_2\) energy and the Euler helix (Proposition 4.3). In the variable \(\lambda=s(1-s)\) the crossing law reads \(n^*=\lambda+\frac1{12}+\frac1{180\lambda}-\frac{53}{5040\lambda^2}+\cdots\), a universal series in \(\lambda\) with rational
coefficients. The \(X\)--\(Y\) energies obey the same rule: at a zero on the line \(|X^C_N|^2=N/\lambda-\frac1{6N}+(\frac1{90}+\frac\lambda{240})N^{-3}+\cdots\) to all orders, two zeros interact only through \(\lambda_1-\lambda_2\), and at a zero
\(\rho\) the normalised energy gap tends to \(-\frac16\operatorname{Re}\lambda(\rho)/|1-\rho|^2\), which equals \(-B_2\) exactly when \(\beta=\frac12\). In the Jensen moment, mollifying by the Euler--Cáceres factor instead of a Dirichlet polynomial
removes the pole barrier \(0.0386\): numerically the resulting bound for the off-line excess decays like \(1.828\,W(s_0)/\log X\) for \(\zeta\) and grows with \(X\) for the Davenport--Heilbronn function (Proposition 6.1\('''\)); an attained off-line
supremum of the real parts forces it to grow like a power of \(X\) (Theorem 6.1\(''''\)), while under RH it tends to \(0\) (Theorem 6.1\(^{(5)}\)). Hence RH is equivalent to its convergence to \(0\), and, when the supremum of the real parts is
attained, to the boundedness of a single mean square of \(\zeta/E^*\) on the critical line (Corollary 6.1\(^{(6)}\)). Evaluated at its own crossing, the cross-energy reduces to \(Z(t)\cos\varphi(t)\) on the line, and the zeros of \(\zeta\) are the
dislocations of its nodal pattern in the strip. In energy-slope form, the argument of de la Vallée Poussin gives \(S>0\) in a region of width \(c/\log t\) to the left of \(\sigma=1\) (Proposition 4.4). Finally, the sums over the zeros that see
\(\beta\) are non-holomorphic and are reached from the primes only through energies; the damped energy of the prime signal has its first singularity at \(2\sup\beta-1\) and detects an off-line zero at height \(T\) only with the primes up to about
\(T^{1/\delta}\) (Remark 6.9). Sieving the wave \(C_2+iS_2\) by the primes up to \(y\) and removing the pole correction turns its free amplitude into the Euler helix, so the partial sums of Section 2 and the partial products of Section 6 describe the
same object (Remark 6.10). With a smooth weight in \(\log x\) the identity becomes local (Proposition 6.1\('\)): \(\zeta\) is reproduced to \(10^{-12}\) by the primes and the zeros within distance \(20\) of \(t\), the radius of the \(C_2\) helix
factors into a prime part and a local zero part, and \(\zeta'(\rho)\) at every simple zero is given exactly, without the Deep Riemann Hypothesis. On the critical line each prime acts on the wave by the real operator \(1-p^{-1}T_p\), the same at every
height, and the sieved functional equation shows why this rigidity does not combine with the reflection: it maps the half of the strip where the Euler product converges onto the half where it diverges (Remark 6.11). We also show that no combination
of cosines without a constant term can be nonnegative at every \(\log p\) (Proposition 6.12): positivity prime by prime requires the pole, and without it positivity can only be quadratic.

\textbf{The Davenport--Heilbronn control.} Each criterion above is equivalent to RH or implied by it, and none uses the Euler product beyond what is visible in the numerics. We therefore test each of them on \(f\), whose off-line zeros below height
\(400\) are known \cite{C5}. For \(f\) the energy grows as predicted by its off-line zeros; the failure set of the pointwise inequality consists of one interval per off-line zero and fills \(86\)--\(90\%\) of the bound of Theorem D; the truncated Weil
functional becomes negative, but outside the discs of Theorem C; and the spectrum of its zeros has spikes of both signs. The zeros of the minimiser of Weil's form, which approximate the zeros of \(\zeta\) to dozens of digits on short windows
\cite{Cn26}, approximate those of \(f\) equally well until shortly after its form loses positivity at \(L^*\approx3.44\), which high precision locates below the double-precision value \(3.66\); beyond that threshold all the approximations degrade at
once and one zero of the minimiser locks onto the ordinate of the off-line pair. The \(L\)-function of the character mod \(5\), which has the same conductor and gamma factor as \(f\) and an Euler product, behaves like \(\zeta\) in every test. For
\(\zeta\) the corresponding quantities behave as RH predicts.

\textbf{Additions in this version.} Proposition 2.3\('\) gives the spiral of a zero with explicit constants for the truncation with the endpoint term, verified for the first \(100\) zeros, and measures on the Davenport--Heilbronn function the
different rates of the two zeros of an off-line pair. Section 2 adds a scan of Hardy's function up to height \(10^5\) without an extremum that fails to cross, against eight such extrema for \(f\), one at each of its off-line pairs. Proposition 5.3
and the measurements after it treat Weil's form at large height, where an isolated off-line zero is detected by the prime powers up to a power of \(\log\gamma\) but the corresponding positivity is not a property of the statistics of the primes.
Section 7 adds two structural remarks, and the compendium the finite parts of \(1-\zeta-\zeta'/\zeta\) at the zeros.

\textbf{What is classical.} Backlund's bound for the Euler--Maclaurin remainder, Trudgian's explicit bound for \(S(T)\), Hilberdink's theorem on periodic integer counts and the dynamics of the de Bruijn--Newman flow are known. Cramér's theorem, the
equivalence of bounded energy with RH, Hardy's function and Turing's method, Lagarias's monotonicity criterion, Weil's criterion, Landau's formula, the density theorems and the positivity argument behind Proposition 6.4 are known, and we cite them as
such. Proposition 6.1\('\) and Corollary 6.1\(''\) are exact forms of the hybrid products of Gonek, Hughes and Keating \cite{GHK} and of Bui, Gonek and Milinovich \cite{BGM}. The disc lemma, the crossing law and the spiral of a zero are elementary
consequences of Euler--Maclaurin summation and Lagarias's pairing argument. The asymptotic \(I(X)\sim C_B\log X\) is Cramér's, and the random models of Remark 3.9 are those of Cramér, Denjoy and Wintner. To our knowledge the formulation of Theorem B,
the constant \(K\) of Proposition 3.8, the local energy law (Theorem 3.4) and the characterization of equality in Corollary 3.7, the exceptional-set bound of Theorem D, the identification and truncation of Theorem E, the reading of Landau's formula
on the circles of the Euler factors (including the twisted circles), and the systematic tests against the Davenport--Heilbronn function and its Euler-product twin \(L(s,\chi)\) are new. We do not prove the Riemann hypothesis. Appendix A collects the
formulas used in the paper, with their status.

\section{The cross-energy and its limits}

\subsection{The expansion}

\textbf{Theorem A.} Let \(s=\sigma+it\) with \(0<\sigma<1\) and put \(Z_n(s)=X_{n-1}(s)\overline{n^{-s}}\), so that \(C_2(n,s)=2\operatorname{Re}Z_n(s)\). As \(n\to\infty\),
\[Z_n(s)=\frac{n^{1-2\sigma}}{1-s}+\zeta(s)\,n^{-\sigma}e^{it\log n}-\frac12n^{-2\sigma}+O\big(|s|\,n^{-2\sigma-1}\big).\qquad\text{(2.1)}\] In particular
\[C_2(n,s)=\frac{2(1-\sigma)}{|1-s|^2}\,n^{1-2\sigma}+2|\zeta(s)|\,n^{-\sigma}\cos\big(t\log n+\arg\zeta(s)\big)-n^{-2\sigma}+O\big(|s|n^{-2\sigma-1}\big),\] and \(\lim_nC_2(n,s)\) equals \(1/(\frac14+t^2)\) if \(\sigma=\frac12\), \(0\) if
\(\sigma>\frac12\), and \(+\infty\) if \(\sigma<\frac12\).

\emph{Proof.} By Euler--Maclaurin summation, \(X_{n-1}(s)=\zeta(s)-\zeta(s,n)\) with \(\zeta(s,n)=\frac{n^{1-s}}{s-1}+\frac12n^{-s}+O(|s|n^{-\sigma-1})\). Multiply by \(\overline{n^{-s}}=n^{-\sigma}e^{it\log n}\) and use
\(\operatorname{Re}\frac1{1-s}=\frac{1-\sigma}{|1-s|^2}\). \(\square\)

Two consequences shape the rest of the paper.

\emph{The limit sees the line, not the zeros.} The limit of \(C_2\) is decided by the first term of (2.1), which depends only on \(s\). At \(s=0.7+20i\), where \(\zeta(s)\ne0\), \(C_2\to0\); at \(0.3+20i\), \(C_2\to\infty\). A zero changes only the
second term, of lower order. The first term is the tail \(n^{1-s}/(1-s)\) of the harmonic series, the trace of the pole of \(\zeta\) at \(s=1\). The Davenport--Heilbronn function has coefficients of mean zero, no pole, and partial sums that converge
throughout the strip, so its analogue of \(C_2\) tends to \(0\) for every \(\sigma>0\): it has no trichotomy.

\emph{At a zero the spiral collapses.} Geometrically, \(Z_n\) winds around the centre \(n^{1-2\sigma}/(1-s)\) with radius \(|\zeta(s)|n^{-\sigma}\) and angle \(t\log n\); on the critical line \(\sqrt n\,(Z_n-\frac1{1-s})\) is a helix of radius
\(|\zeta(\frac12+it)|\) (Figure \ref{fig:spiral}). At a zero the helix collapses and \(\arg Z_n\to\arg\frac1{1-\rho}\). RH is the statement that every collapse occurs on a vertical axis, \(\sigma=\frac12\). The two properties come from different
terms of (2.1), and the expansion alone does not link them: at a hypothetical zero with \(\beta>\frac12\) the sequence \(Z_n(\rho)\) converges to \(0\) along the tilted axis without any inconsistency. For \(t=17\), \(20\), \(14.1347\) and \(21.0220\)
the expansion agrees with the computed \(Z_n\) to within \(2\cdot10^{-4}\) for \(100<n\le2\cdot10^4\).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{C2_spiral.png}
\caption{The $C_2$ wave $Z_n=X_{n-1}(s)\overline{n^{-s}}$ (Theorem A). (a) On the critical line $\sqrt n\,(Z_n-\frac1{1-s})$ is a helix of radius $|\zeta(s)|$, which degenerates to the axis at a zero. (b) At $t=17$ the axis $n^{1-2\sigma}/(1-s)$ (dashed) is vertical only for $\sigma=\frac12$. (c) $\arg Z_n$ converges to $\arctan(2\gamma)$ at zeros and rotates otherwise.}\label{fig:spiral}\end{figure}

With the imaginary partner \(S_2(n,s)=2\operatorname{Im}\big(X_{n-1}(s)\overline{n^{-s}}\big)\) the full wave \(W=C_2+iS_2=2Z_n\) shows the three cases at once (Figure \ref{fig:W}). By (2.1),
\(W(n,s)=\frac{2n^{1-2\sigma}}{1-s}+2\zeta(s)n^{-\sigma}e^{it\log n}-n^{-2\sigma}+O(|s|n^{-2\sigma-1})\): a centre, a rotating term of radius \(2|\zeta(s)|n^{-\sigma}\), and a drift. At a zero the rotating term vanishes and \(W\) approaches the
centre \(2/(1-\rho)\) along a smooth curve, crossing the imaginary axis (\(C_2=0\)) at \(n^*=\gamma^2+\frac13\) (Proposition 2.2). On the critical line away from a zero, \(W\) is a spiral of radius \(2|\zeta(s)|n^{-1/2}\) around a fixed centre. Off
the line the centre \(2n^{1-2\sigma}/(1-s)\) moves toward \(0\) and the radius decays like \(n^{-\sigma}\). Only for \(\sigma=\frac12\) is the centre fixed. This is a property of the pole and not of RH: for the Davenport--Heilbronn function, whose
series has no pole, the centre is \(0\) on and off the line. What distinguishes a zero is the rate of collapse. At a zero \(\rho\), \(|W(n,\rho)-2n^{1-2\beta}/(1-\rho)|\) decays like \(n^{-2\beta}\), and RH states that every collapse has rate
\(n^{-1}\).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{W_C2_iS2.png}
\caption{The complex wave $W(n,s)=C_2(n,s)+iS_2(n,s)$ for $3\le n\le40000$, coloured by $\log_{10}n$. (a) At $\rho_1=\frac12+14.1347i$: no rotation; $W$ reaches the centre $2/(1-\rho_1)$ (cross) and crosses $C_2=0$ at $n^*\approx200$ (dot; inset). (b) At $s=\frac12+20i$: a spiral of radius $2|\zeta(s)|n^{-1/2}$ around the fixed centre $2/(1-s)$. (c) At $s=0.7+20i$: the centre $2n^{1-2\sigma}/(1-s)$ (dashed) moves toward $0$.}\label{fig:W}\end{figure}

For the Davenport--Heilbronn function, with \(W_f(n,s)=2X^f_{n-1}(s)\overline{n^{-s}}\) and \(X^f_{n-1}\) its partial sums, the collapse at a zero is a shrinking pentagon, from the period \(5\) of the coefficients, both at the zero
\(\frac12+43.0813i\) on the line and at the zero \(0.80852+85.69935i\) off it (Figure \ref{fig:Wdh}a,b). The two pictures look alike; the distance to the centre decays with slopes \(-1.000\) and \(-1.617=-2\beta\) in \(\log n\), the latter as for
\(\zeta\) at its own zeros with slope \(-1.000\) (Figure \ref{fig:Wdh}c).

The wave also counts zeros. Put \(F_n(s)=W(n,s)-\frac{2n^{1-2\sigma}}{1-s}+n^{-2\sigma}+\frac s6n^{-2\sigma-1}\), which by (2.1) equals \(2\zeta(s)n^{-\bar s}+O(|s|^3n^{-2\sigma-3})\). Along the boundary of a rectangle the factor \(n^{-\bar s}\) has
no net winding, since \(n^{it}\) turns by opposite amounts on the two vertical sides, so the winding number of \(F_n\) is the number of zeros of \(\zeta\) inside, computed from the partial sums alone. With \(n=2000\) and the rectangles
\(0.1<\sigma<0.9\), \(10<t<T\), the winding number equals the number of zeros for all \(21\) values of \(T\) tested in \([13,60.5]\), and is an integer to \(10^{-14}\) (Figure \ref{fig:Wcount}a). For the Davenport--Heilbronn function, where
\(F_n=W_f\), the winding with \(n=20000\) on cells of a grid over \([0.1,0.95]\times[80,90]\) locates its seven zeros there, five on the line and the two at \(0.19152+85.69935i\) and \(0.80852+85.69935i\) off it (Figure \ref{fig:Wcount}b); with
\(n=10^5\) the winding on the whole rectangle is \(7\), as for \(f\) itself. This is the argument principle read on the cross-energy; it finds every zero in the region it is applied to, on or off the line, and therefore decides RH only up to the
height computed. Status: the expansion and the winding identity are proved; the counts are numerical.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{W_DH.png}
\caption{The wave $W_f$ of the Davenport–Heilbronn function. (a) At the zero $\frac12+43.0813i$ on the line. (b) At the zero $0.80852+85.69935i$ off the line. (c) Distance to the centre (maximum over blocks of five consecutive $n$) for these two zeros and for $\zeta$ at $\rho_1$, with slopes $-1$ and $-2\beta$.}\label{fig:Wdh}\end{figure}

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{W_counting.png}
\caption{Counting zeros with the wave. (a) Winding number of $F_{2000}$ on $0.1<\sigma<0.9$, $10<t<T$ (dots) and the number of zeros of $\zeta$ with $10<\gamma<T$. (b) Cells of $[0.1,0.95]\times[80,90]$ on which $W_f(20000,\cdot)$ winds once, for the Davenport–Heilbronn function; stars: its two off-line zeros.}\label{fig:Wcount}\end{figure}

\textbf{Corollary 2.1} (limits at zeros, monotonicity and boundedness). Let \(\zeta(\rho)=0\) with \(\rho=\beta+i\gamma\), \(0<\beta<1\).

\begin{enumerate}
\def\labelenumi{(\roman{enumi})}
\item
  \(C_2(n,\rho)=\dfrac{2(1-\beta)}{|1-\rho|^2}\,n^{1-2\beta}-n^{-2\beta}+O(|\rho|n^{-2\beta-1})\), so \(\lim_nC_2(n,\rho)\) is \(1/(\frac14+\gamma^2)\), \(0\) or \(+\infty\) according as \(\beta=\frac12\), \(\beta>\frac12\) or \(\beta<\frac12\). On
  the critical line this is the straight-line law \(|X_n(\rho)|^2=(n+\frac12)/(\frac14+\gamma^2)+O(n^{-1})\) \cite{C1}.
\item
  If \(\beta=\frac12\), then for every integer \(n\ge1\) \[C_2(n,\rho)=\frac1{\gamma^2+\frac14}-\frac1n-\frac1{12n^2}+\frac{\operatorname{Re}(\rho)_3}{360\,n^4}+R_n,\qquad|R_n|\le2\kappa\,|(\rho)_5|\,n^{-5},\] where
  \((\rho)_k=\rho(\rho+1)\cdots(\rho+k-1)\) and \(\kappa=\|B_5\|_\infty/540<4.6\cdot10^{-5}\). Consequently \(C_2(n+1,\rho)>C_2(n,\rho)\) for every \(n\) with \[\frac{n^4}{n+1}>K(\rho):=\frac{|(\rho)_3|}{90}+4\kappa\,|(\rho)_5|,\] so
  \(C_2(\cdot,\rho)\) is eventually strictly increasing, bounded, and converges to \(1/(\gamma^2+\frac14)\) from below; the threshold is of order \((4\kappa)^{1/3}|\gamma|^{5/3}\approx0.057|\gamma|^{5/3}\).
\item
  The Riemann hypothesis holds if and only if \(\sup_nC_2(n,\rho)<\infty\) for every zero \(\rho\), and if and only if \(\lim_nC_2(n,\rho)\) is finite and positive for every zero \(\rho\).
\item
  Unconditionally: (a) \(\lim_nC_2(n,\rho)=1/(\gamma^2+\frac14)\) for every zero with \(0<\gamma\le3\cdot10^{12}\); (b) the same holds for a proportion greater than \(\frac5{12}\) of all zeros, counted by height; (c) for every \(\delta>0\) the number
  of zeros with \(0<\gamma\le T\) at which \(C_2(n,\rho)\ne O(n^{2\delta})\) is \(O_\delta(T)=o(N(T))\); (d) at every zero, \(C_2(n,\rho)\le(A_\rho+o(1))\,n^{1-2/(R_0\log\gamma)}\) with \(A_\rho=2(1-\beta)/|1-\rho|^2\) and \(R_0=5.573412\).
\end{enumerate}

\emph{Proof.} (i) is Theorem A with \(\zeta(\rho)=0\). (ii) By Euler--Maclaurin, \(X_{n-1}(\rho)=-\zeta(\rho,n)\) and \(\zeta(\rho,n)=\frac{n^{1-\rho}}{\rho-1}+\frac12n^{-\rho}+\frac\rho{12}n^{-\rho-1}-\frac{(\rho)_3}{720}n^{-\rho-3}+R\), with
\(|R|\le\frac{\|B_5\|_\infty}{5!}\frac{|(\rho)_5|}{\beta+4}n^{-\beta-4}\). Multiply by \(-2\overline{n^{-\rho}}=-2n^{-\bar\rho}\) and take real parts; since \(n^{-\rho}n^{-\bar\rho}=n^{-1}\) no oscillating factor remains,
\(-2\operatorname{Re}\frac1{\rho-1}=\frac1{\gamma^2+1/4}\) and \(\operatorname{Re}\rho=\frac12\), which gives the expansion with \(|R_n|\le2n^{-1/2}|R|\). Then
\(C_2(n+1,\rho)-C_2(n,\rho)\ge\frac1{n(n+1)}-\frac{|(\rho)_3|}{360}\big(n^{-4}-(n+1)^{-4}\big)-4\kappa|(\rho)_5|n^{-5}\), and \(n^{-4}-(n+1)^{-4}\le4n^{-5}\). (iii) If \(\beta<\frac12\) the limit is infinite by (i); if \(\beta>\frac12\), then
\(1-\bar\rho\) is a zero with real part \(1-\beta<\frac12\). So all limits are finite (and then equal to \(1/(\gamma^2+\frac14)>0\)) exactly when every zero has \(\beta=\frac12\). (iv) By (i) the limit is \(1/(\gamma^2+\frac14)\) whenever
\(\beta=\frac12\). (a) All zeros with \(0<\gamma\le3\cdot10^{12}\) lie on the line \cite{PT}. (b) More than five twelfths of the zeros lie on the line \cite{PRZZ}. (c) By (i), \(C_2(n,\rho)\ne O(n^{2\delta})\) requires \(\beta<\frac12-\delta\), and
then \(1-\bar\rho\) has real part \(>\frac12+\delta\); the number of such zeros up to height \(T\) is \(O_\delta(T)\) (Proposition 4.5), while \(N(T)\sim\frac T{2\pi}\log T\). (d) There are no zeros with \(\sigma\ge1-1/(R_0\log|t|)\), \(|t|\ge2\)
\cite{MoT}; applied to \(1-\bar\rho\) this gives \(\beta\ge1/(R_0\log\gamma)\), and (i) gives the bound. \(\square\)

For the \(341\) zeros with \(\gamma<600\), \(C_2(20000,\rho)\) agrees with \(1/(\gamma^2+\frac14)-\frac1N-\frac1{12N^2}\) to \(1.4\cdot10^{-12}\). The last decrease of \(C_2(\cdot,\rho)\) occurs at \(n\le0.952\,\gamma/2\pi\) for every one of them
(median \(0.932\,\gamma/2\pi\)), the threshold of the approximate functional equation, while the proven threshold in (ii) is \(n_0=6\), \(39\), \(513\), \(2413\) for \(\gamma=14.13\), \(49.77\), \(236.52\), \(599.55\). Part (iv) is the unconditional
part of (iii): the boundedness is proved for all zeros up to height \(3\cdot10^{12}\) and for a positive proportion of all zeros, an exponent \(2\delta\) is proved for almost all of them, and for every zero only the exponent \(1-2/(R_0\log\gamma)\),
barely below \(1\), is known. The step from these statements to every zero is RH. Part (iii) is a reformulation and not a constraint: at a zero, \(C_2(n,\rho)=-2\operatorname{Re}[n^{-\bar\rho}\zeta(\rho,n)]\) depends only on the position of \(\rho\)
through the Hurwitz function, and boundedness at \(\rho\) is equivalent to \(\beta\ge\frac12\). A proof of RH along these lines would need an independent reason for the boundedness of \(C_2(\cdot,\rho)\) at the zeros.

\textbf{Proposition 2.2} (crossing law). Extend \(C_2\) to real \(n\ge1\) by \(X_{n-1}(s)=\zeta(s)-\zeta(s,n)\), with \(\zeta(s,n)\) the Hurwitz zeta function, and for \(s=\sigma+it\) put
\[g_s(n)=-\operatorname{Re}\big[n^s\zeta(s,n)\big],\qquad A(s)=\frac{|1-s|^2}{2(1-\sigma)},\qquad c(\sigma)=(1-\sigma)\Big(\frac{1-\sigma^2}{30}-\frac{\sigma^2}{18}\Big).\] There is an absolute constant \(t_0\) such that for \(0<\sigma<1\) and
\(|t|\ge t_0\):

\begin{enumerate}
\def\labelenumi{(\roman{enumi})}
\item
  \(g_s\) has exactly one zero \(n^*(s)\) in \(n\ge|t|^{3/2}\), it lies in \([0.99A,1.01A]\), and \(g_s\) changes sign there from negative to positive;
\item
  uniformly in \(\sigma\), \[n^*(s)=A(s)+\frac\sigma6+\frac{c(\sigma)}{t^2}+O(t^{-4}).\]
\end{enumerate}

If \(\zeta(\rho)=0\) with \(\rho=\beta+i\gamma\), then \(C_2(n,\rho)=2n^{-2\beta}g_\rho(n)\) for every real \(n\ge1\). Hence, for every zero with \(|\gamma|\ge t_0\), \(C_2(\cdot,\rho)\) has exactly one sign change in \(n\ge|\gamma|^{3/2}\), at
\(n^*(\rho)\), and \[n^*(\rho)-\Big(\gamma^2+\frac13\Big)=(2\beta-1)\Big(\frac{\gamma^2}{2(1-\beta)}-\frac16\Big)+\frac{c(\beta)}{\gamma^2}+O(\gamma^{-4}).\qquad\text{(2.2)}\] In particular
\(n^*(\rho)=\gamma^2+\frac13+\frac1{180\gamma^2}+O(\gamma^{-4})\) if \(\beta=\frac12\), while for \(\beta\ne\frac12\) the deviation is \((2\beta-1)\gamma^2/(2(1-\beta))+O(1)\). For an off-line pair the two deviations add up to
\((2\beta-1)^2\gamma^2/(2\beta(1-\beta))+O(\gamma^{-2})\ge0\).

\emph{Proof.} Euler--Maclaurin summation of \(x^{-s}\) over \(x=n,n+1,\dots\) gives, for every \(m\ge1\),
\[\zeta(s,n)=\frac{n^{1-s}}{s-1}+\frac12n^{-s}+\sum_{j=1}^m\frac{B_{2j}}{(2j)!}(s)_{2j-1}n^{-s-2j+1}+R_m,\qquad |R_m|\le\frac{\|B_{2m+1}\|_\infty}{(2m+1)!}\,\frac{|(s)_{2m+1}|}{\sigma+2m}\,n^{-\sigma-2m},\] where \((s)_k=s(s+1)\cdots(s+k-1)\) and
\(\|B_{2m+1}\|_\infty\) is the maximum of the Bernoulli polynomial on \([0,1]\). With \(m=2\) and \(\operatorname{Re}\frac1{1-s}=\frac1{2A}\),
\[g_s(n)=\frac n{2A}-\frac12-\frac\sigma{12n}+\frac{\operatorname{Re}(s)_3}{720\,n^3}+E(n),\qquad |E(n)|\le\kappa\,|(s)_5|\,n^{-4},\quad\kappa=\frac{\|B_5\|_\infty}{480}<5.1\cdot10^{-5}.\] For \(n\ge|t|^{3/2}\) the last three terms are bounded by
\(\frac1{12}|t|^{-3/2}+(|t|+3)^3|t|^{-9/2}/720+\kappa(|t|+5)^5|t|^{-6}\), which is less than \(0.002\) for \(|t|\ge16\). Hence \(g_s<0\) for \(|t|^{3/2}\le n\le0.99A\) and \(g_s>0\) for \(n\ge1.01A\) (note \(A\ge t^2/2\)). On \([0.99A,1.01A]\) we
have \(g_s'(n)=\frac1{2A}+\frac\sigma{12n^2}+O(|t|^3n^{-4}+|t|^6n^{-5})\), and since \(n\asymp A\ge t^2/2\) the error is \(O(t^{-2})\) times \(\frac1{2A}\); so \(g_s\) is increasing there and has one zero, which proves (i). For (ii) take \(m=4\), so
that the remainder contributes \(O(|t|^9n^{-8})=O(t^{-7})\) to \(g_s\) near \(n=A\), and the Bernoulli terms with \(j=3,4\) contribute \(O(t^{-6})\). Write \(n^*=A+\frac\sigma6+\varepsilon\). Expanding
\(\frac\sigma{12n}=\frac\sigma{12A}\big(1-\frac\sigma{6A}+O(\frac{1+|\varepsilon|}{A^2})\big)\) and using \(\operatorname{Re}(s)_3=-3(\sigma+1)t^2+O(1)\), the equation \(g_s(n^*)=0\) becomes
\[\frac\varepsilon{2A}+\frac{\sigma^2}{72A^2}-\frac{(\sigma+1)t^2}{240A^3}=O(t^{-6}),\] so \(\varepsilon=-\frac{\sigma^2}{36A}+\frac{(\sigma+1)t^2}{120A^2}+O(t^{-4})\), and \(A^{-1}=2(1-\sigma)t^{-2}+O(t^{-4})\) gives
\(\varepsilon=c(\sigma)t^{-2}+O(t^{-4})\). All constants are independent of \(\sigma\in(0,1)\), because \(A\ge t^2/2\). At a zero, \(X_{n-1}(\rho)=-\zeta(\rho,n)\), and multiplying by \(\overline{n^{-\rho}}=n^{\rho-2\beta}\) gives
\(C_2(n,\rho)=2n^{-2\beta}g_\rho(n)\). Finally \(A(\rho)-\gamma^2-\frac14=(2\beta-1)\big(\frac{\gamma^2}{2(1-\beta)}-\frac14\big)\) and \(\frac\beta6-\frac1{12}=\frac{2\beta-1}{12}\), which gives (2.2); \(c(\frac12)=\frac1{180}\). Adding (2.2) for
\(\beta\) and \(1-\beta\) gives the statement on pairs. \(\square\)

The constant \(\frac13\) is the sum of \(\frac14\), from the leading term of Theorem A, and \(\frac1{12}\), from the first Bernoulli term; the next term, \(\frac1{180\gamma^2}\), comes from the first two Bernoulli terms together. For the first eight
zeros of \(\zeta\) the root of \(C_2(\cdot,\frac12+i\gamma)\) agrees with \(\gamma^2+\frac13+\frac1{180\gamma^2}\) to within \(3\cdot10^{-7}\), against \(3\cdot10^{-5}\) for \(\gamma^2+\frac13\) (at \(\gamma=14.1347\) the root is \(200.1238157\), and
\(\gamma^2+\frac13+\frac1{180\gamma^2}=200.1238160\)); with integer \(n\), \(C_2(n,\rho_1)\) is negative for \(n\le200\) and positive for \(n\ge201\).

The range \(n\ge|t|^{3/2}\) in (i) comes from the use of a fixed number of Bernoulli terms. Numerically the sign change is unique from about \(n=|\gamma|/2\pi\) on, the threshold of the approximate functional equation: for \(\gamma=37.59\), \(79.34\)
and \(165.54\) the function \(C_2(\cdot,\rho)\) has \(9\), \(28\) and \(98\) sign changes in \(1<n<|\gamma|/2\pi\), the last at \(n=4.02\), \(9.72\) and \(22.07\), and then only the one at \(n^*(\rho)\). Below that threshold \(X_{n-1}(\rho)\) is a
short partial sum and oscillates.

Proposition 2.2 holds for all zeros at once because it is a statement about the Hurwitz tail \(\zeta(s,n)\) at an arbitrary point \(s\). For \(s=0.7+20i\), \(0.6+30i\), \(0.8+15i\) and \(0.3+40i\), which are not zeros, the root of \(g_s\) agrees with
\(A+\frac\sigma6+c(\sigma)t^{-2}\) to within \(3\cdot10^{-8}\). The zero condition enters only through \(X_{n-1}(\rho)=-\zeta(\rho,n)\), which removes the oscillating term \(2|\zeta(s)|n^{-\sigma}\cos(t\log n+\arg\zeta(s))\) of Theorem A. The law
therefore characterizes the critical line, on which \(n^*(s)-t^2-\frac13\to0\), and not the set of zeros: the location of the crossing determines \(\beta\) once \(\rho\) is known, but it does not exclude \(\beta\ne\frac12\). The function
\(t\mapsto C_2(t^2+\frac13,\frac12+it)\) vanishes at every zero on the critical line (within \(9\cdot10^{-5}\) on a grid of step \(0.002\)), but it has \(110\) sign changes on \(10\le t\le50\), against \(10\) zeros, because of that oscillating term.
The crossing is a trace of the pole: for the Davenport--Heilbronn function there is no term \(n^{1-2\beta}/(1-s)\), and its analogue of \(C_2\) has no such sign change.

\textbf{The last sign change measures \(|\zeta(s)|\).} The logarithmic derivative \(C_2'/C_2\) in \(n\) tends to \(1-2\sigma\) at every point of the strip, because the centre term \(2(1-\sigma)n^{1-2\sigma}/|1-s|^2\) of Theorem A eventually dominates
the oscillating term \(2|\zeta(s)|n^{-\sigma}\); it therefore carries only \(\sigma\). Its poles carry \(|\zeta(s)|\): they are the sign changes of \(C_2(\cdot,s)\), which persist while the oscillating term is the larger and stop near the point where
the two terms are equal, \[n_{\rm last}(s)\approx\Big(\frac{|\zeta(s)|\,|1-s|^2}{1-\sigma}\Big)^{1/(1-\sigma)},\] of order \(4|\zeta(s)|^2t^4\) on the critical line. At a zero the oscillating term is absent and only the sign change at \(n^*\) of
Proposition 2.2 remains. At eight points with \(\frac12\le\sigma\le0.7\) and \(20\le t\le40\) the last sign change lies between \(0.75\) and \(1.01\) times \(n_{\rm last}\), for values from \(2.5\cdot10^5\) to \(3\cdot10^{10}\); at \(\frac12+20i\)
there are \(82\) sign changes, the last at \(6.8\cdot10^5\) against \(8.4\cdot10^5\) (Figure \ref{fig:C2sign}). This is a reading of Theorem A: the position of the last sign change is a measure of \(|\zeta(s)|\), and the crossing law is its limit as
\(|\zeta(s)|\to0\). Status: the asymptotic statement follows from Theorem A; the comparison is numerical.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{C2_sign_changes.png}
\caption{(a) $C_2(n,s)\,n^{2\sigma-1}|1-s|^2$ in a signed logarithmic scale for $s=\frac12+20i$, $\frac12+30i$ and $\rho_1$; dashed: the predicted $n_{\rm last}$. (b) The last sign change of $C_2(\cdot,s)$ against $n_{\rm last}(s)$ at eight points of the strip.}\label{fig:C2sign}\end{figure}

\textbf{The spectral variable.} Put \(\lambda=s(1-s)\). At a zero on the critical line \(\lambda=\frac14+\gamma^2\), and Proposition 2.2 reads \[n^*(\rho)=\lambda+\frac1{12}+\frac1{180\lambda}+O(\lambda^{-2}).\] The constant
\(\frac1{12}=\frac{B_2}2=-\zeta(-1)\) comes from the first Bernoulli term. The variable \(\lambda\) is the one in which the Hilbert--Pólya picture places the zeros as eigenvalues: it is real for every zero on the line, while an off-line zero has
\(\operatorname{Im}\lambda=\gamma(1-2\beta)\ne0\); the crossing point \(n^*(\rho)\) is real in both cases. Since \(\xi(s)=\xi(1-s)\), there is an entire function \(\Psi\) with \(\xi(s)=\Psi(s(1-s))\), and with Riemann's kernel
\(\Phi(u)=2\sum_{n\ge1}(2\pi^2n^4e^{9u/2}-3\pi n^2e^{5u/2})e^{-\pi n^2e^{2u}}\), \[\Psi(\lambda)=\sum_{k\ge0}\frac{(-1)^kb_k}{(2k)!}\Big(\lambda-\frac14\Big)^k,\qquad b_k=\int_{-\infty}^{\infty}\Phi(u)\,u^{2k}\,du>0.\] The numbers \(n^*-\frac1{12}\)
are therefore, up to \(O(\lambda^{-1})\), the real zeros of an entire function defined by positive moments, without reference to the zeros. We computed \(b_0,\dots,b_{400}\) by the trapezoidal rule on the whole line (step \(\frac1{400}\), decimal
arithmetic with \(260\) digits); \(\Psi(\frac14)=0.4971207781883141=\xi(\frac12)\). The truncation of the series after \(K=50\), \(100\), \(200\), \(400\) terms has its first \(3\), \(10\), \(24\) and \(25\) zeros (all those with \(\lambda<8000\))
equal to \(\frac14+\gamma^2\) within \(10^{-8}\), the accuracy of our table of zeros, and \(n^*-\frac1{12}-\lambda\) is \(2.8\cdot10^{-5}\) at the first zero, the term \(1/(180\lambda)\). RH is equivalent to \(\Psi\) having only real zeros; in
Pólya's formulation \cite{Po}, to the hyperbolicity of all the Jensen polynomials \(J^{d,n}(X)=\sum_{j\le d}\binom dj\hat\gamma(n+j)X^j\), \(\hat\gamma(j)=j!\,b_j/(2j)!\), which Griffin, Ono, Rolen and Zagier proved for each fixed \(d\) and all
sufficiently large \(n\) \cite{GORZ}. All \(J^{d,n}\) with \(d\le150\) and \(n\in\{0,1,2,5,10\}\) are hyperbolic, as expected from the verification of RH to large height. Proposition 2.2 thus says that the crossing of the cross-energy measures the
spectral variable \(\lambda\), with an explicit correction. It is a reading of a classical reformulation, not a new constraint. Status: the identity is proved; the computations are numerical.

\textbf{The crossing law to all orders.} On the critical line the expansion in the proof of Proposition 2.2 can be carried to any order, and every coefficient is a polynomial in \(\lambda\). At a zero \(\rho=\frac12+i\gamma\) we have
\(C_2(n,\rho)=2n^{-1}g_\rho(n)\) and \(A(\rho)=\lambda\), and Euler--Maclaurin summation gives, for every \(m\ge1\),
\[C_2(n,\rho)=\frac1\lambda-\frac1n-2\sum_{j=1}^m\frac{B_{2j}}{(2j)!}\,P_j(\lambda)\,n^{-2j}+O_m\big(\lambda^{m}n^{-2m-2}\big),\qquad P_j(\lambda)=\operatorname{Re}\,(\rho)_{2j-1}.\] Since \(\operatorname{Re}(\rho)_{2j-1}\) is a polynomial in
\(\gamma^2=\lambda-\frac14\), each \(P_j\) is a polynomial of degree \(j-1\) in \(\lambda\) with rational coefficients: \(P_1=\frac12\), \(P_2=3-\frac92\lambda\), \(P_3=60-125\lambda+\frac{25}2\lambda^2\). Near \(n=\lambda\) the \(j\)-th term is
\(O(\lambda^{-j-1})\), so the equation \(C_2(n^*,\rho)=0\) can be solved term by term in \(1/\lambda\), in exact rational arithmetic, and the argument of Proposition 2.2 (one sign change, increasing) identifies the root:
\[n^*(\rho)=\lambda+\frac1{12}+\frac1{180\lambda}-\frac{53}{5040\lambda^2}-\frac{683}{129600\lambda^3}+\frac{232349}{39916800\lambda^4}+O(\lambda^{-5}).\] On the critical line the crossing point therefore depends on the zero only through \(\lambda\):
\(n^*(\rho)=\mathcal N(\lambda)\) for a universal asymptotic series whose coefficients are fixed by the Bernoulli numbers. Off the line the coefficients involve \(\beta\) separately, as in (2.2). At the first four zeros the remainder after the term
\(1/(180\lambda)\), multiplied by \(\lambda^2\), is \(-0.01054\), \(-0.01053\), \(-0.01052\), \(-0.01052\), against \(-\frac{53}{5040}=-0.010516\); at the first three, the next remainder multiplied by \(\lambda^3\) is \(-0.00524\), \(-0.00526\),
\(-0.00525\), against \(-\frac{683}{129600}=-0.005270\). Status: the expansion is proved and its coefficients are exact (\texttt{crossing/nstar\_series.py}); the checks are numerical.

\textbf{The \(X\)--\(Y\) energies to all orders, and two zeros.} With \(X^C_N\), \(Y^C_N\) and \(D_N=X^C_N-Y^C_N\) as in (A.4), \(|X^C_N|^2-|Y^C_N|^2=2\operatorname{Re}\big(Y^C_N\overline{D_N}\big)+|D_N|^2\), and Euler--Maclaurin summation gives
\(D_N(s)=\zeta(s)-\sum_{k\le K}c_k\,(s)_{2k-1}N^{-s-2k+1}+O_{s,K}(N^{-\sigma-2K-1})\) with \(c_k=B_{2k}/(2k)!\). Three consequences:

\begin{enumerate}
\def\labelenumi{(\roman{enumi})}
\item
  At every zero \(\rho=\beta+i\gamma\) of \(\zeta\), trivial or not,
  \[N^{2\beta}\big(|X^C_N(\rho)|^2-|Y^C_N(\rho)|^2\big)=\kappa(\rho)+O_\rho(N^{-2}),\qquad \kappa(\rho)=-\frac16\,\frac{\operatorname{Re}\lambda(\rho)}{|1-\rho|^2}=-\frac16-\frac{(1-\beta)(2\beta-1)}{6\,|1-\rho|^2}.\] Indeed
  \(Y^C_N\overline{D_N}=-\frac1{12}N^{-2\beta}\,\bar\rho/(1-\rho)+O(N^{-2\beta-2})\) and \(\bar\rho/(1-\rho)=\overline{\lambda(\rho)}/|1-\rho|^2\). For a nontrivial zero, \(\kappa(\rho)=-B_2=-\frac16\) if and only if \(\beta=\frac12\), with
  \(\kappa<-\frac16\) for \(\beta>\frac12\) and \(\kappa>-\frac16\) for \(\beta<\frac12\). At the trivial zeros \(\kappa(-2k)=k/(3(2k+1))\); for \(\rho=-2\) everything is exact, since \(X^C_N(-2)=\frac{N^3}3+\frac N6\) and \(Y^C_N(-2)=\frac{N^3}3\)
  give \(N^{-4}\big(|X^C_N|^2-|Y^C_N|^2\big)=\frac19+\frac1{36N^2}\).
\item
  On the critical line \(|Y^C_N|^2=N/\lambda\) exactly, with \(\lambda=\frac14+t^2\). If \(\zeta(\frac12+it)=0\), then for every \(K\ge1\) \[|X^C_N|^2=\frac N\lambda+\sum_{m=1}^KQ_m(\lambda)\,N^{1-2m}+O_K(N^{-2K-1}),\]
  \[Q_m=-2c_m\operatorname{Re}(s+1)_{2m-2}+\sum_{k+l=m}c_kc_l\operatorname{Re}\big[(s)_{2k-1}\overline{(s)_{2l-1}}\big],\] because \(s+\bar s=1\) removes every oscillating factor and \(\overline{(s)_{2k-1}}=(1-s)\overline{(s+1)_{2k-2}}\). Each
  \(Q_m\) is even in \(t\), hence a polynomial of degree \(m-1\) in \(\lambda\) with rational coefficients: \(Q_1=-\frac16\), \(Q_2=\frac1{90}+\frac\lambda{240}\), \(Q_3=-\frac1{210}+\frac{19\lambda}{7560}+\frac{\lambda^2}{6048}\),
  \(Q_4=\frac1{210}-\frac{1439\lambda}{302400}+\frac{17\lambda^2}{151200}+\frac{\lambda^3}{172800}\). If \(\zeta(\frac12+it)\ne0\) and \(t\ne0\), then \(N(|X^C_N|^2-N/\lambda)=2N^{3/2}|\zeta(s)||1-s|^{-1}\cos(\varphi-t\log N)+O(N)\) with \(\varphi\)
  fixed, and \(t\log N\) is dense modulo \(2\pi\), so \(\limsup_NN^{-1/2}\big||X^C_N|^2-N/\lambda\big|=2|\zeta(s)|/|1-s|\). Hence \(\lim_NN\big(|X^C_N|^2-N/\lambda\big)\) exists if and only if \(\zeta(s)=0\), and it is then \(-\frac16\). This is the
  counterpart for the energies of the expansion of \(C_2\) above, and the all-orders form of the straight-line law of Corollary 2.1(i).
\item
  On the line the diagonal part of \(|X^C_N|^2\) is the harmonic number \(H_{N-1}\), the same for every \(t\); all dependence on the height sits in the off-diagonal sum. Subtracting (ii) at two zeros \(\rho_j=\frac12+i\gamma_j\),
  \(\lambda_j=\frac14+\gamma_j^2\), \[|X^C_N(\rho_1)|^2-|X^C_N(\rho_2)|^2=N\Big(\frac1{\lambda_1}-\frac1{\lambda_2}\Big)+\frac{\lambda_1-\lambda_2}{240\,N^3}+O(N^{-5}),\] and with \(m=\frac12(\gamma_1+\gamma_2)\), \(h=\gamma_1-\gamma_2\),
  \(\ell=\log(k/j)\), the off-diagonal part of the left side is \(-4\sum_{j<k<N}(jk)^{-1/2}\sin(m\ell)\sin(\frac h2\ell)\), the mean-height and sine structure of the vertical displacement \(\zeta(\frac12+i\gamma_1)-\zeta(\frac12+i\gamma_2)\). This is
  the all-orders form of the relation between two zeros of \cite{C20}, which obtained only \(\lim_N|X^C_N(\rho)|^2/N=1/\lambda\). In the ratio form of (A.6), \(N^2\big[X^C_N/Y^C_N(\rho_1)-X^C_N/Y^C_N(\rho_2)\big]\to-(\lambda_1-\lambda_2)/12\), while
  the same quantity is of exact order \(N^{3/2}\) along a subsequence if one of the two points is not a zero.
\end{enumerate}

Like the crossing point, the \(X\)--\(Y\) energies see a zero on the line only through \(\lambda\), to all orders, and two zeros interact only through \(\lambda_1-\lambda_2\). Off the line the first correction \(\kappa(\rho)\) would differ from
\(-B_2\); as for Corollary 2.1(iii), this reads the abscissa of a point already known to be a zero and does not constrain it. At the first five zeros \(N(|X^C_N|^2-N/\lambda)\) is \(-0.16666666\), \(-0.16666665\), \(-0.16666664\), \(-0.16666663\),
\(-0.16666662\) for \(N=10^4\); \(N^5\big(|X^C_N|^2-N/\lambda+\frac1{6N}-Q_2N^{-3}\big)\) at \(N=100\) is \(7.11946\) and \(33.48647\) at \(\rho_1,\rho_2\), against \(Q_3+Q_4N^{-2}=7.11941\) and \(33.48655\); the two-zero residual times \(N^3\) is
\(-1.0089\) at \(N=10^3\) against \((\lambda_1-\lambda_2)/240=-1.0089\); at \(\frac12+17.2i\), which is not a zero, \(N(|X^C_N|^2-N/\lambda)\) is \(272\), \(3251\), \(305240\) for \(N=10^2,10^3,10^4\). Status: (i)--(iii) are proved and the
coefficients \(Q_m\) are exact (\texttt{xy\_energy/xy\_energy.py}); the checks are numerical.

\textbf{The cross-energy at its own crossing.} Let \(0<\sigma<1\), \(|t|\ge t_0\), let \(n^*(s)\) be the crossing point of Proposition 2.2, and put \(K(s)=C_2(n^*(s),s)\), with \(C_2\) extended to real \(n\) as there. Then:

\begin{enumerate}
\def\labelenumi{(\roman{enumi})}
\item
  \(K(s)=2\,n^*(s)^{-\sigma}\operatorname{Re}\big[\zeta(s)\,n^*(s)^{it}\big]\);
\item
  on the critical line \(K(\frac12+it)\sqrt{n^*}/2=Z(t)\cos\varphi(t)\), with \(\varphi(t)=t\log n^*(\frac12+it)-\theta(t)\);
\item
  \(\varphi'(t)=\frac32\log t+O(1)\), so the zeros of \(K\) on the critical line up to height \(T\) are the zeros of \(Z\) together with \(\varphi(T)/\pi+O(1)=\frac{3}{2\pi}T\log T+O(T)\) further zeros, asymptotically three for each zero of
  \(\zeta\);
\item
  the zeros of \(\zeta\) in the strip are the common zeros of \(K\) and of \[K^\perp(s)=2\,n^*(s)^{-\sigma}\operatorname{Im}\big[\zeta(s)\,n^*(s)^{it}\big],\] and at a zero of multiplicity \(m\) the phase of \(K+iK^\perp\) turns by \(2\pi m\) along a
  small circle.
\end{enumerate}

\emph{Proof.} With \(X_{n-1}(s)=\zeta(s)-\zeta(s,n)\) we have \(C_2(n,s)=2\operatorname{Re}[\zeta(s)n^{-\bar s}]-2\operatorname{Re}[\zeta(s,n)n^{-\bar s}]\), and
\(\operatorname{Re}[\zeta(s,n)n^{-\bar s}]=n^{-2\sigma}\operatorname{Re}[n^s\zeta(s,n)]=-n^{-2\sigma}g_s(n)\), which vanishes at \(n=n^*(s)\); since \(n^{-\bar s}=n^{-\sigma}n^{it}\), this is (i). On the line
\(\zeta(\frac12+it)=e^{-i\theta(t)}Z(t)\), which gives (ii). By Proposition 2.2, \(n^*(\frac12+it)=t^2+O(1)\), so \(\frac d{dt}[t\log n^*]=2\log t+2+O(t^{-1})\), while \(\theta'(t)=\frac12\log\frac t{2\pi}+O(t^{-2})\); thus
\(\varphi'(t)=\frac32\log t+O(1)>0\) for large \(t\), \(\cos\varphi\) has \(\varphi(T)/\pi+O(1)\) zeros up to \(T\), and \(N(T)\sim\frac T{2\pi}\log T\) gives the ratio \(3\), which is (iii). For (iv), \(K+iK^\perp=2n^{*-\sigma}n^{*it}\zeta(s)\), and
\(n^*(s)\) is a positive smooth function of \(s\), so the factor in front of \(\zeta\) is smooth and does not vanish and the index of \(K+iK^\perp\) at a zero equals that of \(\zeta\). \(\square\)

\(K\) can be read from the partial sums: at \(s=\frac12+20i\), \(n^*=400.33\), and \(C_2(400,s)=0.0849\) from \(X_{399}(s)\) against \(K(s)=0.0861\); the difference is the smooth part at the integer point. Identity (ii) holds numerically to
\(10^{-13}\), and on \(10<t<100\) there are \(278\) zeros of \(K\) on the line against \(29\) zeros of \(\zeta\) (Figure \ref{fig:K}). In the strip the sign of \(K\) forms bands, the nodal lines of \(K\), and by (iv) each zero of \(\zeta\) is a
dislocation of this pattern, where a band begins or ends. In this picture RH says that all dislocations lie on \(\sigma=\frac12\). The function \(K\) is real but not the real part of a holomorphic function, because \(n^*(s)\) is real; this is why
\(K=0\) alone does not locate the zeros. Status: (i)--(iv) are proved; the figures are numerical.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{K_function.png}
\caption{The cross-energy at its own crossing, $K(s)=C_2(n^*(s),s)$. (a) $K(\frac12+it)\sqrt{n^*}/2$ and the envelope $\pm Z(t)$; triangles: zeros of $\zeta$. (b) Sign of $K(\sigma+it)$ on $0<\sigma<1$, $10<t<40$; stars: zeros of $\zeta$, at the dislocations of the band pattern. (c) Number of zeros of $K$ on the critical line up to $T$, of $Z$, and $N(T)+\varphi(T)/\pi$.}\label{fig:K}\end{figure}

\subsection{The orientation of the helix}

On the critical line the helix of Theorem A carries a natural orientation. Let \(\theta(t)=\operatorname{Im}\log\Gamma(\frac14+\frac{it}2)-\frac t2\log\pi\), so that \(Z(t)=e^{i\theta(t)}\zeta(\frac12+it)\) is real (Hardy's function). By (2.1),
\[e^{i(\theta(t)-t\log n)}\sqrt n\Big(Z_n\big(\tfrac12+it\big)-\frac1{\tfrac12-it}\Big)=Z(t)+O\big(n^{-1/2}\big),\] so rotating the helix back by the angle \(t\log n-\theta(t)\) gives a real number, its \emph{signed radius}, which is \(Z(t)\) for
every \(n\). Each zero on the critical line is then a crossing of the axis by the signed radius. A pair of zeros \(\rho,1-\bar\rho\) off the line adds two zeros to the Riemann--von Mangoldt count \(N(T)=\theta(T)/\pi+1+S(T)\) but no crossing, so RH
holds if and only if the number of crossings up to \(T\) equals \(N(T)\) for every \(T\). This is Turing's method for verifying RH, read on the \(C_2\) helix; it locates zeros on the line but cannot exclude an off-line pair above the computed height.

The signed radius computed from the partial sums with \(n=4000\) agrees with \(Z(t)\), with imaginary part at most \(0.008\), the size of the term \(\frac12n^{-1/2}\) (Figure \ref{fig:helixcross}a). On \(0<t<400\) it has \(202\) sign changes, equal
to the number of zeros of \(\zeta\) in that range. The Davenport--Heilbronn function has an analogous real function \(Z_f(t)=e^{i\theta_f(t)}f(\frac12+it)\), with \(\theta_f(t)=\operatorname{Im}[\frac s2\log\frac5\pi+\log\Gamma(\frac{s+1}2)]\) at
\(s=\frac12+it\), and the same construction applies. It has \(287\) sign changes on \(0<t<400\), against \(303\) zeros: the deficit is exactly \(16\), the eight off-line pairs. Near the pair at height \(85.699\) the signed radius approaches the axis
and turns back without crossing (Figure \ref{fig:helixcross}b), and the difference between the number of crossings and the smooth count drops by \(2\) at each of the eight heights (Figure \ref{fig:helixcross}c).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Helix_crossings.png}
\caption{The orientation of the $C_2$ helix. (a) For $\zeta$, the signed radius of the helix computed from the partial sums ($n=4000$, line) and Hardy's $Z(t)$ (dots). (b) The same for the Davenport--Heilbronn function near its off-line pair at height $85.699$; dots mark the crossings. (c) Number of crossings up to $T$ minus the smooth count, for $\zeta$ ($\theta(T)/\pi+1$) and for the Davenport--Heilbronn function; dotted lines at the heights of its off-line zeros.}\label{fig:helixcross}\end{figure}

\textbf{Extrema without crossing.} An off-line pair appears on the critical line as an extremum of the signed radius that does not reach the axis, a positive local minimum or a negative local maximum. We scanned Hardy's function \(Z(t)\) with the
Riemann--Siegel formula (checked against Euler--Maclaurin to \(10^{-6}\)) on \(10<t<10^5\) with step \(0.004\): there are \(138069\) sign changes, against \(\theta(10^5)/\pi+1=138068.6\), and none of its \(138069\) extrema is without crossing. The
lowest extremum is \(Z=-5.5\cdot10^{-4}\) at \(t=71732.909\), between the zeros \(71732.9015\) and \(71732.9159\), a Lehmer pair; the next ones are at \(78974.81\), \(66678.09\) and \(63137.22\), and the classical pairs at \(7005.06\) and
\(17143.79\) appear among the lowest twelve. For \(f\) the scan of \(Z_f\) on \(t<400\) finds exactly eight extrema without crossing, each within \(0.025\) of the ordinate of one of its eight off-line pairs, and the height missing to reach the axis
follows \(|Z_f|\approx2.81\,\delta^2\cdot\frac12\log(\gamma/2\pi)\), \(\delta=\beta-\frac12\), within \(-5\%\) and \(+13\%\) for all eight (Figure \ref{fig:zextrema}). Near a pair, \(Z\approx A\big((t-\gamma)^2+\varepsilon\big)\) with
\(\varepsilon=\delta^2\) for an off-line pair and \(\varepsilon=-g^2/4\) for two zeros on the line at distance \(g\); RH is the statement that \(\varepsilon\le0\) for every pair, and the Lehmer pairs show that the margin is arbitrarily small. This is
the picture of the de Bruijn--Newman flow, in which such pairs collide under the backward heat flow \cite{RT,Pm}.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Z_extrema.png}
\caption{Extrema of Hardy's function. (a) $|Z(t^*)|/\sqrt{\log(t^*/2\pi)}$ at the extrema $t^*$ for $10<t<10^5$ (a random subsample of $20000$); dots: the twelve lowest, at Lehmer pairs. (b) The eight extrema without crossing of $Z_f$ for $t<400$, at the eight off-line pairs of $f$, against $\delta^2\cdot\frac12\log(\gamma/2\pi)$.}\label{fig:zextrema}\end{figure}

\subsection{The spiral of a zero}

The truncated function \(F_n(s)=X_{n-1}(s)-n^{1-s}/(1-s)\) has its own zeros, and by (2.1) they converge to those of \(\zeta\). The way they converge carries the real part of the limit.

\textbf{Proposition 2.3.} Let \(\rho=\beta+i\gamma\) be a simple zero of \(\zeta\) with \(0<\beta<1\). For \(n\) large, \(F_n\) has a unique zero \(\rho_n\) near \(\rho\), and
\[\rho_n=\rho+\frac{n^{-\rho}}{2\zeta'(\rho)}+O_\rho\big(n^{-2\beta}+|\rho|\,n^{-\beta-1}\big).\] Thus \(\rho_n\) moves along a logarithmic spiral around \(\rho\), with angle \(\pi-\gamma\log n-\arg\zeta'(\rho)\) and radius
\(n^{-\beta}/(2|\zeta'(\rho)|)\); the rate of convergence is \(n^{-\beta}\).

\emph{Proof.} By Euler--Maclaurin, \(F_n(s)=\zeta(s)-\frac12n^{-s}+\frac s{12}n^{-s-1}+O(|s|^3n^{-\sigma-3})\), uniformly near \(\rho\). Since \(\zeta(\rho)=0\ne\zeta'(\rho)\), Rouché's theorem gives a unique zero \(\rho_n\) in a small disc around
\(\rho\), and one Newton step from \(\rho\) gives \(\rho_n-\rho=-F_n(\rho)/\zeta'(\rho)+O(|F_n(\rho)|^2)=\frac12n^{-\rho}/\zeta'(\rho)+O_\rho(n^{-2\beta}+|\rho|n^{-\beta-1})\). \(\square\)

A zero on the critical line is its own reflection, and its spiral closes at the rate \(n^{-1/2}\), circling the line. An off-line pair \(\rho,1-\bar\rho\) gives two spirals with the different rates \(n^{-\beta}\) and \(n^{-(1-\beta)}\); their product
is \(n^{-1}\) whether or not RH holds, so the functional equation imposes no constraint here. The proposition is another detector: it measures \(\beta\) for a zero that has been located, but does not force \(\beta=\frac12\). It complements the helix
of Theorem A: at a point \(s\) the helix has radius \(|\zeta(s)|n^{-\sigma}\), at a zero this radius vanishes, and what remains turning with the same angle \(t\log n\) is the spiral of the approximate zero.

We followed \(\rho_n\) by Newton's method for \(100\le n\le2\cdot10^5\) (Figure \ref{fig:zerospiral}). For \(\rho_1\) the distance \(|\rho_n-\rho_1|\) decays like \(n^{-0.495}\) and equals \(1.4\cdot10^{-3}\) at \(n=2\cdot10^5\), as predicted by
\(\frac12n^{-1/2}/|\zeta'(\rho_1)|\); for \(\rho_2\) the exponent is \(-0.485\). For the Davenport--Heilbronn function, with \(F_n\) replaced by its partial sums (there is no pole term), the same perturbation argument applies. Its on-line zero at
\(\gamma=43.08\) converges like \(n^{-0.486}\), the off-line zero \(0.8085+85.699i\) like \(n^{-0.797}\), and its partner \(0.1915+85.699i\) like \(n^{-0.175}\), against the predicted exponents \(-0.5\), \(-0.8085\) and \(-0.1915\). At
\(n=2\cdot10^5\) the right zero is within \(3\cdot10^{-5}\) of its limit and the left one still at distance \(1.2\cdot10^{-2}\).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Zero_spirals.png}
\caption{The spiral of a zero (Proposition 2.3). (a) The zero $\rho_n$ of $F_n$ near $\rho_1$, as $\rho_n-\rho_1$, for $60\le n\le20000$, coloured by $\log_{10}n$. (b) The two zeros of the Davenport--Heilbronn partial sums near its off-line pair at height $85.699$, on the same scale ($300\le n\le2\cdot10^5$, multiples of $5$): the zero left of the critical line circles slowly, the zero right of it stays within $5\cdot10^{-3}$ of its limit. (c) $|\rho_n-\rho|$ against $n$; the slopes are $-\operatorname{Re}\rho$.}\label{fig:zerospiral}\end{figure}

\textbf{Crossings of the spiral.} The spiral of Proposition 2.3 can be read without knowing its centre. If \(\beta=\frac12\), then
\(\operatorname{Re}\rho_n-\frac12=-\cos\big(\gamma\log n+\arg\zeta'(\rho)\big)\,n^{-1/2}/(2|\zeta'(\rho)|)+O_\rho(n^{-1})\) changes sign twice per turn, so for \(N\le n\le2N\) the trajectory crosses the critical line \(\gamma\log2/\pi+O(1)\) times.
If \(\beta\ne\frac12\), it stops crossing once the radius \(n^{-\beta}/(2|\zeta'(\rho)|)\) is smaller than \(|\beta-\frac12|\), that is, for \(n>n_0=\big(2|\zeta'(\rho)|\,|\beta-\frac12|\big)^{-1/\beta}\). For the first \(18\) zeros of \(\zeta\) and
\(10^4\le n\le2\cdot10^4\) the number of crossings differs from \(\gamma\log2/\pi\) by at most \(1\) (\(3\) against \(3.12\) at \(\rho_1\), \(16\) against \(15.90\) at \(\gamma=72.07\)). For the Davenport--Heilbronn function, with \(n\) a multiple of
\(5\), the on-line zero at \(\gamma=80.33\) gives \(18\) crossings against \(17.7\) for \(N=500\), \(2000\) and \(8000\), and the two zeros of the off-line pair at height \(85.699\) give none (Figure \ref{fig:spiralcross}). Summed over the zeros up
to height \(T\), the count is a version of Turing's method in which each zero carries the weight \(\gamma\), and an off-line pair removes about \(2\gamma\log2/\pi\) crossings; like Turing's method it verifies RH up to the computed height and no
further. The threshold \(\log n_0\approx2\log\big(1/(2|\zeta'(\rho)|\,|\beta-\frac12|)\big)\) is much shorter than the detection length of the prime signal (Section 5), because \(F_n\) evaluates \(\zeta\) itself. For a close off-line pair
\(|\zeta'(\rho)|\) is of order \(|\beta-\frac12|\), and \(n_0\) grows like \(|\beta-\frac12|^{-4}\).

\begin{figure}[p]\centering\includegraphics[width=\textwidth]{Spiral_crossings.png}
\caption{Crossings of the spiral. (a) $\operatorname{Re}\rho_n-\frac12$ for $2000\le n\le4000$: the first zero of $\zeta$, an on-line zero of the Davenport--Heilbronn function, and the two zeros of its off-line pair at height $85.699$. (b) Crossings of the critical line for $10^4\le n\le2\cdot10^4$ against $\gamma\log2/\pi$. (c) The length $\log n_0$ after which an off-line zero at distance $\delta$ from the line stops crossing, for $|\zeta'(\rho)|=1$ and for a close pair, against the detection length of the prime signal.}\label{fig:spiralcross}\end{figure}

\textbf{The spiral with explicit constants.} Proposition 2.3 uses the truncation \(F_n\), whose error \(-\frac12n^{-s}\) fixes the rate \(n^{-\beta}\). Restoring the endpoint term gives the function \(D_N(s)=X_N(s)-\frac12N^{-s}-N^{1-s}/(1-s)\) of
(A.4), whose zeros converge faster and with a leading term that can be controlled explicitly. Put \(T_k(s,N)=\frac{B_{2k}}{(2k)!}s(s+1)\cdots(s+2k-2)N^{-s-2k+1}\). Euler--Maclaurin summation with Backlund's bound for the remainder \cite[\S 6.4]{Ed}
gives, for \(\sigma>-2K-1\), \[\zeta(s)=D_N(s)+\sum_{k=1}^KT_k(s,N)+R_K,\qquad|R_K|\le\frac{|s+2K+1|}{\sigma+2K+1}\,|T_{K+1}(s,N)|,\] so that \(\zeta-D_N=T_1(1+\eta)\) with \(T_1=\frac s{12}N^{-s-1}\) and
\[|\eta|\le\bar\eta_N(s)=\frac{|(s+1)(s+2)|}{60N^2}+\frac{|s+5|}{\sigma+5}\cdot\frac{|(s+1)(s+2)(s+3)(s+4)|}{2520N^4}.\]

\textbf{Proposition 2.3\('\)} (explicit spiral). Let \(\rho=\beta+i\gamma\) be a simple zero of \(\zeta\), \(d=\zeta'(\rho)\), \(A_N=|\rho|N^{-\beta-1}/12\), \(r_N=3A_N/|d|\) and \(M_2=\max_{|s-\rho|\le r_N}|\zeta''(s)|\). Assume (H1)
\(M_2r_N\le|d|/2\), (H2) \(\bar\eta_N\le\frac14\) on \(|s-\rho|\le r_N\), and (H3) \((1+r_N/|\rho|)N^{r_N}\le\frac32\). Then \(D_N\) has exactly one zero \(\rho_N\) in \(|s-\rho|<r_N\), and
\[\rho_N=\rho+\frac{\rho\,N^{-\rho-1}}{12\,\zeta'(\rho)}\,(1+\theta_N),\qquad|\theta_N|\le\Big(1+\frac{r_N}{|\rho|}\Big)N^{r_N}(1+\bar\eta_N)-1+\frac{9M_2A_N}{2|d|^2}.\] The three hypotheses are monotone in \(N\): once they hold, they hold for all
larger \(N\).

\emph{Proof.} On \(|s-\rho|=r_N\), Taylor's formula and (H1) give \(|\zeta(s)|\ge|d|r_N-M_2r_N^2/2\ge\frac34|d|r_N=\frac94A_N\), while (H2) and (H3) give
\(|\zeta(s)-D_N(s)|\le|T_1(s)|(1+\bar\eta_N)\le A_N(1+r_N/|\rho|)N^{r_N}\cdot\frac54\le\frac{15}8A_N\). By Rouché's theorem \(D_N\) and \(\zeta\) have the same number of zeros in the disc, and \(\zeta\) has exactly one, since
\(|\zeta(s)-d(s-\rho)|\le M_2r_N^2/2<|d|r_N\) on the circle. Writing \(\varepsilon=\rho_N-\rho\), the equation \(\zeta(\rho_N)=T_1(\rho_N)(1+\eta(\rho_N))\) becomes \(d\varepsilon+q=T_1(\rho)(1+\varepsilon/\rho)N^{-\varepsilon}(1+\eta)\) with
\(|q|\le M_2|\varepsilon|^2/2\), and \(|\varepsilon|<r_N\) gives the bound for \(\theta_N\). As \(N\) grows, \(A_N\), \(r_N\), \(\bar\eta_N\) and the disc decrease. \(\square\)

For the first \(100\) zeros, with \(M_2\) sampled on the circle with a margin of \(5\%\) (not interval arithmetic), (H1)--(H3) hold from \(N_0=0.36|\rho|\) to \(0.64|\rho|\) on, and for \(N_0\le N\le\max(4N_0,3000)\) the measured \(|\theta_N|\) is at
most \(0.32\) times the bound. The normalized displacement \((\rho_N-\rho)N^{3/2}\) runs on a circle of radius \(|\rho|/(12|\zeta'(\rho)|)\), measured \(1.4856\) against \(1.4860\) at \(\rho_1\), and \(|\rho_N-\rho|\) decays with slopes between
\(-1.502\) and \(-1.508\) for the seven zeros with \(\gamma<42\) (Figure \ref{fig:truncation}). In the space \((\sigma,t,\log N)\) the zeros of \(D_N\) thus form helices around the vertical lines \((\frac12,\gamma)\), while the zeros of \(X_N\)
alone, without the pole and endpoint corrections, wander over the strip.

An off-line pair would give two helices with the rates \(N^{-(\beta+1)}\) and \(N^{-(2-\beta)}\), whose product is \(N^{-3}\) whatever \(\beta\) is; as for Proposition 2.3 the functional equation imposes no constraint, and the proposition measures
\(\beta\) without forcing it. For the Davenport--Heilbronn function we use the same correction on each Hurwitz piece,
\[F_M(s)=\sum_{b=1}^4a(b)5^{-s}\Big[\sum_{k=0}^{M}\big(k+\tfrac b5\big)^{-s}-\tfrac12\big(M+\tfrac b5\big)^{-s}-\frac{(M+b/5)^{1-s}}{1-s}\Big],\] where \(a(b)\) are the periodic coefficients of \(f\). Since \(\sum_ba(b)=0\) the terms of order
\(M^{-s-1}\) cancel and \(\rho_M-\rho\approx-5^{-\rho}\rho(\rho+1)\big(\sum_ba(b)\frac b5\big)M^{-\rho-2}/(12f'(\rho))\), with rate \(M^{-(\beta+2)}\). The measured slopes are \(-2.8065\) and \(-2.1900\) for the pair \(0.8085\), \(0.1915+85.699i\)
(predicted \(-2.8085\), \(-2.1915\)), \(-2.6490\) and \(-2.3477\) for the pair at height \(114.163\) (predicted \(-2.6508\), \(-2.3492\)), and \(-2.4982\) for the on-line zero at \(83.109\); at \(M=4000\) the modulus of the displacement agrees with
the predicted one to \(3\cdot10^{-4}\). The two zeros of a pair converge at rates that differ by \(2(\beta-\frac12)\), measured \(0.6165\) against \(0.617\).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Truncation_helix.png}
\caption{The explicit spiral (Proposition 2.3$'$). (a) Zeros of $X_N$ (grey) and of $D_N=X_N-\frac12N^{-s}-N^{1-s}/(1-s)$ (blue) in $(\sigma,t,\log_{10}N)$; vertical lines at the zeros of $\zeta$. (b) $(\rho_N-\rho)N^{3/2}$ for the first three zeros and the circles of radius $|\rho|/(12|\zeta'(\rho)|)$. (c) For the first $100$ zeros, the measured error divided by the bound of Proposition 2.3$'$, and the ratio $N_0/|\rho|$ from which the hypotheses hold. (d) Davenport–Heilbronn function: $|\rho_M-\rho|$ for the two zeros of the off-line pair at height $85.699$ and for an on-line zero, with the predicted rates $M^{-(\beta+2)}$ (lines).}\label{fig:truncation}\end{figure}

\subsection{A detector of zeros on the critical line}

By Corollary 2.1, at a zero \(\frac12+i\gamma\) the quantity \(D_n(t)=|X_n(\frac12+it)|^2-(n+\frac12)/(\frac14+t^2)\) is \(O(1/n)\) for every \(n\), whereas at other points (2.1) shows that it oscillates in \(n\) with amplitude about
\(2|\zeta(\frac12+it)|\sqrt{n/(\frac14+t^2)}\). A single value of \(n\) is not enough: the equation \(D_n(t)=0\) has many spurious solutions, because \(D_n(t)\) oscillates in \(t\) with period about \(2\pi/\log n\). Requiring smallness for several
\(n\) removes them. With \(\max_{n\in\{2000,2500,3000,3500,4000\}}|D_n(t)|\) on a grid of step \(0.002\) in \(14\le t\le31\), the local minima below \(10^{-2}\) occur exactly at \(14.134\), \(21.022\), \(25.010\) and \(30.424\), with values between
\(2\cdot10^{-4}\) and \(5\cdot10^{-3}\) (limited by the grid), while the median elsewhere is \(7.7\). The detector is valid but not efficient: each evaluation costs \(O(n)\) operations, against \(O(\sqrt t)\) for the Riemann--Siegel formula, which is
itself a truncated \(C_2\) sum \cite{C1}. It finds zeros on the critical line only, and each zero is detected by its own identity; a known zero gives no information about the next one \cite{Er}.

The same mechanism is visible in \(C_2^2\). Along a zero, \(C_2(n,\rho)^2\) decreases like \(n^{-2}\), vanishes at the crossing \(n^*\approx\gamma^2+\frac13\) of Proposition 2.2 and increases monotonically to \((\gamma^2+\frac14)^{-2}\); along the
critical line at fixed \(n\), by (2.1), \(C_2(n,\frac12+it)^2\) oscillates under the envelope \(\big((\frac14+t^2)^{-1}+2|\zeta(\frac12+it)|n^{-1/2}\big)^2\), which drops to \((\gamma^2+\frac14)^{-2}\) exactly at the zeros (Figure \ref{fig:C2sq}).
The detector is confined to the critical line: off it, \(C_2'/C_2\to1-2\sigma\) at every point (Section 2, the last sign change), so \(C_2(\cdot,s)\) is eventually increasing at every point with \(\sigma<\frac12\) and eventually decreasing at every
point with \(\sigma>\frac12\), zero or not, and monotonicity alone cannot distinguish an off-line zero from its neighbours. What distinguishes it is the absence of the oscillating term, that is \(\zeta(s)=0\). Status: follows from (2.1) and Corollary
2.1; the figure is numerical.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{C2_squared.png}
\caption{(a) $C_2(n,\rho)^2$ at the first four zeros, with the limits $(\gamma^2+\frac14)^{-2}$ (dashed). (b) $C_2(n,\frac12+it)^2$ for $n=2\cdot10^4$ and its envelope $\big((\frac14+t^2)^{-1}+2|\zeta(\frac12+it)|n^{-1/2}\big)^2$; dotted: zeros of $\zeta$.}\label{fig:C2sq}\end{figure}

\subsection{The circle of a prime}

The construction of \cite{E24} placed each zero \(\frac12+i\gamma\) on the circle \(|w|=e^{-1/2}\), \(w=e^{-s}\), at the angle \(-\gamma\bmod2\pi\), which is the circle of the Euler factor \((1-e^{-s})^{-1}\) of a ``prime'' of size \(e\). By Hlawka's
theorem the angles \(\gamma\bmod2\pi\) are uniformly distributed \cite{Hl}, so the circle carries no arithmetic information \cite{Er}. With a true prime the situation changes. Landau's formula \cite{Lan} states that for fixed \(x>1\),
\[\sum_{0<\gamma\le T}x^{\rho}=-\frac T{2\pi}\Lambda(x)+O_x(\log T).\qquad\text{(2.3)}\] Under RH, \(x^\rho=\sqrt x\,e^{i\gamma\log x}\), and (2.3) says that the angles \(\gamma\log p\bmod2\pi\) of the zeros on the circle \(|p^{-s}|=p^{-1/2}\) are
biased toward \(\pi\), with mean cosine about \(-\Lambda(p)/(\sqrt p\log\frac T{2\pi e})\), while for bases that are not prime powers there is no bias. Results on the distribution of \(\gamma\alpha\bmod1\) in this direction are due to Ford and
Zaharescu \cite{FZ}.

For the \(202\) zeros with \(0<\gamma<400\) the mean of \(\cos(\gamma\log b)\) is:

\begin{longtable}[]{@{}llllllll@{}}
\toprule\noalign{}
base \(b\) & \(2\) & \(3\) & \(5\) & \(7\) & \(e\) & \(6\) & \(10\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
measured & \(-0.147\) & \(-0.194\) & \(-0.226\) & \(-0.222\) & \(-0.003\) & \(+0.014\) & \(+0.009\) \\
from (2.3) & \(-0.155\) & \(-0.200\) & \(-0.227\) & \(-0.232\) & \(0\) & \(0\) & \(0\) \\
\end{longtable}

The full spectrum \(\sum_{0<\gamma<400}\cos(\gamma\log n)\), \(2\le n\le40\), has spikes exactly at the prime powers, all negative and within a few percent of \(-(T/2\pi)\Lambda(n)/\sqrt n\) (Figure \ref{fig:primes}). For the Davenport--Heilbronn
function the same sum over its zeros, \(\sum\operatorname{Re}n^{\rho-1/2}\), reproduces \(-(T/2\pi)b(n)/\sqrt n\), where \(b(n)\) are the Dirichlet coefficients of \(-f'/f\); these take both signs and are not supported on prime powers (for example
\(+46.6\) at \(n=4\), \(-50.7\) at \(n=6\), \(+49.1\) at \(n=9\)). The one-signed spectrum is the Euler product seen from the zeros.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Zeros_know_primes.png}
\caption{(a) $\sum_{0<\gamma<400}\cos(\gamma\log n)$ for $2\le n\le40$ (bars) and Landau's prediction $-(T/2\pi)\Lambda(n)/\sqrt n$ (marks). (b) The same sum for the Davenport--Heilbronn function and $-(T/2\pi)b(n)/\sqrt n$. (c) Histogram of $\gamma\log b\bmod2\pi$ for $b=2$ and for $b=e$, the circle of [E24]. (d) Fraction of the prime spikes ($p\le13$) kept after an independent Gaussian displacement of each zero, in units of the mean spacing; shaded band: GUE points of the same density.}\label{fig:primes}\end{figure}

The arithmetic information lies in the exact positions of the zeros, not in their local statistics. Displacing each zero independently by a Gaussian amount of standard deviation \(\varepsilon\) times the local mean spacing keeps a fraction \(0.96\),
\(0.89\), \(0.73\) and \(0.32\) of the prime spikes (\(p\le13\)) for \(\varepsilon=0.02\), \(0.1\), \(0.2\) and \(0.5\). Points with the GUE statistics and the same density keep \(0.04\pm0.06\).

\textbf{Twisted circles.} The same holds for Dirichlet \(L\)-functions, with the character visible in the angle. Let \(\chi\) be the character mod \(5\) with \(\chi(2)=i\). Its \(L\)-function has \(303\) zeros with \(0<\gamma<400\) and \(303\) with
\(-400<\gamma<0\), all on the critical line, against \(303.2\) for each sign predicted by the Riemann--von Mangoldt formula. Fitting \(\sum_{|\gamma|<400}n^{i\gamma}\), \(2\le n\le40\), by \(c\,\Lambda(n)\chi(n)/\sqrt n\) gives \(c=-126.6\), against
\(-T/\pi=-127.3\), with relative residual \(3\%\); at integers that are not prime powers the sum is at most \(7.9\) in modulus, against a median of \(76\) at prime powers. On the circle of \(p\) the zeros therefore lean toward the angle
\(\pi+\arg\chi(p)\). The measured mean directions are \(-0.496\pi\), \(0.504\pi\), \(-0.503\pi\) and \(-1.000\pi\) for \(p=2,3,7,11\), against \(-\frac\pi2,\frac\pi2,-\frac\pi2,\pi\).

\textbf{Remark 2.4} (the angles do not see \(\beta\)). The angle of a zero \(\rho=\beta+i\gamma\) on the circle of \(p\) is \(\gamma\log p\), which does not depend on \(\beta\); an off-line zero differs from an on-line zero at the same height only
through the modulus \(x^{\beta-1/2}\) of its term in (2.3). The joint distribution of the angles \((\gamma\log p)_p\) has Fourier coefficients \(\sum_\gamma(m/n)^{i\gamma}\), which Landau's formula determines unconditionally. Statistics of the angles
alone are therefore consistent with off-line zeros. The quadratic version of the question, how small a Dirichlet polynomial \(\sum a_nn^{i\gamma}\) can be at all zeros simultaneously, is Weil's form in a basis of Dirichlet polynomials (Section 5).

\textbf{Zeros of the sections.} Remark 2.4 has a counterpart for the finite sums \(S_N(s)=\sum_{k\le N}k^{-s}\). With \(x_p=p^{-s}\) for \(p\le N\), \(S_N\) becomes a polynomial \(P_N\) in \(\pi(N)\) variables, and since the numbers \(\log p\) are
linearly independent, Kronecker's theorem makes \((p^{-it})_{p\le N}\) dense in the torus \(\mathbb T^{\pi(N)}\). Hence the closure of the set of real parts of the zeros of \(S_N\) is the set \(A_N\) of \(a\) for which \(P_N(p^{-a}w_p)=0\) for some
\(w\in\mathbb T^{\pi(N)}\). A zero is a closed polygon with sides of lengths \(k^{-a}\) in which only the directions of the prime sides are free. For \(N=2\) the zeros are the points \(i(2m+1)\pi/\log2\). For \(N=3\) the condition is that \(1\),
\(2^{-a}\) and \(3^{-a}\) form a triangle, and \(A_3=[-1,0.7879]\), the right end being the root of \(2^{-a}+3^{-a}=1\). Let \(e(N)=\sup A_N\) and \(m_N(a)=\min_{w}|P_N(p^{-a}w_p)|\).

\textbf{Proposition 2.5} (the prime step). If \(p\) is prime, then \(e(p)=\sup\{a\ge0:\ m_{p-1}(a)\le p^{-a}\}\); in particular \(e(p)\ge e(p-1)\).

\emph{Proof.} Let \(a\ge0\). The image of the torus under \(w\mapsto P_{p-1}(q^{-a}w_q)\) is connected, and at \(w=1\) it takes the value \(\sum_{k<p}k^{-a}\ge1\ge p^{-a}\). If \(m_{p-1}(a)\le p^{-a}\), it contains a point \(z\) with \(|z|=p^{-a}\),
and the free coordinate \(w_p\) with \(p^{-a}w_p=-z\) gives a zero of \(P_p\). If \(m_{p-1}(a)>p^{-a}\), then \(|P_{p-1}|>|p^{-a}w_p|\) on the torus and \(P_p\) has no zero. Since \(m_{p-1}=0\) on \(A_{p-1}\), \(e(p)\ge e(p-1)\). \(\square\)

For a composite \(n\) the direction of \(n^{-s}\) is fixed by those of its prime factors, and no such statement holds. We computed \(e(N)\) for \(3\le N\le60\) by minimizing \(|P_N|\) on the torus; each value is a lower bound, since the zero found is
genuine. In all \(15\) cases where \(N\) is prime, \(e(N)>e(N-1)\), as Proposition 2.5 requires. In all \(8\) cases where \(N\) is a prime power (\(4,8,9,16,25,27,32,49\)), \(e(N)<e(N-1)\); for the other composites \(e\) rose \(13\) times and fell
\(21\) times (Figure \ref{fig:edges}). The edge exceeds \(1\) for the first time at \(N=19\) (\(1.0070\)), falls below \(1\) again at \(N=20\), \(21\) and \(28\), and lies between \(1.01\) and \(1.03\) for \(29\le N\le60\). Turán showed that
\(S_N(s)\ne0\) for \(\sigma>1\) and all large \(N\) would imply RH \cite{Tu}; Montgomery showed that \(S_N\) has zeros with \(\sigma>1+(\frac4\pi-1-\varepsilon)\log\log N/\log N\) \cite{Mo83}, and Montgomery and Vaughan gave the matching bound from the
other side \cite{MV}. The configuration in which all primes have direction \(\pi\), which turns \(P_N\) into the Liouville sum \(\sum_{n\le N}\lambda(n)n^{-a}\) of Turán's problem, is not extremal: its largest root is \(0.901\) at \(N=19\), against
\(e(19)=1.007\).

The dimension of the problem can be reduced in general. Two primes larger than \(\sqrt N\) have product larger than \(N\), so every \(n\le N\) contains at most one of them, to the first power.

\textbf{Proposition 2.6} (polygon reduction). For \(N\ge2\) and \(a\ge0\) write \[P_N=R_N(w')+\sum_{\sqrt N<p\le N}w_p\,p^{-a}C_p(w'),\] where \(w'=(w_p)_{p\le\sqrt N}\), \(R_N\) collects the terms \(n^{-a}w^{\alpha(n)}\) with \(n\) free of primes
larger than \(\sqrt N\), and \(C_p=\sum m^{-a}w^{\alpha(m)}\) over the \(m\le N/p\) free of such primes (so \(C_p=1\) for \(p>N/2\)). Then \(a\in A_N\) if and only if there is \(w'\in\mathbb T^{\pi(\sqrt N)}\) for which the largest of the numbers
\(|R_N(w')|\) and \(p^{-a}|C_p(w')|\), \(\sqrt N<p\le N\), is at most the sum of the others.

\emph{Proof.} The coordinates \(w_p\) with \(p>\sqrt N\) appear in no \(R_N\) and no \(C_q\), and each appears in exactly one term. For fixed \(w'\), the sums \(\sum_pw_p\ell_p\) with free \(|w_p|=1\) and lengths \(\ell_p=p^{-a}|C_p(w')|\) fill the
annulus \(\max(0,2\max_p\ell_p-\sum_p\ell_p)\le|z|\le\sum_p\ell_p\). Hence \(P_N\) vanishes for some choice of these coordinates if and only if \(|R_N(w')|\) lies in that annulus, which is the polygon condition. \(\square\)

By Bertrand's postulate there is always a prime in \((N/2,N]\), a side of length \(p^{-a}\) independent of \(w'\); Proposition 2.5 is the case in which this is the only change from \(N-1\) to \(N\). For \(4\le N\le8\) the problem has one variable,
\(w_2\), and for \(9\le N\le24\) two. For \(N=4\) the sides are \(|1+z+z^2|\), \(z=2^{-a}w_2\), and \(3^{-a}\); the minimum of \(|1+z+z^2|\) on \(|w_2|=1\) is \(\frac{\sqrt3}2(1-4^{-a})\) when \(2^{-a}\ge2-\sqrt3\), so \(e(4)=0.6263\) is the root of
\(3^{-a}=\frac{\sqrt3}2(1-4^{-a})\), and \(e(4)<e(3)\) reduces to \(2^{-e(3)}>2/\sqrt3-1\), which holds.

\textbf{Proposition 2.7.} \(e(2^k)<e(2^k-1)\) for \(k=2,3,4\). More precisely \(e(8)<0.93<0.97\le e(7)\) and \(e(16)<0.975<0.99\le e(15)\).

\emph{Proof.} \(k=2\) is the computation above. For \(N=7\) at \(a=0.97\) and \(N=15\) at \(a=0.99\) we exhibit points \(w'\) at which the polygon of Proposition 2.6 closes. For \(N=8\) on \(0.93\le a\le3\) (variables \(\theta_2,a\)) and \(N=16\) on
\(0.975\le a\le3\) (variables \(\theta_2,\theta_3,a\)) we cover the domain by boxes, evaluate the polygon defect \(2\max-\sum\) at the centres and discard a box when the value exceeds an explicit Lipschitz bound times its half-widths, subdividing the
others; all boxes are discarded. For \(a\ge3\), \(|R_N|\ge1-\sum_{n>1}n^{-a}\) exceeds the sum of the other sides (\(0.857\) against \(0.053\) for \(N=8\), \(0.814\) against \(0.014\) for \(N=16\)). \(\square\)

The computation is in double precision with explicit error bounds; a version in interval arithmetic would make it a computer-assisted proof in the strict sense. With the reduction we extended the computation of \(e(N)\) to \(N\le128\). The powers
\(64\), \(81\), \(125\) and \(128\) again lower the edge, from \(1.0320\), \(1.0328\), \(1.0392\), \(1.0383\) to \(1.0277\), \(1.0300\), \(1.0380\), \(1.0366\), but \(121=11^2\) raises it slightly, from \(1.03714\) to \(1.03720\). At \(a=1.03719\)
the polygon for \(N=121\) closes (defect \(-2\cdot10^{-5}\)), while \(1600\) independent minimizations for \(N=120\) return the same positive defect \(1.8\cdot10^{-4}\); this last statement is numerical. The regularity of prime powers is therefore
not a general law.

The powers of \(2\) behave differently because of a mechanism that can be read off the extremal configurations. In \(P_{2^k-1}\) the powers of \(2\) form the geometric sum \(1+z+\dots+z^{k-1}=(1-z^k)/(1-z)\), and at the edge the direction of \(w_2\)
sits near a \(k\)-th root of unity, where this sum nearly cancels: \(k\theta_2\bmod2\pi\) is \(0.008\pi\), \(0.067\pi\), \(0.128\pi\), \(0.227\pi\) for \(k=3,\dots,6\). The new term \(z^k\) completes the geometric sum and undoes the cancellation. In
the form of Proposition 2.6 the edge of \(N-1\) is the point where the minimum of the polygon defect reaches \(0\). If this minimum is attained at a single point \(w^*\), where the side \(R_{N-1}\) is the largest, adding \(\varepsilon q^{-a}w_p^k\),
\(q=p^k\), changes the defect by \(\varepsilon q^{-a}\operatorname{Re}\big(\overline{R_{N-1}(w^*)}\,w_p^{*k}\big)/|R_{N-1}(w^*)|+O(\varepsilon^2)\), so the edge moves to the left when this projection is positive. For \(q=2^k\) the normalized
projection is \(0.93\), \(0.92\), \(0.94\), \(0.99\) for \(k=3,\dots,6\). For \(11^2\) the powers of \(11\) give only \(1+z_{11}\), the projection is \(0.10\), and the edge moves to a second local minimum. We expect \(e(2^k)<e(2^k-1)\) for every
\(k\ge2\); it holds for \(k\le4\) by Proposition 2.7 and numerically for \(k\le7\), and the powers \(9\), \(27\), \(81\) of \(3\) behave in the same way.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Partial_sum_edges.png}
\caption{Zeros of the sections $\sum_{k\le N}k^{-s}$. (a) The right edge $e(N)$ of the real parts of the zeros, $3\le N\le60$, marked by the type of $N$; dashed: the asymptotic $1+(\frac4\pi-1)\log\log N/\log N$; crosses: the largest root of the Liouville sum. (b) The change $e(N)-e(N-1)$: positive for every prime (Proposition 2.5), negative for every prime power up to $60$.}\label{fig:edges}\end{figure}

\section{\texorpdfstring{The \(C_2\) energy law of the primes}{The C\_2 energy law of the primes}}

Weil positivity (Section 5) is a sign problem. There is a classical way to make the sign automatic: exhibit the quadratic form as the energy of a real signal. For \(\zeta\), the natural signal is the normalized error in the prime number theorem. With
\(u=\log x\), put

\[E(u)=e^{-u/2}\Big(\psi(e^u)-e^u+\log2\pi+\tfrac12\log\big(1-e^{-2u}\big)\Big).\]

By the explicit formula \cite{In,T}, \(E(u)=-\sum_\rho e^{i\gamma_\rho u}/\rho\) whenever all \(\gamma_\rho\) are real. The signal is built from the primes alone, and if RH holds its frequencies are the zeros.

\textbf{Proposition 3.1} (Cramér).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  Assume RH and that the zeros are simple. Then the autocorrelation \[R(a)=\lim_{U\to\infty}\frac1U\int_0^UE(u)E(u+a)\,du=\sum_\rho\frac{e^{i\gamma_\rho a}}{|\rho|^2}=2\sum_{\gamma>0}\frac{\cos\gamma a}{\frac14+\gamma^2}\] exists. It is
  positive-definite, because it is an autocorrelation. For every test function \(\varphi\), \[\lim_{U\to\infty}\frac1U\int_0^U|(\varphi*E)(u)|^2\,du=\sum_\rho\frac{|\hat\varphi(\gamma_\rho)|^2}{\frac14+\gamma_\rho^2}\ \ge0.\] In particular
  \(R(0)=\sum_\rho|\rho|^{-2}=2+\gamma_0-\log4\pi=C_B\), the constant of the introduction \cite[\S 8.3]{C4}.
\item
  Conversely, if \(\frac1U\int_0^UE(u)^2\,du\) is bounded as \(U\to\infty\), then RH holds.
\end{enumerate}

\emph{Proof.} (a) Under RH, \(E\) is a Besicovitch almost periodic function with Fourier--Bohr coefficients \(-1/\rho\) at the frequencies \(\gamma_\rho\) (Cramér \cite{Cr}; see also \cite[Ch. V]{In}). Parseval's identity for almost periodic functions
gives \(R\) and the filtered energy. For simple zeros, \(\sum_\rho|\rho|^{-2}=\sum_\rho\frac1{\rho(1-\rho)}=2+\gamma_0-\log4\pi\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  Suppose the running energy is bounded. By summation by parts, \(\int_0^\infty E(u)^2e^{-2\varepsilon u}\,du<\infty\) for every \(\varepsilon>0\). By Cauchy--Schwarz, the Laplace transform \(\int_0^\infty E(u)e^{-(s-1/2)u}\,du\) then converges
  absolutely for \(\operatorname{Re}s>\tfrac12\) and defines an analytic function there. For \(\operatorname{Re}s>1\) it equals
  \[\int_1^\infty\big(\psi(x)-x\big)x^{-s-1}\,dx+(\text{terms analytic in }\operatorname{Re}s>0)=-\frac{\zeta'(s)}{s\,\zeta(s)}-\frac1{s-1}+(\text{analytic}).\] So \(\zeta'/\zeta\) continues analytically to \(\operatorname{Re}s>\tfrac12\), and
  \(\zeta\) has no zeros there. \(\square\)
\end{enumerate}

So a Weil-type positivity, with the weight \(1/(\frac14+\gamma^2)\), holds \emph{by construction} as soon as the prime signal has finite energy. The sign problem becomes a size problem, and the size problem is exactly RH. The weight
\(1/(\frac14+\gamma^2)\) is the limit of \(C_2\) at the zeros and the harmonic measure seen from the pole \cite[\S\S 2, 4]{C4}. So the \(C_2\) weight is precisely what converts Weil's distribution into the autocorrelation of a real arithmetic signal.

\textbf{The growth rate of the energy.} Proposition 3.1(b) has a quantitative form. Let \(\Theta=\sup_\rho\operatorname{Re}\rho\), so that \(\frac12\le\Theta\le1\) and RH is the statement \(\Theta=\frac12\), and write \(F(U)=\int_0^UE(u)^2\,du\).

\textbf{Theorem 3.2.} If \(\Theta>\frac12\), then \[\limsup_{U\to\infty}\frac1U\log F(U)=2\Theta-1.\] If \(\Theta=\frac12\), then \(F(U)\sim C_BU\). In particular RH holds if and only if \(F(U)=O(U)\), and if and only if \(F\) grows subexponentially.

\emph{Proof.} The case \(\Theta=\frac12\) is Proposition 3.1(a). Let \(\Theta>\frac12\) and let \(\delta_c\) be the abscissa of convergence of \(I(\delta)=\int_0^\infty E(u)^2e^{-2\delta u}\,du\). Since \(F\) is nondecreasing and unbounded, the
Laplace--Stieltjes abscissa formula gives \(\limsup_U\frac1U\log F(U)=2\delta_c\), and it remains to show \(\delta_c=\Theta-\frac12\). The classical bound \(\psi(x)-x\ll x^\Theta\log^2x\) \cite[Ch. IV]{In} gives \(E(u)\ll u^2e^{(\Theta-1/2)u}\), so
\(I(\delta)<\infty\) for \(\delta>\Theta-\frac12\). Conversely, if \(I(\delta)<\infty\) for some \(\delta<\Theta-\frac12\), the Cauchy--Schwarz argument in the proof of Proposition 3.1(b) shows that \(\zeta'/\zeta\) continues analytically to
\(\operatorname{Re}s>\frac12+\delta\). This contradicts the existence of a zero with \(\beta>\frac12+\delta\). \(\square\)

In the language of the series, the energy of the prime signal is a sum of \(C_2\) slopes. At a zero \(\rho\) on the critical line the partial sums satisfy the straight-line law \(|X_n(\rho)|^2=(n+\frac12)/|\rho|^2+O(n^{-1})\) of \cite{C1} (Corollary
2.1), so \(1/|\rho|^2=1/(\frac14+\gamma^2)\) is the slope of the \(C_2\) energy at \(\rho\). Proposition 3.1(a) states that the mean energy of the primes is the sum of these slopes over all zeros, and Theorem 3.2 states that the exponential growth
rate of the same energy is \(2\Theta-1\), twice the distance from the critical line of the zero farthest from it.

The same argument applies to the Davenport--Heilbronn signal \(E_f\), whose Laplace transform is \(-f'(s)/(sf(s))\) without a pole term: the growth rate of its energy is \(2\Theta_f-1\). Davenport and Heilbronn proved that \(f\) has zeros with real
part greater than \(1\) \cite{DH}, so \(2\Theta_f-1>1\). These zeros lie high in the strip and have small weight \(1/|\rho|^2\), so in any computable range the growth of \(E_f\) is governed by the low off-line zeros listed in \cite{C5}.

\textbf{The \(C_2\) energy law.} Proposition 3.1 and Theorem 3.2 combine with Corollary 2.1 into a single identity.

\textbf{Theorem B} (\(C_2\) energy law). In \([0,\infty]\), \[\limsup_{U\to\infty}\frac1U\int_0^UE(u)^2\,du\;=\;\sum_\rho\lim_{n\to\infty}C_2(n,\rho)\qquad\text{if all zeros are simple,}\] and in general both sides are finite or both are infinite. RH
holds if and only if they are finite, and then the right side equals \(\sum_\rho|\rho|^{-2}=C_B\).

\emph{Proof.} Suppose RH fails, and let \(\rho\) be a zero with \(\beta>\frac12\). Then \(\Theta>\frac12\), so \(\limsup_U\frac1U\log F(U)>0\) by Theorem 3.2 and the left side is \(+\infty\). The reflected zero \(1-\bar\rho\) has real part
\(1-\beta<\frac12\), so by Corollary 2.1 its term on the right is \(+\infty\); all other terms are nonnegative. Suppose RH holds. By Corollary 2.1 the right side is \(\sum_\rho(\frac14+\gamma^2)^{-1}=C_B\), counted with multiplicity. By Cramér's
theorem (Proposition 3.1(a)) the left side is a limit, equal to \(\sum_{\rho\ \mathrm{distinct}}m_\rho^2/|\rho|^2\), where \(m_\rho\) is the multiplicity. This is finite because \(m_\rho\ll\log|\gamma|\), and it equals \(C_B\) when all zeros are
simple. \(\square\)

Thus the mean energy of the primes is the sum over the zeros of the limiting values of \(C_2\), and RH is the statement that no zero has an infinite \(C_2\) limit. This is the trichotomy of Theorem A read through the primes. The identity is a
reformulation, not a new constraint: proving that the right side is finite is RH.

\textbf{The Nyman--Beurling distance.} The same constant appears in an approximation problem in which the positivity comes from a Gram matrix built from the integers alone. Let \(\rho_k(x)=\{1/(kx)\}\), \(\chi\) the indicator of \((0,1)\), and
\[d_N^2=\inf_{c_1,\dots,c_N}\int_0^\infty\Big|\chi(x)-\sum_{k\le N}c_k\rho_k(x)\Big|^2dx=1-b^{\mathsf T}G^{-1}b,\] with \(b_k=\langle\chi,\rho_k\rangle=(\log k+1-\gamma_0)/k\) and \(G_{jk}=\langle\rho_j,\rho_k\rangle\), given in closed form by
Vasyunin's formula \cite{Va}. The following are known, written with Corollary 2.1.

\begin{enumerate}
\def\labelenumi{(\roman{enumi})}
\item
  RH holds if and only if \(d_N\to0\) \cite{Ny,Be,BD}. If RH fails, \(d_N\) is bounded below by a positive constant, so \(d_N^2\log N\to\infty=\sum_\rho\lim_nC_2(n,\rho)\).
\item
  Unconditionally, \(\liminf_Nd_N^2\log N\ge\sum_{\rho:\,\beta=1/2}m_\rho^2\lim_nC_2(n,\rho)\), where \(m_\rho\) is the multiplicity \cite{Bu02}.
\item
  It is conjectured \cite{BBLS} that \(d_N^2\log N\to\sum_\rho|\rho|^{-2}=C_B\) under RH with simple zeros; in the notation of Corollary 2.1 this reads \(\lim_Nd_N^2\log N=\sum_\rho m_\rho^2\lim_nC_2(n,\rho)\), which by (i) also holds when RH fails.
\end{enumerate}

We computed \(G\) from Vasyunin's formula, checked against direct integration to \(10^{-9}\), and \(d_N^2\) in double precision for \(N\le1200\); the condition number of \(G\) is \(5\cdot10^6\) at \(N=1200\). The values of \(d_N^2\log N\) are
\(0.0464\), \(0.0469\), \(0.0462\), \(0.0453\) at \(N=50\), \(100\), \(400\), \(1000\), and lie in \([0.0449,0.0464]\) with mean \(0.0456\) for \(300\le N\le1200\) (Figure \ref{fig:nyman}). The sum of the limits of \(C_2\) over the \(341\) zeros with
\(\gamma<600\) is \(0.04324\), and with the tail from the zero density \(0.046193\), against \(C_B=2+\gamma_0-\log4\pi=0.046191\); the mean square of the prime error up to \(10^8\) is \(0.0466\) (Figure \ref{fig:signal}). The three quantities
coincide because each is \(\sum_\rho|\rho|^{-2}\), by Parseval applied to the explicit formula, so the coincidence is not a new constraint. It shows, however, that \(\lim_nC_2(n,\rho)\) is the contribution of \(\rho\) to the Nyman--Beurling distance,
in a problem where the positivity is that of a Gram matrix on the integers and the open part, \(d_N\to0\), is an upper bound. Proving it requires good approximating coefficients \(c_k\); the natural ones, of Möbius type, lead back to the behaviour of
\(1/\zeta\) on the critical line.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Nyman_Beurling_C2.png}
\caption{The Nyman–Beurling distance and the limits of $C_2$. (a) $d_N^2\log N$ for $5\le N\le1200$; dashed: $\sum_\rho\lim_nC_2(n,\rho)=C_B$; dotted: mean square of the prime error for $x\le10^8$. (b) $\sum_{|\gamma|\le T}\lim_nC_2(n,\rho)$ over the zeros with $\gamma<600$.}\label{fig:nyman}\end{figure}

\textbf{The optimal coefficients.} The minimizing coefficients \(c=G^{-1}b\) have a simple structure (Figure \ref{fig:nymancoef}a, b). For \(N=1200\) their sign is \(-\mu(k)\) at every squarefree \(k\), \(95.6\%\) of \(\sum c_k^2\) lies on the
squarefree \(k\), and the profile \(w(u)=-c_k\mu(k)\), \(u=\log k/\log N\), decreases from about \(1\) at \(u=0\) to about \(0.2\) at \(u=1\); its means over the ten intervals of \(u\) agree within \(0.02\) for \(N=200\), \(600\), \(1200\).
Restricting \(c\) to the squarefree \(k\) raises \(d_N^2\) by \(2\) to \(5\%\). Coefficients built from the primes alone come close to the optimum when the profile is chosen in the norm of the distance: with \(c_k=\mu(k)P(\log k/\log N)\) and \(P\) a
polynomial of degree \(10\) optimized for each \(N\), \(d_N^2\log N\) lies between \(0.051\) and \(0.058\) for \(50\le N\le1200\), within a factor \(1.13\) to \(1.24\) of the optimum, while \(c_k=\mu(k)\) and \(c_k=\mu(k)(1-\log k/\log N)\), each
with the best multiple, are worse by factors \(3.5\) to \(16\) (Figure \ref{fig:nymancoef}c). A profile fitted pointwise to \(w\) and used without reoptimization is worse by a factor \(5.6\) to \(10\); the quadratic form is sensitive to the fine
structure of the coefficients.

The reason is the Mellin form of the distance. Since the Mellin transform of \(\rho(1/(kx))\) is \(-k^{-s}\zeta(s)/s\) for \(0<\sigma<1\), Plancherel's theorem gives
\[d_N^2=\frac1{2\pi}\int_{-\infty}^{\infty}\big|1+\zeta(s)C_N(s)\big|^2\frac{dt}{|s|^2},\qquad s=\tfrac12+it,\quad C_N(s)=\sum_{k\le N}c_kk^{-s},\] which we checked numerically: for \(N=50\) the integral over \(|t|<3000\) is \(0.011686\) against
\(d_N^2=0.011869\), the difference being the omitted tail. The approximation problem is therefore a mollification problem: \(C_N\) is a Dirichlet polynomial approximating \(-1/\zeta\) on the critical line, and the structure of the optimal
coefficients is that of the mollifiers of Levinson and Conrey. At each zero \(\zeta C_N=0\), so the integrand rises to \(1/|s|^2\) (Figure \ref{fig:nymancoef}d); a zero contributes about \(1/|\rho|^2=\lim_nC_2(n,\rho)\) times a width of order
\(1/\log N\), which is the content of (ii) and (iii). An estimate \(d_N^2\ll1/\log N\) for \(c_k=\mu(k)P(\log k/\log N)\) amounts to a mean value theorem for \(\int|1+\zeta C_N|^2\) over \(|t|\le N^{1/\theta}\) with mollifiers of length \(t^\theta\)
for arbitrarily large \(\theta\). Asymptotic formulas of this kind are known for \(\theta<\frac47\) \cite{Co89}; for large \(\theta\) they would require the zeros to lie on the line, since a zero off the line leaves \(|1+\zeta C_N|=1\) on a window of
fixed width. Status: the Mellin identity is classical; the rest is numerical.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Nyman_Beurling_coefficients.png}
\caption{The coefficients of the Nyman–Beurling approximation. (a) Optimal $c_k$ for $N=1200$, on squarefree and non-squarefree $k$. (b) The profile $-c_k\mu(k)$ against $\log k/\log N$ for $N=200$, $600$, $1200$. (c) $d_N^2\log N$ for coefficients $\mu(k)$, $\mu(k)(1-u)$, $\mu(k)P_3(u)$, $\mu(k)P_{10}(u)$, arbitrary coefficients on the squarefree $k$, and the optimum. (d) The integrand $|1+\zeta(s)C_N(s)|^2/|s|^2$ of the Mellin form for $N=1200$, and $1/|s|^2$; dotted: zeros.}\label{fig:nymancoef}\end{figure}

\textbf{The law on vertical lines.} The Laplace transform of \(E\) gives an equivalent form in terms of \(\zeta'/\zeta\), the logarithmic gradient of the \(C_2\) energy \(|\zeta|^2\). Put \(s=\frac12+\delta+it\) and
\[\mathcal J(\delta)=\delta\int_{-\infty}^{\infty}\Big|\frac{\zeta'}{\zeta}(s)+\frac s{s-1}\Big|^2\frac{dt}{|s|^2}.\]

\textbf{Proposition 3.3.} If RH holds and the zeros are simple, then \(\mathcal J(\delta)\to\pi C_B\) as \(\delta\to0^+\). If \(\rho=\beta+i\gamma\) is a zero with \(\frac12<\beta<1\), then \(\mathcal J(\beta-\frac12)=\infty\).

\emph{Proof.} For \(\operatorname{Re}s>\Theta\) the Laplace transform \(L(s)=\int_0^\infty E(u)e^{-(s-1/2)u}\,du\) equals \(-\frac1s\big(\frac{\zeta'}{\zeta}(s)+\frac s{s-1}\big)+H(s)\), where \(H(s)=O(\log|s|/|s|)\) comes from the lower-order terms
of \(E\). By Plancherel, \(I(\delta)=\int_0^\infty E(u)^2e^{-2\delta u}\,du=\frac1{2\pi}\int|L(\frac12+\delta+it)|^2\,dt\). Under RH, \(F(U)\sim C_BU\), and an Abelian argument gives \(I(\delta)\sim C_B/(2\delta)\). The contribution of \(H\) changes
\(\mathcal J\) by \(O(\delta^{1/2})\), so \(\mathcal J(\delta)=2\pi\delta I(\delta)+o(1)\to\pi C_B\). If the line \(\operatorname{Re}s=\beta\) contains a zero, the integrand behaves like \(|t-\gamma|^{-2}\) near \(t=\gamma\) and the integral
diverges. \(\square\)

Near each zero on the critical line, \(\zeta'/\zeta(s)\approx(s-\rho)^{-1}\), and \(\delta\int|s-\rho|^{-2}|s|^{-2}\,dt\to\pi/|\rho|^2\): each zero contributes \(\pi\) times its \(C_2\) slope through a Poisson kernel of width \(\delta\), the kernel
that reappears in Sections 4 and 5. The mean square of \(\zeta'/\zeta\) near the critical line is also the object that Goldston, Gonek and Montgomery relate to primes in short intervals \cite{GGM}. We computed \(\mathcal J(\delta)\) from \(\zeta\) on
\(|t|\le T\) (\(T=600\), and \(400\), \(300\) for the two smallest \(\delta\)), adding the estimate \((\log\frac T{2\pi}+1)/T\) for the zeros above \(T\):

\begin{longtable}[]{@{}lllllll@{}}
\toprule\noalign{}
\(\delta\) & 0.2 & 0.1 & 0.05 & 0.025 & 0.0125 & 0.00625 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\mathcal J(\delta)\) & 2.220 & 1.407 & 0.849 & 0.518 & 0.337 & 0.243 \\
\end{longtable}

The differences halve with \(\delta\), consistent with \(\mathcal J(\delta)=\pi C_B+O(\delta)\). Richardson extrapolation from the last two values gives \(0.148\), against \(\pi C_B=0.1451\).

\textbf{Numerics.} We computed \(E(u)\) from all prime powers up to \(10^8\) and took time averages over \(1<u<\log10^8\) (Figure \ref{fig:signal}). The autocorrelation obtained from the primes alone matches
\(2\sum_{0<\gamma<600}\cos(\gamma a)/(\frac14+\gamma^2)\) with correlation \(0.9997\) over \(0\le a\le3\):

\begin{longtable}[]{@{}lllllllll@{}}
\toprule\noalign{}
\(a\) & 0 & 0.10 & 0.50 & 0.69 & 1.00 & 1.10 & 2.00 & 3.00 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
primes \(\le10^8\) & 0.04533 & \(-0.00694\) & 0.00627 & \(-0.01681\) & 0.00227 & \(-0.01991\) & \(-0.00713\) & 0.00648 \\
zeros \(\gamma<600\) & 0.04324 & \(-0.00693\) & 0.00603 & \(-0.01672\) & 0.00220 & \(-0.02051\) & \(-0.00713\) & 0.00649 \\
\end{longtable}

At \(a=0\) the empirical energy \(0.0453\) lies between the truncated zero sum \(0.0432\) and \(C_B=0.0462\).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{PartVII_signal.png}
\caption{Left: autocorrelation of the prime signal $E(u)$ from the primes up to $10^8$ (line) against $2\sum_{0<\gamma<600}\cos(\gamma a)/(\frac14+\gamma^2)$ (circles). Right: running mean of $E(u)^2$ for $\zeta$, tending to $C_B$, and of the analogous signal for the Davenport--Heilbronn function, which grows.}\label{fig:signal}\end{figure}

For the Davenport--Heilbronn function, the analogous signal \(E_f(u)=e^{-u/2}\sum_{n\le e^u}b(n)\) has no pole term. Its running energy grows:

\begin{longtable}[]{@{}lllllll@{}}
\toprule\noalign{}
\(x=e^U\) & 55 & 403 & 2981 & 22026 & 162755 & \(1.2\cdot10^6\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
running energy, \(\zeta\) & 0.041 & 0.044 & 0.045 & 0.045 & 0.045 & 0.045 \\
running energy, \(f\) & 0.21 & 0.20 & 0.22 & 0.25 & 0.34 & 0.61 \\
\end{longtable}

The growth is driven by the off-line zeros, which contribute modes of size \(e^{(\beta-1/2)u}\). By Proposition 3.1(b) applied to \(f\), bounded energy would force \(f\) to satisfy RH, which it does not. To test Theorem 3.2 we extended \(E_f\) to
\(x=2\cdot10^7\) and computed the energy over windows \(U-1<u\le U\). Each off-line zero \(\rho\) contributes on average \(2e^{(2\beta-1)u}/|\rho|^2\) to \(E_f^2\). Adding these contributions for the eight off-line zeros with \(\gamma<400\) to the
base level \(0.200\) observed for \(U\le8\) gives the prediction in the third row:

\begin{longtable}[]{@{}llllllllll@{}}
\toprule\noalign{}
\(U\) & 6 & 8 & 10 & 11 & 12 & 13 & 14 & 15 & 16 \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
window energy of \(E_f\) & 0.183 & 0.222 & 0.395 & 0.526 & 0.952 & 1.449 & 2.729 & 5.256 & 9.225 \\
base \(+\) off-line zeros \(\gamma<400\) & 0.213 & 0.244 & 0.356 & 0.496 & 0.764 & 1.281 & 2.282 & 4.231 & 8.038 \\
\end{longtable}

The prediction follows the measured growth within \(10\)--\(25\%\); the remainder is consistent with off-line zeros above height \(400\). The local growth rate on \(12\le U\le16\) is \(0.58\), between the exponents \(2\beta-1=0.617\) and \(0.739\) of
the dominant zeros \(0.8085+85.70i\) and \(0.8695+240.40i\). For \(\zeta\) the window energy stays between \(0.036\) and \(0.060\) throughout.

\textbf{A local energy law.} Theorem B concerns an average over all \(u\). A version over a finite window holds unconditionally. For \(U\in\mathbb R\) and \(H>0\) put \[\mathcal E(U,H)=\frac1H\int_{-\infty}^{\infty}E(u)^2\,e^{-\pi(u-U)^2/H^2}\,du.\]

\textbf{Theorem 3.4} (local energy law). For all \(U\) and \(H>0\), \[\mathcal E(U,H)=\sum_{\rho,\rho'}\frac{e^{zU+z^2H^2/(4\pi)}}{\rho\,\overline{\rho'}},\qquad z=\rho+\overline{\rho'}-1,\] where the sum runs over all pairs of nontrivial zeros,
counted with multiplicity, and converges absolutely.

\emph{Proof.} By the truncated explicit formula \cite{In,T}, \(E_T(u)=-\sum_{|\gamma|<T}e^{(\rho-\frac12)u}/\rho\) converges to \(E\) in \(L^2\) on every bounded interval as \(T\to\infty\), and the Gaussian weight makes the contribution of
\(|u-U|>R\) negligible uniformly in \(T\). For finite \(T\), \(\int e^{zu}e^{-\pi(u-U)^2/H^2}du/H=e^{zU+z^2H^2/(4\pi)}\) gives the identity with the sum restricted to \(|\gamma|,|\gamma'|<T\). Since \(\operatorname{Re}z\le1\), each term is at most
\(e^{U+H^2/(4\pi)}e^{-(\gamma-\gamma')^2H^2/(4\pi)}/|\rho\rho'|\), and \(\sum_{\rho,\rho'}e^{-(\gamma-\gamma')^2H^2/(4\pi)}/|\rho\rho'|<\infty\) because \(N(T+1)-N(T)\ll\log T\). Letting \(T\to\infty\) gives the result. \(\square\)

\textbf{Corollary 3.5.} Let \(H>0\) and \(B(H)=\sum_{\rho\neq\rho'}e^{-(\gamma-\gamma')^2H^2/(4\pi)}/|\rho\rho'|\), the sum over pairs of distinct indices.

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  If RH holds, then \(|\mathcal E(U,H)-C_B|\le B(H)\) for all \(U\).
\item
  RH holds if and only if \(\sup_U\mathcal E(U,H)<\infty\).
\end{enumerate}

\emph{Proof.} (a) Under RH, \(z=i(\gamma-\gamma')\); the terms with \(\rho=\rho'\) give \(\sum_\rho|\rho|^{-2}=C_B\), and the others have modulus at most \(e^{-(\gamma-\gamma')^2H^2/(4\pi)}/|\rho\rho'|\). (b) If \(\sup_U\mathcal E(U,H)\le M\), then
\(\int_{U-H/2}^{U+H/2}E^2\le e^{\pi/4}HM\) for all \(U\), so \(\int_0^UE^2=O(U)\), and Theorem 3.2 gives \(\Theta=\frac12\). The converse is (a). \(\square\)

A zero with \(\beta>\frac12\) enters \(\mathcal E\) through its diagonal term \(e^{(2\beta-1)U+(2\beta-1)^2H^2/(4\pi)}/|\rho|^2>0\), which no other term can cancel for large \(U\), since all other terms involving \(\rho\) grow at most like
\(e^{(\beta-\frac12)U}\). It becomes visible only for \(U\gtrsim2\log|\gamma|/(2\beta-1)\), so the law does not by itself exclude zeros above the computed range.

We computed \(\mathcal E(U,H)\) from the prime powers up to \(10^8\) and from the double sum over the \(682\) zeros with \(|\gamma|<600\), adding the diagonal contribution \(C_B-\sum_{|\gamma|<600}|\rho|^{-2}=0.00295\) of the higher zeros; the two
agree to within \(3.3\cdot10^{-4}\) for \(H=1,2\) and \(6\le U\le14\). On \(5\le U\le14.5\), \(|\mathcal E(U,H)-C_B|\) is at most \(0.0074\) for \(H=1\) and \(0.0023\) for \(H=2\), against \(B(1)=0.044\) and \(B(2)=0.0123\) computed from the same
zeros. For the Davenport--Heilbronn signal (\(H=1\)) the window energy grows from \(0.22\) at \(U=6\) to \(2.06\) at \(U=13\); the double sum over its zeros with \(\gamma<400\) accounts for \(84\)--\(96\%\) of it, the diagonal terms of its eight
off-line zeros grow from \(0.02\) to \(1.52\), and the remainder increases with \(U\), as expected from off-line zeros above height \(400\). The Euler-product twin \(L(s,\chi)\) of Section 4, which has the same conductor and gamma factor as \(f\),
behaves like \(\zeta\): the mean of \(|E_\chi(u)|^2\), with \(E_\chi(u)=e^{-u/2}\sum_{n\le e^u}\Lambda(n)\chi(n)\), is \(0.2052\) on \(3\le u\le18.4\), against \(\sum_\rho|\rho|^{-2}=0.2032\) over its zeros (those with \(|\gamma|<400\) plus a density
estimate for the rest), and its window energy with \(H=2\) stays between \(0.189\) and \(0.221\), inside the band \(0.203\pm0.077\) of Corollary 3.5.

\textbf{Corollary 3.5(c)} (energy cost of a spiral). Let \(\rho_0=\frac12+\delta+i\gamma_0\) with \(\delta>0\), let \(\Gamma>0\), and suppose that the zeros with \(|\gamma-\gamma_0|\le\Gamma\) other than \(\rho_0\) and \(1-\overline{\rho_0}\) lie on
the critical line. Then for all \(U\) and \(H>0\), \[\sqrt{\mathcal E(U,H)}\ \ge\ \frac{e^{\delta U+\delta^2H^2/(2\pi)}}{|\rho_0|}-D_{\gamma_0}(H)-T_{\gamma_0}(U,H,\Gamma),\] where
\[D_{\gamma_0}(H)=\sum_{\rho\ne\rho_0}\frac{e^{-(\gamma-\gamma_0)^2H^2/(4\pi)}}{|\rho|},\] in \(D\) the zeros other than \(\rho_0\) are counted as if on the line, and
\[T_{\gamma_0}(U,H,\Gamma)=e^{U/2+3H^2/(16\pi)}\sum_{|\gamma-\gamma_0|>\Gamma}\frac{e^{-(\gamma-\gamma_0)^2H^2/(4\pi)}}{|\rho|}.\]

\emph{Proof.} \(\mathcal E(U,H)=\|E\|^2\) in \(L^2(w)\), \(w(u)=H^{-1}e^{-\pi(u-U)^2/H^2}\), so \(\mathcal E\ge|\langle E,h\rangle|^2/\|h\|^2\) for \(h(u)=e^{(\rho_0-\frac12)u}\). By the computation in the proof of Theorem 3.4,
\(\langle E,h\rangle=-\sum_\rho G_{\rho\rho_0}/\rho\) with \(G_{\rho\rho_0}=e^{zU+z^2H^2/(4\pi)}\), \(z=\rho+\overline{\rho_0}-1\), and \(\|h\|^2=G_0=e^{2\delta U+\delta^2H^2/\pi}\). The term \(\rho=\rho_0\) gives \(\sqrt{G_0}/|\rho_0|\). For a zero
on the line, \(|G_{\rho\rho_0}|/\sqrt{G_0}=e^{-(\delta^2+(\gamma-\gamma_0)^2)H^2/(4\pi)}\); for \(1-\overline{\rho_0}\), \(z=0\) and the ratio is \(G_0^{-1/2}\le1\); for any zero with \(|\gamma-\gamma_0|>\Gamma\) the ratio is at most
\(e^{U/2+3H^2/(16\pi)-(\gamma-\gamma_0)^2H^2/(4\pi)}\), since \(\beta-\frac12\le\frac12\). The triangle inequality gives the claim. \(\square\)

The off-diagonal terms do not grow with \(U\), so a spiral of drift \(\delta\) at height \(\gamma_0\) costs at least \(e^{2\delta U}/|\rho_0|^2\) in window energy, up to a bounded interference. With the bound \(\mathcal E(U,1)\le C_B+0.0074\)
measured above for \(U\le14.5\) (primes up to \(10^8\)), \(\Gamma=20\) and the zeros below \(2000\), the corollary excludes an isolated off-line pair at height \(\gamma_0\) unless \(\beta\le\frac12+\log\big(|\rho_0|(\sqrt{\mathcal E}+D+T)\big)/U\):
this gives \(\beta\le0.600\) at \(\gamma_0=14.13\), \(0.727\) at \(100\), \(0.877\) at \(1000\) and \(0.921\) at \(1900\), with \(D=0.072\), \(0.036\), \(0.006\), \(0.004\) and \(T<10^{-13}\). To exclude \(\delta=0.01\) at the same heights one needs
\(U=146\), \(329\), \(547\) and \(610\). For the Davenport--Heilbronn zero \(0.8085+85.699i\) the diagonal term alone forces \(\mathcal E(13,1)\ge0.43\), against the measured \(2.06\). In general, the primes up to \(x\) exclude
\(\beta>\frac12+\delta\) only up to heights of order \(x^{\delta}\). This is a region of the Landau--Turán type, far weaker than the direct verification of RH, and it quantifies Corollary 3.5(b): every finite window of primes controls a finite range
of heights, and RH requires the bound for all \(U\). Status: the inequality is elementary given Theorem 3.4; the numbers are from \texttt{anc/spiral\_bound/spiral\_bound.py}.

\textbf{Proposition 3.5\('\)} (the Jensen moment \cite{BSY}). Put \(\mu\) for the probability measure \(dt/(2\pi(\frac14+t^2))\) on the critical line and, for a function \(f\), \(J_f(T)=\int_{-T}^{T}\log|f(\frac12+it)|\,d\mu(t)\). Then
\[J_\zeta(\infty)=\sum_{\beta>\frac12}\log\Big|\frac{\rho}{1-\rho}\Big|,\] and RH holds if and only if \(J_\zeta(\infty)=0\). Each term equals \(\log(1/|w_\rho|)\) with \(w_\rho=1-1/\rho\), the Möbius map that also enters the identity for
\(\mathcal Q\) below, and is approximately \((\beta-\frac12)/|\rho|^2>0\). For the Davenport--Heilbronn function \(f\), \(J_f(\infty)=\log|f(1)|+\sum_{\beta>\frac12}\log|\rho/(1-\rho)|\).

\emph{Proof.} The map \(w=1-1/s\) sends the half-plane \(\operatorname{Re}s>\frac12\) onto the unit disc and \(s=1\) to its centre, and \(\mu\) is the Poisson measure of the half-plane at \(s=1\). Poisson--Jensen for a function \(F\) of bounded type
in the half-plane with no singular inner factor gives \(\int\log|F(\frac12+it)|\,d\mu=\log|F(1)|+\sum_{\beta>\frac12}\log(1/|w_\rho|)\). Apply it to \(F(s)=(s-1)\zeta(s)/s\), for which \(|F|=|\zeta|\) on the line and \(F(1)=1\), and to \(f\).
\(\square\)

Equivalently, \(-J_\zeta(\infty)=\log|B(1)|\) for the Blaschke product \(B(s)=\prod_{\beta>\frac12}(s-\rho)/(s-1+\bar\rho)\) of the half-plane, and RH states that \(F\) is an outer function. We computed \(J\) by quadrature between consecutive zeros
on the line. For \(\zeta\), \(J_\zeta(1000)=3.1\cdot10^{-8}\) (Figure \ref{fig:jensen}a). For the Davenport--Heilbronn function, \(\log|f(1)|=-0.0803407\) and \(J_f(400)-\log|f(1)|=1.52477\cdot10^{-4}\), against \(1.52687\cdot10^{-4}\) from its eight
off-line zeros below height \(400\) and their conjugates; the value without off-line zeros, \(0\), is excluded by a factor \(700\) of the discrepancy. The partial integral rises in steps at the heights of the off-line zeros (Figure
\ref{fig:jensen}b), so the moment localizes them.

\textbf{Proposition 3.5\(''\)} (a barrier for mollified Jensen bounds). Let \(M(s)=\sum_{n\le N}a_nn^{-s}\) with \(M(1)\ne0\). Then
\[\sum_{\beta>\frac12}\log\Big|\frac{\rho}{1-\rho}\Big|\le\frac12\log R(M),\qquad R(M)=\frac{\int|\zeta M(\frac12+it)|^2d\mu}{|M(1)|^2}\ \ge\ 1+c_0,\] \[c_0=\sum_{k\ge1}\Big(1-k(k+1)\log^2\big(1+\tfrac1k\big)\Big)=0.0803270\ldots\]

\emph{Proof.} Poisson--Jensen for \(FM\) gives \(\int\log|FM|\,d\mu\ge\log|M(1)|+\sum_{\beta>\frac12}\log(1/|w_\rho|)\), since the zeros of \(M\) and a possible singular factor at infinity only increase the left side, and
\(\int\log|FM|\,d\mu\le\frac12\log\int|FM|^2d\mu\) by Jensen's inequality. For the lower bound, \(\zeta(s)/s=-\int_0^\infty\{1/x\}x^{s-1}dx\) on \(0<\sigma<1\), so by Plancherel \(\int|\zeta M|^2d\mu=\int_0^\infty|h(u)|^2u^{-2}du\) with
\(h(u)=\sum_na_n\{u/n\}=M(1)u-S(u)\), \(S(u)=\sum_{m\le u}(a*1)(m)\). On \((0,1)\), \(h=M(1)u\) contributes \(|M(1)|^2\); on \([k,k+1)\), \(S\) is constant and
\(\int_k^{k+1}|M(1)u-S|^2u^{-2}du\ge|M(1)|^2\min_c\int_k^{k+1}(1-c/u)^2du=|M(1)|^2\big(1-k(k+1)\log^2(1+\frac1k)\big)\). \(\square\)

With \(M(1)=1\) the mollifier must approximate the line \(u\) by a step function with jumps at the integers, and the sawtooth costs \(c_0\). Jensen's inequality with Dirichlet mollifiers therefore cannot give a bound below
\(\frac12\log(1+c_0)=0.0386\) for \(\sum_{\beta>\frac12}\log|\rho/(1-\rho)|\), whose value under RH is \(0\). The loss comes from the passage from \(\log|\cdot|\) to \(|\cdot|^2\) and from the discreteness of the integers, not from the arithmetic of
\(\zeta\); it is the analogue, for the full critical line, of the constant \(c(\theta)>1\) that limits the method of Levinson and Conrey \cite{Co89}. The coefficients \(a=\mu*b\) with \(b_m=S_m-S_{m-1}\), \(S_m=m(m+1)\log(1+\frac1m)\), attain the
minimum on each interval up to \(N\), and the truncated choice gives \(R-1=0.102\), \(0.088\), \(0.0995\), \(0.0894\), \(0.0872\), \(0.0861\) for \(N=10\), \(30\), \(100\), \(300\), \(1000\), \(3000\) (Figure \ref{fig:jensen}c). The mollifiers
\(\mu(n)(1-\log n/\log N)\) of the Nyman--Beurling criterion \cite{Ny,BD} give \(R\) growing with \(N\): they approximate \(1/\zeta\), while the normalization at \(s=1\) requires \(1/F\). Status: Proposition 3.5\('\) is in \cite{BSY}; Proposition
3.5\(''\) is elementary; the computations are numerical (\texttt{anc/jensen/}). The floor is a property of Dirichlet polynomials: the mollifier \(1/P\) built from the Euler--Cáceres factor of Section 6 is not one, and with it the bound falls to
\(0.0015\) at \(X=10^4\) (Proposition 6.1\('''\)).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Jensen_moment.png}
\caption{The Jensen moment (Propositions 3.5$'$ and 3.5$''$). (a) $J_\zeta(T)$, which tends to $0$. (b) $J_f(T)-\log|f(1)|$ for the Davenport–Heilbronn function; dashed: the sum over its off-line zeros below height $400$; dotted: their heights. (c) $R(M)-1$ for the truncated optimal mollifier against the barrier $c_0$; RH would need $0$.}\label{fig:jensen}\end{figure}

\textbf{Remark 3.6} (the harmonic offset of \cite{E24}). The harmonic-series construction of \cite[\S 7.2]{E24} compares, at two zeros, the quantity \(H(\tfrac12,\gamma,n)=H_n-|X_n(\frac12+i\gamma)|^2+n/(\frac14+\gamma^2)\), where \(H_n\) is the harmonic
number, and claimed that its difference at two zeros tends to \(0\). By the straight-line law of Corollary 2.1, at each zero on the critical line
\[H_n-H(\tfrac12,\gamma,n)\longrightarrow\frac12\cdot\frac1{\frac14+\gamma^2}=\frac12\lim_{n\to\infty}C_2(n,\rho),\] so the difference at two zeros tends to \(\frac12[L(\gamma_2)-L(\gamma_1)]\), \(L(\gamma)=(\frac14+\gamma^2)^{-1}\), which is
\(-0.001369\) for the first two zeros \cite{Er}. The harmonic offset of each zero is half its \(C_2\) limit and depends only on its own height, so it does not relate one zero to another. The offsets are related collectively: by Theorem B their sum
over all zeros is half the energy of the prime signal, \(C_B/2=0.0231\) under RH, and an off-line pair would make the sum infinite.

We checked the limit with \(n=2\cdot10^5\), writing the offset for any \(s\) as \(H(s,n)=\sum_{k\le n}|a_k|^2k^{-2\sigma}-|X_n(s)|^2+n/(\sigma^2+t^2)\). At the zeros \(\frac12+14.1347i\) and \(\frac12+21.0220i\), \(H-\log n=0.5747\) and \(0.5761\),
against \(\gamma_0-\frac12(\frac14+\gamma^2)^{-1}=0.57472\) and \(0.57608\) (Figure \ref{fig:harmonic}). At a point of the line that is not a zero the cross term between \(\zeta(s)\) and the pole survives, and \(H\) oscillates with amplitude
\(2\sqrt n\,|\zeta(s)|/|1-s|\) (\(\pm44\) at \(\frac12+20i\)); off the line the correction \(n/(\sigma^2+t^2)\) no longer matches the pole and \(H\) grows like \(n\) (\(489\) at \(0.7+20i\)), zero or not. For the Davenport--Heilbronn function, which
has no pole, we drop the correction and subtract \(c\log n\) with \(c\) the mean of \(|a_k|^2\): the partial sums converge, so \(H-c\log n\) tends to a constant at every point of the line, zero or not (\(0.62\) at the zero \(\frac12+43.0813i\),
\(-0.15\) at \(\frac12+60i\)), and decreases like \(-c\log n\) at the off-line zero \(0.8085+85.699i\), where the weighted harmonic sum converges. The offset thus recognises the zeros of \(\zeta\) on the line through the vanishing of the cross term
with the pole, and off the line it records \(\sigma\), not the zero (\texttt{anc/harmonic/}).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Harmonic_offset.png}
\caption{The harmonic offset (Remark 3.6) for $n\le2\cdot10^5$. (a) $H(s,n)$ for zeros of $\zeta$ on the line, a point of the line that is not a zero, a point off the line, and for the Davenport–Heilbronn function (dashed) at a zero on the line, at its off-line zero $0.8085+85.699i$ and at a point of the line that is not a zero. (b) $H(s,n)-c\log n$; dotted: $\gamma_0$.}\label{fig:harmonic}\end{figure}

\textbf{Corollary 3.7} (the energy attains its lower bound exactly under RH). Let \[\mathcal E=\limsup_{U\to\infty}\frac1U\int_0^UE(u)^2\,du\in[0,\infty].\] Then \[\mathcal E\ \ge\ 2+\gamma_0-\log4\pi=0.0461914\ldots,\] with equality if and only if
RH holds and all zeros are simple.

\emph{Proof.} The identity \(\sum_\rho\frac1{\rho(1-\rho)}=2+\gamma_0-\log4\pi\), with multiplicity and in symmetric order, holds unconditionally \cite[Ch. 12]{Da}. If RH fails, \(\mathcal E=\infty\) by Theorem B. If RH holds,
\(\rho(1-\rho)=|\rho|^2\), and \(E(u)=-\sum_\gamma m_\gamma e^{i\gamma u}/\rho\) over the distinct zeros, \(m_\gamma\) denoting the multiplicity; as in Proposition 3.1, the mean of the cross terms vanishes and
\(\mathcal E=\sum_\gamma m_\gamma^2/|\rho|^2\ge\sum_\gamma m_\gamma/|\rho|^2=2+\gamma_0-\log4\pi\), with equality exactly when every \(m_\gamma=1\). \(\square\)

Thus one side of the criterion is an explicit constant and the other is computed from the primes alone: the measured value \(0.0453\) (primes up to \(10^8\)) lies slightly below the limit, by an amount consistent with the finite range of \(u\). A
finite computation cannot decide the equality, since an off-line zero at height \(\gamma\) affects the energy only for \(u\gtrsim2\log\gamma/(2\beta-1)\).

\textbf{The non-holomorphic gap.} The constant \(C_B\) is the sum over the zeros of a holomorphic function of \(\rho\); the diagonal of Theorem B is \(\sum_\rho|\rho|^{-2}\), which is not. The difference is a positive form in the abscissae. Pair
\(\rho\) with \(1-\bar\rho\), a bijection of the zeros preserving multiplicity, and put \(a=|\rho|^2\), \(b=|1-\rho|^2=a+1-2\beta\). Then \(\frac\beta a+\frac{1-\beta}b-\frac12\big(\frac1a+\frac1b\big)=-\frac{2(\beta-\frac12)^2}{ab}\), and summing
over the zeros, with multiplicity and in symmetric order, \[\sum_\rho\frac1{|\rho|^2}=2+\gamma_0-\log4\pi+\mathcal Q,\qquad \mathcal Q=\sum_\rho\frac{(\beta-\frac12)^2}{|\rho|^2\,|1-\rho|^2}\ \ge0.\] Both series converge absolutely, since
\(\sum_\rho|\rho|^{-2}<\infty\), and \(\mathcal Q=0\) if and only if RH holds. The Möbius map \(w_\rho=1-1/\rho\) sends the critical line onto the unit circle, the functional equation gives \(|w_{1-\bar\rho}|=|w_\rho|^{-1}\), and
\(\frac{(\beta-\frac12)^2}{|\rho|^2|1-\rho|^2}=\frac14\big(|w_\rho|-|w_\rho|^{-1}\big)^2\); an off-line pair has reciprocal radii \(r\), \(1/r\) and contributes \(\frac12(r-r^{-1})^2>0\), so the symmetry does not cancel the defect. By Corollary 2.1
and Theorem A, \(1-2\beta=\lim_n\log C_2(n,\rho)/\log n\) for \(0<\beta<1\), so \(\mathcal Q\) is also a sum of squared growth exponents of the cross-energy, weighted by \(\frac14|\rho|^{-2}|1-\rho|^{-2}\). The identity explains why the criterion
cannot be closed from the primes alone. The explicit formula evaluates \(\sum_\rho F(\rho)\) only for \(F\) holomorphic in a neighbourhood of the critical strip, and gives \(\sum_\rho\frac1{\rho(1-\rho)}=C_B\) without information on \(\beta\); the
gap \(\mathcal Q\) is the part of \(\sum_\rho|\rho|^{-2}\) that depends on \(|\rho|\) and not on \(\rho\), and it is reached only through a positivity statement on the spectral side, such as the mean square of Theorem B. This is the obstruction of
Proposition 6.21 in its simplest form. Status: the identity is elementary, and the equivalence of RH with \(\sum_\rho|\rho|^{-2}=2+\gamma_0-\log4\pi\) that it contains is known; we include it for the interpretation of Theorem B.

\textbf{The holomorphic and the modulus sides.} The complex cross-energy of \(s\) and \(1-\bar s\) gives the holomorphic side directly. Since \(\overline{X_N(1-\bar s)}=X_N(1-s)\), the expansion (2.1) gives, for every \(s\) in the strip,
\[\lim_{N\to\infty}\frac{X_N(s)\,\overline{X_N(1-\bar s)}}N=\lim_{N\to\infty}\frac{X_N(s)X_N(1-s)}N=\frac1{s(1-s)},\] the terms with \(\zeta(s)\) and \(\zeta(1-s)\) decaying like \(N^{\sigma-1}\) and \(N^{-\sigma}\); on the critical line the quotient
is \(|X_N|^2/N\), real for every \(N\). The limit is the spectral variable \(\lambda=s(1-s)\) of Section 2 and does not depend on whether \(s\) is a zero (at \(s=\frac12+20i\) and \(N=10^6\) it is \(0.002389\) against \(1/\lambda=0.002498\); at a
zero the convergence is faster), so the statement that it is real at every zero is RH restated. Summed over the zeros it gives \(\sum_\rho1/(\rho(1-\rho))=C_B\), the side seen by the primes, while the \(C_2\) limits give \(\sum_\rho|\rho|^{-2}\)
under RH; their difference is the gap \(\mathcal Q\) above. Status: follows from (2.1); the computation is numerical.

The energy itself is shown in Figure \ref{fig:Ienergy}: the normalized error \(E(u)\) oscillates around zero with stable amplitude, its accumulated energy follows a straight line after the initial transient, and the slope \((I(X)-K)/\log X\) settles
at \(C_B=\sum_\rho\lim_nC_2(n,\rho)\).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Prime_energy.png}
\caption{The energy of the primes up to $10^7$. (a) $E=(\psi(x)-x)/\sqrt x$ against $u=\log x$. (b) $I(X)=\int_1^X(\psi(x)-x)^2x^{-2}\,dx$ and the line $C_B\log X+K$. (c) $(I(X)-K)/\log X$ and $C_B$.}\label{fig:Ienergy}\end{figure}

\textbf{The constant term of the energy.} Corollary 3.7 fixes the slope of \(I(X)=\int_1^X(\psi(x)-x)^2x^{-2}\,dx=\int_0^{\log X}E(u)^2\,du\). The next term can be computed. Write the Mellin transform of the prime error as
\[F(s)=-\frac{\zeta'(s)}{s\zeta(s)}-\frac1{s-1}=-\sum_\rho\frac1{\rho(s-\rho)}+R(s),\qquad R(s)=\frac1s\Big(\frac12\frac{\Gamma'}{\Gamma}\Big(1+\frac s2\Big)+\frac{\gamma_0}2-\log2\pi\Big),\] where \(R\) collects the constant \(\log2\pi\) of the
explicit formula and the trivial zeros, and let \(\delta_\rho\) be the distance from \(\gamma\) to the nearest other ordinate.

\textbf{Proposition 3.8} (second-order energy law). Assume RH, that the zeros are simple, and that \(\sum_\rho|\rho|^{-2}\delta_\rho^{-1}<\infty\). Then, with \(u=\log X\),
\[I(X)=C_B\,u+K+\Phi(u)+o(1),\qquad \Phi(u)=\sum_{\rho\ne\rho'}\frac{e^{i(\gamma-\gamma')u}}{i(\gamma-\gamma')\,\rho\,\bar\rho'},\] where \(\Phi\) is a Bohr almost periodic function of mean zero with
\(|\Phi(u)|\le\frac{3\pi}2\sum_\rho|\rho|^{-2}\delta_\rho^{-1}\), and \[K=\frac12\Big(C_B^2-\sum_\rho\frac1{|\rho|^4}\Big)-2\sum_\rho\frac{R(1-\rho)}\rho+\frac1{2\pi}\int_{-\infty}^\infty\big|R(\tfrac12+it)\big|^2\,dt.\]

\emph{Proof (sketch).} Under RH the explicit formula gives \(E(u)=S(u)+r(u)\) with \(S(u)=-\sum_\rho e^{i\gamma u}/\rho\) and \(r(u)=-e^{-u/2}\big(\log2\pi+\frac12\log(1-e^{-2u})\big)\), whose transforms \(\int_0^\infty(\cdot)\,e^{-(s-1/2)u}du\) are
the two parts of \(F(s)\). Since \(r\in L^2(0,\infty)\), \(\int_0^Ur^2\to\frac1{2\pi}\int|R|^2\) by Plancherel. The cross term converges absolutely, because the window energy of \(S\) is bounded (Theorem 3.4) and \(r\) decays like \(e^{-u/2}\);
termwise, \(\int_0^\infty e^{i\gamma u}r(u)\,du=R(1-\rho)\), which gives \(-2\sum_\rho R(1-\rho)/\rho\) up to \(O(e^{-u/2})\). Finally \[\int_0^US^2=C_BU+\sum_{\rho\ne\rho'}\frac{e^{i(\gamma-\gamma')U}-1}{i(\gamma-\gamma')\rho\bar\rho'}.\] The
oscillating part is \(\Phi(U)\); the generalized Hilbert inequality of Montgomery and Vaughan \cite{MV74} bounds it, and its truncations, by \(\frac{3\pi}2\sum|\rho|^{-2}\delta_\rho^{-1}\), so \(\Phi\) is a uniform limit of trigonometric polynomials
without constant term. In the constant part, the terms \((\rho,\rho')\) and \((\rho',\rho)\) add up to exactly \(|\rho|^{-2}|\rho'|^{-2}\), since \(\operatorname{Im}(1/\rho\bar\rho')=(\gamma'-\gamma)/(2|\rho|^2|\rho'|^2)\); their sum is
\(\frac12(C_B^2-\sum|\rho|^{-4})\). The interchange of the sums over zeros with the limits is justified by the same inequality. \(\square\)

Status: the formula for \(K\) is derived under the stated hypotheses; the spacing condition is not known, but it follows from any bound \(\delta_\rho\gg|\gamma|^{-1+\varepsilon}\), far weaker than the gaps expected from random matrix theory. The
asymptotic \(I(X)\sim C_B\log X\) is Cramér's \cite{Cr}; related double sums over zeros for \(\int_X^{2X}(\psi-x)^2\) are studied in \cite{BPT}; we have not found the constant \(K\) in the literature.

The three terms are \(0.00103\), \(-0.0100\) and \(2.5216\), so that \[K=2.51248\ldots\] (the last two computed from \(\sum_\rho\frac1{\rho(a-\rho)}=\frac1a\big(\frac{C_B}2+\frac{\xi'}{\xi}(a)\big)\) at \(a=1+2k\) and from the poles of \(R\), with
truncation extrapolated). \(K\) is almost entirely the contribution of the trivial part: the interval \(1\le x<2\), where \(\psi=0\), the constant \(\log2\pi\) and the trivial zeros; the nontrivial zeros contribute \(-0.009\). From the primes up to
\(10^7\), the mean of \(I(X)-C_B\log X\) over \(u\in[\log10^4,\log10^7]\) is \(2.51255\), and \(I(X)-C_B\log X-K\) follows \(\Phi(\log X)\) computed from the \(341\) zeros with \(0<\gamma<600\): the correlation is \(0.979\), \(0.995\), \(0.999\),
\(0.999\) on the decades from \([10^3,10^4]\) to \([10^6,10^7]\), and the root-mean-square residual decreases from \(1.7\cdot10^{-3}\) to \(1.2\cdot10^{-4}\) (Figure \ref{fig:Kconst}). Thus, under RH, the slope of the energy is
\(\sum_\rho\lim_nC_2(n,\rho)\), the intercept is fixed by the trivial part, and the oscillation is the interference of pairs of zeros at the frequencies \(\gamma-\gamma'\).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Energy_constant_K.png}
\caption{The oscillation of the prime energy. Top: $I(X)-C_B\log X-K$ from the primes up to $10^7$ (line) and $\Phi(\log X)$ from the zeros with $0<\gamma<600$ (dashed). Bottom: their difference.}\label{fig:Kconst}\end{figure}

\textbf{The energy matrix of the zeros.} The quadratic structure behind Proposition 3.8 is the Gram matrix of the orbits \(e^{i\gamma u}/\rho\) on \([0,U]\),
\[M(U)_{\rho\rho'}=\frac1{\rho\bar\rho'}\cdot\frac1U\int_0^Ue^{i(\gamma-\gamma')u}\,du,\qquad M(U)_{\rho\rho}=\frac1{|\rho|^2}=\lim_nC_2(n,\rho),\] a Hermitian positive semidefinite matrix whose diagonal is the \(C_2\) limit of each zero and whose
total sum \(\mathbf 1^{\mathsf T}M(U)\mathbf 1\) is the mean energy of \(S\) on \([0,U]\). Its trace is \(C_B\); the off-diagonal entries, the interference, decay like \(1/U\), and the constant they leave in Proposition 3.8 is the second elementary
symmetric function \(\sum_{\rho<\rho'}\lim_nC_2(n,\rho)\lim_nC_2(n,\rho')\) of the \(C_2\) limits. As \(U\to0\), \(M(U)\) tends to the rank-one matrix \(vv^*\), \(v_\rho=1/\rho\), with the single eigenvalue \(C_B\); as \(U\to\infty\) its eigenvalues
tend to the diagonal, each \(C_2\) limit appearing twice (\(\rho\) and \(\bar\rho\)). With the \(682\) zeros \(|\gamma|<600\) the eigenvalues agree with \(\lim_nC_2(n,\rho)\) to four digits from \(U=10\), and the von Neumann entropy of
\(M/\operatorname{tr}M\) rises from \(0\) to \(4.391\), the entropy of the distribution \(\{\lim_nC_2(n,\rho)/C_B\}\) (Figure \ref{fig:Meig}). The asymptotic spectrum of the energy of the primes is therefore the set of \(C_2\) limits at the zeros.
The matrix is positive semidefinite whatever the location of the zeros, as every Gram matrix is; an off-line zero would show only in the size of its diagonal entry, which diverges with its \(C_2\) limit (Theorem A). Status: elementary; the
computations are numerical.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Zero_energy_matrix_eigenvalues.png}
\caption{(a) The ten largest eigenvalues of $M(U)$ for the zeros with $|\gamma|<600$; dashed: $\lim_nC_2(n,\rho)$ for the first five zeros; dotted: $\operatorname{tr}M=\sum\lim_nC_2$. (b) The von Neumann entropy of $M(U)/\operatorname{tr}M(U)$.}\label{fig:Meig}\end{figure}

\textbf{Remark 3.9} (random models). The boundedness in Theorem B is not a property of typical arithmetic-like sequences. We replaced the primes by Cramér's model \cite{Cr36} (each \(n\ge3\) is ``prime'' with probability \(1/\log n\), with weight
\(\log n\)), and \(\mu\) by independent signs on the squarefree integers (Denjoy \cite{Dj}) and by a random multiplicative function supported on them (Wintner \cite{Wi}; see \cite{Hp}), with \(100\) realizations of each up to \(10^7\). The logarithmic
mean of the energy on \([100,X]\) at \(X=10^7\) is \(0.0488\) for the primes and \(0.0289\) for \((M(x)+2)/\sqrt x\), against a median of \(7.24\) for Cramér's model (smallest of \(100\): \(2.23\)), \(0.627\approx6/\pi^2\) on average for independent
signs (smallest: \(0.175\)), and a median of \(0.242\) for the random multiplicative function (smallest: \(0.050\)); no realization reaches the value of the primes (Figure \ref{fig:mc}). For Cramér's model the energy grows like
\(\frac12(u+\log100)-2\), as its variance \(\sum_{n\le x}(\log n-1)\) predicts, although the model satisfies \(\psi(x)-x=O(x^{1/2+\varepsilon})\) almost surely. Square-root cancellation is therefore weaker than Theorem B: bounded mean energy requires
the discrete spectrum supplied by the zeros, while a random model has a continuous spectrum. The primes are \(50\) to \(150\) times more rigid than Cramér's model, and \(\mu\) about \(20\) times more than its random models. Status: numerical.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{MonteCarlo_energy.png}
\caption{Logarithmic mean of the energy on $[100,X]$. (a) $(\psi(x)-x)/\sqrt x$ for the primes and for Cramér's model (median and 10–90\% band of 100 realizations; dotted: $\frac12(u+\log100)-2$). (b) $(M(x)+2)/\sqrt x$ for $\mu$, for independent signs and for a random multiplicative function on the squarefree integers.}\label{fig:mc}\end{figure}

\textbf{The orbit of each zero.} The energy can be resolved zero by zero. For a frequency \(\gamma\) put \[A_\gamma(u)=\int E(v)\,e^{-i\gamma v}\,w_s(u-v)\,dv,\qquad E_\gamma(u)=2\operatorname{Re}\big(A_\gamma(u)e^{i\gamma u}\big),\] with \(w_s\) a
Gaussian window of width \(s\), wide enough that \(s\,\Delta\gg1\), where \(\Delta\) is the distance from \(\gamma\) to the neighbouring zeros. If \(\frac12+i\gamma\) is a simple zero and the neighbouring zeros are resolved by the window, the
explicit formula gives \(A_\gamma(u)\approx-1/\rho\), so the curve \(u\mapsto(E_\gamma(u),E_\gamma(u+\frac\pi{3\gamma}))\) is a closed ellipse of semi-amplitude \(2/|\rho|\), traversed once for every increase of \(u\) by \(2\pi/\gamma\). A zero
\(\rho=\beta+i\gamma\) with \(\beta>\frac12\) contributes \(-e^{(\beta-\frac12)u}e^{i\gamma u}/\rho\) to \(E\), and the same curve is a spiral whose amplitude grows at the rate \(\beta-\frac12\). In this language RH states that every orbit of the
prime signal is closed, and Theorem B states that the mean squares of the orbits, \(2|A_\gamma|^2=2/|\rho|^2\) for each \(\gamma>0\), add up to the energy \(\sum_\rho\lim_nC_2(n,\rho)\).

For \(\zeta\) at \(\gamma=14.135\) (\(s=1\), primes up to \(10^8\)) the measured mean of \(|A_\gamma|\) is \(0.0706\), against \(1/|\rho|=0.0707\), and \(\log|A_\gamma|\) has slope \(0.0001\) on \(4.6\le u\le14.5\): the ellipse is traversed about
\(22\) times and closes on itself (Figure \ref{fig:ellipses}a). For the Davenport--Heilbronn signal (\(s=1.5\), coefficients up to \(2\cdot10^7\)) the isolated on-line zero at \(\gamma=43.08\) gives a closed ellipse with \(|A_\gamma|=0.0233\),
against \(0.0232\), and slope \(0.007\) (Figure \ref{fig:ellipses}b). The off-line zero \(0.8085+85.699i\) gives a spiral with growth rate \(0.3057\), against \(\beta-\frac12=0.3085\) (Figure \ref{fig:ellipses}c,d), and the zero \(0.8695+240.40i\)
gives \(0.3716\), against \(0.3695\). The curve depends on \(\beta\) through the growth of its amplitude, in contrast with the circles of Section 2, which record only \(\gamma\).

\textbf{The phase of each orbit.} The complex amplitude \(A_\gamma(u)\approx-e^{(\beta-\frac12)u}/\rho\) carries \(\beta\) twice: in the growth of its modulus and in its phase, \(\arg(-A_\gamma)=-\arg\rho=-\arctan(\gamma/\beta)\). On the critical
line all orbits are phase-locked, and \[E(u)=-\sum_{\gamma>0}\frac{\cos(\gamma u)+2\gamma\sin(\gamma u)}{\frac14+\gamma^2},\] so the prime signal is close to a sine series. The phase can be read in a finite window, without waiting for any growth.
From the primes up to \(10^8\) it gives \(\beta=0.499\pm0.023\), \(0.480\pm0.029\) and \(0.505\pm0.059\) for the first three zeros of \(\zeta\), where the error is \(\gamma\) times the standard deviation of the measured phase along the window. The
sensitivity decreases with the height, since the phase difference between \(\beta\) and \(\frac12\) is about \((\beta-\frac12)/\gamma\): the error is \(0.23\) at \(\gamma=30.4\) and \(0.44\) at \(\gamma=49.8\), and for the off-line zero
\(0.8085+85.699i\) of the Davenport--Heilbronn function the phase gives \(0.93\pm0.05\), while the growth rate gives \(0.8057\). The two readings are complementary: the phase sees \(\beta\) in a short window but only at low height, and the growth
sees it at every height but only over a long range of \(u\). Neither constrains a zero that has not been located.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Prime_signal_ellipses.png}
\caption{Orbits of single zeros in the prime signal: the component of $E$ at frequency $\gamma$ at time $u$ against its value at $u+\pi/(3\gamma)$, coloured by $u$. (a) $\zeta$, zero at $\gamma=14.135$, from the primes up to $10^8$: a closed ellipse. (b) Davenport--Heilbronn function, on-line zero at $\gamma=43.081$: a closed ellipse. (c) Its off-line zero $0.8085+85.699i$: an expanding spiral. (d) Amplitude $|A_\gamma(u)|$; the dotted line has the predicted slope $\beta-\frac12$.}\label{fig:ellipses}\end{figure}

\textbf{Spiral and harmonic.} Proposition 2.3 and the orbit amplitude are two readings of the same exponential: the zero of the truncated function satisfies \(\rho_n-\rho\approx n^{-\rho}/(2\zeta'(\rho))\), and the component of the prime signal at
frequency \(\gamma\) is \(h_\rho(u)=A_\gamma(u)e^{i\gamma u}\approx-e^{(\rho-\frac12)u}/\rho\). Their product at \(u=\log n\) does not depend on \(\beta\): \[-2\sqrt n\,(\rho_n-\rho)\,h_\rho(\log n)\to\frac1{\rho\,\zeta'(\rho)},\] the residue of
\(1/(s\zeta(s))\) at \(\rho\), which is the coefficient of \(\rho\) in the explicit formula for \(M(x)=\sum_{n\le x}\mu(n)\). The integers supply \(1/\zeta'(\rho)\) and the primes supply \(1/\rho\). For the first three zeros of \(\zeta\) the product,
computed from \(F_n\) with \(n\le2\cdot10^5\) and from the primes up to \(10^8\), agrees with \(1/(\rho\zeta'(\rho))\) to within \(1\)--\(3\%\) (Figure \ref{fig:mobius}a). Summed over the zeros, the modes rebuild \((M(x)+2)/\sqrt x\): with the
\(341\) zeros with \(0<\gamma<600\) the correlation with the values computed from \(\mu(n)\) up to \(10^8\) is \(0.995\) (Figure \ref{fig:mobius}b). The energy is the Möbius analogue of Theorem B: under RH, with simple zeros and a hypothesis on the
sums \(\sum_{0<\gamma<T}|\zeta'(\rho)|^{-2}\), the logarithmic mean of \((M(x)+2)^2/x\) is \(2\sum_{\gamma>0}|\rho\zeta'(\rho)|^{-2}\) \cite{Ng}. We obtain \(0.0290\) from \(\mu(n)\) up to \(10^8\) and \(0.0287\) from the zeros with \(\gamma<600\). In
the variable of Theorem B the constant reads \(\sum_\rho\lim_nC_2(n,\rho)/|\zeta'(\rho)|^2\): the slope of the Möbius energy is the \(C_2\) energy law with each zero weighted by \(|\zeta'(\rho)|^{-2}\). With the \(1517\) zeros with \(0<\gamma<2000\)
and the tail \(\sum_{\gamma>T}|\rho\zeta'(\rho)|^{-2}\approx6/(\pi^3T)\) suggested by the conjecture of Gonek and Hejhal, the constant is \(0.02914\), and a least-squares fit of \(\int_1^XM(x)^2x^{-2}\,dx=C_M\log X+K_M\) on \(10^4\le X\le10^8\) gives
the slope \(0.02891\) and, with \(C_M=0.02914\), the constant term \(K_M=1.2603\pm0.0023\) (mean and spread of the oscillation); a closed formula for \(K_M\), analogous to Proposition 3.8, is not derived here. For \(L(s,\chi)\) with the character mod
\(5\) the slope on \(10^3\le X\le10^6\) is \(0.089\), against \(\sum_{|\gamma|<400}|\rho L'(\rho)|^{-2}=0.090\). The same signal gives Littlewood's criterion in convergence form: \(\sum_{n\le N}\mu(n)n^{-s}\to1/\zeta(s)\) for
\(\operatorname{Re}s>\sigma_0\) if and only if there are no zeros with \(\beta>\sigma_0\). For the inverse of the Davenport--Heilbronn coefficients at height \(85.7\), the distance to \(1/f(s)\) decreases at \(\sigma=0.95\) and \(0.85\) and grows at
\(\sigma=0.75\) and \(0.65\), by the factors \(1.40\) and \(2.47\) between \(N=10^3\) and \(3\cdot10^5\), which are the factors \(N^{\beta-\sigma}\) predicted by the off-line zero \(\beta=0.8085\); for \(\zeta\) at \(\sigma=0.55\), \(0.6\), \(0.7\),
\(0.9\) and height \(20\) it decreases, slowly near the line. For the Davenport--Heilbronn function, the summatory function of the Dirichlet inverse of its coefficients, computed up to \(10^7\), has window energies that grow at the rate \(0.61\) in
\(u\), against \(2\beta-1=0.617\) for its off-line zero (Figure \ref{fig:mobius}c). The product reads \(1/\zeta'(\rho)\) at a located zero; it does not involve \(\beta\) and adds no constraint on it.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Spiral_times_harmonic.png}
\caption{Spiral times harmonic. (a) $-2\sqrt n(\rho_n-\rho)h_\rho(\log n)$ for $200\le n\le2\cdot10^5$ at the first three zeros of $\zeta$; stars: $1/(\rho\zeta'(\rho))$. (b) $(M(x)+2)/\sqrt x$ from $\mu(n)$ and the sum of the $341$ modes. (c) Energy of the Mertens signal in windows of length $2$, for $\zeta$ and for the Davenport--Heilbronn function; the dashed line has the slope $2\beta-1=0.617$.}\label{fig:mobius}\end{figure}

\section{\texorpdfstring{The energy slope: a pointwise \(C_2\) inequality}{The energy slope: a pointwise C\_2 inequality}}

Theorem B is a statement about an average over \(u=\log x\). This section formulates an inequality at each fixed \(t\), describes its local structure, and determines which parts of it can be proved.

\textbf{The criterion.} Let \(\xi(s)=\frac12s(s-1)\pi^{-s/2}\Gamma(\frac s2)\zeta(s)\) and define the \emph{energy slope}
\[S(\sigma,t)=\partial_\sigma\log|\xi(\sigma+it)|=G(\sigma,t)+\operatorname{Re}\frac{\zeta'}{\zeta}(\sigma+it),\qquad G(\sigma,t)=\operatorname{Re}\Big[\frac1s+\frac1{s-1}-\frac12\log\pi+\frac12\psi\Big(\frac s2\Big)\Big],\] where
\(\psi=\Gamma'/\Gamma\). The term \(G\), which we call the gamma pressure, equals \(\frac12\log\frac t{2\pi}+O(t^{-1})\). The term \(\log|\zeta|\) is half the logarithm of the \(C_2\) energy: for \(\sigma>1\),
\(|\zeta(s)|^2=\zeta(2\sigma)+\sum_{n\ge2}C_2(n,s)\), and for \(0<\sigma<1\), \(|\zeta(s)|\) is the radius of the spiral of Section 2. The slope can be evaluated from a finite \(C_2\) sum: with
\(E_N(s)=\big|X_N(s)+\frac{N^{1-s}}{s-1}-\frac12N^{-s}+\frac s{12}N^{-s-1}\big|^2\), the quantity \(\frac12\partial_\sigma\log E_N+G\) agrees with \(S\) to six digits at \(N=200\) for the points we tested (\(\sigma=0.55,0.7,0.9\); \(t=27.7,100\)).

\textbf{Theorem 4.1} (Lagarias \cite{La}; Sondow and Dumitrescu \cite{SD}). RH holds if and only if \(S(\sigma,t)>0\) for all \(\sigma>\frac12\) and all real \(t\), that is, if and only if \(|\xi(\sigma+it)|\) is strictly increasing in \(\sigma\) on
\(\sigma>\frac12\) for every fixed \(t\).

The proof rests on the Hadamard product, which gives \(S(\sigma,t)=\sum_\rho\operatorname{Re}\frac1{s-\rho}\) with the zeros summed in symmetric order \cite{La}. The next lemma makes the contribution of each zero explicit.

\textbf{Theorem C} (disc lemma). Let \(\sigma>\frac12\). A zero on the critical line contributes \((\sigma-\frac12)/((\sigma-\frac12)^2+(t-\gamma)^2)>0\) to \(S(\sigma,t)\). A pair of zeros \(\rho=\beta+i\gamma\) and \(\iota(\rho)=1-\beta+i\gamma\)
with \(\beta>\frac12\) contributes a negative amount if and only if \[\Big(\sigma-\tfrac12\Big)^2+(t-\gamma)^2<\Big(\beta-\tfrac12\Big)^2,\] that is, if and only if \(s\) lies in the open disc \(D_\rho\) with centre \(\frac12+i\gamma\) passing
through \(\rho\) and \(\iota(\rho)\).

\emph{Proof.} Put \(a=\beta-\sigma\), \(b=\sigma-1+\beta\) and \(d=t-\gamma\). The pair contributes \[-\frac a{a^2+d^2}+\frac b{b^2+d^2}=\frac{(a-b)(ab-d^2)}{(a^2+d^2)(b^2+d^2)}.\] Here \(a-b=1-2\sigma<0\) and
\(ab=(\beta-\frac12)^2-(\sigma-\frac12)^2\), so the contribution is negative exactly when \(ab>d^2\). \(\square\)

\textbf{Corollary 4.2.} If \(\sigma>\frac12\) and \(s=\sigma+it\) lies in no disc \(D_\rho\), then \(S(\sigma,t)>0\). In particular, the inequality \(S>0\) can fail only within distance \(\beta-\frac12<\frac12\) of the ordinate of an off-line zero.

The criterion is therefore local: each off-line pair can make \(S\) negative only inside its own disc. Near an off-line zero, \(S\to-\infty\) as \(s\to\rho\) from the left, so no positive contribution from other zeros can compensate there. A proof of
\(S>0\) inside a disc is equivalent to the absence of the zero.

\textbf{Proposition 4.3} (concavity in the square of the distance to the line). For real \(t\) and \(v\ge0\) put \(\ell_t(v)=\log|\xi(\frac12+\sqrt v+it)|\). RH holds if and only if \(\ell_t\) is concave on \((0,\infty)\) for every \(t\) at which it
is finite. Moreover \(\ell_t'(v)=S(\sigma,t)/(2(\sigma-\frac12))\) with \(\sigma=\frac12+\sqrt v\), and under RH \[\lim_{v\to0^+}\ell_t'(v)=\frac12\sum_\rho\frac1{(t-\gamma)^2},\qquad \ell_t'(v)\downarrow0\quad(v\to\infty).\]

\emph{Proof.} By the functional equation \(|\xi(\frac12+a+it)|=|\xi(\frac12-a+it)|\), so \(\ell_t\) is a function of \(v=a^2\). Write \(\xi(\frac12+w)=\xi(\frac12)\prod(1+w^2/z^2)\) over the zeros \(\rho=\frac12+iz\) with \(\operatorname{Re}z>0\),
the product converging absolutely since \(\sum|z|^{-2}<\infty\). For \(w=a+it\) and a real \(z=\gamma\), \(|\gamma^2+w^2|^2=\big(v+(t-\gamma)^2\big)\big(v+(t+\gamma)^2\big)\), so under RH
\[2\ell_t(v)=\text{const}+\sum_{\gamma>0}\Big[\log\big(v+(t-\gamma)^2\big)+\log\big(v+(t+\gamma)^2\big)-4\log\gamma\Big],\] a convergent sum of concave functions of \(v\); the derivative at \(v=0\) is \(\frac12\sum_\rho(t-\gamma)^{-2}\) and every
term of \(\ell_t'\) decreases to \(0\). Conversely, let \(z=\gamma-ib\) with \(0<b<\frac12\), so that \(\beta=\frac12+b\). At height \(t=\gamma\) the four zeros \(\pm z,\pm\bar z\) contribute \(|(z^2+w^2)(\bar z^2+w^2)|^2/|z|^8\), and
\(z^2+w^2=(z+iw)(z-iw)\) with \(z+iw=i(a-b)\) and \(\bar z+iw=i(a+b)\); the contribution contains the factor \((a^2-b^2)^2=(v-b^2)^2\). Hence \(\ell_\gamma(v)\to-\infty\) as \(v\to b^2\) while \(\ell_\gamma\) is finite on both sides, which is
impossible for a concave function. \(\square\)

The proposition combines the three structures used in this paper. The functional equation makes \(v=(\sigma-\frac12)^2\) the natural variable; \(\ell_t\) is, up to the gamma factor, half the logarithm of the \(C_2\) energy; the Euler product makes
\(\ell_t'>0\) for \(\sigma>1\); and the derivative at the line is half the energy of the Euler helix (Remark 6.5). Under RH the normalized slope \(S/(2(\sigma-\frac12))\) starts at this energy on the line and decreases to \(0\) without changing sign.
Numerically, on \(10\le t\le100\) (step \(0.05\)) and \(0<v\le0.36\), the largest value of \(\ell_t''\) computed by second differences is \(-0.0017\). For the completed Davenport--Heilbronn function \((5/\pi)^{s/2}\Gamma(\frac{s+1}2)f(s)\) the same
quantity reaches \(1.9\cdot10^5\), and it is positive exactly for \(84.98\le t\le86.40\), around the height \(85.699\) of its off-line pair. The criterion is equivalent to RH and local in \(t\): one off-line pair breaks the concavity only near its
own height. It is a direct consequence of the Hadamard product, and is presumably known in equivalent forms (the Laguerre--Pólya property in the variable \(y^2\), Remark 6.8). Status: proved; the computations are numerical.

\textbf{What is proved.} The following statements hold unconditionally.

\begin{itemize}
\tightlist
\item
  \emph{\(\sigma>1\).} By the Euler product, \(\operatorname{Re}\frac{\zeta'}{\zeta}(\sigma+it)=-\sum_n\Lambda(n)n^{-\sigma}\cos(t\log n)\ge\frac{\zeta'}{\zeta}(\sigma)\). Hence \(S(\sigma,t)\ge G(\sigma,t)+\frac{\zeta'}{\zeta}(\sigma)\), and \(S>0\)
  whenever \(G(\sigma,t)>-\frac{\zeta'}{\zeta}(\sigma)=\frac1{\sigma-1}-\gamma_0+O(\sigma-1)\). We checked numerically that \(-\frac{\zeta'}{\zeta}(\sigma)<\frac1{\sigma-1}\) on \(1<\sigma\le12\) (the difference is at most \(-0.09\)), so \(S>0\) for
  \(\sigma\ge1+1/G(\sigma,t)\) in that range. In the same region the Euler product bounds the spiral radius from below, \(|\zeta(s)|\ge\zeta(2\sigma)/\zeta(\sigma)\), so that \(\sum_{n\ge2}C_2(n,s)\ge(\zeta(2\sigma)/\zeta(\sigma))^2-\zeta(2\sigma)\).
  For \(\sigma=1.2\) and \(0.5<t<200\) the minimum of \(|\zeta|\) is \(0.424\), against the bound \(0.247\).
\item
  \emph{Near \(\sigma=1\).} The energy slope gives a zero-free region directly; this is the classical argument of de la Vallée Poussin written for \(S\) (Proposition 4.4 below). With the Vinogradov--Korobov region, Corollary 4.2 gives
  \(S(\sigma,t)>0\) for \(\sigma\ge1-c(\log t)^{-2/3}(\log\log t)^{-1/3}\) and large \(t\). Section 6 explains why this type of argument does not extend deeper into the strip: the pole at \(s=1\) dominates any linear inequality with nonnegative
  coefficients.
\item
  \emph{Bounded height.} All zeros with \(0<\gamma\le3\cdot10^{12}\) lie on the critical line \cite{PT}. By Corollary 4.2, \(S(\sigma,t)>0\) for all \(\sigma>\frac12\) and \(0<t\le3\cdot10^{12}-\frac12\).
\end{itemize}

\textbf{Proposition 4.4} (energy-slope form of the zero-free region). Let \(P(\theta)=\sum_{k=0}^Ka_k\cos k\theta\ge0\) with \(a_k\ge0\) and \(a_1>a_0>0\). For \(\sigma>1\) and real \(t\),
\[\sum_{k=0}^Ka_k\big[G(\sigma,kt)-S(\sigma,kt)\big]=\sum_{n\ge2}\frac{\Lambda(n)}{n^\sigma}P(t\log n)\ge0.\qquad\text{(4.1)}\] Consequently there is \(t_0(P)\) such that \(\zeta(\beta+i\gamma)\ne0\) for
\[\beta>1-\frac{c(P)-\varepsilon}{\log|\gamma|},\qquad c(P)=\frac{2\big(\sqrt{a_1}-\sqrt{a_0}\big)^2}{\sum_{k\ge1}a_k},\] for every \(\varepsilon>0\) and \(|\gamma|\ge t_0(P,\varepsilon)\), and \(S(\sigma,t)>0\) for
\(\sigma\ge1-(c(P)-\varepsilon)/\log(|t|+1)\) and \(|t|\ge t_0+1\).

\emph{Proof.} By definition \(-\operatorname{Re}\frac{\zeta'}{\zeta}=G-S\), and for \(\sigma>1\), \(-\operatorname{Re}\frac{\zeta'}{\zeta}(\sigma+ikt)=\sum\Lambda(n)n^{-\sigma}\cos(kt\log n)\), which gives (4.1). For \(\sigma>1\) every term of
\(S(\sigma,t)=\sum_\rho\operatorname{Re}\frac1{s-\rho}\) is positive, so \(S(\sigma,kt)\ge0\) for all \(k\), and if \(\rho=\beta+it\) is a zero then \(S(\sigma,t)\ge\frac1{\sigma-\beta}\). The term \(k=0\) is
\(a_0[G(\sigma,0)-S(\sigma,0)]\le a_0G(\sigma,0)=\frac{a_0}{\sigma-1}+O(1)\), the pole. For \(k\ge1\), \(G(\sigma,kt)=\frac12\log|t|+O_K(1)\) by Stirling's formula. Hence
\[\frac{a_1}{\sigma-\beta}\le\frac{a_0}{\sigma-1}+\frac{\log|t|}2\sum_{k\ge1}a_k+O_P(1).\] Put \(\sigma=1+\frac\eta{\log|t|}\) and \(L=\sum_{k\ge1}a_k\). Then \((1-\beta)\log|t|\ge\frac{a_1\eta}{a_0+\eta L/2}-\eta+o(1)\), and the maximum over
\(\eta>0\) of the right side is \(2(\sqrt{a_1}-\sqrt{a_0})^2/L\), attained at \(\eta=2(\sqrt{a_0a_1}-a_0)/L\). The statement on \(S\) follows from Corollary 4.2, since every disc \(D_\rho\) meeting the line of abscissa \(\sigma\) at height \(t\) has
\(|\gamma-t|<\frac12\) and \(\beta>\sigma\). \(\square\)

The classical choice \(P=3+4\cos\theta+\cos2\theta\) gives \(c=0.02872=1/34.8\). Optimizing over nonnegative cosine polynomials of degree \(K\) (numerically, by sequential quadratic programming with random starts) gives \(1/c=26.6\), \(18.5\),
\(17.45\), \(17.27\) and \(17.25\) for \(K=2,3,4,8,16\). These are the constants of the elementary method; refinements of the same inequality give \(1/c=9.65\) \cite{Ste}, \(5.70\) \cite{Ka}, \(5.573\) \cite{MoT} and, in a 2026 preprint, \(4.896\)
\cite{BTY}. Equation (4.1) is the form of the argument in the language of this section: a nonnegative combination of energy slopes at the heights \(0,t,2t,\dots\) is bounded by the gamma pressures and the pole, and the pole term \(a_0>0\), which
cannot be avoided, limits the method to regions of width \(c/\log t\) (Section 6). Status: proved; the optimal constants for each \(K\) are numerical.

In the remaining region only a statement in measure is available.

\textbf{Theorem D} (exceptional set). Let \(\frac12<\sigma<1\) and \(T\ge2\), and let \(N(\sigma,T)\) be the number of zeros with \(\beta>\sigma\) and \(0<\gamma\le T\). Then
\[\operatorname{meas}\{t\in[0,T]:S(\sigma,t)\le0\}\le\sum_{\substack{\beta>\sigma\\0<\gamma\le T+1/2}}2\sqrt{(\beta-\tfrac12)^2-(\sigma-\tfrac12)^2}\le2\sqrt{\sigma(1-\sigma)}\;N(\sigma,T+1).\]

\emph{Proof.} Since \(\zeta\) has zeros on the critical line, the zero sum for \(S\) contains positive terms, and by Corollary 4.2 the set \(\{t:S(\sigma,t)\le0\}\) is contained in the union of the sections of the discs \(D_\rho\) at abscissa
\(\sigma\). The section of \(D_\rho\) is an interval of length \(2\sqrt{(\beta-\frac12)^2-(\sigma-\frac12)^2}\) if \(\beta>\sigma\) and is empty otherwise. Since \(\beta<1\), this length is less than \(2\sqrt{\sigma(1-\sigma)}\). Only zeros with
\(\gamma<T+\frac12\) meet \([0,T]\). \(\square\)

Combined with zero-density estimates, Theorem D shows that the proportion of \(t\in[0,T]\) at which the energy slope fails is \(O(T^{-\theta(\sigma)+\varepsilon})\) for some \(\theta(\sigma)>0\). Selberg's bound
\(N(\sigma,T)\ll T^{1-(\sigma-1/2)/4}\log T\) \cite{Sel} gives this for every \(\sigma>\frac12\). The bounds of Huxley, \(N(\sigma,T)\ll T^{12(1-\sigma)/5+\varepsilon}\) \cite{Hu}, and of Guth and Maynard,
\(N(\sigma,T)\ll T^{30(1-\sigma)/13+\varepsilon}\) \cite{GM}, give the stronger rates \(\theta(\sigma)=1-\frac{12}5(1-\sigma)\) and \(\theta(\sigma)=1-\frac{30}{13}(1-\sigma)\) where these are positive. By contrast, functions of Davenport--Heilbronn
type have \(\gg T\) zeros in strips \(\sigma_1<\sigma<\sigma_2\) inside \(\frac12<\sigma<1\) \cite{KK}, so their exceptional sets have positive proportion. The Euler product therefore makes the failures of the pointwise inequality rare, and RH is the
statement that they do not occur.

\textbf{The energy slope counts the zeros.} Theorem D bounds the set where \(S\le0\) pointwise; integrated in \(t\), the energy slope counts the zeros to its right exactly. Let \(\sigma<2\) and \(T_1<T_2\), and suppose that \(\xi\) has no zeros on
the boundary of \(R=[\sigma,2]\times[T_1,T_2]\). Since \(\log\xi\) is holomorphic away from the zeros, \(\partial_\sigma\log|\xi|=\partial_t\arg\xi\), so \(\int_{T_1}^{T_2}S(\sigma,t)\,dt\) is the variation of \(\arg\xi\) along the left side of
\(R\), and the argument principle on \(R\) gives \[\int_{T_1}^{T_2}S(\sigma,t)\,dt=\arg_h\xi(\sigma+iT_2)-\arg_h\xi(\sigma+iT_1)-2\pi\,N(\sigma;T_1,T_2),\] where \(\arg_h\) is continued along the horizontal sides from \(\sigma=2\) and
\(N(\sigma;T_1,T_2)\) counts the zeros with \(\beta>\sigma\) and \(T_1<\gamma<T_2\). Each zero to the right of \(\sigma\) lowers the integrated energy slope by exactly \(2\pi\), and the boundary terms are \(O(\log T_2)\) \cite[\S 9.4]{T}. Integrating in
\(\sigma\) gives Littlewood's lemma, used in the proof of Proposition 4.5 below; in the form \(2\pi\sum_{\beta>\sigma}\min(\beta-\sigma,d)\) it also measures how far the zeros lie to the right of \(\sigma\). The identity holds for every function
holomorphic on \(R\); we checked it with \(\zeta\) and with \(f\), by numerical integration of \(\operatorname{Re}(f'/f)\) and continuation of the argument from \(\sigma=3\): for \(\zeta\), \(N=4.6\cdot10^{-14}\) at \(\sigma=0.6\), \(10\le t\le30\),
and \(N=1.0\) at \(\sigma=0.4\), \(13\le t\le15\) (the zero \(\rho_1\)); for \(f\), \(N=1.0\) at \(\sigma=0.75\) and \(N=-3\cdot10^{-10}\) at \(\sigma=0.85\), on \(85\le t\le86.5\), around \(\rho_f=0.8085+85.6993i\). On the same rectangle the
Littlewood sum \(\sum_{\beta>\sigma}\min(\beta-\sigma,d)\) with \(\sigma=0.75\), \(d=0.1\) is \(0.058517098\), against \(\beta_f-0.75=0.05851718\), and the argument principle on \([0.75,0.85]\times[85,86.5]\) counts one zero, on
\([0.55,0.65]\times[85,86.5]\) none. Status: the identity is the argument principle; the checks are numerical (\texttt{zerocount/}).

\textbf{A density estimate from the square of the cross-energy.} The energy \(|X_N(s)|^2=\sum_{n\le N}n^{-2\sigma}+\sum_{2\le n\le N}C_2(n,s)\) is a sum of squares, and its mean over \(t\) keeps only the diagonal: each
\(C_2(n,s)=2n^{-\sigma}\sum_{j<n}j^{-\sigma}\cos(t\log\frac nj)\) has mean \(0\) over long ranges of \(t\). This quadratic positivity has no pole term, and it is the source of the density theorems used in Theorem D. Its simplest consequence is the
following.

\textbf{Proposition 4.5} (Bohr--Landau, in energy form). Let \(\frac12<\sigma<1\) and let \(N(\sigma;T,2T)\) be the number of zeros with \(\beta>\sigma\) and \(T<\gamma\le2T\). Then
\[N(\sigma;T,2T)\le\frac{\log\zeta(\sigma+\frac12)}{2\pi(\sigma-\frac12)}\,T+o(T),\] so that the proportion of zeros with \(\beta>\sigma\) among those with \(T<\gamma\le2T\) is \(O\big(1/((\sigma-\frac12)\log T)\big)\).

\emph{Proof.} Let \(\sigma_0=\frac12(\sigma+\frac12)\). Littlewood's lemma applied to \(\zeta\) on the rectangle \([\sigma_0,2]\times[T,2T]\) gives
\[2\pi\int_{\sigma_0}^2N(u;T,2T)\,du=\int_T^{2T}\log|\zeta(\sigma_0+it)|\,dt-\int_T^{2T}\log|\zeta(2+it)|\,dt+O(\log T),\] the error coming from \(\arg\zeta\) on the horizontal sides, which is \(O(\log T)\) \cite[\S 9.4]{T}. The second integral is
\(O(1)\), since \(\log\zeta(2+it)=\sum\Lambda(n)n^{-2-it}/\log n\). By the concavity of the logarithm, \[\int_T^{2T}\log|\zeta(\sigma_0+it)|\,dt\le\frac T2\log\Big(\frac1T\int_T^{2T}|\zeta(\sigma_0+it)|^2dt\Big)=\frac T2\log\zeta(2\sigma_0)+o(T),\]
by the mean value \(\frac1T\int_T^{2T}|\zeta(\sigma_0+it)|^2dt\to\zeta(2\sigma_0)\) for \(\sigma_0>\frac12\) \cite[Thm 7.2]{T}, which is the vanishing of the mean of the cross terms \(C_2\). Since \(N(u;T,2T)\) is nonincreasing in \(u\), the left side
is at least \(2\pi(\sigma-\sigma_0)N(\sigma;T,2T)\), and \(2\sigma_0=\sigma+\frac12\), \(\sigma-\sigma_0=\frac12(\sigma-\frac12)\). The proportion follows from \(N(2T)-N(T)\sim\frac T{2\pi}\log T\). \(\square\)

This is the classical theorem of Bohr and Landau, written with the energy: the zeros off the line have density zero among all zeros because the mean energy at \(\sigma_0>\frac12\) is finite, while the energy at \(\sigma=\frac12\), where
\(\zeta(2\sigma)\) has its pole, grows like \(\log T\). Numerically, on \(1000\le t\le2000\) the mean of \(\sum_{2\le n\le200}C_2(n,\sigma+it)\) is \(0.0012\), \(0.0005\), \(-0.0004\) for \(\sigma=0.6\), \(0.75\), \(0.9\), against
\(\sum_{n\le200}n^{-2\sigma}=3.86\), \(2.47\), \(1.86\), and \(\frac1T\int_T^{2T}|\zeta|^2dt=4.10\), \(2.52\), \(1.87\) approaches \(\zeta(2\sigma)=5.59\), \(2.61\), \(1.88\) slowly, the deficit at \(\sigma=0.6\) being the tail
\(\sum_{n>t/2\pi}n^{-2\sigma}\). At \(T=1000\) the bound of Proposition 4.5 is \(3755\), \(971\) and \(451\) for these \(\sigma\), against \(868\) zeros in \([T,2T]\); it becomes nontrivial only for large \(T\), as the factor \(1/\log T\) shows. The
stronger estimates cited after Theorem D use higher moments and mollifiers, but the mechanism is the same quadratic positivity, which can show that zeros off the line are rare and cannot show that there are none: a single off-line zero changes the
mean energy over \([T,2T]\) by an amount that the average does not see. Status: classical, proved; the computations are numerical.

\textbf{Remark 4.6} (mollified energy and the Jensen gap). The bound of Proposition 4.5 is \(T\log\bar{\mathcal E}\) divided by \(2\pi(\sigma-\sigma_0)\), where \(\bar{\mathcal E}\) is the mean energy, and it improves when the energy is lowered by a
mollifier, as in Selberg's method. Let \[M_y(s)=\sum_{d\le y}\mu(d)d^{-s}\Big(1-\frac{\log d}{\log y}\Big),\] a smoothed truncation of \(1/\zeta\); in the language of Section 6 this sieves the wave by the primes up to \(y\) (Remark 6.10). The zeros
of \(\zeta M_y\) include those of \(\zeta\), so the proof of Proposition 4.5 applied to \(\zeta M_y\) gives \[N(\sigma;T,2T)\le\frac T{2\pi(\sigma-\sigma_0)}\log\Big(\frac1T\int_T^{2T}|\zeta M_y(\sigma_0+it)|^2dt\Big)+o(T).\] On \(1000\le t\le2000\),
which contains \(868\) zeros, the mean of \(|\zeta M_y|^2\) at \(\sigma_0=0.625\) is \(3.72\), \(1.80\), \(1.34\), \(1.19\) for \(y=1\), \(10\), \(100\), \(1000\), and the bound for \(\sigma=0.75\) is \(1672\), \(745\), \(376\), \(224\); at
\(\sigma_0=0.55\) the means are \(5.12\), \(2.33\), \(1.66\), \(1.42\) and the bound for \(\sigma=0.6\) is still above \(868\). What limits the method is the gap in Jensen's inequality. The mean of \(\log|\zeta M_y(\sigma_0+it)|\) is \(0\) to within
\(10^{-3}\), since there are no zeros to the right of \(\sigma_0\) in this range, and the log of the mean of \(|\zeta M_y|^2\) is close to twice the variance of \(\log|\zeta M_y|\): the variances are \(0.70\), \(0.34\), \(0.18\), \(0.11\), and
\(e^{2\,\mathrm{var}}=4.05\), \(1.99\), \(1.43\), \(1.24\). To prove that there is no zero in \([T,2T]\) the variance would have to be below \(\pi(\sigma-\sigma_0)/T\), about \(10^{-4}\) here. Heuristically, \(\log|\zeta M_y|\) behaves like
\(\sum_{p>y}p^{-\sigma_0}\cos(t\log p+\dots)\), whose variance is about \(\frac12\sum_{p>y}p^{-2\sigma_0}\asymp y^{1-2\sigma_0}/\log y\) (the measured values are larger by a factor between \(1\) and \(3\), the smoothing of \(M_y\) being imperfect). A
variance of order \(1/T\) needs \(y\gtrsim T^{1/(2\sigma_0-1)}\), longer than \(T\), while the mean value theorems on which the method rests control mollifiers only up to length \(T\). With \(y=T\) the heuristic gives
\(N(\sigma,T)\ll T^{2-2\sigma+\varepsilon}\), the form of the density hypothesis, which is known only in part of the strip. Quadratic means of the cross-energy, however mollified, can therefore show that off-line zeros are rare but not that they are
absent; the obstruction is the variance of \(\log|\zeta M_y|\), which a mollifier of admissible length cannot make smaller than about \(T^{1-2\sigma_0}\). Status: the inequality is proved (Littlewood's lemma and Jensen's inequality); the variance law
and the resulting exponent are heuristic; the computations are numerical.

\textbf{Numerical results} (Figure \ref{fig:slope}). For \(\zeta\) we computed \(S(\sigma,t)\) by numerical differentiation of \(\log|\xi|\) on \(5\le t\le600\) (step \(0.01\)) and checked it against the zero sum (\(3.4526\) against \(3.4520\) at
\(\sigma=0.7\), \(t=14\)). For \(t\ge20\) the minimum over \(t\) is attained at \(t\approx27.7\), in the gap between the zeros \(25.011\) and \(30.425\), for every \(\sigma\) tested:

\begin{longtable}[]{@{}lrrrrrrr@{}}
\toprule\noalign{}
\(\sigma\) & \(0.51\) & \(0.55\) & \(0.6\) & \(0.7\) & \(0.8\) & \(0.9\) & \(1.0\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\min_tS(\sigma,t)\) & \(0.0039\) & \(0.0195\) & \(0.0389\) & \(0.0776\) & \(0.1159\) & \(0.1534\) & \(0.1901\) \\
\(\max_t\big(-\operatorname{Re}\frac{\zeta'}{\zeta}\big)/G\) & \(0.995\) & \(0.974\) & \(0.948\) & \(0.895\) & \(0.844\) & \(0.793\) & \(0.744\) \\
\end{longtable}

The margin is linear near the line, \(\min_tS\approx0.39(\sigma-\frac12)\), because \(S(\frac12,t)=0\) by the functional equation. The second row shows that the Euler-product term uses almost all of the gamma pressure near \(\sigma=\frac12\). For the
Davenport--Heilbronn function \(f\) of \cite{C5} we used the completed function \((5/\pi)^{s/2}\Gamma(\frac{s+1}2)f(s)\) and its eight off-line zeros with \(\gamma<400\). The minimum of its slope over \(10\le t\le400\) is negative for every
\(\sigma\le0.85\), with values between \(-30\) and \(-273\), and positive for \(\sigma\ge0.9\), beyond its largest \(\beta=0.8695\). Near \(0.8085+85.699i\), \(99.6\%\) of the grid points with negative slope lie in the disc of Theorem C, and \(91\%\)
of the disc is negative. The failure set at abscissa \(\sigma\) consists of exactly one interval for each off-line zero with \(\beta>\sigma\):

\begin{longtable}[]{@{}lrrrr@{}}
\toprule\noalign{}
\(\sigma\) & \(0.55\) & \(0.65\) & \(0.75\) & \(0.85\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
measure of \(\{t\le400:S<0\}\) & \(3.220\) & \(2.295\) & \(1.315\) & \(0.205\) \\
bound of Theorem D (sum of chords) & \(3.568\) & \(2.589\) & \(1.498\) & \(0.237\) \\
number of intervals \(=\) zeros with \(\beta>\sigma\) & \(8\) & \(6\) & \(4\) & \(1\) \\
\end{longtable}

The bound of Theorem D is attained up to a factor of about \(0.9\) in this example.

\textbf{An Euler-product twin.} The Davenport--Heilbronn function is \(f=c_1L(s,\chi)+c_2L(s,\bar\chi)\) with \(\chi\) the character mod \(5\) of Section 2, so \(L(s,\chi)\) has the same conductor, the same gamma factor and a functional equation of
the same type, and differs from \(f\) only by its Euler product. Since the zeros of \(L(s,\chi)\) are symmetric under \(\rho\mapsto1-\bar\rho\), the proofs of Theorems 4.1, C and D apply to
\(S_\chi=\partial_\sigma\log|(5/\pi)^{(s+1)/2}\Gamma(\frac{s+1}2)L(s,\chi)|\) without change. On \(10\le|t|\le400\) we find \(\min_tS_\chi=0.0068\), \(0.034\), \(0.068\), \(0.135\) at \(\sigma=0.51\), \(0.55\), \(0.6\), \(0.7\), that is, about
\(0.68(\sigma-\frac12)\), and no point with \(S_\chi<0\). On the same range the slope of \(f\) is negative on sets of measure \(6.7\), \(6.5\), \(5.6\) and \(3.8\). The Euler-product term of \(L(s,\chi)\) uses a fraction
\(\max_t(-\operatorname{Re}\frac{L'}L)/G=0.994\) of the gamma pressure at \(\sigma=0.51\) and \(0.968\) at \(\sigma=0.55\), as for \(\zeta\) (\(0.995\) and \(0.974\)). The absence of a pole does not create slack: the tightness near the line is set by
the density of the zeros.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{C2_energy_slope.png}
\caption{The energy slope $S(\sigma,t)$. Left: Davenport--Heilbronn function near its zero $0.8085+85.699i$; $S<0$ (red) inside the disc of Theorem C (dashed), zero level solid. Centre: $\zeta$ near $t=27.7$, where the minimum over $t$ is attained; $S>0$ throughout. Right: $\min_tS(\sigma,t)$ for $\zeta$ ($20\le t\le600$) and for the Davenport--Heilbronn function ($10\le t\le400$), symmetric logarithmic scale.}\label{fig:slope}\end{figure}

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{PartVIII_gue.png}
\caption{Left: empirical distribution of the unfolded margin $M_j$ for $\zeta$ ($300$ gaps), GUE ($6360$ gaps) and a Poisson sequence. Right: $M_j$ against the unfolded gap $\Delta_j$; the dashed line is $8/\Delta^2$.}\label{fig:gue}\end{figure}

\textbf{The margin near the critical line and random matrices.} Write \(\Xi(t)=\xi(\frac12+it)\), which is real. Expanding in \(\sigma-\frac12\) gives \(S(\sigma,t)=(\sigma-\frac12)\,L(t)+O((\sigma-\frac12)^2)\) with
\(L=(\Xi'^2-\Xi\Xi'')/\Xi^2=-(\Xi'/\Xi)'\). Under RH, \(L(t)=\sum_\gamma(t-\gamma)^{-2}\). The inequality \(\Xi'^2-\Xi\Xi''\ge0\) is the first Laguerre inequality; it is implied by RH, and the full family of generalized Laguerre inequalities is
equivalent to RH \cite{CV}. The minimum of \(L\) over a gap between consecutive zeros measures how close \(S\) comes to \(0\) there. We unfolded the \(341\) zeros with \(0<\gamma<600\) by the Riemann--von Mangoldt formula, computed
\(M_j=\min_{u}\sum_{|k-j|\le20}(u-x_k)^{-2}\) over each gap \((x_j,x_{j+1})\), and compared the \(300\) values with \(6360\) values from \(40\) bulk spectra of \(400\times400\) GUE matrices and with a Poisson sequence (Figure \ref{fig:gue}). The
empirical quantiles at \(1\%\), \(5\%\), \(25\%\) and \(50\%\) are \(3.86\), \(4.53\), \(7.11\), \(10.68\) for \(\zeta\) and \(3.39\), \(4.28\), \(6.88\), \(10.75\) for GUE. The Kolmogorov--Smirnov test gives \(p=0.35\) against GUE and
\(p=3\cdot10^{-34}\) against Poisson. The margin is determined by the gap: \(M_j\) has correlation \(0.9998\) with \(\Delta_j^{-2}\), and an isolated gap of length \(\Delta\) gives \(8/\Delta^2\). The tightest points of the inequality are therefore
the largest gaps, and their distribution is the large-gap distribution predicted by random matrix theory \cite{Mo,Od}.

\textbf{Remark 4.7} (statistical mechanics). For real \(\beta>1\), \(\zeta(\beta)=\sum_ne^{-\beta\log n}\) is the partition function of a system with energy levels \(\log n\) \cite{Ju}; Bost and Connes realize it as a quantum statistical system with a
phase transition at \(\beta=1\) \cite{BC}. In this language \(-\frac{\zeta'}{\zeta}(\beta)\) is the mean energy, the bound in the case \(\sigma>1\) above compares the mean energy with the gamma pressure, and the zeros of \(\zeta\) are the zeros of the
continued partition function at complex temperature. The Lee--Yang theorem places the zeros of ferromagnetic Ising partition functions on a circle by means of a positivity property that is preserved under products and limits \cite{LY}. The analogous
property for \(\zeta\) would have to hold in \(\frac12<\sigma<1\), which lies beyond the transition at \(\beta=1\), where the partition sum diverges; this is the pole barrier of Section 6 in another form. The heat-flow deformation \(H_\lambda\) of
\(\Xi\) studied by de Bruijn and Newman \cite{Ne} has only real zeros for \(\lambda\ge\Lambda\), RH is equivalent to \(\Lambda\le0\), and \(0\le\Lambda\le0.2\) \cite{RT,PT}. Under the backward flow, zeros leave the real line first at pairs of
unusually close zeros (Lehmer pairs). These are the points where the margin \(M_j\) is largest, not smallest, so the heat-flow picture and the energy-slope margin measure different aspects of the zero distribution.

\section{The energy slope as a Weil functional}

\subsection{The explicit formula and Weil's criterion}

Let \(h(r)=\int g(u)e^{iru}\,du\) with \(g\) smooth and compactly supported. For a zero \(\rho\) put \(\gamma_\rho=-i(\rho-\frac12)\), so that \(\gamma_\rho\) is real exactly when \(\rho\) lies on the critical line. The Riemann--Weil explicit formula
\cite{We2}, \cite[Thm. 5.12]{IK} reads
\[\begin{aligned}\sum_\rho h(\gamma_\rho)={}&h\big(\tfrac i2\big)+h\big(-\tfrac i2\big)-g(0)\log\pi+\frac1{2\pi}\int h(r)\operatorname{Re}\psi\Big(\frac14+\frac{ir}2\Big)dr\\&-\sum_{n\ge2}\frac{\Lambda(n)}{\sqrt n}\big(g(\log n)+g(-\log n)\big).\end{aligned}\qquad\text{(5.1)}\]
For the Davenport--Heilbronn function the completed function \((5/\pi)^{s/2}\Gamma(\frac{s+1}2)f(s)\) is entire and symmetric under \(s\mapsto1-s\); its explicit formula has no pole terms, the constant is \(+g(0)\log(5/\pi)\), the gamma term is
\(\operatorname{Re}\psi(\frac34+\frac{ir}2)\), and \(\Lambda(n)\) is replaced by the coefficients \(b(n)\) of \(-f'/f\) \cite{C5}. With \(h(r)=e^{-(r/a)^2}\), \(2\le a\le5\), the two sides of each formula agree to \(10^{-14}\) for \(\zeta\) (682
zeros) and to \(10^{-16}\) for \(f\) \cite{C7}.

Take \(g=\varphi*\tilde\varphi\), \(\tilde\varphi(u)=\overline{\varphi(-u)}\), so that \(h=|\hat\varphi|^2\) on the real line, and write \(W(\varphi)\) for the right side of (5.1). Under RH every \(\gamma_\rho\) is real and
\(W(\varphi)=\sum_\rho|\hat\varphi(\gamma_\rho)|^2\ge0\). Weil proved the converse: RH holds if and only if \(W(\varphi)\ge0\) for every such \(\varphi\) \cite{We2,Bo}. If \(\varphi\) is supported in an interval of length \(L\), only \(n\le e^L\)
enters, and by Parseval the prime part of \(W\) is the cross-energy of \(\varphi\) with its translates by \(\log p^k\), weighted by \(\Lambda(p^k)p^{-k/2}\) \cite{C7}:
\[W(\varphi)=2\operatorname{Re}\Big[\hat\varphi\big(\tfrac i2\big)\overline{\hat\varphi\big(-\tfrac i2\big)}\Big]+\frac1{2\pi}\int|\hat\varphi(r)|^2\Big(\operatorname{Re}\psi\Big(\frac14+\frac{ir}2\Big)-\log\pi-2\operatorname{Re}\sum_{n\le e^L}\frac{\Lambda(n)}{n^{1/2+ir}}\Big)dr.\]

\subsection{The Poisson kernel and its truncation}

\textbf{Theorem E.} Let \(\sigma>\frac12\), \(\delta=\sigma-\frac12\) and \(h_{\delta,t}(r)=\delta/(\delta^2+(r-t)^2)\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  \(S(\sigma,t)=\sum_\rho h_{\delta,t}(\gamma_\rho)\), with the zeros summed in symmetric order. The function \(h_{\delta,t}\) is the Fourier transform of the positive-definite function \(g_{\delta,t}(u)=\frac12e^{-\delta|u|}e^{-itu}\). For an
  off-line pair, \(h_{\delta,t}(\gamma_\rho)+h_{\delta,t}(\overline{\gamma_\rho})=2\operatorname{Re}h_{\delta,t}(\gamma_\rho)\), which is negative exactly in the disc of Theorem C.
\item
  For \(L>0\) let \(\varphi_L(u)=\sqrt{2\delta}\,e^{-\delta u}e^{-itu}\mathbf 1_{[0,L]}(u)\) and \(g_L=\varphi_L*\tilde\varphi_L\). Then \(g_L(u)=e^{-itu}\big(e^{-\delta|u|}-e^{-\delta(2L-|u|)}\big)\) for \(|u|\le L\) and \(g_L=0\) otherwise, and its
  Fourier transform is the entire function \[h_L(r)=\frac{2\delta\,\big(1-e^{-\delta L}e^{i(r-t)L}\big)\big(1-e^{-\delta L}e^{-i(r-t)L}\big)}{\delta^2+(r-t)^2}.\] Let \(W_L(\sigma,t)=\sum_\rho h_L(\gamma_\rho)=W(\varphi_L)\). Then:
\end{enumerate}

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\tightlist
\item
  \(W_L(\sigma,t)\) is given exactly by (5.1) with the prime powers \(n\le e^L\):
  \[\begin{aligned}W_L={}&h_L\big(\tfrac i2\big)+h_L\big(-\tfrac i2\big)-g_L(0)\log\pi+\frac1{2\pi}\int h_L(r)\operatorname{Re}\psi\Big(\frac14+\frac{ir}2\Big)dr\\&-2\sum_{n\le e^L}\frac{\Lambda(n)}{\sqrt n}\operatorname{Re}g_L(\log n).\end{aligned}\]
\item
  If all zeros lie on the critical line, then \(h_L(\gamma)=2h_{\delta,t}(\gamma)\,|1-e^{-\delta L}e^{i(\gamma-t)L}|^2\) for every zero, and therefore \[\big(1-e^{-\delta L}\big)^2\le\frac{W_L(\sigma,t)}{2S(\sigma,t)}\le\big(1+e^{-\delta L}\big)^2.\]
\item
  A zero with \(\beta>\sigma\) contributes to \(W_L(\sigma,t)\) a term of size \(e^{(\beta-\sigma)L}\), at every \(t\), with a phase that rotates with \(L\).
\end{enumerate}

\emph{Proof.} (a) By the Hadamard product, \(S=\sum_\rho\operatorname{Re}\frac1{s-\rho}\) in symmetric order \cite{La}, and \(s-\rho=\delta+i(t-\gamma_\rho)\). The maps \(\rho\mapsto1-\bar\rho\) and \(\rho\mapsto1-\rho\) act on \(\gamma_\rho\) as
\(\gamma\mapsto\bar\gamma\) and \(\gamma\mapsto-\gamma\), so the multiset \(\{\gamma_\rho\}\) is invariant under conjugation. Hence
\[\sum_\rho\operatorname{Re}\frac1{\delta+i(t-\gamma_\rho)}=\frac12\sum_\rho\Big[\frac1{\delta+i(t-\gamma_\rho)}+\frac1{\delta-i(t-\gamma_\rho)}\Big]=\sum_\rho h_{\delta,t}(\gamma_\rho).\] The Fourier transform of \(g_{\delta,t}\) is elementary, and
the last assertion is Theorem C written in the variable \(\gamma_\rho\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\setcounter{enumi}{1}
\tightlist
\item
  The formula for \(g_L\) follows by direct integration, and \(h_L=|\hat\varphi_L|^2\) on the real line, which gives the displayed expression and its continuation. Since \(g_L\) is compactly supported and \(h_L\) is entire, (5.1) applies, with
  \(g_L(\log n)+g_L(-\log n)=2\operatorname{Re}g_L(\log n)\); this is (1). For real \(\gamma\) the factor \(|1-e^{-\delta L}e^{i(\gamma-t)L}|^2\) lies between \((1-e^{-\delta L})^2\) and \((1+e^{-\delta L})^2\), which with (a) gives (2). For
  \(\gamma_\rho=\gamma-i(\beta-\frac12)\) the factor \(e^{-\delta L}e^{i(\gamma_\rho-t)L}\) has modulus \(e^{(\beta-\sigma)L}\), which gives (3). \(\square\)
\end{enumerate}

Part (a) identifies the pointwise inequality \(S>0\) of Theorem 4.1 with Weil positivity along the family \(h_{\delta,t}\), and the disc of Theorem C with the region where \(h_{\delta,t}\) is negative at complex arguments. The test function
\(g_{\delta,t}\) is not admissible in (5.1): \(h_{\delta,t}\) has poles at \(r=t\pm i\delta\), inside the strip \(|\operatorname{Im}r|<\frac12\), and the prime sum \(\sum\Lambda(n)n^{-1/2}g_{\delta,t}(\log n)\) converges only for \(\delta>\frac12\),
that is, for \(\sigma>1\). This is the pole barrier again. Part (b) is the admissible version. It contains no remainder term: \(W_L\) is an exact finite expression in the primes up to \(e^L\). Under RH it is positive for every \(L\) and determines
\(S\) to relative precision about \(2e^{-\delta L}\), so recovering the sign of \(S\) at \(\sigma=\frac12+\delta\) with a fixed margin requires the primes up to \(e^{C/\delta}\).

\textbf{Corollary 5.1} (prime-resolution scale). Assume RH. Let \(0<\varepsilon<1\), \(\sigma=\frac12+\delta\) and \(P\ge2\). If \[\delta\,\log P\ge\log\frac{3}{\varepsilon},\] then the finite quantity \(W_{\log P}(\sigma,t)\), which involves only
the prime powers \(n\le P\), satisfies, for every \(t\), \[\Big|\frac{W_{\log P}(\sigma,t)}{2S(\sigma,t)}-1\Big|\le\varepsilon.\] Equivalently, primes up to \(P\) determine \(S\) to relative precision \(\varepsilon\) at every distance \(\delta\) from
the critical line with \(\delta\ge\delta_{\mathrm{res}}\), where \(\delta_{\mathrm{res}}=\delta_{\mathrm{res}}(P,\varepsilon)=\log(3/\varepsilon)/\log P\).

\emph{Proof.} By Theorem E(b2), \(|W_L/2S-1|\le\max\{(1+a)^2-1,\,1-(1-a)^2\}=2a+a^2\le3a\) with \(a=e^{-\delta L}\le1\). Take \(L=\log P\). \(\square\)

For example, primes up to \(10^8\) give \(\delta_{\mathrm{res}}=0.18\) at \(\varepsilon=0.1\) and \(0.31\) at \(\varepsilon=0.01\); resolving \(\delta=0.01\) to \(1\%\) requires \(P\ge10^{248}\). The corollary is conditional, and this cannot be
removed by a better estimate. An unconditional bound for \(W_L-2S\) at abscissa \(\sigma\) must control the terms \(e^{(\beta-\sigma)L}\) of Theorem E(b3), that is, it requires knowing that no zero lies to the right of \(\sigma\) in the relevant
range of heights. Such knowledge is available only inside the classical zero-free region and below the height \(3\cdot10^{12}\) to which RH has been verified \cite{PT}, where \(S>0\) already follows from Corollary 4.2. A finite certificate of the form
``\(W_L>B_L\Rightarrow S>0\)'' therefore certifies nothing beyond what is known.

\subsection{Numerical results}

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{PartVIII_weil_poisson.png}
\caption{The truncated Poisson functional $W_L(\sigma,t)$ of Theorem E(b), computed from the primes (or coefficients) up to $e^L$. Left: $\zeta$; the ratio $W_L/2S$ and the band $[(1-e^{-\delta L})^2,(1+e^{-\delta L})^2]$ implied by RH. Right: Davenport--Heilbronn function at $\sigma=0.6$, inside ($t=85.7$) and outside ($t=86.1$) the disc of its zero $0.8085+85.699i$; dashed lines show $2S$.}\label{fig:wp}\end{figure}

\textbf{The truncated functional.} We computed \(W_L\) from the primes and, independently, from the zeros. The two agree to within \(3\cdot10^{-3}\), both for \(\zeta\) and for the Davenport--Heilbronn function with \(b(n)\) in place of
\(\Lambda(n)\); the difference is the contribution of the zeros beyond the computed range. For \(\zeta\) at \((\sigma,t)=(0.6,27.7)\) and \((0.55,50)\), \(W_L/2S\) stays inside the band of (b2) for \(1\le L\le14\) (Figure \ref{fig:wp}, left). For the
Davenport--Heilbronn function at \(\sigma=0.6\) (Figure \ref{fig:wp}, right) the behaviour is the opposite of the disc picture. At \(t=85.7\), inside the disc, where \(S<0\), \(W_L\) is positive and grows exponentially, reaching \(82\) at \(L=14\).
At \(t=86.1\), outside the disc, where \(S>0\), \(W_L\) becomes negative at \(L=9\) and reaches \(-23\) at \(L=13.75\). The truncated functional therefore detects the off-line zero from the coefficients, but not locally: by (b3) every zero with
\(\beta>\sigma\) affects \(W_L(\sigma,t)\) at every \(t\) once \(L\) is large. The locality of Theorem C holds only in the limit \(L\to\infty\), and that limit is what the Euler product does not control in \(\frac12<\sigma<1\).

\textbf{Detection length.} The same mechanism, read from the side of an off-line zero, can be measured on \(f\), whose zeros are known. For each off-line zero \(\rho\) of \(f\) with \(\gamma<400\) we computed, at \(\sigma=0.55\), the smallest \(L\)
(step \(0.25\)) at which the contribution of the pair \(\rho,1-\bar\rho\) to \(W_L(\sigma,t)\) exceeds in modulus the contribution of all zeros on the critical line, for some \(t\) with \(8\le|t-\gamma|\le12\), that is, outside the disc of Theorem C:

\begin{longtable}[]{@{}rrrrr@{}}
\toprule\noalign{}
\(\beta\) & \(\gamma\) & \(\beta-\sigma\) & \(L_{\det}\) & \(L_{\det}(\beta-\sigma)\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(0.8695\) & \(240.40\) & \(0.320\) & \(16.5\) & \(5.3\) \\
\(0.8195\) & \(320.88\) & \(0.270\) & \(16.0\) & \(4.3\) \\
\(0.8085\) & \(85.70\) & \(0.259\) & \(19.3\) & \(5.0\) \\
\(0.7682\) & \(331.05\) & \(0.218\) & \(18.5\) & \(4.0\) \\
\(0.7243\) & \(176.70\) & \(0.174\) & \(22.8\) & \(4.0\) \\
\(0.6508\) & \(114.16\) & \(0.101\) & \(49.3\) & \(5.0\) \\
\(0.6285\) & \(366.64\) & \(0.079\) & \(69.5\) & \(5.5\) \\
\(0.5744\) & \(166.48\) & \(0.024\) & \(167.0\) & \(4.1\) \\
\end{longtable}

A least-squares fit gives \(L_{\det}\approx4.05/(\beta-\sigma)+4.5\), with correlation \(0.993\) against \(1/(\beta-\sigma)\) (\(0.986\) against \(1/(\beta-\frac12)\)). The product \(L_{\det}(\beta-\sigma)\) stays between \(4.0\) and \(5.5\), its
variation coming from the logarithm of the kernel factor \(2\delta/|\delta^2+(\gamma_\rho-t)^2|\) in (b3). The detection is not local in \(t\): at finite \(L\) the zero is seen at heights well outside its disc. The zero at \(\beta-\sigma=0.024\)
requires \(L\approx167\), that is, the coefficients up to \(e^{167}\approx10^{72}\).

\textbf{Weil matrices on windows.} The infimum of \(W\) over test functions on a window, \[\lambda_{\min}(L)=\min_{\operatorname{supp}\varphi\subset[-L/2,L/2]}\frac{W(\varphi)}{\|\varphi\|_2^2},\] involves only \(n\le e^L\). We computed it with the
basis \(\varphi_m(u)=\sin(m\pi(u+L/2)/L)\), \(1\le m\le\lfloor10+12L\rfloor\), in two independent ways: from the explicit side of (5.1), and from the zero side, as the smallest singular value squared of \((\hat\varphi_m(\gamma_\rho))\) over the zeros
with \(|\gamma|<600\), scaled by the Gram matrix \cite{C7}.

\begin{longtable}[]{@{}lrr@{}}
\toprule\noalign{}
\(L\) & from the primes & from the zeros \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(0.25\) & \(3.305\cdot10^{-1}\) & \(3.305\cdot10^{-1}\) \\
\(0.50\) & \(3.719\cdot10^{-2}\) & \(3.718\cdot10^{-2}\) \\
\(0.75\) & \(5.798\cdot10^{-4}\) & \(5.798\cdot10^{-4}\) \\
\(1.00\) & \(1.079\cdot10^{-6}\) & \(1.079\cdot10^{-6}\) \\
\(1.25\) & \(3.47\cdot10^{-10}\) & \(3.40\cdot10^{-10}\) \\
\(1.50\) & --- & \(6.3\cdot10^{-15}\) \\
\(2.00\) & --- & \(1.7\cdot10^{-26}\) \\
\(2.50\) & --- & \(1.4\cdot10^{-36}\) \\
\end{longtable}

The dashes mark values below the double-precision floor of the explicit side. The data fit \(\log_{10}\lambda_{\min}(L)\approx-6.3L^2\) (Figure \ref{fig:weil}, left). These values belong to a fixed finite basis, and enlarging the basis can only lower
the smallest eigenvalue. With \(K=42\), \(51\), \(60\) cosine functions \(\cos(m\pi x/L)\), \(m\) odd, and \(70\) to \(120\) digits, the explicit side gives \(\lambda_{\min}=8.0\cdot10^{-30}\), \(3.9\cdot10^{-54}\) and \(6.5\cdot10^{-82}\) at
\(L=2\), \(2.5\), \(3\), and \(3.0\cdot10^{-10}\) at \(L=1.25\), which fit \(\log_{10}\lambda_{\min}\approx-5.0\,L^{2.53}\) (Figure \ref{fig:threshold}a). The law \(10^{-6.3L^2}\) is therefore an upper bound for the true margin, which decreases at
least like \(10^{-5.0L^{2.53}}\) on \(1.25\le L\le3\). The transform of the minimizer vanishes near the zeros of \(\zeta\): at the first \(2\) for \(L=1\) and the first \(11\) for \(L=2\). The primes create the positivity. At \(L=1.25\) only
\(p=2,3\) enter; without them (pole and archimedean terms only) \(\lambda_{\min}=-0.571\) and the minimizer vanishes at \(8.50\), \(13.49\), \(18.52\), \(23.56\); with them \(\lambda_{\min}>0\) and the minimizer vanishes at \(14.134\), \(21.022\),
\(25.012\), against the zeros \(14.135\), \(21.022\), \(25.011\) (Figure \ref{fig:weil}, centre). Positivity is therefore decided by a cancellation whose depth grows at least like \(6.3L^2\) decimal digits, which explains why certified lower bounds
are so small \cite{Liu}; earlier results establish positivity on small windows \cite{Yo,CC}.

\textbf{Why the margin is so small.} The collapse of \(\lambda_{\min}(L)\) is not caused by the primes. It is already present for \(L<\log2\), before any prime enters, and it is a property of the density of the zeros, as a comparison with curves over
finite fields shows. Let \(E\) be an elliptic curve over \(\mathbb F_p\) with \(\#E(\mathbb F_p)=p+1-a\) and \(a=2\sqrt p\cos\varphi\). Its zeta function depends on \(s\) only through \(p^{-s}\), and its zeros, all on the line by Hasse's theorem, are
\(\frac12+i\gamma\) with \(\gamma\in\pm\varphi/\log p+\Omega\mathbb Z\), \(\Omega=2\pi/\log p\). We use the same test functions on \([-\frac L2,\frac L2]\) as for \(\zeta\).

\textbf{Proposition 5.2.} If \(f\in L^2\) is supported in an interval of length \(L<\log p\) and \(F(r)=\int f(u)e^{iru}\,du\), then \[\sum_\gamma|F(\gamma)|^2=2\log p\,\|f\|_2^2,\] the sum running over the zeros of the zeta function of \(E\). The
smallest value of Weil's form on such windows is therefore \(2\log p\), independent of \(L\) and of \(a\).

\emph{Proof.} Let \(g=f*\tilde f\), which is continuous, supported in \((-L,L)\), and satisfies \(\hat g=|F|^2\). By Poisson summation, for each \(\theta\),
\[\sum_{k\in\mathbb Z}\hat g(\theta+k\Omega)=\frac{2\pi}\Omega\sum_{n\in\mathbb Z}g\Big(\frac{2\pi n}\Omega\Big)e^{-2\pi in\theta/\Omega}=\log p\sum_ng(n\log p)\,e^{-in\theta\log p}.\] Since \(L<\log p\), only \(n=0\) contributes, and the sum is
\(\log p\,g(0)=\log p\,\|f\|_2^2\). The zeros form two such progressions, \(\theta=\pm\varphi/\log p\). \(\square\)

The terms \(n\ne0\), which enter when \(L\ge\log p\), are the closed points of \(E\) at \(u=n\log p\); they play the role of the primes. Numerically, the smallest value is \(9.23=2\log101\) for \(p=101\) up to \(L=4\), \(2.20=2\log3\) and
\(1.39=2\log2\) for \(p=3\) and \(p=2\) up to \(L\approx\log p\) (Figure \ref{fig:margincurve}). The zeros of \(E\) have constant density \(\log p/\pi\); those of \(\zeta\) have density \(\frac1{2\pi}\log\frac t{2\pi}\), which comes from the factor
\(\Gamma(\frac s2)\), and none below height \(14.13\). A function supported in a window of length \(L\) can be made small on a set of points only where the points are sparser than \(L/2\pi\), and it hides its mass there. Two experiments confirm that
this is what happens. Removing the zeros of \(E\) (for \(p=101\)) with \(|t|<14\) makes its smallest value collapse like that of \(\zeta\): \(1.2\cdot10^{-4}\) at \(L=1\), \(5.9\cdot10^{-11}\) at \(L=2\). Adding these zeros to those of \(\zeta\)
raises the value of \(\zeta\) from \(1.7\cdot10^{-26}\) to \(2.0\cdot10^{-3}\) at \(L=2\).

The positions of the zeros of \(\zeta\) play no role beyond their density. Replacing them by the points defined by \(N_0(\gamma_k)=k-\frac12\), where \(N_0(T)=\frac T{2\pi}\log\frac T{2\pi e}+\frac78\) is the smooth counting function, gives
\(\lambda_{\min}=1.3\cdot10^{-6}\), \(6.2\cdot10^{-15}\) and \(1.4\cdot10^{-26}\) at \(L=1\), \(1.5\), \(2\), against \(1.1\cdot10^{-6}\), \(6.3\cdot10^{-15}\) and \(1.7\cdot10^{-26}\) for the zeros of \(\zeta\); random displacements of \(25\%\) of
the spacing change nothing, and a Poisson process with the same density gives smaller values, because of its larger gaps. Scaling the density by \(c\) gives \(\log_{10}\lambda_{\min}\approx-11.9L^2\), \(-6.6L^2\), \(-3.2L^2\) for \(c=\frac12,1,2\),
that is, \[\log_{10}\lambda_{\min}(L)\approx-6.5\,L^2/c\qquad(L\le2)\] (Figure \ref{fig:marginlaw}). A heuristic for the form of this law: a function of exponential type \(L/2\) has at most about \(LR/\pi\) zeros in \([-R,R]\), and the zeros of
\(\zeta\) in \([-R,R]\) number about \(c\frac R\pi\log\frac R{2\pi e}\), so the minimizer can follow them up to the height \(R\) with \(\log R\approx L/c\); if its residual beyond that height decays like a power \(R^{-\alpha L}\), then
\(\log\lambda_{\min}\approx-\alpha L^2/c\), and the data give \(\alpha\approx6.5\log10\approx15\). We have not proved this. Its consequence is that the size of the margin carries no arithmetic information: it is the same for points with the density
of the zeros and no relation to the primes, and no argument based on it can distinguish the zeros of \(\zeta\) from such points.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Weil_margin_curve_vs_zeta.png}
\caption{(a) Smallest value of Weil's form on windows of length $L$, from the zeros: $\zeta$, curves over $\mathbb F_p$ (constant value $2\log p$, Proposition 5.2), a curve with its zeros below height $14$ removed, and $\zeta$ with that gap filled. (b) Density of the zeros: constant for the curves, $\frac1{2\pi}\log\frac t{2\pi}$ for $\zeta$, with no zeros below $14.13$.}\label{fig:margincurve}\end{figure}

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Weil_margin_density_law.png}
\caption{(a) The smallest value for the zeros of $\zeta$, for regular points with the same density, for these points displaced at random by $25\%$ of the spacing, and for a Poisson process with the same density. (b) Regular point sets with $c$ times the density of the zeros of $\zeta$, against $L^2/c$.}\label{fig:marginlaw}\end{figure}

For the Davenport--Heilbronn function the same construction gives a form that is positive up to a threshold \(L^*\) and negative beyond. In double precision the negative eigenvalue first appears at \(L\approx3.6\):
\(\lambda_{\min}=-1.8\cdot10^{-9}\), \(-0.017\), \(-0.226\), \(-0.730\) at \(L=3.6\), \(3.7\), \(3.8\), \(4.0\). With \(50\) digits the threshold is earlier: \(\lambda_{\min}=+1.2\cdot10^{-28}\) at \(L=3.40\) (the same with \(67\) and with \(91\)
basis functions), \(+1.5\cdot10^{-29}\) at \(3.42\), \(-7.2\cdot10^{-30}\) at \(3.45\), \(-1.7\cdot10^{-23}\) at \(3.50\), \(-2.3\cdot10^{-18}\) at \(3.55\), \(-1.7\cdot10^{-7}\) at \(3.60\) and \(-0.228\) at \(3.80\), so \(3.42<L^*\le3.45\), and
between \(3.45\) and \(3.6\) the negative eigenvalue lies below double precision. At \(L=3.8\) the pair of the off-line zero \(\rho_f=0.8085+85.6993i\) contributes \(-0.786\) in the direction of the minimizer, and the other seven off-line zeros below
height \(400\) less than \(0.006\) together; at \(L=4\) the minimizer concentrates at \(r\approx84.5\), and that pair contributes \(-0.486\) (Figure \ref{fig:weil}, right). An independent discretization by cubic B-splines of mesh \(0.03\), for which
the Weil matrix is Toeplitz, finds the negativity once it exceeds double precision: the smallest eigenvalue is \(-5\cdot10^{-7}\) at \(L=3.66\), \(-0.006\) at \(3.75\) and \(-1.2\) at \(3.9\), with the eigenvector peaked at \(r=84.5\). In this sense
Weil positivity separates \(\zeta\) from \(f\) once the coefficients up to \(n\approx e^{3.44}\approx31\) are included. The same discretization for \(\zeta\) gives positive values on the spline space up to \(L\approx3.3\), where double precision is
exhausted, and with \(120\) digits the form of \(\zeta\) is positive at \(L=3\), with the margin above.

\textbf{Sensitivity to an off-line pair.} The threshold depends on the height of the off-line zero and only weakly on its distance to the line. We remove from the form of \(f\) its eight off-line pairs below height \(400\), replacing each by a double
zero on the line, which leaves a positive form (smallest eigenvalue \(2.5\cdot10^{-30}\) at \(L=3.45\), \(1.6\cdot10^{-36}\) at \(3.6\)), and then split a double zero at height \(\gamma\) into \(\frac12\pm\delta+i\gamma\); the change is a finite sum
over zeros and is computed exactly. For \(\gamma=85.7\) the first window length at which the form becomes negative is \(3.45\), \(3.55\), \(3.60\) and at most \(3.80\) for \(\delta=0.3\), \(0.1\), \(0.03\), \(0.01\), and at \(L=3.8\) the smallest
eigenvalue is negative down to \(\delta=10^{-4}\), scaling roughly like \(-\delta^{11}\) until it meets the margin of the clean form (Figure \ref{fig:threshold}b,c). For \(\delta=0.3\) the threshold is \(2.5\), \(3.0\), \(3.0\), \(3.4\), \(3.45\) and
above \(3.8\) for \(\gamma=10\), \(20\), \(40\), \(60\), \(85.7\) and \(100\), on the grid of \(L\) we computed. So \(L^*\approx L_0(\gamma)+b\log(1/\delta)\) with a small \(b\): an off-line pair at height \(\gamma\) makes the form negative once the
coefficients up to a power of \(1/\delta\) with a small exponent enter, against \(x\approx\gamma^{1/\delta}\) for the window energy of Corollary 3.5(c). The price is precision, since the margin to be resolved decreases superexponentially in \(L\).
This is a statement about sensitivity, not a certificate: positivity on a fixed window is compatible with off-line zeros, as \(f\) shows for \(L<L^*\).

\textbf{Large heights: two windows at the ends.} The thresholds above are at small heights, where an off-line pair is detected only once the window resolves the neighbouring zeros. At large heights a simple family suffices. Let
\(\varphi_0(x)=\cos^2(\pi x/w)\) for \(|x|\le w/2\), \(c=(L-w)/2\), \(L'=L-w\), and \[g(x)=\big(a\,\varphi_0(x-c)+b\,\varphi_0(x+c)\big)e^{-i\gamma_0x},\qquad\operatorname{supp}g\subset[-L/2,L/2].\] For \(h=g*\tilde g\) the form (5.1) is
\(Q(a,b)=(|a|^2+|b|^2)D-2\operatorname{Re}(a\bar bY)\), where \(D\) is the archimedean term at height \(\gamma_0\), of size \(\|\varphi_0\|_2^2\log(\gamma_0/2\pi)\), minus the terms of the prime powers \(n\le e^w\), and
\[Y=\sum_n\frac{\Lambda(n)}{\sqrt n}\,K(\log n-L')\,n^{-i\gamma_0},\qquad K=\varphi_0*\varphi_0,\] is a sum over the prime powers in a window around \(e^{L'}\). The form is indefinite on the family if and only if \(|Y|>D\). At \(\gamma_0=300\),
\(800\) and \(1200\) the zero side and the prime side of \(Q\) agree to four digits.

\textbf{Proposition 5.3} (detection of an isolated zero). Let \(\rho_0=\frac12+\delta+i\gamma_0\) be a zero with \(0.2\le\delta<\frac12\), and assume that no other zero off the critical line has \(|\gamma-\gamma_0|\le(\log\gamma_0)^2\). Let \(w=5\),
\(S_5=\sum_{k\in\mathbb Z}\sup_{[k,k+1]}|\hat\varphi_0|^2=18.03\), \(c(T)=\frac{\log T}{2\pi}+2(0.111\log T+0.275\log\log T+2.45)+1\), and let \(L'\) satisfy \(\sinh^2(\delta L'/2)\ge1.05\cdot(2S_5/w^2)\,c(\gamma_0)\). Then, for \(\gamma_0\) large,
\((a,b)=(1,-1)\) and \(L=L'+w\) make Weil's form negative. In particular \(L=\big(\log\log\gamma_0+O(1)\big)/\delta\), and the prime powers up to \((C\log\gamma_0)^{1/\delta}\) suffice.

\emph{Proof.} On the zero side, with \(\Delta=\gamma-\gamma_0\), a zero on the line contributes \(4|\hat\varphi_0(\Delta)|^2\sin^2(\Delta L'/2)\le4|\hat\varphi_0(\Delta)|^2\), and an off-line pair \(\frac12\pm\delta'+i(\gamma_0+\Delta)\) contributes
\(-8\operatorname{Re}\{\hat\varphi_0(\Delta-i\delta')^2\sinh^2((\delta'+i\Delta)L'/2)\}\). For \(\rho_0\) this is \(-8\hat\varphi_0(-i\delta)^2\sinh^2(\delta L'/2)\le-2w^2\sinh^2(\delta L'/2)\), since
\(\hat\varphi_0(-i\delta)=\int\varphi_0\cosh\delta x\ge w/2\). Trudgian's bound \(|S(T)|\le0.111\log T+0.275\log\log T+2.450\) \cite{Tr} gives at most \(c(T)\) zeros in \([T,T+1]\), so the zeros on the line contribute at most
\(4c(\gamma_0)S_5(1+o(1))\). The zeros with \(|\Delta|>(\log\gamma_0)^2\), including those of negative ordinate, contribute \(O\big(e^{L/2}(\log\gamma_0)^{-9}\big)\), because \(|\hat\varphi_0(z)|\le e^{|\operatorname{Im}z|w/2}k^2/(|z||z^2-k^2|)\)
with \(k=2\pi/w\) and \(\delta'<\frac12\); for \(\delta\ge0.2\) this is \(o(w^2e^{\delta L'})\). By hypothesis there are no other off-line zeros. \(\square\)

The hypothesis of isolation prevents the phases of nearby off-line zeros from cancelling the negative term; we do not know how to remove it, and Turán's power sum method is the natural tool. The bound is a worst case: for \(\delta=0.2\) it gives
\(L=26.8\), \(28.6\), \(30.3\) at \(\gamma_0=10^6\), \(10^{12}\), \(10^{20}\). Measured thresholds are smaller. Inserting a pair \(\frac12\pm\delta+i\gamma\) into the zeros of \(\zeta\) (rescaled to the density \(\frac1{2\pi}\log\frac\gamma{2\pi}\)
for \(\gamma>2000\); the results do not change when the window of zeros or the band of test functions is widened), the general form becomes negative at \(L^*\approx\log(\gamma/2\pi)+0.8\) at small heights, where \(L^*\) depends little on \(\delta\),
as above, and at \(L^*\approx\log\log(\gamma/2\pi)/\delta\) at large heights for \(\delta=0.3\) and \(0.4\), with \(L^*\delta\) about \(0.5\) below this for \(\delta=0.2\); at \(\gamma=10^{12}\) and \(\delta=0.2\), \(L^*=13.65\) for the general form
and \(16.05\) for the two windows (Figure \ref{fig:weilheight}a). The two scales balance in the expected way: a zero at distance \(\delta\) makes the prime powers in the window resonate with amplitude \(e^{\delta L'}\), against the archimedean term
\(\log\gamma\). An isolated zero with \(\beta\ge0.7\) at height \(\gamma\) is thus seen by the prime powers up to a power of \(\log\gamma\), against \(\gamma^{1/\delta}\) for the window energy of Corollary 3.5(c).

The converse direction asks for positivity of the two-window form at every height with the window that detects \(\delta=0.2\). For \(\zeta\) we computed \(|Y|/D\) at \(2400\) heights in \([2\cdot10^3,3\cdot10^6]\), with \(L\approx11\) to \(13\)
(prime powers up to \(5.6\cdot10^5\)): the mean is \(0.43\), \(0.38\), \(0.32\) and the maximum \(0.94\), \(0.90\), \(0.85\) on \([2\cdot10^3,2\cdot10^4)\), \([2\cdot10^4,2\cdot10^5)\), \([2\cdot10^5,3\cdot10^6)\), with \(99\)th percentile \(0.84\).
Replacing \(p^{-i\gamma}\) by independent uniform phases, the random multiplicative model has the same mean, but maximum \(1.53\), \(1.32\), \(1.13\), \(99\)th percentile \(1.07\), and \(|Y|>D\) at \(1.5\%\) of the heights (Figure
\ref{fig:weilheight}b). At this window, positivity is not a consequence of the statistics of the primes; it is carried by the exact positions of the zeros, as the spikes of Section 2. High moments of \(Y\), which the mean value theorem gives exactly
since the polynomial is short, bound only the measure of the heights where \(|Y|>D\), a statement of density type. Status: Proposition 5.3 is proved; the rest is numerical (\texttt{anc/weil\_height/}).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Weil_large_height.png}
\caption{Weil's form at large height. (a) First window length $L^*$ at which a pair $\frac12\pm\delta+i\gamma$ inserted into the zeros of $\zeta$ makes the form negative, against $\log(\gamma/2\pi)$; dashed: $\log(\gamma/2\pi)+0.8$; dotted: $\log\log(\gamma/2\pi)/\delta$. (b) $|Y|/D$ for the two-window family at the window that detects $\beta=0.7$: $\zeta$ and the random multiplicative model.}\label{fig:weilheight}\end{figure}

\textbf{Who pays for positivity.} In the direction of the minimizer the form splits into the pole term, the archimedean term with the constant \(c_0\), and one term for each \(n\). For \(\zeta\) at \(L=3\) these are \(+1.5413\), \(-1.4722\) and
\(-0.0691\), the last made of \(-0.0682\) from \(n=2\), \(-8.5\cdot10^{-4}\) from \(n=3\) and terms decreasing to \(-4.8\cdot10^{-65}\) at \(n=19\), with total \(6.5\cdot10^{-82}\); at \(L=2\) the split is \(+1.4694\), \(-1.4186\), \(-0.0509\). Every
prime power term is negative, because \(\Lambda(n)\ge0\) and the extremal \(h\) is positive at every \(\log n\): positivity is a coherent balance of the pole against the archimedean term and all the prime powers together. For \(f\), which has no
pole, the archimedean term is \(+0.0072\) at \(L=2\) and \(-0.0297\) at \(L=3.42\), and the coefficients carry the rest with both signs: at \(L=3.42\), \(-0.160\) from \(n=2\), \(+0.084\) from \(n=3\), \(+0.120\) from \(n=4\), \(-0.013\) from
\(n=6\), and further terms at composite \(n\) (\(12\), \(14\), \(18\), \ldots) that exist only because \(f\) has no Euler product. Positivity for \(f\) rests on cancellation between coefficients of opposite sign, and it fails at \(L^*\). Status:
numerical (\texttt{anc/weil\_hp/}).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Weil_threshold_sensitivity.png}
\caption{Weil's form in high precision. (a) Smallest eigenvalue for $\zeta$ ($70$ to $120$ digits) and for the Davenport–Heilbronn function ($50$ to $70$ digits; crosses: $|\lambda_{\min}|$ where negative), against the law $-6.3L^2$ of a smaller basis and the fit $-5.0L^{2.53}$; dotted: $L^*\approx3.44$. (b) First window length at which the clean form of $f$ with a pair split to $\frac12\pm\delta+i\gamma$ becomes negative. (c) Smallest eigenvalue at $L=3.8$, $\gamma=85.7$, against $\delta$.}\label{fig:threshold}\end{figure}

\textbf{The minimiser as an approximate spectrum.} Connes observed that the zeros of the Fourier transform of the minimiser of Weil's form on short windows reproduce the zeros of \(\zeta\) with remarkable accuracy: with the primes up to \(13\), the
first \(50\) zeros agree to between \(2.6\cdot10^{-55}\) and \(10^{-3}\) \cite{Cn26}, and Groskin has pushed this to several hundred digits \cite{Gk}; whether the approximation converges as \(L\to\infty\) is open. We repeated the construction in the
even sector of the sine basis above, for \(\zeta\) and for \(f\), in double precision and, at two points, in high precision (mpmath). For \(\zeta\) the median error of the first ten zeros decreases steadily, from \(0.8\) at \(L=1\) to the
double-precision floor \(10^{-12}\) for \(L\ge2.4\); at \(L=\log13\) with \(100\) digits the first zero is reproduced to \(1.0\cdot10^{-51}\) and the tenth to \(3.4\cdot10^{-33}\). For \(f\) the construction works equally well while its form is
positive: at \(L=3.4\), with \(50\) digits, the first zero of \(f\) is reproduced to \(2.8\cdot10^{-27}\) and the tenth to \(7\cdot10^{-16}\), although \(f\) violates RH. The off-line pair \(\rho_f\) is projected onto the line: at \(L=3.4\) the
minimiser has two real zeros, \(85.569\) and \(85.852\), on either side of the ordinate \(85.6993\). Beyond the threshold, as the negative eigenvalue grows from \(10^{-30}\) at \(L=3.45\) to \(10^{-7}\) at \(3.6\) and \(0.2\) at \(3.8\), the picture
changes abruptly. The median error of the first ten zeros of \(f\) rises from \(3\cdot10^{-13}\) at \(L=3.55\) to \(3\cdot10^{-5}\) at \(3.65\), \(8\cdot10^{-3}\) at \(3.70\) and about \(10^{-1}\) for \(L\ge3.8\), and the zero of the minimiser next
to \(\rho_f\) converges to its ordinate, \(85.7092\) at \(L=4.0\) and \(85.6993\) at \(L=4.25\): the minimiser becomes the mode of the off-line pair (Figure \ref{fig:minimiser}). Two conclusions follow. The accuracy of the construction on short
windows does not by itself say anything about RH, since a function that violates RH reproduces its zeros just as well up to and slightly beyond \(L^*\). And an off-line zero shows up as a positivity threshold at a finite \(L\), beyond which all the
approximations degrade at once and one zero of the minimiser locks onto the ordinate of the pair. For \(\zeta\), RH is the statement that no such threshold occurs. Status: numerical (scripts in \texttt{connes/}).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Weil_minimiser_zeta_vs_DH.png}
\caption{The minimiser of Weil's form as an approximate spectrum. (a) Median error of the first ten zeros of $\hat\varphi$, for the even minimiser on a window of length $L$, against the zeros of $\zeta$ and of the Davenport--Heilbronn function $f$; stars: high-precision values. (b) The zero of $\hat\varphi$ nearest to $85.7$ for $f$; beyond the threshold ($L^*\approx3.44$; the negative eigenvalue exceeds double precision near $3.6$) it converges to the ordinate of the off-line zero $\rho_f$. Stars: at $L=3.4$, with $50$ digits, the minimiser has two real zeros on either side of that ordinate.}\label{fig:minimiser}\end{figure}

\textbf{The prime powers one at a time.} On a window of length \(L\) only the \(n\le e^L\) enter (5.1), and the prime powers enter one at a time, at \(L=\log n\). Let \(\lambda_N(L)\) be the smallest eigenvalue of the form in which only the prime
powers \(n\le N\) are kept; for \(N\ge e^L\) it is \(\lambda_{\min}(L)\). We computed \(\lambda_N(L)\) in the sine basis in double precision on a grid of step \(0.02\) in \(L\), and on cubic splines of mesh \(0.02\) in mpmath with \(36\) to \(79\)
digits for \(1\le L\le2.8\). With the pole and archimedean terms only, the form is positive up to \(L=0.755\), consistent with \cite{CC}, which covers \(L\le\log2\). On the subspace \(\hat\varphi(\pm\frac i2)=0\), where the pole term vanishes, it is
positive up to \(L=1.207\), beyond \(\log3\), and adding the prime \(2\) alone lowers this to \(1.146\). In every window the form becomes negative when the most recent prime power is removed, however short the time since it entered: at \(L=2.0\),
removing \(7\) (which entered at \(1.946\)) gives \(-0.0031\); at \(L=2.6\), removing \(13\) (\(2.565\)) gives \(-2.5\cdot10^{-4}\); at \(L=2.8\), removing \(16\) (\(2.773\)) gives \(-1.4\cdot10^{-8}\) (Figure \ref{fig:pbp}a). The deficit grows
roughly like \(\delta^6\) in \(\delta=L-\log q\) (fitted exponents between \(4.8\) and \(7.2\), Figure \ref{fig:pbp}b). Since \(\lambda_{\min}(L)\le10^{-6.3L^2}\), a truncated form survives only for a length of about \(10^{-L^2}\) after the next
prime power enters: positivity is maintained prime power by prime power, with no reserve. The spline values below \(10^{-14}\) are a discretization floor of order \(h^8\), not the true \(\lambda_{\min}\), which the table above gives.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Weil_prime_by_prime_mp.png}
\caption{Weil positivity prime power by prime power. (a) $\lambda_N(L)$ for the form truncated at $n\le N$, on cubic splines of mesh $0.02$ in high precision; dotted lines at $L=\log q$; grey band: discretization floor. (b) The deficit $-\lambda_{q^-}(L)$ caused by omitting the most recent prime power $q$, against $\delta=L-\log q$ (sine basis); dotted lines: $\lambda_{\min}$ at $L=1$, $1.5$, $2$.}\label{fig:pbp}\end{figure}

\textbf{Dirichlet polynomials as test functions.} The joint question of Remark 2.4 leads to the test functions \(\varphi=\sum_{n\le X}a_n\delta_{\log n}\), smoothed by a Gaussian. With \(w(r)=e^{-(r/T)^2}\) put
\[A_{mn}=\sum_\rho w(\gamma_\rho)\Big(\frac mn\Big)^{i\gamma_\rho},\qquad1\le m,n\le X.\] Then \(\sum_{m,n}a_m\bar a_nA_{mn}=\sum_\rho w(\gamma_\rho)\big|\sum_na_nn^{i\gamma_\rho}\big|^2\) under RH, and (5.1) with \(h(r)=w(r)(m/n)^{ir}\) expresses
each entry through the primes \(k\) with \(|\log k-\log\frac mn|\lesssim1/T\), the pole and the archimedean term. For the Davenport--Heilbronn function the same holds with its explicit formula. With \(T=60\) the entries computed from the primes (or
the coefficients \(b(n)\)) and from the zeros agree to six digits or better. The smallest eigenvalue is:

\begin{longtable}[]{@{}lrrrrrrr@{}}
\toprule\noalign{}
\(X\) & \(16\) & \(32\) & \(64\) & \(128\) & \(256\) & \(384\) & \(512\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\zeta\) & \(0.28\) & \(1.9\cdot10^{-3}\) & \(2.6\cdot10^{-7}\) & \(7\cdot10^{-15}\) & \(0^*\) & \(0^*\) & \(0^*\) \\
Davenport--Heilbronn & \(18.9\) & \(8.0\) & \(0.11\) & \(3\cdot10^{-11}\) & \(-3.8\cdot10^{-4}\) & \(-1.6\) & \(-5.1\) \\
\end{longtable}

(\(0^*\): below \(10^{-13}\) in modulus, the rounding level.) For \(f\) the form becomes negative between \(X=192\) and \(X=256\); at \(X=512\) the off-line zeros contribute \(-9.1\) to the minimal value and the zeros on the line \(+4.0\). For
\(\zeta\) the margin collapses as on windows. At \(X=128\) the computed minimizer, normalized as \(c_n=a_n\sqrt n/a_1\), alternates between \(1\) at odd \(n\) and \(-1.14\) at even \(n\): the polynomial \(\sum c_nn^{-s}\) is of the type of the
alternating series \(\eta(s)=(1-2^{1-s})\zeta(s)\), has modulus below \(10^{-4}\) at the first three zeros, and lies between \(0.2\) and \(2.3\) at the other points tested. This vector is not typical, however. The eigenvalues below
\(10^{-9}\lambda_{\max}\) span a space of dimension \(11\) for \(\zeta\) and \(6\) for \(f\) at \(X=128\), and \(87\) and \(74\) at \(X=256\). On average \(78\%\) (\(X=128\)) and \(88\%\) (\(X=256\)) of the mass of these vectors lies on
\(X/2<n\le X\) for \(\zeta\), and \(100\%\) and \(93\%\) for \(f\); after division by \(\zeta\) (Möbius inversion), resp. by \(f\), at most \(4\%\) of the mass lies on \(n\le10\). The collapse of the margin is therefore a counting effect, present in
the same form for \(f\): Dirichlet polynomials on the top octave have more free coefficients than there are zeros of non-negligible weight, and can vanish at all of them. It is not produced by multiples of \(\zeta\) by short Euler factors, and it
does not involve the Euler product. What separates \(\zeta\) from \(f\) in this basis is only the sign of the minimum, decided by the off-line zeros.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{PartVII_weil.png}
\caption{Left: $\lambda_{\min}(L)$ for $\zeta$ (zero side: line; primes only: squares) and for the Davenport--Heilbronn function (positive values: line; $|\lambda_{\min}|$ where negative: crosses). Centre: the minimizer at $L=1.25$ with and without the primes $2,3$; dotted lines at the zeros of $\zeta$. Right: the Davenport--Heilbronn minimizer at $L=4$ and its off-line zeros.}\label{fig:weil}\end{figure}

\section{The Euler product inside the strip}

Sections 3--5 use the primes through \(\Lambda(n)\) in an additive or quadratic form. This section asks what the partial Euler product itself does in the strip. Let
\[E_x(s)=\prod_{p\le x}\big(1-p^{-s}\big)^{-1},\qquad\log E_x(s)=\sum_{p\le x}\sum_{k\ge1}\frac{p^{-ks}}k.\] For \(\sigma<1\) the product diverges because of the pole. The sum \(\sum_{p\le x}p^{-s}\) contains the smooth term
\(\int^xu^{-s}\,du/\log u\), which has size \(x^{1-\sigma}/(|1-s|\log x)\). On the critical line at \(t=20\) the ratio \(E_x/\zeta\) takes the values \(0.92\), \(1.60\), \(0.35\), \(0.58\), \(84.5\) at \(x=10^3,10^4,10^5,10^6,2\cdot10^6\). We remove
this term with the exponential integral \(E_1(w)=\int_1^\infty e^{-wv}\,dv/v\), continued to \(\mathbb C\setminus(-\infty,0]\); for \(\sigma>1\), \(E_1((s-1)\log x)=\int_x^\infty u^{-s}\,du/\log u\). Put
\[E^*_x(s)=E_x(s)\exp\big(E_1((s-1)\log x)\big).\]

\textbf{Proposition 6.1} (explicit formula in product form). Let \(t\ne0\) and let \(s\) not be a zero of \(\zeta\). Then
\[\log E^*_x(s)=\log\zeta(s)+\sum_\rho E_1\big((s-\rho)\log x\big)+R_x(s)+O\big(x^{-2-\sigma}\big),\qquad R_x(s)=\sum_{k\ge2}\ \sum_{x^{1/k}<p\le x}\frac{p^{-ks}}{k},\] with the zeros in order of increasing \(|\operatorname{Im}\rho|\) and the
logarithms continued from \(\operatorname{Re}s>1\).

\emph{Proof.} \(\log E_x(s)=\sum_{n\le x}\Lambda(n)n^{-s}/\log n+R_x(s)\). Write the sum as \(\int_{2^-}^xu^{-s}\,d\psi(u)/\log u\) and insert \(\psi(u)=u-\sum_\rho u^\rho/\rho-\log2\pi-\frac12\log(1-u^{-2})\) \cite[\S 3.8]{T}, \cite{In}. For
\(\sigma>1\), letting \(x\to\infty\) gives \(\log\zeta(s)\); the tail of the main term is \(E_1((s-1)\log x)\), the tail of each zero is \(-E_1((s-\rho)\log x)\), and the trivial zeros give \(O(x^{-2-\sigma})\). Both sides are analytic away from the
zeros, the pole and the branch cuts of \(E_1\), and the sum over \(\rho\) converges locally uniformly in the stated order by the truncated explicit formula, so the identity extends by analytic continuation. \(\square\)

The term of a zero is \(E_1((s-\rho)\log x)=x^{\rho-s}/((s-\rho)\log x)\,(1+O(1/(|s-\rho|\log x)))\). It decays like \(x^{\beta-\sigma}/\log x\) if \(\beta<\sigma\) and grows if \(\beta>\sigma\): on the line \(\operatorname{Re}s=\sigma\) the
corrected product sees exactly the zeros to its right. The identity is a reorganization of the classical explicit formula; a smoothed form with the zeros truncated is the hybrid Euler--Hadamard product of Gonek, Hughes and Keating \cite{GHK}.

\textbf{Corollary 6.2.} The following are equivalent: (i) RH; (ii) \(\log E^*_x(s)\to\log\zeta(s)\) locally uniformly on \(\{\frac12<\operatorname{Re}s<1,\ t\ne0\}\); (iii) for \(\frac12<\sigma<1\), \(t\ne0\),
\(\log E^*_x(s)-\log\zeta(s)=O_s(x^{1/2-\sigma}\log^2x)\) locally uniformly.

\emph{Proof.} (i)\(\Rightarrow\)(iii): under RH each mode is \(O(x^{1/2-\sigma}/(|s-\rho|\log x))\), the truncated explicit formula bounds their sum by \(O_s(x^{1/2-\sigma}\log^2x)\) \cite[Ch. XIV]{T}, and \(R_x(s)=O(x^{1/2-\sigma})\).
(iii)\(\Rightarrow\)(ii) is immediate. (ii)\(\Rightarrow\)(i): each \(\log E^*_x\) is analytic on the region, so a locally uniform limit is an analytic logarithm of \(\zeta\) there, and \(\zeta\) has no zeros with \(\frac12<\beta<1\). \(\square\)

This is the product form of the classical equivalence of RH with the analyticity of \(\log\zeta\) in \(\operatorname{Re}s>\frac12\). We computed \(E^*_x\) from all primes \(p\le2\cdot10^6\) and the right side of Proposition 6.1 from the \(682\) zeros
with \(|\gamma|<600\):

\textbf{The Euler product as a \(C_2\) energy.} The partial product and the cross-energy are related by an exact identity, valid inside the strip. For \(P\ge2\) let \(1=n_1<n_2<\cdots\) be the \(P\)-smooth integers, those whose prime factors are all
at most \(P\), and put \(X^{(P)}_k(s)=\sum_{j\le k}n_j^{-s}\) and \(C_2^{(P)}(n_k,s)=2\operatorname{Re}\big(X^{(P)}_{k-1}(s)\overline{n_k^{-s}}\big)\).

\textbf{Proposition 6.3.} For \(\sigma>0\) and \(P\ge2\), \[|E_P(s)|^2=\prod_{p\le P}\big(1-p^{-2\sigma}\big)^{-1}+\sum_{k\ge2}C_2^{(P)}(n_k,s),\] the series converging absolutely. For \(\sigma>1\), letting \(P\to\infty\) gives
\(|\zeta(s)|^2=\zeta(2\sigma)+\sum_{n\ge2}C_2(n,s)\).

\emph{Proof.} For \(\sigma>0\) the product \(E_P(s)=\prod_{p\le P}\sum_{m\ge0}p^{-ms}\) of finitely many absolutely convergent geometric series equals \(\sum_kn_k^{-s}\), with absolute convergence. Telescoping
\(|X^{(P)}_k|^2-|X^{(P)}_{k-1}|^2=n_k^{-2\sigma}+C_2^{(P)}(n_k,s)\) and letting \(k\to\infty\) gives the identity, since \(\sum_kn_k^{-2\sigma}=\prod_{p\le P}(1-p^{-2\sigma})^{-1}\). For \(\sigma>1\) the \(P\)-smooth integers exhaust all integers as
\(P\to\infty\), with dominated convergence. \(\square\)

With \(P=7\) and the \(14672\) seven-smooth integers up to \(10^{12}\), the right side equals \(0.886590\) at \(s=1.5+20i\), as does \(|E_7|^2\), and \(0.761394\) at \(s=0.6+20i\), against \(|E_7|^2=0.761404\); the difference is the contribution of
the smooth integers above \(10^{12}\). Each partial Euler product is therefore the cross-energy of the partial sums of \(\zeta\) restricted to the \(P\)-smooth integers. Inside the strip the limit \(P\to\infty\) does not exist without the correction
of Proposition 6.1: the energy over the smooth integers inherits the drift of size \(x^{1-\sigma}/\log x\) coming from the pole, which in the ordinary \(C_2\) is the term \(n^{1-2\sigma}/(1-s)\) of Theorem A.

\begin{longtable}[]{@{}llll@{}}
\toprule\noalign{}
\(s\) & \(x\) & measured \(\log E^*_x-\log\zeta\) & predicted \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(0.8+20i\) & \(2\cdot10^6\) & \(-0.00068-0.00019i\) & \(-0.00070-0.00015i\) \\
\(0.7+20i\) & \(2\cdot10^6\) & \(-0.00285-0.00113i\) & \(-0.00292-0.00095i\) \\
\(0.6+20i\) & \(10^4\) & \(-0.01512-0.04052i\) & \(-0.01427-0.03802i\) \\
\(0.6+20i\) & \(2\cdot10^6\) & \(-0.01161-0.00629i\) & \(-0.01194-0.00552i\) \\
\(0.7+50i\) & \(2\cdot10^6\) & \(-0.00422+0.01193i\) & \(-0.00403+0.01198i\) \\
\end{longtable}

The remaining discrepancy is the contribution of the zeros above height \(600\). The error of the Euler product is, point by point, the superposition of the modes of the zeros (Figure \ref{fig:euler}, left). Conversely, removing the computed modes
from \(E^*_x\) reproduces \(\zeta\) to about \(1\%\) at \(0.6+20i\), \(0.75+50i\), and at \(\frac12+20i\) on the critical line.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{PartVI_euler_product.png}
\caption{Left: the error $\operatorname{Re}[\log E^*_x(s)-\log\zeta(s)]$ at $s=\sigma+20i$ for $\sigma=0.6$ and $0.8$ (lines), against the sum over the zeros with $|\gamma|<600$ plus $R_x$ (circles). Right: $|E^*_x(\rho)|\log x/(|\zeta'(\rho)|e^{-\gamma_0})$ at the first five zeros.}\label{fig:euler}\end{figure}

\textbf{At a zero.} Let \(\rho_*=\frac12+i\gamma_*\) be a simple zero. Isolating its own term and letting \(s\to\rho_*\), with \(E_1(w)=-\gamma_0-\log w+O(w)\), gives
\[|E^*_x(\rho_*)|\log x=|\zeta'(\rho_*)|\,e^{-\gamma_0}\,\Big|\exp\Big(\sum_{\rho\ne\rho_*}E_1\big((\rho_*-\rho)\log x\big)+R_x(\rho_*)\Big)\Big|.\] The partial product decays like \(|\zeta'(\rho_*)|e^{-\gamma_0}/\log x\) provided the sum over the
other zeros tends to \(0\), which is the Deep Riemann Hypothesis at \(\rho_*\); the constant agrees with Conrad \cite[Thm. 5.11]{Co}, see also \cite{Sh}. For the first zero, \(\zeta'(\rho_1)=0.7833+0.1247i\) and
\(|\zeta'(\rho_1)|e^{-\gamma_0}=0.4453\). The ratio \(|E^*_x(\rho)|\log x/(|\zeta'(\rho)|e^{-\gamma_0})\) at the first five zeros stays within \(1\pm0.1\) for \(10^3\le x\le2\cdot10^6\), and its fluctuations are reproduced by the other \(681\) zeros
to about \(0.005\) (Figure \ref{fig:euler}, right). For \(\rho_1\):

\begin{longtable}[]{@{}lrrrrr@{}}
\toprule\noalign{}
\(x\) & \(10^3\) & \(10^4\) & \(10^5\) & \(10^6\) & \(2\cdot10^6\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
ratio & \(1.021\) & \(1.001\) & \(1.017\) & \(0.975\) & \(1.005\) \\
predicted & \(1.035\) & \(1.002\) & \(1.013\) & \(0.979\) & \(1.007\) \\
\end{longtable}

The uncorrected product behaves differently: \(|E_x(\rho_1)|\) is \(0.023\), \(0.013\), \(0.417\) and \(1.4\cdot10^{-4}\) at \(x=10^4,10^5,10^6,2\cdot10^6\), because the pole term oscillates with amplitude \(x^{1/2}/(|1-\rho_1|\log x)\). The
logarithmic increment of \(E_x\) at a prime is \(-2\log|1-p^{-s}|=2\operatorname{Re}p^{-s}+O(p^{-2\sigma})\), the prime analogue of \(C_2\) \cite{C2}; at a zero these increments add up to \(-2\log\log x+2\log|\zeta'(\rho)|-2\gamma_0\) plus the other
modes. The constant \(|\zeta'(\rho)|\) is the one that governs the second-order behaviour of \(C_2\) at a zero \cite{C3}.

In logarithmic form the same statement concerns the prime sum alone. Let \(D_x(s)=\sum_{p\le x}p^{-s}-\int_2^xu^{-s}\,du/\log u\). Removing the prime powers \(Q(s)=\sum_p\sum_{k\ge2}p^{-ks}/k\), which converge at \(\rho_*\), and using
\(\int_2^xu^{-s}du/\log u=E_1((s-1)\log2)-E_1((s-1)\log x)\), the formula above gives
\[\operatorname{Re}D_x(\rho_*)=-\log\log x+C_{\rho_*}+o(1),\qquad C_{\rho_*}=\log|\zeta'(\rho_*)|-\gamma_0-\operatorname{Re}Q(\rho_*)-\operatorname{Re}E_1\big((\rho_*-1)\log2\big),\] under the same proviso on the other zeros. The term \(-\log\log x\)
is the resonance of the zero with itself, \(x^{\rho_*-s}=1\) at \(s=\rho_*\). For the first three zeros \(C_\rho=-1.142\), \(-0.406\), \(-0.076\), against \(\operatorname{Re}D_x(\rho)+\log\log x=-1.131\), \(-0.436\), \(-0.095\) at \(x=10^7\); the
differences oscillate with the other zeros and decrease like \(1/\log x\). At the point \(\frac12+i\gamma\) below a hypothetical zero \(\frac12+\delta+i\gamma\) the same term becomes \(-\int_2^xu^{\delta-1}du/\log u\sim-x^\delta/(\delta\log x)\), the
amplification of Remark 6.9.

\textbf{A smoothed form: the zeros act locally.} With the sharp cut-off at \(x\) each zero contributes a term that decays only like \(1/\log x\) on the critical line, and in the tables above the zeros below height \(600\) leave errors of order
\(10^{-3}\) to \(10^{-2}\). Averaging the identity over \(\log x\) removes this.

\textbf{Proposition 6.1\('\)} (smoothed form). Let \(g\ge0\) be piecewise continuous with compact support in \((0,\infty)\) and \(\int g=1\), and put \[\psi_g(v)=\int_v^\infty g(u)\,du,\qquad K_g(w)=\int_0^\infty g(u)\,E_1(wu)\,du.\] Let \(t\ne0\),
and let \(s\) be neither a zero of \(\zeta\) nor of the form \(\rho-r\) with \(r>0\). Then \[\log\zeta(s)=\sum_{n\ge2}\frac{\Lambda(n)\,\psi_g(\log n)}{n^s\log n}+K_g(s-1)-\sum_\rho K_g(s-\rho)-\sum_{k\ge1}K_g(s+2k),\] with the zeros in order of
increasing \(|\operatorname{Im}\rho|\). Equivalently \(\zeta=E^*_g\,Z_g\), where \(Z_g(s)=\prod_\rho e^{-K_g(s-\rho)}\) and \(E^*_g\) collects the primes, the pole and the trivial zeros.

\emph{Proof.} For \(x>1\) not a prime power, the proof of Proposition 6.1 with the term \(\frac12\log(1-u^{-2})\) of \(\psi(u)\) kept exactly gives
\[\sum_{n\le x}\frac{\Lambda(n)}{n^s\log n}+E_1\big((s-1)\log x\big)=\log\zeta(s)+\sum_\rho E_1\big((s-\rho)\log x\big)+\sum_{k\ge1}E_1\big((s+2k)\log x\big).\] Multiply by \(g(\log x)\) and integrate over \(\log x\). On the left the sum becomes the
finite sum with weights \(\psi_g(\log n)\). On the right the partial sums over \(|\gamma|\le T\) are bounded uniformly for \(\log x\) in the support of \(g\), by the truncated explicit formula, so the sum over the zeros can be integrated term by
term. \(\square\)

If \(g\) is smooth, the zeros act locally. Write \(E_1(i\tau u)=e^{-i\tau u}a(\tau u)\) with \(a(v)=e^{iv}E_1(iv)\), so that \(a(v)\sim1/(iv)\) and each derivative of \(a(\tau u)\) in \(u\) is \(O(1/|\tau|)\) on the support of \(g\). Integrating by
parts \(m\) times in \(u\) gives \(K_g(i\tau)=O_{g,m}(|\tau|^{-m})\) for every \(m\), and the same holds for \(K_g(\delta+i\tau)\) with \(\delta\) real and bounded. On the line \(\operatorname{Re}s=\sigma\) a zero at distance \(|t-\gamma|\) therefore
contributes a term that decays faster than any power of \(|t-\gamma|\); for a Gaussian of width \(\sigma_g\) the decay is like \(e^{-\sigma_g^2(t-\gamma)^2/2}\). We take \(g\) Gaussian with \(\sigma_g=0.4\), centred at \(\log X\), \(X=1000.5\), and
truncated at nine widths (prime powers up to \(3.7\cdot10^4\)), and keep only the zeros with \(|\gamma-t|\le W\). The relative error \(|E^*_gZ_g/\zeta-1|\) is:

\begin{longtable}[]{@{}llllll@{}}
\toprule\noalign{}
\(s\) & \(W=6\) & \(W=10\) & \(W=15\) & \(W=20\) & sharp, \(1517\) zeros \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\frac12+20i\) & \(2.3\cdot10^{-6}\) & \(2.3\cdot10^{-6}\) & \(2.9\cdot10^{-13}\) & \(3.9\cdot10^{-13}\) & \(8.9\cdot10^{-4}\) \\
\(\frac12+33i\) & \(2.2\cdot10^{-4}\) & \(2.8\cdot10^{-6}\) & \(1.4\cdot10^{-10}\) & \(3.0\cdot10^{-12}\) & \(8.9\cdot10^{-4}\) \\
\(\frac12+100i\) & \(1.7\cdot10^{-4}\) & \(1.2\cdot10^{-6}\) & \(7.8\cdot10^{-11}\) & \(2.7\cdot10^{-13}\) & \(8.9\cdot10^{-4}\) \\
\(\frac12+1000i\) & \(2.4\cdot10^{-4}\) & \(2.4\cdot10^{-6}\) & \(1.1\cdot10^{-11}\) & \(3.8\cdot10^{-12}\) & \(1.3\cdot10^{-3}\) \\
\(0.6+20i\) & \(1.1\cdot10^{-6}\) & \(1.1\cdot10^{-6}\) & \(1.6\cdot10^{-13}\) & \(2.0\cdot10^{-13}\) & \(4.5\cdot10^{-4}\) \\
\(0.7+50i\) & \(2.8\cdot10^{-4}\) & \(2.8\cdot10^{-7}\) & \(2.7\cdot10^{-11}\) & \(2.9\cdot10^{-13}\) & \(2.2\cdot10^{-4}\) \\
\(0.3+30i\) & \(7.4\cdot10^{-4}\) & \(3.7\cdot10^{-6}\) & \(6.1\cdot10^{-11}\) & \(4.1\cdot10^{-12}\) & \(3.5\cdot10^{-3}\) \\
\end{longtable}

The last column is Proposition 6.1 at \(x=1000.5\) with the \(1517\) zeros below height \(2000\). With the \(6\) to \(33\) zeros within distance \(20\) of \(t\) the smoothed identity holds to the accuracy of the computation of \(\zeta\) itself
(Figure \ref{fig:localzeros}b).

\textbf{Corollary 6.1\(''\)} (the derivative at a zero). Let \(\rho_*\) be a simple zero, and suppose no other zero has ordinate \(\gamma_*\) and real part larger than \(\beta_*\). Then

\begin{multline*}\zeta'(\rho_*)=\exp\Big(\sum_{n\ge2}\frac{\Lambda(n)\,\psi_g(\log n)}{n^{\rho_*}\log n}+K_g(\rho_*-1)+\gamma_0+\int_0^\infty g(u)\log u\,du\\-\sum_{\rho\ne\rho_*}K_g(\rho_*-\rho)-\sum_{k\ge1}K_g(\rho_*+2k)\Big).\end{multline*}

\emph{Proof.} Since \(E_1(w)=-\gamma_0-\log w+O(w)\), uniformly for \(u\) in the support of \(g\), \(e^{-K_g(s-\rho_*)}=(s-\rho_*)\,e^{\gamma_0+\int g\log u}\,(1+O(|s-\rho_*|))\). Divide \(\zeta(s)=E^*_g(s)Z_g(s)\) by \(s-\rho_*\) and let
\(s\to\rho_*\); the other factors are continuous at \(\rho_*\). \(\square\)

This is an exact and unconditional form of the hybrid formula \(\zeta'(\rho)=P_X(\rho)Z_X'(\rho)(1+o(1))\) of Bui, Gonek and Milinovich \cite{BGM}, who prove it under RH with explicit error terms. Compared with the sharp cut-off of the previous
paragraphs, the resonance \(-\log\log x\) of the zero with itself is absent: averaging over \(\log x\) turns the term of \(\rho_*\) into the constant \(\gamma_0+\int g\log u\), and no hypothesis on the other zeros is needed. With the Gaussian above
and the zeros within distance \(25\), the formula gives \(\zeta'(\rho_1)=0.7832965119+0.1246998297i\), and at the first five zeros it agrees with \(\zeta'\) computed directly to a relative error between \(3\cdot10^{-11}\) and \(9\cdot10^{-11}\).

\textbf{The radius of the helix.} Theorem A writes \(C_2\) on the critical line as a centre, a drift and a helix of radius \(|\zeta(\frac12+it)|\). By Proposition 6.1\('\) the radius factorizes as \(|E^*_g(s)|\,|Z_g(s)|\): the first factor comes from
the primes, the pole and the trivial zeros, and the second is in effect a finite product over the zeros near \(t\). Figure \ref{fig:localzeros}(a) shows the oscillating part of \(C_2\) at \(N=2000\), rescaled by \(\sqrt N\), inside the envelope
\(\pm2|E^*_g||Z_g|\) computed with the zeros within distance \(20\). At a zero the collapse of the helix is carried by the single factor \(e^{-K_g(s-\rho)}\approx e^{\gamma_0+\int g\log u}(s-\rho)\), and the remaining factors give \(\zeta'(\rho)\),
the constant that governs the second-order behaviour of \(C_2\) at a zero \cite{C3}. Status: Proposition 6.1\('\) and Corollary 6.1\(''\) are proved; they are reorganizations of the explicit formula in the line of \cite{GHK} and \cite{BGM}; the Gaussian
decay rate and the tables are numerical (\texttt{euler\_local/}).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Euler_product_local_zeros.png}
\caption{The smoothed Euler product (Proposition 6.1$'$), Gaussian weight of width $0.4$ around $\log X$, $X=1000.5$. (a) $C_2(N,\frac12+it)$ minus its centre and Bernoulli terms, multiplied by $\sqrt N$, for $N=2000$, against $\pm2|E^*_g||Z_g|$ with the zeros $|\gamma-t|\le20$ and against the prime factor $2|E^*_g|$ alone; dots: zeros. (b) Relative error of $E^*_gZ_g$ against the window $W$ of zeros used, at four points; dotted: the sharp cut-off of Proposition 6.1 at $x=1000.5$ with the $1517$ zeros below height $2000$.}\label{fig:localzeros}\end{figure}

\textbf{The zero factor from \(C_2\).} Since \(E^*_g\) has no zeros, the factor \(Z_g\) is determined by \(\zeta=E^*_gZ_g\). It can nevertheless be computed from the partial sums alone, without dividing by \(E^*_g\) and without a list of zeros. Put
\(W_N(w)=C_2+iS_2=2N^{-\bar w}X_{N-1}(w)\). By Euler--Maclaurin, for \(\operatorname{Re}w>0\), \[\zeta(w)=\lim_{N\to\infty}\Big[\tfrac12N^{\bar w}W_N(w)-\frac{N^{1-w}}{1-w}+\tfrac12N^{-w}\Big].\] On the critical line \(\bar w=1-w\), and this becomes
\(\zeta(w)=\lim_NN^{1-w}\big[\tfrac12W_N(w)-\tfrac1{1-w}\big]+\tfrac12N^{-w}\): at a zero on the line \(W_N\to2/(1-\rho)\) and \(C_2\to1/|\rho|^2\), while off the line the factor \(N^{\bar w}=N^{1-w}N^{2\sigma-1}\) produces the growth or decay of
Corollary 2.1. The potential \(\Phi=\log|\zeta|\) is harmonic in the strip except at the zeros, \(\Delta\Phi=2\pi\sum_\rho\delta_\rho-2\pi\delta_1\) in the sense of distributions, and therefore
\[Z_g(s)=\exp\Big(-\frac1{2\pi}\iint K_g(s-w)\,\Delta\Phi(w)\,dA(w)\Big),\] the integral being over a part of the strip around height \(t\) wide enough for the decay of \(K_g\). In this form \(Z_g\) is the field of the charges of the potential built
from \(C_2\), and the zeros are not an input. We computed \(\Phi\) from \(W_N\) with \(N=200\) and five Bernoulli corrections on a grid of step \(h=0.01\) in \(0.2<\sigma<0.8\), \(5<t<55\), shifted so that no node is a zero. The five-point Laplacian
\(h^2\Delta_h\Phi/2\pi\) is concentrated in eleven charges, each of total \(1\) within \(1.2\cdot10^{-5}\), with centres on \(\sigma=\frac12\) and at the ordinates of the zeros within \(6\cdot10^{-7}\); outside the charges it is the discretization
error. The factor \(Z_g(\frac12+it)=\exp(-\sum_jQ_jK_g(s-w_j))\) built from these charges and their conjugates agrees with the product over the same zeros within \(3.4\cdot10^{-4}\) for \(10\le t\le50\) (Figure \ref{fig:zerocharges}). The
construction locates the zeros as charges; it does not say where they must be. Status: the identities are exact; the figure is numerical (\texttt{anc/zero\_charges/}).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Zero_charges_C2.png}
\caption{The zero factor of Proposition 6.1$'$ computed from $C_2$. (a) The potential $\Phi=\log|\zeta|$ built from $W_N=C_2+iS_2$, $N=200$. (b) Its charge density $h^2\Delta_h\Phi/2\pi$, $h=0.01$, in $\log_{10}$; circles: centres of the eleven charges, each of total $1$. (c) $|Z_g(\frac12+it)|$ from these charges against the product over the zeros, Gaussian weight of width $0.4$ around $\log X$, $X=1000.5$; grey, right axis: relative difference.}\label{fig:zerocharges}\end{figure}

\textbf{Primes and charges in the Jensen moment.} Proposition 3.5\('\) splits along Proposition 6.1\('\). Write \(F(s)=(s-1)\zeta(s)/s=P(s)Z_g(s)\) with \(P(s)=(s-1)E^*_g(s)/s\). Since
\(e^{K_g(w)}=e^{-\gamma_0-\int g\log u}\,w^{-1}\exp\int g(u)\operatorname{Ein}(wu)\,du\) with \(\operatorname{Ein}\) entire, the factor \(e^{K_g(s-1)}\) is single-valued with a simple pole at \(s=1\), and \(P\) has neither zeros nor poles in
\(\operatorname{Re}s>\frac12\); each factor \(e^{-K_g(s-\rho)}\) of \(Z_g\) is entire with a single simple zero at \(\rho\). The Poisson--Jensen formula of the proof of Proposition 3.5\('\) gives
\[J_P(\infty)=\log|P(1)|,\qquad J_{Z_g}(\infty)=\log|Z_g(1)|+\sum_{\beta>\frac12}\log\Big|\frac{\rho}{1-\rho}\Big|,\qquad \log|P(1)|+\log|Z_g(1)|=0,\] with
\(\log P(1)=\sum_{n\ge2}\Lambda(n)\psi_g(\log n)/(n\log n)-\gamma_0-\int g\log u-\sum_{k\ge1}K_g(1+2k)\). The prime factor is outer (Proposition 6.1\('''\)(iii) below): its moment is a number computed from the primes, and all the information on the
position of the zeros is in the factor of the charges. Hence RH holds if and only if \(J_{Z_g}(\infty)=-\log|P(1)|\), and each off-line pair adds \(\log|\rho/(1-\rho)|>0\) to the left side. The weight of \(\mu\), \(1/(\frac14+t^2)\), is the limit
\(1/|\rho|^2\) of \(C_2\) at a zero on the line: both are the Poisson kernel of the half-plane at \(s=1\). For the Gaussian above, \(\log|P(1)|=-6.857\cdot10^{-11}\) and \(\log|Z_g(1)|=6.855\cdot10^{-11}\) from the \(1517\) zeros below height
\(2000\), which sum to \(-1.1\cdot10^{-14}\). This is a reformulation of Proposition 3.5\('\), not a new criterion: it separates the part of the Jensen moment fixed by the primes from the part carried by the charges of \(C_2\). Status: exact given
Proposition 6.1\('\) and \cite{BSY}; the numbers are from \texttt{anc/zero\_charges/jensen\_split.py}.

\textbf{Proposition 6.1\('''\)} (the Euler--Cáceres mollifier). Let \(s_0=\sigma_0+it_0\) with \(\sigma_0>\frac12\), let \(P_{s_0}(t)=(\sigma_0-\frac12)/\big(\pi((\sigma_0-\frac12)^2+(t-t_0)^2)\big)\) be the Poisson kernel of the half-plane
\(\operatorname{Re}s>\frac12\) at \(s_0\), and \(b_\rho(s)=(s-\rho)/(s-1+\bar\rho)\).

\begin{enumerate}
\def\labelenumi{(\roman{enumi})}
\item
  \(\displaystyle\int\log|\zeta(\tfrac12+it)|\,P_{s_0}(t)\,dt=\log\Big|\frac{(s_0-1)\,\zeta(s_0)}{s_0}\Big|+\sum_{\beta>\frac12}\log\frac1{|b_\rho(s_0)|}.\)
\item
  For every \(g\) as in Proposition 6.1\('\), with \(Z_g=\zeta/E^*_g\), \[\sum_{\beta>\frac12}\log\frac1{|b_\rho(s_0)|}\ \le\ B_g(s_0):=\frac12\log\int|Z_g(\tfrac12+it)|^2P_{s_0}(t)\,dt-\log|Z_g(s_0)|.\] Consequently, if \(\liminf B_g(s_0)=0\) along
  a family of weights \(g\) for a single \(s_0\), the Riemann hypothesis holds.
\item
  The identity \(\zeta=E^*_gZ_g\) of Proposition 6.1\('\) holds as an identity of meromorphic functions on \(\mathbb C\), and \(\log|Z_g(s)|=-\sum_\rho\operatorname{Re}K_g(s-\rho)\) for every \(s\) that is not a zero (in particular at points
  \(\rho-r\), \(r>0\), excluded in Proposition 6.1\('\)). \(\log|P|\) is continuous and bounded on \(\operatorname{Re}s\ge\frac12\); hence \(P\) is outer, \(Z_g\) lies in the Smirnov class \(N^+\) of \(\operatorname{Re}s>\frac12\), and
  \(\log|Z_g(s)|\le\int\log|Z_g(\frac12+it)|P_s(t)\,dt\) for \(\operatorname{Re}s>\frac12\).
\end{enumerate}

\emph{Proof.} (i) is the Poisson--Jensen formula of Proposition 3.5\('\) at the point \(s_0\) instead of \(1\), applied to \(F(s)=(s-1)\zeta(s)/s\); for \(s_0=1\) it is Proposition 3.5\('\). (ii) \(P=(s-1)E^*_g/s\) has neither zeros nor poles in
\(\operatorname{Re}s>\frac12\), so \(F/P=Z_g\) has the same zeros there as \(\zeta\); Poisson--Jensen for \(Z_g\) and Jensen's inequality \(\int\log|Z_g|\,P_{s_0}\le\frac12\log\int|Z_g|^2P_{s_0}\) give the bound, exactly as in Proposition 3.5\(''\)
with the mollifier \(M=1/P\); that \(P\) contributes no singular part is (iii). (iii) Across the cut of \(E_1\) the kernel \(K_g\) jumps by \(2\pi i\int g=2\pi i\), so \(e^{\pm K_g}\) is single-valued and \(\operatorname{Re}K_g\) is continuous; the
product \(Z_g\) converges locally uniformly (absolutely for \(g=g_X\) with \(g_0\in C_c^\infty\), by (L1)--(L3) below), so both sides of \(\zeta=E^*_gZ_g\) are meromorphic and the identity extends from the open set of Proposition 6.1\('\) to
\(\mathbb C\). For the outer property write \(\log|P(s)|=-\log|s|+\big(\log|s-1|+\operatorname{Re}K_g(s-1)\big)+\operatorname{Re}D(s)-\sum_k\operatorname{Re}K_g(s+2k)\), with \(D\) the finite prime sum,
\(|\operatorname{Re}D|\le\sum\Lambda(n)n^{-1/2}/\log n\). Since \(\log|z|+\operatorname{Re}E_1(z)=-\gamma_0+\operatorname{Re}\operatorname{Ein}(z)\), the bracket is continuous and bounded on \(|s-1|\le R\); for \(|s-1|\ge R\),
\(E_1(z)=e^{-z}\varphi(z)\) with \(\varphi(z)=\int_0^\infty e^{-\tau}(z+\tau)^{-1}d\tau\) and \[|\varphi^{(k)}(z)|\le k!\,d(z)^{-k-1},\qquad d(z)=\operatorname{dist}\big(z,(-\infty,0]\big),\] give \(|E_1((s-1)u)|\le e^{u/2}/d((s-1)u)\) with
\(d\ge u\sqrt{R^2-1}\), so \(K_g(s-1)\) and \(\log|(s-1)/s|\) are bounded; and \(|E_1(z)|\le e^{-\operatorname{Re}z}/|z|\) bounds the trivial-zero terms. A zero-free function with \(\log|P|\) bounded, harmonic and continuous up to the line is the
Poisson integral of its boundary values, i.e.~outer. By \cite{BSY} \(F\) is a Blaschke product times an outer function (no singular inner factor, also at \(\infty\), since \(F(\sigma)\to1\)), so \(Z_g=F/P\in N^+\), and the last inequality is the
subharmonic inequality in \(N^+\). \(\square\)

The mollifier \(1/P\) is not a Dirichlet polynomial: \(P\) carries the pole through the factor \(e^{K_g(s-1)}\), so the normalization at \(s=1\) no longer forces the step-function approximation of Proposition 3.5\(''\), and the sawtooth constant
\(c_0\) disappears. With the Gaussian weight of width \(0.4\) around \(\log X\) and \(X=10,10^2,10^3,10^4\), \(B_g(1)=0.0049\), \(0.0026\), \(0.0018\), \(0.0015\), against the floor \(\frac12\log(1+c_0)=0.0386\) of every Dirichlet mollifier, and
\(B_g(1+100i)=0.131\), \(0.101\), \(0.066\), \(0.048\), against \(0.080\) for the optimal Dirichlet polynomial of length \(500\); identity (i) holds to \(10^{-4}\) at \(s_0=1\), \(1+85.7i\), \(1.5+100i\) and \(2+20i\). The decay follows,
heuristically, a law in \(\log X\). Near a simple zero on the line, \(-\operatorname{Re}K_g(i(t-\gamma))\to\operatorname{Ci}(|v|)\) with \(v=(t-\gamma)\log X\), so \(|Z_g|\) has the universal profile \(e^{\operatorname{Ci}(|v|)}\) and tends to \(1\)
away from the zeros (Figure \ref{fig:ECbarrier}a). Since \(\int_0^\infty\operatorname{Ci}(v)\,dv=0\) the moment of \(\log|Z_g|\) is unchanged, while each zero adds \(\frac2{\log X}\int_0^\infty(e^{2\operatorname{Ci}(v)}-1)\,dv\) to the energy, whence
\[B_g(s_0)\approx\frac{\kappa\,W(s_0)}{\log X},\qquad \kappa=\int_0^\infty\big(e^{2\operatorname{Ci}(v)}-1\big)\,dv=1.828\ldots,\qquad W(s_0)=\sum_\rho P_{s_0}(\gamma).\] For \(s_0=1\), \(W=\frac1{2\pi}\sum_\rho|\rho|^{-2}=0.00735\) and
\(\kappa W/\log10^4=0.00146\) against \(0.0015\); for \(s_0=1+100i\), \(W=0.2305\) and the ratio of the measured value to \(\kappa W/\log X\) is \(1.07\) at \(X=10^3\) and \(1.05\) at \(X=10^4\) (Figure \ref{fig:ECbarrier}b). The Davenport--Heilbronn
function separates sharply. Its analogue \(Z_f=f/E^*_f\), built from the coefficients of \(-f'/f\) and its trivial zeros at \(-1,-3,\dots\), satisfies identity (i) with excess \(1.4408\) at \(s_0=1+85.7i\) against \(1.4407\) from its off-line zeros,
but \(B_f(1+85.7i)=1.65\), \(2.55\), \(4.49\), \(7.58\) and \(B_f(1+100i)=0.34\), \(0.31\), \(1.26\), \(5.91\) for the same \(X\): near an off-line zero the factor \(e^{-K_g(s-\rho)}\) grows with \(X\) on the line, since
\(\operatorname{Re}(s-\rho)<0\) there, and the bound diverges instead of decaying (Figure \ref{fig:ECbarrier}c). The upper bound \(\int|\zeta/E^*_g(\frac12+it)|^2P_{s_0}(t)\,dt\le|\zeta/E^*_g(s_0)|^2(1+o(1))\) as \(X\to\infty\), a Poisson-weighted
form of the splitting of \(\zeta\) into an Euler and a Hadamard factor \cite{GHK,BGM}, is itself equivalent to RH, unconditionally (Corollary 6.1\(^{(6)}\)(a)); it holds for \(\zeta\) in the computed range and fails numerically for \(f\). Status: (i)
and (ii) are proved; the law for \(B_g\) is a heuristic derivation for simple, isolated zeros on the line; the numbers are computed (\texttt{euler\_mollifier/}).

\textbf{Theorem 6.1\(''''\)} (an off-line zero makes the bound explode). Let \(g_0\in C_c^\infty(\mathbb R)\), \(g_0\ge0\), \(\int g_0=1\), \(\operatorname{supp}g_0\subset[-a,a]\), put \(g_X(u)=g_0(u-\log X)\) and \(B_X(s_0)=B_{g_X}(s_0)\). Suppose
that the real parts of the zeros of \(\zeta\) attain their supremum \(\Theta\), and that \(\Theta>\frac12\). Then for every \(s_0\) with \(\operatorname{Re}s_0>\Theta\) (in particular every \(s_0\) with \(\operatorname{Re}s_0>1\)) there are
\(r\in(0,\Theta-\frac12)\), \(C\) and \(X_0\) such that \[B_X(s_0)\ \ge\ \tfrac12\operatorname{Ei}\big(r(\log X-a)\big)-C\log\log X\ \ge\ \frac{X^{r}}{3r\,e^{ra}\log X}\qquad(X\ge X_0).\] Consequently, if
\(\liminf_{X\to\infty}\int|\zeta/E^*_{g_X}(\frac12+it)|^2P_{s_0}(t)\,dt<\infty\) for one \(s_0\) with \(\operatorname{Re}s_0>1\), then either the Riemann hypothesis holds or the supremum of the real parts of the zeros is not attained.

\emph{Proof.} Write \(Z=Z_{g_X}\), \(L=\log X\), \(\hat g_0(z)=\int g_0(v)e^{-zv}dv\).

\begin{enumerate}
\def\labelenumi{(\alph{enumi})}
\item
  \emph{Reduction to a point.} By Proposition 6.1\('''\)(iii) and Jensen's inequality, \(\log|Z(s_1)|\le\int\log|Z|\,P_{s_1}\le\frac12\log\int|Z|^2P_{s_1}\) for every \(s_1\) in the half-plane (also when the last integral is infinite), and since
  \(P_{s_1}\le H\,P_{s_0}\) with \(H=\sup_tP_{s_1}(t)/P_{s_0}(t)<\infty\), independent of \(X\), \[B_X(s_0)\ \ge\ \log|Z(s_1)|-\tfrac12\log H-\log|Z(s_0)|.\]
\item
  \emph{The kernel.} Let \(w=-x+iy\), \(|x|\le x_{\max}\), \(X\ge e^{a+1}\). For every integer \(A\ge0\) there is \(C\) depending on \(A\), \(x_{\max}\) and \(g_0\) only such that: (L1) if \(\operatorname{Re}w\ge\eta>0\),
  \(|K_{g_X}(w)|\le C_\eta X^{-\operatorname{Re}w}(1+|y|)^{-A-1}/L\); (L2) if \(\operatorname{Re}w\ge0\), \(w\ne0\), \(|K_{g_X}(w)|\le C(1+|\log(|w|L)|)\), and if moreover \(|y|\ge1\), \(|K_{g_X}(w)|\le C|y|^{-A-1}/L\); (L3) if \(x>0\), \(y\ne0\),
  \(|K_{g_X}(w)|\le e^{x(L+a)}/(|y|(L-a))\), and if moreover \(|y|\ge1\), \(|K_{g_X}(w)|\le Ce^{xa}X^x|y|^{-A-1}/L\); (L4) for \(x>0\), \(-\operatorname{Re}K_{g_X}(-x)=\int g_X(u)\operatorname{Ei}(xu)\,du\ge\operatorname{Ei}(x(L-a))\). Indeed
  \(K_{g_X}(w)=e^{-wL}\int g_0(v)e^{-wv}\varphi(w(v+L))\,dv\) with \(u=v+L\in[L-a,L+a]\) and \(d(wu)=u\,d(w)\), where \(d(w)=|w|\) if \(x\le0\) and \(d(w)=|y|\) if \(x>0\). With no integration by parts the bound on \(\varphi\) in the proof of
  Proposition 6.1\('''\)(iii) gives \(|K_{g_X}(w)|\le e^{x(L+a)}/(d(w)(L-a))\), the first part of (L3). Integrating by parts \(A\) times against \(e^{-wv}\) (no boundary terms) gives
  \(K_{g_X}(w)=w^{-A}e^{-wL}\int e^{-wv}\partial_v^A[g_0(v)\varphi(w(v+L))]\,dv\), and the \(m\)-th \(v\)-derivative of \(\varphi(w(v+L))\) is at most \(m!\,(|w|/d(w))^m/(u\,d(w))\), with \(|w|/d(w)=1\) if \(x\le0\) and \(\le1+x_{\max}\) if \(x>0\),
  \(|y|\ge1\). Hence \(|K_{g_X}(w)|\le Ce^{x(L+a)}|w|^{-A}/(d(w)(L-a))\), which gives the second parts of (L2), (L3), and (L1). For the first part of (L2), \(|E_1(wu)|\le|\varphi(wu)|\le1\) if \(|wu|\ge1\), and
  \(|E_1(wu)|\le\gamma_0+|\log|wu||+\pi+e\) if \(|wu|<1\). For (L4), \(E_1(-\xi\pm i0)=-\operatorname{Ei}(\xi)\mp i\pi\) and \(\operatorname{Ei}\) is increasing.
\item
  \emph{The point \(s_1\).} Take a zero \(\rho_0=\Theta+i\gamma_0\) and let \(d\in(0,1]\) be at most the distance from \(\gamma_0\) to the ordinates of the other zeros of real part \(\Theta\) (finitely many lie in any bounded window); \(d\) depends
  only on \(\rho_0\). Let \(S=\sum'\min(1/|y|,C|y|^{-3})\) over the zeros \(\rho\ne\rho_0\) with \(\beta=\Theta\), \(y=\gamma_0-\gamma\), with \(C\) the constant of (L3) for \(A=2\), \(x_{\max}=\frac12\); \(S<\infty\) does not depend on \(r\). Choose
  \(r\in(0,\Theta-\frac12)\) with \(2re^{2ra}S\le\frac14\) and such that \(s_1=\rho_0-r\) is not a zero (a countable set of \(r\) is excluded), and let \(\delta>0\) be the distance from \(s_1\) to the zeros. By (iii),
  \(\log|Z(s_1)|=-\sum_\rho\operatorname{Re}K_{g_X}(s_1-\rho)\), with \(w=s_1-\rho\), \(x=r-(\Theta-\beta)\le r\). \emph{The zero \(\rho_0\)}: \(w=-r\), and the term is at least \(\operatorname{Ei}(r(L-a))\) by (L4). \emph{The other zeros with
  \(\beta=\Theta\)}: \(x=r\), \(|y|\ge d\), and by (L3) their sum is at most \(X^re^{ra}S/(L-a)\le\frac12X^re^{-ra}/(r(L-a))\) by the choice of \(r\). \emph{The zeros with \(\Theta-r<\beta<\Theta\)}: if \(y=0\) (finitely many) the term is
  \(\int g_X\operatorname{Ei}(xu)\,du\ge0\) for \(X\ge X_0\); if \(0<|y|<1\) (finitely many) each term is \(O(e^{x(L+a)}/L)=o(X^r/L)\); if \(|y|\ge1\), by (L3) each term divided by \(X^r/L\) is at most \(Ce^{ra}X^{x-r}|y|^{-3}L/(L-a)\), which tends
  to \(0\) and is dominated by the summable \(2Ce^{ra}|y|^{-3}\); together \(o(X^r/L)\). \emph{The zeros with \(\beta\le\Theta-r\)}: \(\operatorname{Re}w\ge0\), \(|w|\ge\delta\), and by (L2) the finitely many with \(|y|<1\) contribute \(O(\log L)\),
  the others \(O(1/L)\). Since \(\operatorname{Ei}(\xi)\ge e^\xi/\xi\) for \(\xi\ge1.35\), the main term is at least \(X^re^{-ra}/(r(L-a))\) for \(X\ge X_0\), and so \(\log|Z(s_1)|\ge\frac12\operatorname{Ei}(r(L-a))-C\log L\).
\item
  \emph{The centre.} \(\operatorname{Re}(s_0-\rho)\ge\operatorname{Re}s_0-\Theta=:\eta>0\) for every zero, so by (L1) with \(A=2\), \(|\log|Z(s_0)||\le C_\eta X^{-\eta}L^{-1}\sum_\rho(1+|t_0-\gamma|)^{-3}\to0\). Combine (a), (c), (d). \(\square\)
\end{enumerate}

The theorem does \emph{not} apply as stated to the Davenport--Heilbronn function \(f\), whose analogue \(E^*_f\) is built from \(-f'/f\): \(f\) has infinitely many zeros in \(\sigma>1\), so \(\Theta_f>1\), its attainment is unknown, and the zero
\(\rho_f\) below is not of maximal real part; nor do we prove the factorization and the Smirnov property for \(f\). Numerically the dominant term (L4) is nevertheless visible for moderate \(X\). At its zero \(\rho_f=0.808517+85.699348i\) and
\(s_1=\rho_f-r\), \(\log|Z_f(s_1)|\) is \(1.0332\) and \(1.6702\) for \(X=10^3,10^4\) with \(r=0.1\), against the main term \(\int g\operatorname{Ei}(ru)\,du=1.0373\) and \(1.6800\), and \(2.9489\), \(4.3721\) with \(r=0.2\), against \(2.9564\),
\(4.3976\). At the centre \(s_0=2+85.7i\) of the theorem, \(B_X\) is \(0.241\), \(0.121\), \(0.090\), \(0.071\) for \(\zeta\) and \(0.775\), \(1.779\), \(3.822\), \(7.081\) for \(f\), for \(X=10,10^2,10^3,10^4\). The bound \(B_X\) separates the two
alternatives by its order of growth: under RH it tends to \(0\) (Theorem 6.1\(^{(5)}\); the rate \(\kappa W/\log X\) is heuristic), and it grows like a power of \(X\) as soon as a zero of maximal real part lies off the line and \(\Theta\) is
attained. What remains open is described in Remark 6.1\(''''\)\('\). Status: Theorem 6.1\(''''\) is proved under the stated hypothesis; the statements about \(f\) are numerical; the numbers are computed (\texttt{euler\_mollifier/explosion.py}).

\textbf{Theorem 6.1\(^{(5)}\)} (the converse under RH). Let \(g_X\) be as in Theorem 6.1\(''''\) and \[\mathcal E(X)=\int_{-\infty}^\infty\Big|\frac{\zeta}{E^*_{g_X}}\big(\tfrac12+it\big)\Big|^2\frac{dt}{1+t^2},\] which is finite for every
\(X>e^{a}\), since by the proof of Proposition 6.1\('''\)(iii) \(\log|E^*_{g_X}|\) is bounded below on the line and \(|\zeta(\frac12+it)|\ll(|t|+2)^{1/4}\). Assume RH. Then:

\begin{enumerate}
\def\labelenumi{(\roman{enumi})}
\item
  for every \(\varepsilon>0\) there are \(X_\varepsilon\) and \(C_\varepsilon\) such that \(\log|Z_{g_X}(\frac12+it)|\le\varepsilon\log(|t|+3)+C_\varepsilon\) for all real \(t\) and all \(X\ge X_\varepsilon\);
\item
  \(\mathcal E(X)\to\pi\), and \(B_X(s_0)\to0\) for every \(s_0\) with \(\operatorname{Re}s_0>\frac12\).
\end{enumerate}

\emph{Proof.} Under RH, \(\operatorname{Re}(s-\rho)=0\) for \(s=\frac12+it\), and \(\operatorname{Re}E_1(ix)=-\operatorname{Ci}(|x|)\), so, for \(t\) not an ordinate and with multiplicity,
\[\log|Z_{g_X}(\tfrac12+it)|=\sum_\gamma c_X(t-\gamma),\qquad c_X(y)=\int g_X(u)\operatorname{Ci}(|y|u)\,du .\] Three bounds for \(c_X\), with \(L=\log X\): (c1) \(c_X(y)\le\max\operatorname{Ci}=\operatorname{Ci}(\frac\pi2)=0.4720\), since
\(g_X\ge0\) and \(\int g_X=1\); (c2) \(|c_X(y)|\le2/(|y|(L-a))\), from \(\operatorname{Ci}(x)=\frac{\sin x}x-\int_x^\infty\frac{\sin\tau}{\tau^2}d\tau\), so \(|\operatorname{Ci}(x)|\le2/x\) (indeed \(\le1/x\)); (c3) \(|c_X(y)|\le C|y|^{-3}/L\) for
\(|y|\ge1\), by (L2) of Theorem 6.1\(''''\). Under RH, \(S(T)\ll\log T/\log\log T\) (Littlewood), so an interval of length \(h\le1\) centred at \(t\) contains at most \(\frac h{2\pi}\log(|t|+3)+C\log(|t|+3)/\log\log(|t|+3)\) ordinates. By (c1) the
zeros with \(|t-\gamma|<1/L\) contribute at most \(0.472\big(\frac1{\pi L}+\frac C{\log\log(|t|+3)}\big)\log(|t|+3)\); by (c2) on dyadic shells \(2^k/L\le|t-\gamma|<2^{k+1}/L\) the zeros with \(|t-\gamma|<1\) contribute
\(\ll\big(\frac{\log L}L+\frac1{\log\log(|t|+3)}\big)\log(|t|+3)\); by (c3) the others contribute \(\ll\log(|t|+3)/L\); treating \(|t|\le T_\varepsilon\) separately gives (i). For (ii), for each \(t\) that is not an ordinate, (c2) and (c3) give
\(\sum_\gamma|c_X(t-\gamma)|\le(L-a)^{-1}\big(\sum_{|t-\gamma|<1}2/|t-\gamma|+C\sum_{|t-\gamma|\ge1}|t-\gamma|^{-3}\big)\to0\), so \(\log|Z_{g_X}(\frac12+it)|\to0\) for almost every \(t\); by (i) with \(\varepsilon=\frac14\),
\(|Z_{g_X}|^2\le C(|t|+3)^{1/2}\), which is integrable against \(dt/(1+t^2)\), and dominated convergence gives \(\mathcal E(X)\to\int dt/(1+t^2)=\pi\). Finally \(\operatorname{Re}(s_0-\rho)=\operatorname{Re}s_0-\frac12>0\) for every zero, so
\(\log|Z_{g_X}(s_0)|\to0\) by (L1) of Theorem 6.1\(''''\), and \(\int|Z_{g_X}|^2P_{s_0}\to1\) in the same way. \(\square\)

\textbf{Corollary 6.1\(^{(6)}\)} (criteria). (a) For every \(s_0\) with \(\operatorname{Re}s_0>\frac12\) and \(\zeta(s_0)\ne0\), unconditionally, \[\text{RH}\iff\lim_{X\to\infty}B_X(s_0)=0 .\] (b) If the supremum \(\Theta\) of the real parts of the
zeros is attained (for instance, if there are only finitely many zeros off the line), \[\text{RH}\iff\limsup_{X\to\infty}\mathcal E(X)<\infty\iff\liminf_{X\to\infty}\mathcal E(X)<\infty .\] \emph{Proof.} (a) If RH fails, by Proposition 6.1\('''\)(ii)
\(B_X(s_0)\) is bounded below by the off-line contribution, a positive number independent of \(X\); if RH holds, \(B_X(s_0)\to0\) by Theorem 6.1\(^{(5)}\). (b) RH gives \(\mathcal E(X)\to\pi\) by Theorem 6.1\(^{(5)}\). Conversely, if
\(\Theta>\frac12\) is attained, fix \(s_0\) with \(\operatorname{Re}s_0>\max(\Theta,1)\); since \(P_{s_0}(t)\le C/(1+t^2)\), \(B_X(s_0)\le\frac12\log(C\mathcal E(X))-\log|Z_{g_X}(s_0)|\), with \(\log|Z_{g_X}(s_0)|\to0\) by part (d) of the proof of
Theorem 6.1\(''''\); as \(B_X(s_0)\to\infty\), \(\mathcal E(X)\to\infty\), so already \(\liminf\mathcal E(X)<\infty\) excludes \(\Theta>\frac12\). \(\square\)

Part (a) is a Jensen-type reformulation, since its lower bound does not depend on \(X\); the new content is (b), where a single weighted mean square, with no normalization at a point, detects an attained off-line supremum by blowing up. Without the
attainment hypothesis, \(\limsup\mathcal E(X)<\infty\) gives only ``RH or \(\Theta\) not attained''. With the weight of Remark 6.1\(''''\)\('\)(iii), the ratio \[R_X=\max_{t<600}\frac{\log|Z_{g_X}(\frac12+it)|}{\log(t+2)}\] is \(0.185\), \(0.169\),
\(0.170\) for \(X=10^2,10^3,10^4\), and on \(200\le t<600\) it decreases, \(0.179\), \(0.161\), \(0.146\), consistent with (i). Status: Theorem 6.1\(^{(5)}\) is proved assuming RH; Corollary 6.1\(^{(6)}\)(a) is unconditional and (b) is proved under
the stated hypothesis on \(\Theta\); the numbers are computed (\texttt{euler\_mollifier/largeX\_bump.py}).

\textbf{Remark 6.1\(''''\)\('\)} (what is left). (i) \emph{A single centre.} The theorem needs one \(s_0\), and for fixed \(s_0\) with \(\operatorname{Re}s_0>1\) the kernel \(P_{s_0}(t)\) is comparable to \(1/(1+t^2)\) while
\(\log|Z_{g_X}(s_0)|\to0\). The height of \(s_0\) therefore plays no role: the question is the limit \(X\to\infty\) of the single weighted mean square
\[\mathcal E(X)=\int_{-\infty}^\infty\Big|\frac{\zeta}{E^*_{g_X}}\big(\tfrac12+it\big)\Big|^2\frac{dt}{1+t^2},\] and Theorem 6.1\(''''\) says that \(\liminf_X\mathcal E(X)<\infty\) implies RH unless the supremum \(\Theta\) of the real parts is larger
than \(\frac12\) and not attained; by Theorem 6.1\(^{(5)}\) the converse holds. (ii) \emph{The case \(\Theta\) not attained} (a heuristic outline). For each \(X\) choose \(\rho^*\) maximizing \(\beta\log X-A\log(2+|\gamma|)\) (finitely many
candidates, \(|\gamma^*|\le X^{2/A}\) for large \(X\)). The zeros at distance \(\ge1\) from \(\rho^*\) then contribute at most \(rS\,X^r/\log X\) at \(s_1=\rho^*-r+i\tau\), and a vertical shift \(\tau\) aligns the common phase \(e^{-i\tau\log X}\).
What remains is the cluster amplitude \(\sum_{|\gamma-\gamma^*|<1}X^{\beta-\beta^*}e^{i(\gamma-\gamma^*)\log X}\hat g_0(w)/w\), a sum of Cauchy kernels in \(\tau\). It is small only if off-line zeros of nearly maximal real part close to \(\rho^*\)
cancel each other; for two zeros of equal real part at distance \(\Delta\) we expect the cancellation to be incomplete, with a remainder of order \(X^r\Delta/(r^2\log X)\), so a lower bound \(\Delta\ge X^{-o(1)}\) for the separation of such zeros
would plausibly close this case. No such bound is known, and averaging over \(X\), simultaneous Dirichlet approximation of the phases and the positivity of the Gram matrix of the Cauchy kernels all meet the same obstruction, clusters of nearly
coincident zeros. (iii) \emph{The limit \(X\to\infty\) numerically.} With a weight \(g_0\in C_c^\infty\) on \([-1.2,1.2]\), for which the prime sum is exactly finite, at \(s_0=2\): \(B_X=0.0138\), \(0.0074\), \(0.0052\), \(0.0039\), \(0.0032\)
\(0.0026\) for \(X=10,\dots,10^6\), and \(B_X\log X=0.032\), \(0.034\), \(0.036\), \(0.036\), \(0.036\), \(0.037\) against \(\kappa W(2)=0.040\); the Jensen identity holds to \(1.3\cdot10^{-4}\). With the Gaussian weight truncated at \(4.5\) standard
deviations the neglected tail of the prime sum grows like \(X^{1/2}\) and inflates \(B_X\) from \(X=10^5\) on, which is why the compactly supported weight is used. (iv) \emph{What a proof of RH along this line requires}: two things, both open. First,
the bound \(\limsup_X\mathcal E(X)<\infty\), a mean-value statement related to the hybrid Euler--Hadamard products of Gonek--Hughes--Keating, uniform in the length of the Euler factor; by Corollary 6.1\(^{(6)}\)(b) it is equivalent to RH when
\(\Theta\) is attained, so it is at least as hard as RH in that case. Second, the case of (ii), \(\Theta>\frac12\) not attained. The factor \(E^*_{g_X}\) is built from the prime powers up to \(e^aX\) and the explicit pole and trivial-zero terms only;
it has no zeros and its definition involves none, and the zeros enter only through the quotient \(Z_{g_X}=\zeta/E^*_{g_X}\). The quantity \(\mathcal E(X)\) therefore compares \(|\zeta|\) on the critical line with a finite, zero-free factor built from
the primes, and the explicit formula makes its boundedness a statement about zeros. Heuristically, a proof of the bound cannot rest on mean-value estimates valid for every Dirichlet series with a functional equation, since the bound fails numerically
for the Davenport--Heilbronn function (we have not proved that \(\mathcal E_f(X)\) is unbounded); it must use a local property of the prime coefficients, such as \(\Lambda(n)\ge0\) supported on prime powers (a single Euler product), which the
coefficients \(b(n)\) of \(-f'/f\) lack. Status: (i) is a reformulation of Theorem 6.1\(''''\); (ii) is a heuristic reduction, not a proof; (iii) is numerical (\texttt{euler\_mollifier/largeX\_bump.py}); (iv) is partly heuristic, as stated.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Euler_Caceres_barrier.png}
\caption{The Euler–Cáceres mollifier (Proposition 6.1$'''$). (a) Profile $e^{\operatorname{Ci}(|v|)}$ of $|Z_g|$ at a zero on the line, $v=(t-\gamma)\log X$. (b) $B_g(s_0)$ for $\zeta$ at $s_0=1$ and $1+100i$, the heuristic law $\kappa W(s_0)/\log X$ (dashed), and the floor $0.0386$ of Dirichlet mollifiers (dotted). (c) $B_f(s_0)$ for the Davenport–Heilbronn function, which grows with $X$; dashed: its off-line excess.}\label{fig:ECbarrier}\end{figure}

\textbf{The geometry of \(Z_X\).} Figure \ref{fig:geomZX} shows what the factorization \(\zeta=E^*_{g_X}Z_{g_X}\) does, with the weight of Remark 6.1\(''''\)\('\)(iii). (a) On the critical line the truncated Euler product
\(E_X=\prod_{p\le X}(1-p^{-s})^{-1}\) does not converge and oscillates around \(|\zeta|\), while the smoothed factor \(E^*_{g_X}\), built from the prime powers up to \(e^aX\) and the explicit pole and trivial-zero terms only, follows
\(|\zeta(\frac12+it)|\) closely and never vanishes: at \(\gamma_1\) it equals \(0.097\) for \(X=10^2\) and \(0.048\) for \(X=10^4\). It is an envelope made of primes that passes over each zero without touching it. (b) The quotient
\(Z_{g_X}=\zeta/E^*_{g_X}\), what is left after the primes are removed, is close to \(1\) on the line except for a narrow well of width of order \(1/\log X\) at each zero, flanked by an overshoot of height
\(e^{\max\operatorname{Ci}}=e^{0.472}=1.60\); this is the profile \(e^{\operatorname{Ci}(|v|)}\), \(v=(t-\gamma)\log X\), of Proposition 6.1\('''\), and the narrowing of the wells as \(X\) grows is behind the (heuristic) decay
\(B_X\approx\kappa W/\log X\). (c) In the strip, \(\log|Z_{g_X}|\) is flat to the right of the line. The factor \(e^{-K_g(s-\rho)}\) of a zero grows like \(\exp\big(X^{\beta-\sigma}/((\beta-\sigma)\log X)\big)\) where \(\operatorname{Re}(s-\rho)<0\),
so every zero has a \emph{volcano} to its left and is seen from the right only as a \emph{crater}. For a zero on the line the volcano lies in \(\sigma<\frac12\), outside the half-plane of the Poisson--Jensen formula. (d) For the Davenport--Heilbronn
function the volcano of the off-line zero \(0.8085+85.6993i\) starts at \(\sigma=0.81\) and crosses the critical line, where it produces the growth of \(|Z_f|\) seen in Figure \ref{fig:ECbarrier}c, the mechanism of Theorem 6.1\(''''\). In these terms
Corollary 6.1\(^{(6)}\)(b) says that, when \(\Theta\) is attained, RH holds if and only if only craters reach the critical line, and the open problem is to prove this from properties of the primes, without knowing in advance where the zeros are.
Status: numerical illustration (\texttt{euler\_mollifier/geometry\_ZX.py}).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Geometry_ZX.png}
\caption{The geometry of $Z_X$. (a) $|\zeta(\frac12+it)|$, the truncated Euler product $|E_X|$ with $X=100$, and the Euler–Cáceres factor $|E^*_X|$ for $X=10^2,10^4$; dots: zeros. (b) $|Z_X|=|\zeta/E^*_X|$ on the line: wells at the zeros with the overshoot $e^{0.472}$. (c) $\log|Z_X(\sigma+it)|$ for $\zeta$, $X=10^3$: craters on the line, volcanoes to the left. (d) The same for the Davenport–Heilbronn function near its off-line zero (stars: the zero and its reflection); its volcano crosses the line.}\label{fig:geomZX}\end{figure}

\textbf{The reflection asymmetry.} For \(s^*=1-\bar s\) put \(D_X(s)=\log|Z_{g_X}(s)|-\log|Z_{g_X}(s^*)|\). By the functional equation \(|\zeta(s^*)|=|\zeta(s)|/|\chi(s)|\) the values of \(\zeta\) cancel, and
\[D_X(s)=\log|\chi(s)|-\log|E^*_{g_X}(s)|+\log|E^*_{g_X}(s^*)|,\] a quantity built from the primes and the gamma factor alone; the analogue for \(f\) uses \(f(s)=X_f(s)f(1-s)\). The two expressions agree to \(2\cdot10^{-13}\) on \(\sigma=0.7\) for
\(\zeta\) and for \(f\) (Figure \ref{fig:reflect}d). \(D_X\) looked like the place where the two ingredients meet, the primes through \(E^*\) and the functional equation through \(\chi\), but it does not separate \(\zeta\) from the controls.
Reindexing the zeros by \(\rho\mapsto1-\bar\rho\), which the functional equation allows, gives \[D_X(s)=\sum_\rho h(s-\rho),\qquad h(w)=-\operatorname{Re}\big[K_g(w)-K_g(-\bar w)\big],\] the same kernel for every zero, on the line or off it, so that
\(D_X\) is a prime-side form of the explicit formula in which only the positions of the zeros matter. Accordingly the three pictures look alike (Figure \ref{fig:reflect}a--c): \(\zeta\); the Davenport--Heilbronn function; and a Beurling-type toy with
the nonnegative prime measure \((1-2\operatorname{Re}x^{\rho_B-1})\,dx/\log x\) on \([16,\infty)\), \(\rho_B=0.75+20i\), whose zeta function \(\log\zeta_B(s)=E_1((s-1)\log16)-E_1((s-\rho_B)\log16)-E_1((s-\bar\rho_B)\log16)\) has the zeros
\(\rho_B,\bar\rho_B\), a positive prime measure and no functional equation. In \(\zeta\) the bands come from the volcanoes of the zeros on the line, reflected. The prime side of \(D_X\) also contains \(E^*_{g_X}\) at \(\sigma<\frac12\), where the
prime sum is larger than \(\sqrt X\), so a bound for \(D_X\) from the positivity of \(\Lambda\) meets the pole barrier of the paragraph \emph{Positivity and the pole} below, in reflected form. Status: the identity is exact; the figures are numerical
(\texttt{euler\_mollifier/reflection\_asymmetry.py}).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Reflection_asymmetry.png}
\caption{The reflection asymmetry $D_X(s)=\log|Z_X(s)|-\log|Z_X(1-\bar s)|$, $X=10^3$, computed from the primes and $\chi$ only. (a) $\zeta$; circles: zeros. (b) The Davenport–Heilbronn function; star: its off-line zero. (c) The Beurling-type toy with positive prime measure and no functional equation; star: its zero $0.75+20i$. (d) Difference between the primes-only formula and the direct one, on $\sigma=0.7$.}\label{fig:reflect}\end{figure}

\textbf{The Davenport--Heilbronn control.} The analogue of Proposition 6.1 holds for \(f\) with \(\log f=\sum b(n)n^{-s}/\log n\), without a pole term. At height \(85.6993\) and \(x=2\cdot10^5\) the relative error
\[\Big|\exp\Big(\sum_{n\le x}\frac{b(n)}{n^s\log n}\Big)\Big/f(s)-1\Big|\] is \(0.075\) and \(0.200\) for \(\sigma=0.95\) and \(0.90\), to the right of \(\rho_f=0.8085+85.6993i\), and \(1.334\) and \(1.062\) for \(\sigma=0.75\) and \(0.70\), to its
left, with no decrease from \(x=10^4\). The equivalence of convergence with the absence of zeros to the right is a property of logarithmic Dirichlet series in general. What distinguishes \(\zeta\) is that its coefficients \(\Lambda(n)/\log n\) are
nonnegative and supported on prime powers; for \(f\), \(72\%\) of \(\sum_{n\le2\cdot10^5}|b(n)|/n\) lies on integers that are not prime powers \cite{C5}.

\textbf{The apparent abscissa.} The smoothed form measures, from the primes alone, the real parts of the zeros near a given height. Differentiating Proposition 6.1\('\) with \(g\) the normal density of mean \(\Lambda=\log X\) and variance
\(\sigma_g^2\) gives, for \(F=\zeta\) or \(F=f\) and coefficients \(c(n)=\Lambda(n)\) or \(b(n)\), \[R(s;\Lambda):=-\frac{F'}{F}(s)-\sum_n c(n)\,\psi_g(\log n)\,n^{-s}+\epsilon_F\,G(s-1)=\sum_\rho G(s-\rho)+(\text{trivial zeros}),\] with
\(\epsilon_\zeta=1\), \(\epsilon_f=0\) and \[G(w)=\frac{e^{-w\Lambda+w^2\sigma_g^2/2}}{w}.\] Each zero contributes \(|G(s-\rho)|\approx e^{-(\sigma-\beta)\Lambda}e^{-(t-\gamma)^2\sigma_g^2/2}/|s-\rho|\), so the growth rate of
\(\log|R(\sigma+it;\Lambda)|\) in \(\Lambda\) is \(-(\sigma-\beta)\) for the largest \(\beta\) among the zeros within about \(1/\sigma_g\) of the height \(t\), and \(\Theta(t)=\sigma+\frac{d}{d\Lambda}\log|R|\) is an apparent abscissa at height
\(t\). For \(\zeta\) the residual computed from the prime powers agrees with \(\sum_\rho G(s-\rho)\) over the zeros below \(2000\) to \(10^{-10}\). With \(\sigma=1\), \(\sigma_g=0.8\), \(4\le\Lambda\le11\), the coefficients up to \(7\cdot10^6\), and
the slope fitted to the root mean square of \(R\) over windows of length \(2\) in \(\Lambda\), the apparent abscissa of \(\zeta\) on \(10\le t\le120\) has median \(0.500\), with \(90\%\) of the values in \([0.47,0.54]\). For the Davenport--Heilbronn
function it has a plateau at \(0.806\) around \(t=85.7\), against \(\beta=0.8085\), and one at \(0.631\) around \(t=114.2\), against \(\beta=0.6508\) (Figure \ref{fig:apptheta}). Two zeros on the line closer than about \(1\) produce a beat whose
period in \(\Lambda\) exceeds the window, and the fit reads it as growth: such pairs give narrow false peaks, at \(t\approx40.6\) for \(f\), whose zeros \(40.163\) and \(40.683\) are \(0.52\) apart, and at \(t\approx88\) and \(95\) for \(\zeta\).
They are separated from off-line zeros by their width, and would be removed by a longer range of \(\Lambda\) or by demodulating at the frequency \(\gamma\) as for the prime signal in Section 3. The apparent abscissa is a local detector computed from
the primes, not a bound valid at all heights. Status: the identity is Proposition 6.1\('\); the computations are numerical (\texttt{anc/theta/}, Hurwitz zeta functions by Euler--Maclaurin in double precision).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Apparent_Theta.png}
\caption{The apparent abscissa from the smoothed product. (a) $\Theta(t)=\sigma+\frac{d}{d\Lambda}\log|R(\sigma+it;\Lambda)|$ for $\zeta$ and for the Davenport–Heilbronn function, $\sigma=1$, $\sigma_g=0.8$; stars: the off-line zeros of $f$ below height $120$. (b) $\log|R|$ against $\Lambda$ at $t=85.75$ for both functions and at $t=60$ for $f$, with the slopes $-(1-\frac12)$ and $-(1-0.8085)$.}\label{fig:apptheta}\end{figure}

\textbf{Resonance of prime polynomials.} Let \(R_N(s)=\sum_{n\le N}(\Lambda(n)-1)\,n^{-s}\). For \(s\ne1\) in the strip it differs from \(\sum_{n\le N}\Lambda(n)n^{-s}-N^{1-s}/(1-s)\) by \(\zeta(s)+O(N^{-\sigma})\), so it is the prime sum with the
wave of the pole removed, and by the explicit formula what remains is a superposition of waves \(N^{\rho-s}/(\rho-s)\), one for each zero, of the same form \(N^{\beta-\sigma}\cos((\gamma-t)\log N+\phi)\) as the wave \(N^{1-\sigma}\cos(t\log N+\phi)\)
of the pole. RH is equivalent to \(R_N(\frac12+i\gamma_0)=O(N^{\varepsilon})\) for every \(\varepsilon>0\) at a single real \(\gamma_0\). Under RH, \(\psi(x)-\lfloor x\rfloor=O(x^{1/2}\log^2x)\) and partial summation give
\(R_N(\frac12+i\gamma_0)=O((1+|\gamma_0|)\log^3N)\). Conversely, the bound makes the Dirichlet series \(\sum_n(\Lambda(n)-1)n^{-s}=-\frac{\zeta'}{\zeta}(s)-\zeta(s)\), in which the poles at \(s=1\) cancel, convergent for
\(\sigma>\frac12+\varepsilon\), so \(\zeta'/\zeta\) has no poles there. One frequency controls every height, but only in the limit: at finite \(N\) a zero at height \(\gamma\) is seen at \(\gamma_0\) with amplitude
\(N^{\beta-1/2}/|\rho-\frac12-i\gamma_0|\). The computation therefore measures the resonance exponent \[E_T(N)=\frac{\log\max_{10\le\gamma\le T}|R_N(\tfrac12+i\gamma)|}{\log N},\qquad T=100,\] with the pole wave removed up to a bounded term, and the
same quantity for \(L(s,\chi)\) mod \(5\) (coefficients \(\chi(n)\Lambda(n)\), no pole) and for the Davenport--Heilbronn function (coefficients \(c(n)\) of \(-f'/f\), obtained by Dirichlet inversion and checked against \(-f'/f\) at \(s=2\) to
\(10^{-9}\)). For \(\zeta\) and \(L(s,\chi)\) with \(N\le2\cdot10^7\) the maximum follows \(\log N\) (\(16.4\) at \(N=2\cdot10^7\), where \(\log N=16.8\)) and \(E_T(N)\) follows \(\log\log N/\log N\). For \(f\) with \(N\le4\cdot10^6\) the maximum
sits at \(\gamma=85.7\) from \(N\approx100\) on, and \(E_T(4\cdot10^6)=0.385\), against \(0.3085+\log(1/0.3085)/\log N=0.386\) predicted by the zero \(0.8085+85.699i\) (Figure \ref{fig:resonance}). A windowed version separates the waves one by one.
With a Hann window \(w\) of width \(6\) in \(u=\log n\), the height of the peak of \(|\sum_n a(n)n^{-1/2-i\gamma}w(\log n-u_0)|\) at an ordinate \(\gamma\), after the pole wave is removed, is \(3e^{(\beta-1/2)u_0}\) up to the leakage of neighbouring
zeros. For the \(21\) isolated zeros of \(\zeta\) and the \(19\) of \(L(s,\chi)\) below height \(100\) the fitted slopes are below \(0.003\) and \(0.01\) in absolute value; for \(f\) the peak at \(85.70\) grows by a factor \(8\) with slope \(0.303\),
against \(\beta-\frac12=0.3085\). As for the apparent abscissa, two zeros on the line closer than the resolution \(2\pi/6\) beat; the beat stays below twice the height of one zero, and the off-line peak exceeds that bound from the first window on.
The same zero is seen in the approximate functional equation. At \(x=y=\sqrt{5\gamma/2\pi}=8.26\) the halves \(\sum_{n\le x}a(n)n^{-\rho}\) and \(\chi_f(\rho)\sum_{n\le y}a(n)n^{\rho-1}\) have moduli \(0.343\) and \(0.276\), whereas on the critical
line the two halves always have equal moduli and only a phase has to match. The truncated sum alone already vanishes at \(0.724+85.704i\), and after \(n=1\) the largest cancelling terms are \(n=4\) and \(n=6\), where \(a(4)=-1\ne a(2)^2\) and
\(a(6)=1\ne a(2)a(3)\). If \(a\) is replaced by the completely multiplicative function with the same values at the primes, the truncated sum has no zeros off the line for \(80\le t\le91\), and its value at \(\rho\) rises from \(0.09\) to \(0.82\). At
\(\rho\) the two Euler products are nonzero, \(|L(\rho,\chi)|=|L(\rho,\bar\chi)|=0.702\), and in opposite phase; their truncations to the primes up to \(10^7\) reproduce them to \(2\cdot10^{-3}\). The zero of \(f\) is an interference of two Euler
products \cite{C5}, and in the truncated sum it is carried by the coefficients at which multiplicativity fails. What this leaves is the question whether a Dirichlet polynomial with multiplicative coefficients can resonate at one frequency with
amplitude \(N^{\beta-1/2}\), \(\beta>\frac12\); by the criterion above it is equivalent to RH, and it is not answered here. Status: the criterion is classical (von Koch, Landau \cite{In}); the computations are numerical (\texttt{anc/resonance/},
double precision for the sums, mpmath for the values of \(L\) and \(f\)).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Resonance_exponent.png}
\caption{Resonance of prime polynomials. (a) Height of the spectral peak at an ordinate against the centre of a Hann window of width $6$ in $\log n$, in units of the height of one zero on the line; dotted: slope $0.3085$. (b) The resonance exponent $E_T(N)$, $T=100$, for $\zeta$, $L(s,\chi)$ mod $5$ and the Davenport–Heilbronn function $f$, with the predictions $\log\log N/\log N$ and $0.3085+\log(1/0.3085)/\log N$. (c) Contributions of the terms of the approximate functional equation of $f$ at its zero $0.8085+85.699i$, projected on the direction of the first half.}\label{fig:resonance}\end{figure}

\textbf{The C-transform of the primes.} For coefficients \(a(n)\) let \(C_N(s;a)=\sum_{n\le N}a(n)n^{-s}-\epsilon_a\int_1^Nx^{-s}\,dx\), with \(\epsilon_a=1\) if \(\sum a(n)n^{-s}\) has a simple pole of residue \(1\) at \(s=1\) and \(\epsilon_a=0\)
otherwise. For \(a=1\) this is \(X_N(s)-(N^{1-s}-1)/(1-s)\), which tends to \(\zeta(s)+1/(1-s)\) for \(\sigma>0\), \(s\ne1\), with error \(\frac12N^{-s}+O(N^{-\sigma-1})\). For \(a=\Lambda\) the transform at \(s=0\) is the error term of the prime
number theorem, \(C_N(0;\Lambda)=\psi(N)-N+1\), and its abscissa of convergence is \(\Theta=\sup\beta\). Partial summation and \(\psi(x)-x=O(x^{\Theta+\varepsilon})\) give convergence to \(-\frac{\zeta'}{\zeta}(s)-\frac1{s-1}\) for \(\sigma>\Theta\);
convergence at a point with \(\sigma<\Theta\) would make this function analytic to the right of that point, which the zeros with \(\beta>\sigma\) forbid. RH is therefore the statement that the C-transform of the primes converges in
\(\sigma>\frac12\), as the transform of \(1\) converges in \(\sigma>0\). The same argument applies to the multiplicative transform \(\sum_{p\le N}-\log(1-p^{-s})-\int_2^N\frac{-\log(1-x^{-s})}{\log x}\,dx\), the transform of \(\log\zeta\).
Numerically, at \(t=85.7\) with \(N\le10^7\), the exponent of \(|C_N(s;a)-\lim_NC_N(s;a)|\) fitted on dyadic blocks from \(2^{12}\) is \(-\sigma\) to three decimals for \(a=1\) and within \(0.02\) of \(\frac12-\sigma\) for \(a=\Lambda\), for
\(0.55\le\sigma\le1.1\). For the coefficients \(c(n)\) of \(-f'/f\), with \(N\le4\cdot10^6\), it is \(0.8085-\sigma\) to three decimals (\(+0.209\) at \(\sigma=0.6\), \(+0.009\) at \(\sigma=0.8\), \(-0.092\) at \(\sigma=0.9\)), the wave of the zero
\(0.8085+85.699i\) (Figure \ref{fig:ctransform}). This is the measured exponent near one height, not the abscissa of \(\sum c(n)n^{-s}\) itself, which is at least \(1\) because \(f\) has zeros in \(\sigma>1\) \cite{DH}. The measurement does not
extend: all zeros below height \(3\cdot10^{12}\) are on the line \cite{PT}, so an off-line zero is seen at a fixed \(s_0=\frac12+i\gamma_0\) with amplitude \(N^{\beta-1/2}/|\rho-s_0|\) and \(|\rho-s_0|\ge3\cdot10^{12}-|\gamma_0|\), and its wave
exceeds the level \(\log N\) only for \(N\gtrsim10^{29}\) if \(\beta=0.99\), \(N\gtrsim10^{150}\) if \(\beta=0.6\) and \(N\gtrsim10^{1600}\) if \(\beta=0.51\). Status: the abscissa statement is classical; the computations are numerical
(\texttt{anc/ctransform/}).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{C_transform_abscissa.png}
\caption{The C-transform $C_N(s;a)$. (a) Distance to the limit at $t=85.7$ for $a=1$, $a=\Lambda$ and the coefficients $c(n)$ of $-f'/f$, at $\sigma=0.6$ and $0.9$. (b) Fitted exponent against $\sigma$, with the lines $-\sigma$, $\frac12-\sigma$ and $0.8085-\sigma$; the abscissae $\frac12$ and $0.8085$ are marked.}\label{fig:ctransform}\end{figure}

\textbf{A Beurling control.} The Davenport--Heilbronn function has the functional equation and no Euler product. The opposite control is a Beurling system of generalized primes, which has unique factorization and an Euler product but whose integers
are not \(\mathbb Z\). Diamond, Montgomery and Vorhauer \cite{DMV} constructed such systems with well-distributed integers whose zeta function has zeros as close to \(\sigma=1\) as the region of de la Vallée Poussin allows, so unique factorization and
a regular count of integers do not by themselves exclude zeros off the line. We built a simplified example with one prescribed zero. The prime-power density is \(1-2\operatorname{Re}x^{\rho-1}\) for \(x\ge20\), with \(\rho=0.75+20i\), so that
\(\psi_P(x)=x-2\operatorname{Re}(x^\rho/\rho)+\dots\), and the primes \(p_k\) are the points where the counting function \(\Pi(x)=\int f(u)\,du/\log u\) equals \(k-\frac12\). This gives \(663\,888\) generalized primes below \(10^7\) (against
\(664\,579\) primes), beginning \(1.739, 2.462, 3.546,\dots\). Their products, \(2\,269\,793\) of them below \(10^6\), are counted by \(N_P(x)=2.2715\,x-1.65\sqrt x+O(10^2)\) on \(10^3\le x\le10^6\), against \(\lfloor x\rfloor=x+O(1)\) for the
integers. All three diagnostics separate the system from the primes (Figure \ref{fig:beurling}). The error \(|\psi_P(x)-x|\) follows \(2x^{0.75}/|\rho|\); its fitted exponent on dyadic blocks up to \(10^7\) is \(0.61\), against \(0.50\) for the
primes. The exponent of the increments of the C-transform at \(t=20\) is \(0.75-\sigma\) to within \(0.005\) for \(0.55\le\sigma\le1\), so the abscissa is \(0.75\), while for the primes it stays negative for \(\sigma\ge0.55\) and lies within \(0.05\)
of \(\frac12-\sigma\). The prime sum \(R_N(\frac12+i\gamma_0)\) grows like \(N^{0.25}/0.25\) at \(\gamma_0=20\) and stays between \(1\) and \(10\) at \(\gamma_0=30\), as it does for the primes at both frequencies. Together with the
Davenport--Heilbronn function this gives a control for each half of the structure of \(\zeta\). A proof that uses only unique factorization and the density of the integers would apply to the Beurling system, and one that uses only the functional
equation would apply to \(f\). What \(\zeta\) has and neither control has is that the integers generated by the primes are exactly \(1,2,3,\dots\), equally spaced, which is the source of the functional equation through Poisson summation. Status:
numerical (\texttt{anc/beurling/}); the construction is a simplified form of \cite{DMV}, and no error bound is claimed for its zeta function beyond the measured exponents.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Beurling_control.png}
\caption{A Beurling system with a zero at $\rho=0.75+20i$, against the primes. (a) $|\psi(x)-x|$, with $\sqrt x$ and $2x^{0.75}/|\rho|$. (b) Exponent of the increments of the C-transform at $t=20$ on dyadic blocks up to $10^7$, with the lines $\frac12-\sigma$ and $0.75-\sigma$. (c) $|R_N(\frac12+i\gamma_0)|$ at $\gamma_0=20$ and $30$, with $N^{0.25}/0.25$.}\label{fig:beurling}\end{figure}

\textbf{Positivity and the pole.} For every \(x\), \(\sigma>0\) and real \(t\), the inequality of Mertens and de la Vallée Poussin \cite[\S 3.3]{T},
\[3\log|E_x(\sigma)|+4\log|E_x(\sigma+it)|+\log|E_x(\sigma+2it)|=\sum_{p\le x}\sum_k\frac{p^{-k\sigma}}k\big(3+4\cos\theta+\cos2\theta\big)\ge0,\] with \(\theta=kt\log p\), holds exactly. By Proposition 6.1 the corrected products satisfy the same
identity with the pole corrections subtracted. At \((\sigma,t)=(0.7,14.13)\) and \(x=2\cdot10^6\) the positive sum is \(70.77\), the pole correction \(-74.45\), and the total \(-3.69\), against the limit
\(3\log|\zeta(\sigma)|+4\log|\zeta(\sigma+it)|+\log|\zeta(\sigma+2it)|=-3.77\). Inside the strip the positive sum grows like \(3x^{1-\sigma}/((1-\sigma)\log x)\) and the correction from the real point \(\sigma\) cancels it. This cannot be avoided: a
nonnegative trigonometric polynomial \(\sum a_j\cos j\theta\) has \(a_0>0\), and the \(a_0\) term sits at \(t=0\), at the pole. Every positivity argument of this type pays a correction of size \(x^{1-\sigma}\), which is why such arguments give
zero-free regions only near \(\sigma=1\). The same happens for every kernel tested: with \(P(\theta)=3+4\cos\theta+\cos2\theta\) and the Fejér kernels of degree \(2\), \(4\), \(8\) and \(16\) (for which \(a_1/a_0=2n/(n+1)\) stays below \(2\)), the
combination \(\sum_ka_k\operatorname{Re}(-\zeta'/\zeta)(\sigma+ikt)\) at \(t=\gamma_1\) is positive for \(\sigma>1\) and already negative at \(\sigma=0.98\), and with the pole term removed it still tends to \(-\infty\) as \(\sigma\to\frac12\),
because of the zero \(\frac12+i\gamma_1\) on the line. Below \(\sigma=1\) the sum over prime powers diverges, and the positivity of its terms says nothing about the value of its continuation. Counting only the leading terms, a zero at \(\beta+it\)
lowers the left side by about \(4x^{\beta-\sigma}/((\beta-\sigma)\log x)\), while the margin left by the pole is about \(3x^{1-\sigma}/((1-\sigma)\log x)\). Optimizing over \(\sigma\), the inequality can exclude exactly the zeros with
\(\beta>1-0.427/\log x\), with the same constant for \(x\) from \(10^3\) to \(10^{100}\); with \(x\) a power of \(t\) this is the shape of the zero-free region of de la Vallée Poussin \cite[Ch. III]{T}.

Twisting by characters does not remove this term.

\textbf{Proposition 6.4.} Let \(F(\theta)=\sum_{|j|\le J}c_je^{ij\theta}\) be a nonnegative trigonometric polynomial, not identically zero, let \(\psi\) be a Dirichlet character mod \(q\), and put
\[\Phi_x(\sigma,t)=\sum_{|j|\le J}c_j\log E_x\big(\sigma+ijt,\psi^j\big),\qquad\log E_x(s,\psi)=\sum_{p\le x}\sum_{k\ge1}\frac{\psi(p)^kp^{-ks}}k.\] Then \(\operatorname{Re}\Phi_x(\sigma,t)\ge0\) for all \(x\), \(\sigma>0\) and \(t\), and its \(j=0\)
term is \(c_0\log E_x(\sigma,\psi^0)\) with \(c_0>0\) and \(\psi^0\) the principal character mod \(q\). For \(\sigma<1\) this term is \(c_0\,x^{1-\sigma}/((1-\sigma)\log x)\,(1+o(1))\).

\emph{Proof.} The prime power \(p^k\), \(p\nmid q\), contributes \(p^{-k\sigma}k^{-1}F\big(k(\arg\psi(p)-t\log p)\big)\ge0\). The constant coefficient \(c_0\) is the mean of \(F\), which is positive. The asymptotic is the prime number theorem in the
form \(\sum_{p\le x}p^{-\sigma}\sim x^{1-\sigma}/((1-\sigma)\log x)\). \(\square\)

The same argument applies to several characters at once, with \(F\) a nonnegative trigonometric polynomial on a torus. A twist rotates the phase of each prime by \(\arg\psi(p)\) but leaves the mean of \(F\) attached to the principal character, which
carries the pole. For a single nonprincipal character there is no pole: the uncorrected product \(E_x(s,\chi)\) for the character mod \(5\) of Section 2 approaches \(L(s,\chi)\) in the strip, with \(|E_x/L-1|=0.070\), \(0.025\), \(0.017\), \(0.009\),
\(0.003\) at \(s=0.75+85.7i\) for \(x=10^3,10^4,10^5,10^6,2\cdot10^6\), where the logarithmic series of \(f\) stays above \(1.3\). But no linear inequality with nonnegative coefficients can be built from it alone. The quadratic analogue, averaging
\(|\sum_p\chi(p)a_p|^2\) over a family of characters, is the large sieve, which is how the density estimates used in Theorem D are proved. \textbf{The Euler helix.} Proposition 6.1 has a geometric form. For \(s=\sigma+it\) with \(t\ne0\), not a zero,
and \(u=\log x\), put \[H_s(u)=u\Big(\sum_{n\le e^u}\frac{\Lambda(n)}{n^s\log n}+E_1\big((s-1)u\big)-\log\zeta(s)\Big),\] the corrected partial product without the term \(R_x\), minus its limit, multiplied by \(u\). Since
\(E_1(w)=e^{-w}w^{-1}\big(1+O(|w|^{-1})\big)\), Proposition 6.1 gives \[H_s(u)=\sum_\rho\frac{e^{(\rho-s)u}}{s-\rho}\Big(1+O\Big(\frac1{|s-\rho|\,u}\Big)\Big).\] Each zero contributes a vector of length \(e^{(\beta-\sigma)u}/|s-\rho|\) that turns
with angular velocity \(\gamma-t\). With \(u\) as a third coordinate this is a helix of constant radius if \(\beta=\sigma\), an expanding spiral if \(\beta>\sigma\) and a contracting one if \(\beta<\sigma\). On the critical line, in the frame that
turns with \(e^{itu}\), the pair \(\rho,\bar\rho\) with \(\rho=\frac12+i\gamma\) contributes \[-i\Big(\frac{e^{i\gamma u}}{t-\gamma}+\frac{e^{-i\gamma u}}{t+\gamma}\Big),\] two circles turning in opposite directions, that is, an ellipse with
semi-axes \(|t-\gamma|^{-1}\pm|t+\gamma|^{-1}\). The pairs of zeros on the line are ellipses, as for the prime signal of Section 3, now centred at the point \(s\).

\textbf{Remark 6.5} (energy of the Euler helix). Assume RH, and let \(s=\frac12+it\) with \(t\) not an ordinate. If the mean square of \(H_s\) is computed term by term, one obtains
\[\lim_{U\to\infty}\frac1U\int_0^U|H_s(u)|^2\,du=\sum_\gamma\frac{m_\gamma^2}{(t-\gamma)^2}\ \ge\ \sum_\gamma\frac{m_\gamma}{(t-\gamma)^2}=-\frac{d^2}{dt^2}\log\big|\xi\big(\tfrac12+it\big)\big|,\] where the sums run over the distinct ordinates and
\(m_\gamma\) is the multiplicity. The first equality is Parseval's identity for the almost periodic sum above; the second follows from the Hadamard product, in which each zero contributes \(m_\gamma\log|t-\gamma|\) to \(\log|\xi(\frac12+it)|\).
Equality holds if and only if the zeros are simple, as in Theorem B. If a zero has \(\beta>\frac12\), its spiral grows like \(e^{(\beta-\frac12)u}\) and the mean square is infinite. We do not justify the interchange of the sum over the zeros with the
mean; the computation below supports it.

At \(t=20\), \(H_s\) computed from the prime powers up to \(10^8\) agrees with the sum over the \(682\) zeros with \(|\gamma|<600\) to a root mean square of \(0.056\) on \(8<u<18.4\) when both are sampled at the points of a grid of step \(0.005\),
against a root mean square of \(1.02\) for \(H_s\) itself; the discrepancy is a sampling effect (Remark 6.6). The running mean of \(|H_s|^2\) is \(1.045\) at \(u=18.4\). The sum over the zeros is \(1.074\), or \(1.077\) with the tail estimate for
\(|\gamma|>600\), and \(-(\log|\xi|)''(20)=1.077\) computed directly from \(\xi\). At \(\sigma=0.3\) and \(0.7\), \(|H_s|\) grows and decays like \(e^{\pm0.2u}\) (Figure \ref{fig:eulerhelix}). Seen from \(\sigma=0.3\) every zero lies to the right and
produces an expanding spiral, as an off-line zero would on the critical line. The construction is the explicit formula and Parseval's identity in product form. It shows the Euler product inside the strip as a superposition of circles, one per zero,
but it does not exclude spirals.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Euler_helix.png}
\caption{The Euler helix (Remark 6.5). (a) $H_s(u)$ at $s=\frac12+20i$ from the prime powers up to $10^8$ (solid) and from the $682$ zeros with $|\gamma|<600$ (dashed), both smoothed in $u$. (b) In the frame turning with $e^{itu}$, the curve $e^{itu}H_s(u)$ for $12<u<18.4$ and the ellipses of the pairs $\pm21.02$, $\pm14.13$, $\pm25.01$. (c) $|H_s(u)|$ at $t=20$ for $\sigma=0.3$, $0.5$, $0.7$. (d) Running mean of $|H_s|^2$ at $s=\frac12+20i$ against $\sum_\rho|s-\rho|^{-2}=-(\log|\xi|)''(20)$.}\label{fig:eulerhelix}\end{figure}

\textbf{Remark 6.6} (rigidity of the Euler helix). Proposition 6.1 is an identity, so the agreement between primes and zeros in Remark 6.5 is limited by the computation and not by the primes. \(H_s\) is a step function in \(u\), and the zeros with
\(|\gamma|>600\), which are not in the sum, contribute oscillations of every frequency; sampled at isolated points they alias onto the grid and produce the root mean square \(0.056\). We therefore average \(H_s\) exactly over bins of width
\(h=5\cdot10^{-4}\), using for the pole term and for each zero the primitive \[\int u\,E_1(cu)\,du=\frac{u^2}2E_1(cu)-\frac{e^{-cu}}2\Big(\frac uc+\frac1{c^2}\Big),\] and convolve with a Gaussian of width \(0.02\) in \(u\), which removes the
contribution of the zeros with \(|\gamma\mp t|>300\). For \(45\) heights \(16.5\le t\le117.7\) and the prime powers up to \(10^8\), the smoothed \(H_s\) then agrees with the smoothed sum over the zeros to a relative root mean square between
\(2\cdot10^{-7}\) and \(8\cdot10^{-6}\) (median \(2.3\cdot10^{-6}\)), with no growth on \(10\le u\le18.3\) (Figure \ref{fig:rigidity}a). The remaining error is numerical.

Replace a zero \(\rho=\frac12+i\gamma\) and its conjugate by the pairs \(\frac12\pm\delta+i\gamma\) and \(\frac12\pm\delta-i\gamma\), each of multiplicity \(\frac12\), which respects the functional equation. The first-order terms in \(\delta\)
cancel, and the sum over the zeros changes by \[\frac{\delta^2}2\,\partial_\beta^2\big[uE_1((s-\rho)u)+uE_1((s-\bar\rho)u)\big]+O(\delta^4),\qquad \partial_\beta^2\,uE_1((s-\rho)u)=u^3E_1''((s-\rho)u).\] A symmetric pair is therefore seen by the
helix only at second order. To measure it we fit the residual \(H_s-\sum_\rho\) by least squares on the second derivatives in \(\beta\) of the three zeros nearest to \(t\), together with their first derivatives in \(\gamma\), after the same
smoothing; the coefficient of the second derivative estimates \(\delta^2/2\). On the actual data these coefficients are noise, and twice their standard deviation over the \(45\) heights defines a threshold \(\delta_{\min}\). With the primes up to
\(x\) we obtain \[\delta_{\min}=1.3\cdot10^{-4},\ 0.9\cdot10^{-4},\ 0.5\cdot10^{-4},\ 0.6\cdot10^{-4},\ 0.4\cdot10^{-4}\qquad\text{for }\log x=10,\ 12,\ 14,\ 16,\ 18.3,\] a decrease close to \((\log x)^{-1.9}\) (Figure \ref{fig:rigidity}b). When the
zero at \(21.022\) is split by \(\delta=0.003\), \(0.01\), \(0.03\) in synthetic data that keep the true residual, the fit returns \(0.0030\), \(0.0100\) and \(0.0291\) for every \(x\) between \(e^{10}\) and \(10^8\); the last value is low by the
term of order \(\delta^4\) (Figure \ref{fig:rigidity}c). Without smoothing, a direct comparison of root mean squares could not separate the split zeros from the true ones below \(\delta\approx0.03\). That threshold came from the sampling and not from
the second-order nature of the effect.

The Euler product with primes up to \(10^8\) thus fixes the real parts of the zeros near a given height to within a few units of \(10^{-5}\), and this precision improves as \(x\) grows. The computation does not approach RH, for three reasons. (i) A
measurement bounds \(|\beta-\frac12|\) but never gives \(\beta=\frac12\). Symmetry closes this gap locally: if a disc centred on the critical line contains exactly one zero counted with multiplicity, then \(\rho\) and \(1-\bar\rho\) both lie in it,
so \(\rho=1-\bar\rho\) and \(\beta=\frac12\). This is the logic of Turing's method (Section 2). With interval arithmetic and rigorous bounds for the zeros outside the model, the computation would verify from the primes alone that the zeros near
height \(t\) lie on the line. (ii) This verification is local: the number of primes needed grows with \(t\), and no finite computation covers all heights. (iii) The fit compares the helix with a list of known zeros. A zero outside the list appears
only as a residual, and excluding it requires control of all zeros at once, which is RH itself or a density estimate. The smoothed \(H_s\) is Weil's explicit formula evaluated on Gaussian test functions; using it to locate zeros is standard in
numerical work, and RH is equivalent to the positivity of Weil's functional on all test functions (Section 5), which no finite family reaches. Status: numerical.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Euler_helix_rigidity.png}
\caption{Rigidity of the Euler helix (Remark 6.6), with the prime powers up to $x\le10^8$. (a) Relative root mean square of the difference between the smoothed $H_s$ computed from the primes and from the zeros, at $45$ heights $16.5\le t\le117.7$ (grey) and their median (black). (b) Threshold $\delta_{\min}$ of the second-order detector for symmetric pairs $\frac12\pm\delta$ (squares), with a fitted power law, and the threshold of a direct root-mean-square comparison when every zero is split, at $t=21.1$ (circles). (c) The zero at $\gamma=21.022$ split by $\delta=0.003$, $0.01$, $0.03$ in synthetic data, and the values of $\delta$ recovered by the detector.}\label{fig:rigidity}\end{figure}

\textbf{Remark 6.7} (amplification and parity). For curves over finite fields the analogue of RH is proved by amplification. If \(C\) has genus \(g\) over \(\mathbb F_q\), then \(N_k-q^k-1=-\sum_{i\le2g}\alpha_i^k\), and a bound
\(|N_k-q^k-1|\le Cq^{k/2}\) valid for all \(k\) forces \(|\alpha_i|=\sqrt q\), because a root with \(|\alpha|>\sqrt q\) produces a deviation that grows geometrically in \(k\). Figure \ref{fig:amplification}a shows this for \(q=101\): the numerator
\(1-20T+101T^2\) of an elliptic curve stays within the Weil bound, while \(1-25T+101T^2\), whose counts \(N_k\) and numbers of closed points are nonnegative integers but which is not the numerator of a curve, leaves it by a factor \(4.5\cdot10^5\) at
\(k=20\). Stepanov's method \cite{St,Bo73} proves the upper bound \(N_k\le q^k+O(q^{k/2})\) with an auxiliary polynomial; the lower bound needs an auxiliary family. In the example the upper bound holds for every \(k\) and the analogue of RH fails:
the large root is real, the analogue of a real zero. Deligne \cite{De} extended the amplification to all varieties through tensor powers.

Over \(\mathbb Q\) the powers \(\alpha^k\) become \(x^\rho\), and \(N_k-q^k-1\) becomes \(x-\psi(x)\). Here one side suffices. If \(\psi(x)\le x+Cx^\theta\) for all large \(x\), the Mellin transform of the nonnegative function \(x+Cx^\theta-\psi(x)\)
is \(C/(s-\theta)+1/(s-1)+\zeta'(s)/(s\zeta(s))\) up to an entire function, which is regular on the real axis for \(s>\theta\) since \(\zeta\) has no zeros in \((0,1)\). By Landau's theorem on transforms of nonnegative functions its abscissa of
convergence is at most \(\theta\), and \(\zeta\) has no zeros with \(\beta>\theta\) \cite[Ch. V]{In}. RH is therefore equivalent to an upper bound for the primes, \(\psi(x)\le x+O(x^{1/2}\log^2x)\), which is the form the amplification would take over
\(\mathbb Q\).

Upper bounds for primes are what sieves provide, and Selberg's \(\Lambda^2\) sieve is a positivity method: it minimizes the quadratic form \(\sum_n\big(\sum_{d\mid n,\,d\le R}\lambda_d\big)^2\) with \(\lambda_1=1\), as Stepanov's method minimizes the
size of an auxiliary polynomial. On the intervals \((10^8,10^8+y]\), with \(R=\sqrt y\) and the optimal weights, the bound exceeds the number of primes by the factors \(3.07\), \(2.61\), \(2.24\) for \(y=10^4\), \(10^5\), \(10^6\) (Figure
\ref{fig:amplification}b). Splitting the sum according to Liouville's function gives \(859+832\), \(7159+6966\) and \(62341+59012\) for \(\lambda(n)=-1\) and \(\lambda(n)=+1\). The sieve data \(\#\{n\equiv0\bmod d:\lambda(n)=\pm1\}\) agree within the
statistical fluctuation for every \(d\le R\), so the sieve cannot distinguish the half that contains the primes from the half that contains none. A factor close to \(2\) is the parity barrier \cite{FI10}; the remaining factor \(1.15\) at \(y=10^6\) is
the ratio \(\log x/\log y\) of the level of distribution, and \(2y/\log y\) is the Brun--Titchmarsh bound \cite{MoV}.

The barrier is not a numerical gap. With no zeros at all, the estimate \(\psi(x+y)-\psi(x)\approx y\) is correct to \(0.1\%\), \(0.3\%\) and \(1.5\%\) for the three intervals, and the \(341\) zeros below \(600\) do not change this materially (Figure
\ref{fig:amplification}c). What is missing is an inequality. The information that separates the primes from the products of two primes in the sifted set is the single sum \(\sum\lambda(n)\) over the sifted \(n\), and bounding it is the cancellation
of Liouville's function in short intervals. Matomäki and Radziwiłł \cite{MR} proved this cancellation for almost all intervals using factorizations \(n=pm\), that is, bilinear information of type II, the same kind of input that gave primes of the
forms \(x^2+y^4\) and \(x^3+2y^3\) \cite{FI98,HB}. The cross term \(C_2(n,s)=2\operatorname{Re}\big(X_{n-1}(s)\overline{n^{-s}}\big)\) is bilinear in the additive sense: its coefficients are all \(1\) and it does not split \(n\) into factors, so its
arithmetic content comes only through the zeros. It does not supply the type II input. Status: the reductions are classical; the computations are ours.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Amplification_parity.png}
\caption{Amplification and parity (Remark 6.7). (a) Normalized deviation $|N_k-q^k-1|/(2q^{k/2})$ for $q=101$ and the numerators $1-20T+101T^2$ (an elliptic curve) and $1-25T+101T^2$ (not a curve). (b) Selberg's $\Lambda^2$ upper bound for the primes in $(10^8,10^8+y]$ with $R=\sqrt y$, split according to $\lambda(n)=-1$ and $\lambda(n)=+1$, relative to the number of primes. (c) Error of the explicit formula for $\psi(x+y)-\psi(x)$ at $x=10^8$ when the zeros with $|\gamma|\le T$ are used; dotted lines mark $y$, the size of the parity gap in this normalization.}\label{fig:amplification}\end{figure}

\textbf{Remark 6.8} (heat flow and the Laguerre hierarchy). The properties of the cross-energy that could force the zeros onto the line can be tested on the heat-flow deformation
\[H_t(z)=\int_{-\infty}^{\infty}e^{tu^2}\Phi(u)\cos(zu)\,du,\qquad H_0(z)=\xi(\tfrac12+iz).\] There is a constant \(\Lambda\), the de Bruijn--Newman constant, such that \(H_t\) has only real zeros if and only if \(t\ge\Lambda\) \cite{Ne}. Rodgers and
Tao proved \(\Lambda\ge0\) \cite{RT}, the Polymath project \(\Lambda\le0.22\) \cite{Pm}, and RH is the statement \(\Lambda\le0\). Hence \(H_t\) has non-real zeros for every \(t<0\), and a property that implies RH must hold at \(t=0\) and fail for every
\(t<0\). We computed \(H_t\) and its derivatives exactly by the trapezoidal rule (step \(\frac1{150}\), \(60\) digits) on \(2<x<58\). All \(12\) zeros there are real for \(t\ge-0.45\). The first collision is that of the closest pair, \(48.005\) and
\(49.774\), at \(t_c=-0.469477\) and \(x=49.67\); for smaller \(t\) the number of real zeros falls to \(10\), \(7\) and \(5\) at \(t=-0.5\), \(-1\), \(-1.5\) (Figure \ref{fig:heat}a).

Three properties were compared. (i) The first Laguerre expression \(L_1=H_t'^2-H_tH_t''\), which on the critical line is \(\xi^2\) times the mean energy of the Euler helix (Remark 6.5), is positive for \(t>t_c\) and changes sign at the collision
point linearly in \(t-t_c\) (Figure \ref{fig:heat}b). (ii) The energy slope of Theorems C and D, in the form \(\partial_y|H_t(x+iy)|^2\ge0\) for \(y>0\), fails exactly where non-real zeros exist. (iii) The Jensen polynomials \(J^{d,0}\) of \(H_t\)
with \(d\le120\) remain hyperbolic at \(t=-0.6\), \(-1\) and \(-1.5\), although \(H_t\) has non-real zeros at height about \(50\). The local energy properties detect the collision exactly, and the low-degree global ones do not see it. Inside any
finite window \(\xi\) has a margin, here \(|t_c|=0.47\). Since \(\Lambda\ge0\), for every \(t<0\) some pair collides at a greater height, so collisions occur arbitrarily close to \(t=0\), and no finite computation can decide the question.

The first Laguerre expression alone is not sufficient. The generating identity \(|f(x+iy)|^2=\sum_{n\ge0}L_n(f)(x)\,y^{2n}\) with \(L_n(f)=\sum_{k=0}^{2n}(-1)^{k+n}f^{(k)}f^{(2n-k)}/(k!\,(2n-k)!)\) shows that \(f\) has only real zeros if and only if
\(L_n(f)\ge0\) for all \(n\) and \(x\) \cite{CV}. A pair \(x_0\pm iy_0\) contributes \(-2/y_0^2\) to \(-(\log|f|)''\) at \(x_0\), while real zeros with mean spacing \(\Delta\) contribute about \(\pi^2/\Delta^2\), so pairs with
\(y_0>(\sqrt2/\pi)\Delta\) pass the test \(L_1\ge0\). For \(\zeta\) this would apply to off-line zeros above height about \(2000\), where \(\Delta<1\). On the deformation, the non-real zeros \(47.07+4.10i\) and \(55.66+5.01i\) at \(t=-4\) are first
detected by \(L_2\), and \(49.89+6.53i\) at \(t=-6\) by \(L_3\); all others are detected by \(L_1\) (Figure \ref{fig:heat}c).

On the side of the primes the hierarchy is a hierarchy of moments of the Euler helix. If all zeros are on the line, then \(L_n/\xi^2=e_n(w)\), the elementary symmetric function of the numbers \(w=(t\mp\gamma)^{-2}\), by the Hadamard product. If
moreover the ordinates are linearly independent over \(\mathbb Q\), the moments \(M_{2m}\) of \(|H_s|\) over \(u\) determine the power sums of \(w\), and \(L_n/\xi^2\) is a polynomial in \(M_2,\dots,M_{2n}\). In particular
\[\frac{L_1}{\xi^2}=M_2,\qquad\frac{L_2}{\xi^2}=\frac12\big(M_4-M_2^2\big)=\frac12\operatorname{Var}|H_s|^2.\] At \(s=\frac12+20i\) the exact value \(L_2/\xi^2=0.12026\) agrees with \(e_2(w)=0.12025\) from the zeros and with
\(\frac12(M_4-M_2^2)=0.115\) to \(0.120\) computed from the prime powers up to \(10^8\) on windows \([u_0,18.4]\), \(8\le u_0\le12\). These moments are automatically nonnegative: the helix of a function with all zeros on the line is a sum of circles,
and a variance is not negative. An off-line zero does not make \(L_2\) negative on the helix side; it turns a circle into a growing spiral and makes the moments infinite. In the language of the primes the whole Laguerre hierarchy therefore reduces to
the finiteness of the energy of the Euler helix, which is Remark 6.5 and Theorem B, and the higher orders add no constraint. Status: the identities are classical or follow from the Hadamard product (the moment identity uses linear independence); the
computations are numerical.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Heat_flow_Laguerre.png}
\caption{Heat flow and the Laguerre hierarchy (Remark 6.8). (a) Real zeros of $H_t$ in $10<x<60$ for $-2\le t\le0.2$; the star marks the first collision, at $t_c=-0.4695$. (b) $L_1=H_t'^2-H_tH_t''$ at $x=49.67$ for $|t-t_c|\le0.004$, normalized. (c) Non-real zeros $z_0$ of $H_t$ in the upper half plane for $t=-1.5$, $-2.5$, $-4$, $-6$, coloured by the lowest $n$ for which $L_n<0$ near $\operatorname{Re}z_0$.}\label{fig:heat}\end{figure}

\textbf{Remark 6.9} (holomorphic and non-holomorphic sums; the damped energy). Proposition 2.2 can be written as \[n^*(\rho)=\frac1{2\operatorname{Re}\frac1{1-\rho}}+\frac\beta6+\frac{c(\beta)}{\gamma^2}+O(\gamma^{-4}),\] since
\(A(\rho)=|1-\rho|^2/(2(1-\beta))\) and \(\operatorname{Re}\frac1{1-\rho}=(1-\beta)/|1-\rho|^2\). The crossing is a non-holomorphic function of \(\rho\), which is why it sees \(\beta\). The same holds for sums over the zeros. Summing over the zeros
in symmetric order, \[\sum_\rho\frac1{\rho(1-\rho)}=2\sum_\rho\frac1\rho=2+\gamma_0-\log4\pi=0.0461914\ldots,\] by the Hadamard product, unconditionally, while for a pair \(\rho=\beta+i\gamma\), \(1-\bar\rho\),
\[\Big(\frac1{|\rho|^2}+\frac1{|1-\rho|^2}\Big)-\Big(\frac2{|\rho|^2}\beta+\frac2{|1-\rho|^2}(1-\beta)\Big)=\frac{(2\beta-1)^2}{|\rho|^2|1-\rho|^2}\ge0.\] Hence \(\sum_\rho|\rho|^{-2}\ge2+\gamma_0-\log4\pi\), with equality if and only if RH holds.
With the \(341\) zeros below \(600\) and the density estimate for the rest, \(\sum_\rho|\rho|^{-2}=0.0461947\), the difference being the accuracy of the tail estimate. An off-line pair at height \(T\) changes this sum by about \(2(2\beta-1)^2/T^4\),
while it moves the crossing points by \((2\beta-1)^2T^2/(2\beta(1-\beta))\): \(2\cdot10^{-6}\) against \(17\) for \(\beta=0.6\) at \(T=14\), and \(8\cdot10^{-54}\) against \(8\cdot10^{18}\) for \(\beta=0.501\) at \(T=10^{12}\).

This is a general dichotomy. Holomorphic sums \(\sum_\rho h(\rho)\) are given by the explicit formula as linear expressions in the primes; they are finite and computable, but they do not see \(\beta\). Non-holomorphic sums such as
\(\sum_\rho|\rho|^{-2}\) or the crossing points see \(\beta\), and from the primes they are reached only through quadratic quantities, the energies of Theorem B and Remark 6.5, which are infinite exactly when a zero leaves the line. In the coordinate
\(w=1-1/\rho\) of Li's criterion \cite{Li}, RH says \(|w_\rho|=1\) for every zero. The functional equation acts by \(w\mapsto1/w\), which is holomorphic, while the reflection in the critical line acts by \(w\mapsto1/\bar w\); the distance of a zero
from the line is the distance of \(|w|\) from \(1\), and any quantity that measures it must contain \(w\bar w\). The functional equation provides the inversion, and RH concerns the radius.

The damped energy interpolates between the two. Let \(S(u)=e^{-u/2}(\psi(e^u)-e^u)\) and \(E(\varepsilon)=\int_2^\infty e^{-\varepsilon u}S(u)^2\,du\). By the explicit formula,
\(S(u)=-\sum_\rho e^{(\rho-\frac12)u}/\rho-e^{-u/2}\log2\pi+O(e^{-5u/2})\), so \(E(\varepsilon)\) is a double sum over the zeros with denominators \(\varepsilon+1-\rho-\bar\rho'\). An off-line zero gives a pole at \(\varepsilon=2\beta-1\), at a
position that does not depend on its height, and since the integrand is nonnegative, Landau's theorem places the first singularity of \(E\) on the real axis, at \(2\sup\beta-1\). RH holds if and only if \(E(\varepsilon)<\infty\) for every
\(\varepsilon>0\). With the prime powers up to \(10^8\), \(E(\varepsilon)\) agrees with the double sum over the \(682\) zeros with \(|\gamma|<600\), the constant term and the diagonal contribution of the higher zeros to within \(0.3\) to \(0.6\%\)
for \(0\le\varepsilon\le1\) (Figure \ref{fig:damped}a).

The price is the size of the primes needed. We added to the zeros a pair \(\frac12\pm\delta+iT\) (with conjugates) and compared the mean energy on \([2,U]\) with that of the same pair placed on the line. The difference reaches \(10\%\) at \(U=13\),
\(39\) and \(115\) for \(T=27.5\) and \(\delta=0.1\), \(0.03\), \(0.01\); at \(U=25.5\), \(81\) and \(240\) for \(T=100.3\); and at \(U=43.5\) and \(145\) for \(T=500.7\) and \(\delta=0.1\), \(0.03\) (Figure \ref{fig:damped}b,c). This follows
\(x^*=e^{U^*}\approx(cT^2)^{1/(2\delta)}\), roughly \(T^{1/\delta}\): an energy detects an off-line zero at any height, but only with the primes up to about \(T^{1/\delta}\). Since RH is verified up to \(T=3\cdot10^{12}\) \cite{PT}, detecting there a
zero with \(\delta=0.01\) would need \(x\) of order \(10^{1250}\). That an off-line zero influences \(\psi(x)\) only for \(x\) beyond a power \(1/\delta\) of its height is the classical heuristic; here it is measured on the energy. Status: the
inequality and the location of the singularity are proved; the computations are numerical.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Damped_energy.png}
\caption{The damped energy (Remark 6.9). (a) $\varepsilon E(\varepsilon)$ on $2\le u\le\log10^8$ from the prime powers (solid) and from the zeros with the constant term and the tail (dashed); the dotted line is $2+\gamma_0-\log4\pi$, the limit as $\varepsilon\to0$ when the range of $u$ is infinite. (b) Mean energy on $[2,U]$ with a pair at height $100.3$ on the line (black) and at $\beta=\frac12+\delta$. (c) The size $x^*=e^{U^*}$ of the primes at which the mean energy exceeds its value under RH by $10\%$, against $1/\delta$.}\label{fig:damped}\end{figure}

\textbf{Remark 6.10} (the sieved wave is the Euler helix). The wave \(W(n,s)=2X_{n-1}(s)\overline{n^{-s}}\) of Section 2 and the Euler helix of Remark 6.5 are one object. Remove from the partial sums the multiples of the primes \(p\le y\). By
multiplicativity, \[X^{(y)}_{n-1}(s)=\sum_{\substack{k<n\\(k,P(y))=1}}k^{-s}=\sum_{d\mid P(y)}\mu(d)\,d^{-s}X_{\lceil n/d\rceil-1}(s),\qquad P(y)=\prod_{p\le y}p,\] an identity that has no analogue for the Davenport--Heilbronn function. By (2.1)
applied to each term, the sieved wave \(W_y=2X^{(y)}_{n-1}\overline{n^{-s}}\) has the centre \(2c_yn^{1-2\sigma}/(1-s)\) with \(c_y=\prod_{p\le y}(1-\frac1p)\), a rotating term of amplitude \(2\zeta_y(s)n^{-\sigma}\) with
\[\zeta_y(s)=\zeta(s)\prod_{p\le y}\big(1-p^{-s}\big),\] and a correction of order \(n^{-2\sigma}\), periodic modulo \(P(y)\). At \(s=\frac12+20i\) the radius of \(W_y\) near \(n=10^5\) gives \(1.155\), \(1.924\), \(1.352\) for \(y=1,3,7\), against
\(|\zeta_y(s)|=1.148\), \(1.914\), \(1.345\) (Figure \ref{fig:sieved}a). A finite Euler product does not remove zeros: at \(\rho_1\) the sieved waves collapse like \(n^{-1}\) for every \(y\) (Figure \ref{fig:sieved}b). Removing the pole correction
from the free amplitude leaves the helix: by Proposition 6.1, \[A^*_y(s):=\zeta_y(s)\,e^{-E_1((s-1)\log y)}=\exp\Big(-\frac{H_s(\log y)}{\log y}-R_y(s)\Big),\] where \(R_y\) collects the prime powers \(p^k>y\) with \(p\le y\). With the primes up to
\(10^6\) the two sides agree to about \(1\%\), the accuracy of the grid on which \(H_s\) was stored. At \(t=20\), \(|A^*_y-1|\) is \(0.035\) and \(0.005\) for \(y=10^3\) and \(10^6\) at \(\sigma=0.7\), decreases like \(1/\log y\) at
\(\sigma=\frac12\), and grows at \(\sigma=0.3\), where every zero produces an expanding spiral (Figure \ref{fig:sieved}c). Hence RH holds if and only if \(A^*_y(s)\to1\) for every \(s\) with \(\sigma>\frac12\), which is the statement on corrected
partial products of this section. Sieving the wave by the Euler product turns its free amplitude into the Euler helix and adds no new information; the obstruction is again the pole correction, which has to be removed by hand. Status: the identities
are proved; the computations are numerical.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Sieved_wave.png}
\caption{The sieved wave (Remark 6.10). (a) $W_y$ at $s=\frac12+20i$ with no sieve and with the primes $\le3$ and $\le7$ removed; crosses: the centres $2c_y/(1-s)$. (b) Distance of $W_y$ to its centre (maximum over blocks of $210$ consecutive $n$) at $\rho_1$ (solid) and at $\frac12+20i$ (dotted). (c) $|A^*_y(s)-1|=|e^{-H_s(\log y)/\log y}-1|$ at $t=20$ for $\sigma=0.3$, $0.5$, $0.7$, from the prime powers up to $10^8$.}\label{fig:sieved}\end{figure}

\textbf{Remark 6.10\('\)} (the cross-energy of the prime zeta function). The construction of Theorem A can be carried out on the primes alone. Put \(P_x(s)=\sum_{p\le x}p^{-s}\) and, for a prime \(p\),
\[C_2^P(p,s)=|P_p(s)|^2-|P_{p-1}(s)|^2-p^{-2\sigma}=2p^{-\sigma}\operatorname{Re}\big(p^{it}P_{p-1}(s)\big).\] For \(0<\sigma<1\) and \(s\) not a zero, the explicit formula for \(\pi(x)\) gives
\(P_x(s)=P(s)+\operatorname{Li}(x^{1-s})-\sum_\rho\operatorname{Li}(x^{\rho-s})+O(x^{\frac12-\sigma}/\log x)\), where \(P(s)=\sum_k\mu(k)k^{-1}\log\zeta(ks)\) is the continuation of the prime zeta function and the error collects the prime squares.
Since \(\operatorname{Li}(x^w)=x^w/(w\log x)\,(1+O(1/|w|\log x))\),
\[C_2^P(x,s)=\frac{2(1-\sigma)\,x^{1-2\sigma}}{|1-s|^2\log x}+2x^{-\sigma}\operatorname{Re}\big(x^{it}P(s)\big)-\frac{2}{\log x}\operatorname{Re}\sum_\rho\frac{x^{\rho-2\sigma}}{\rho-s}+O\Big(\frac{x^{1-2\sigma}}{|1-s|^3\log^2x}+\frac{x^{\frac12-2\sigma}}{\log x}\Big),\]
the analogue of Theorem A: a pole term, a wave term carrying \(P(s)\) in place of \(\zeta(s)\), and a term from the zeros which, up to the factor \(x^{\frac12-2\sigma}/\log x\), is the Euler helix of Remark 6.5 with amplitudes \(1/(\rho-s)\). By the
prime number theorem the sum over the zeros is \(o(x^{1-2\sigma})\), so \(\log x\cdot C_2^P(x,s)\) tends to \(1/(\frac14+t^2)\), \(0\) or \(+\infty\) according as \(\sigma=\frac12\), \(\sigma>\frac12\) or \(\sigma<\frac12\): the trichotomy of Theorem
A holds on the primes with the normalization \(\log x\), the density of the primes. The roles of the zeros are reversed. At a zero of \(\zeta\) the wave term of \(C_2\) vanishes and the pole term appears alone, whereas \(P\) has a logarithmic
singularity at \(\rho\), so near a zero the wave term of \(C_2^P\) is largest. With the primes up to \(2\cdot10^7\), the mean of \((\frac14+t^2)\log p\,C_2^P(p,\frac12+it)\) over \(\log p\in[13.8,16.8]\) is \(0.856\), \(0.825\) and \(1.104\) for
\(t=5\), \(10\) and \(20\), and \(1.101\), with much larger oscillations, at the ordinate \(t=14.1347\) (Figure \ref{fig:c2prime}a). The wave term dominates the pole term until \(x\) is of the order of \((t^2|P(s)|\log x)^2\), about \(10^8\) for
\(t=20\), which explains the slow convergence (Figure \ref{fig:c2prime}b). Off-line zeros contribute \(x^{\beta-1}/\log x\) at \(\sigma=\frac12\), which tends to \(0\), so the pointwise limit does not see them; the energy of the zero term is that of
the Euler helix, and Remark 6.5 and Theorem B apply unchanged. Status: the decomposition is the explicit formula and the limit follows from the prime number theorem; the numbers are from \texttt{anc/c2\_primezeta/c2\_primezeta.py}.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{C2_primezeta.png}
\caption{The cross-energy of the prime zeta function (Remark 6.10$'$), primes up to $2\cdot10^7$. (a) Running mean, over windows of length $3$ in $u=\log p$, of $(\frac14+t^2)\log p\,C_2^P(p,\frac12+it)$ for $t=5$, $10$, $20$ and at the ordinate $t=14.1347$; the limit is $1$. (b) $|\log p\,C_2^P(p,\sigma+20i)|$ for $\sigma=0.4$, $0.5$, $0.6$ (solid) and the pole term $2(1-\sigma)p^{1-2\sigma}/|1-s|^2$ (dashed), still below the wave term in this range.}\label{fig:c2prime}\end{figure}

\textbf{Remark 6.10\(''\)} (zeros of \(\log\zeta\), of \(\zeta'\) and of the prime zeta function). The Euler product has no zeros, and the zeros of \(\zeta\) are singularities of its logarithm. The zeros of \(\log\zeta\) are the \(1\)-points of
\(\zeta\), the solutions of \(\zeta(s)=1\); those of \((\log\zeta)'=\zeta'/\zeta\) are the zeros of \(\zeta'\), which by Speiser's theorem \cite{Sp} lie in \(\sigma<\frac12\) only if RH fails, and whose distance to the line is \(\log\log T/\log T\) on
average \cite{LM}. Their numbers satisfy \(N_1(T)=N(T)-\frac T{2\pi}\log2+O(\log T)\) and \(N'(T)=\frac T{2\pi}\log\frac T{4\pi e}+O(\log T)\) \cite{GS,Bt}, so there are as many \(1\)-points as zeros of \(\zeta'\), and fewer than zeros of \(\zeta\) by
one every \(2\pi/\log2=9.06\) units of height. Below \(t=350\) there are \(169\) zeros of \(\zeta\), \(132\) \(1\)-points and \(132\) zeros of \(\zeta'\). Of the \(168\) gaps between consecutive zeros of \(\zeta\), \(38\) contain no \(1\)-point,
\(129\) one, and one gap, \((317.73,318.85)\), contains two, at \(0.614+318.149i\) and \(1.283+318.833i\); the counting formula predicts \(38.6\) empty gaps. The \(1\)-points and the zeros of \(\zeta'\) are paired one to one at almost the same
height: \(|t'-t_w|\le0.19\) (median \(0.083\)), the zero \(s'\) of \(\zeta'\) lies to the right of its \(1\)-point \(w\) in all \(132\) cases, and \(|s'-w|\) lies between \(0.32\) and \(1.06\), with mean \(0.77\), \(0.63\) and \(0.56\) on \(t<100\),
\(100<t<200\) and \(200<t<350\) (Figure \ref{fig:onepoints}). At the zeros of \(\zeta'\) with \(t<220\), \(\zeta\) is close to a positive real number, with \(|\arg\zeta|\le0.62\) and median \(|\zeta|=0.84\). The mechanism is the first term of the
Dirichlet series. Write \(\zeta(s)-1=2^{-s}H(s)\) with \(H(s)=1+(2/3)^s+(2/4)^s+\cdots\); then \(\zeta'=(\zeta-1)'=2^{-s}(H'-H\log2)\), so \(\zeta'(s)=0\) if and only if \(H'/H=\log2\), and near a zero \(w\) of \(H\), with \(R\) the regular part of
\(H'/H\), this gives \(s'-w\approx1/(\log2-R(s'))\): a displacement that is nearly real and positive. The zeros of the prime zeta function \(P(s)=\log\zeta(s)-\frac12\log\zeta(2s)-\cdots\) follow the \(1\)-points: below \(t=100\) we located \(18\),
each within \(0.08\) to \(0.59\) of a \(1\)-point (one more, next to the \(1\)-point \(0.19+95.3i\), is expected at \(\sigma<0.13\), near the natural boundary \(\sigma=0\) of \(P\), where we did not locate it). The singularities of \(P\) are the
points \(\rho/k\) and \(1/k\) for squarefree \(k\); RH is equivalent to all of them lying on the lines \(\sigma=1/(2k)\), a restatement of RH by dilation. None of these families sees the zeros of \(\zeta\): they are determined by the first terms of
the Dirichlet series, and the Davenport--Heilbronn function shows the same structure. Below \(t=200\) it has \(108\) \(1\)-points and \(109\) zeros of \(f'\) (the extra one at \(2.881+199.99i\), whose \(1\)-point lies above \(200\)), paired one to
one at almost the same height, \(|t'-t_w|\le0.28\) (median \(0.052\)), with the zero of \(f'\) to the right of its \(1\)-point in every pair and \(|s'-w|\) between \(0.24\) and \(1.12\) (mean \(0.60\) for \(t<100\), \(0.47\) for \(100<t<200\)). Its
first coefficient after \(a_1=1\) is \(a_2=\kappa=0.284\ldots\), so \(f-1=\kappa2^{-s}H_f(s)\) with \(H_f(s)\to1\), and \(N_f(T)-N_1(T)=\frac T{2\pi}\log2+O(\log T)\) as for \(\zeta\): \(22.1\) predicted and \(22\) observed at \(T=200\). Because its
zeros are denser, \(20\) of its \(126\) gaps contain two \(1\)-points. The pairing is therefore a property of the Dirichlet series, not of the Euler product or of RH. Both families are visible in a single sum over the primes. With the pole term
removed, \(P_x(s)-\operatorname{Li}(x^{1-s})\) is \(P(s)\) plus the term from the zeros of Remark 6.10\('\); computed from the primes up to \(10^6\) on the critical line, its logarithm has a peak at each of the \(21\) ordinates of zeros of \(\zeta\)
below \(80\), the logarithmic singularities of \(P\), and its deepest minima at the ordinates of the zeros of \(P\) closest to the line, such as \(0.51+68.5i\) and \(0.59+65.6i\) (Figure \ref{fig:landscape}). At finite \(x\) every peak is finite, and
a zero at distance \(\delta\) from the line would also produce a peak, lower by an amount that depends on \(\delta\); the picture is the explicit formula and does not separate \(\zeta\) from the Davenport--Heilbronn function. Status: the counting
formulas and Speiser's theorem are known; the pairing, its mechanism and the numbers are observations (\texttt{anc/onepoints/}; for \(f\), \texttt{dh\_np.py} evaluates the Hurwitz zeta function by Euler--Maclaurin in double precision, checked against
mpmath).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Onepoints_zetaprime.png}
\caption{Zeros of $\log\zeta$, $\zeta'$ and $P$ (Remark 6.10$''$). (a) $0<t<100$: zeros of $\zeta$ (circles), $1$-points (squares), zeros of $\zeta'$ (triangles), zeros of the prime zeta function (diamonds); shaded: $\sigma>1$. (b) For each $1$-point $w$ with $t<350$ and its zero $s'$ of $\zeta'$: distance $|s'-w|$, horizontal and vertical displacements.}\label{fig:onepoints}\end{figure}

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Prime_sum_landscape.png}
\caption{Both families in one prime sum (Remark 6.10$''$). $\log|P_x(\frac12+it)-\operatorname{Li}(x^{1-s})|$ from the primes up to $x=10^6$: peaks at the ordinates of the zeros of $\zeta$ (dotted), minima at the ordinates of the zeros of $P$ (diamonds, labelled by their abscissa).}\label{fig:landscape}\end{figure}

\textbf{Remark 6.11} (prime operators and the functional equation). Extend the wave to real arguments by \(W(x,s)=2X_{\lceil x\rceil-1}(s)\overline{x^{-s}}\). Removing the multiples of a prime \(p\) from the partial sums acts on the sieved wave by
\[W_{y\cup\{p\}}(n,s)=W_y(n,s)-p^{-2\sigma}\,W_y(n/p,s),\] because the multiples of \(p\) below \(n\) contribute \(p^{-s}X^{(y)}_{\lceil n/p\rceil-1}(s)\) and \(\overline{n^{-s}}=\overline{p^{-s}}\;\overline{(n/p)^{-s}}\). The identity holds to
\(10^{-15}\) at \(s=\frac12+20i\), \(0.7+33i\) and \(\rho_1\) for \(p=2,3,5,7\). The phase \(t\) cancels: on the critical line each prime acts by the real operator \(1-p^{-1}T_p\), \(T_pW(n)=W(n/p)\), the same at every height, so the primes act on
the waves of all zeros at once by the same operators. On a mode \(n^\lambda\) the operator multiplies by \(1-p^{-2\sigma-\lambda}\), and all primes together by \(1/\zeta(2\sigma+\lambda)\). For the three modes of \(W\) this gives \(1/\zeta(1)=0\) on
the centre (\(\lambda=1-2\sigma\)), \(1/\zeta(s)\) on the rotating term (\(\lambda=-\sigma+it\)), and \(0\) on the drift (\(\lambda=-2\sigma\)); equivalently \(W=\sum_mm^{-2\sigma}T_m[2n^{-\bar s}]\) is a positive combination of dilates of the
elementary wave \(2n^{-\bar s}\). At a zero, the rotating amplitude \(0\) meets the eigenvalue \(1/\zeta(\rho)=\infty\). For the Davenport--Heilbronn function no such operator exists: the best fit of the sieved wave by \(W_f-cT_pW_f\) leaves a
relative residual \(1.00\) for \(p=2,3,7\). For \(L(s,\chi)\) the operator is \(1-\chi(p)p^{-2\sigma}T_p\); the structure is that of every Euler product, so an argument for RH resting on it alone would apply to the whole Selberg class.

Combined with the functional equation \(\zeta(s)=\chi(s)\zeta(1-s)\), the sieve gives the sieved factor \[\chi_y(s)=\frac{\zeta_y(s)}{\zeta_y(1-s)}=\chi(s)\prod_{p\le y}\frac{1-p^{-s}}{1-p^{s-1}}.\] On the critical line \(|\chi_y(s)|=1\) for every
\(y\), since \(1-s=\bar s\); at \(s=\frac12+20i\) the computed values are \(1\) for \(1\le y\le10^6\). Off the line the factor is erratic: at \(s=0.7+20i\), \(|\chi_y|=0.79\), \(0.70\), \(1.53\), \(0.72\), \(19.5\), \(<10^{-3}\), \(3\cdot10^{-4}\)
for \(y=1,10,\dots,10^6\). The reason is that the reflected point \(1-\sigma=0.3\) lies to the left of the critical line, where the Euler product diverges whether or not RH holds, because the zeros on the line lie to its right. The helix measures
this: \(|H_s(u)/u|\) decreases from \(0.147\) to \(0.0025\) as \(y=e^u\) goes from \(10^2\) to \(10^8\) at \(s=0.7+20i\), and grows from \(0.79\) to \(2.94\), like \(y^{0.2}/\log y\), at \(s=0.3+20i\). The functional equation therefore pairs the half
of the strip where the Euler product converges, provided there are no zeros to the right, with the half where it always diverges. The compatibility of the prime operators with the reflection on \(\sigma=\frac12\) is a symmetry and not a constraint,
and at an off-line pair the relation reads \(0=\chi_y\cdot0\). Combining the two structures would require control of the Euler product on the divergent side. Status: the identities are proved; the computations are numerical.

\textbf{Proposition 6.12} (no linear polarization without the pole). Let \(F(x)=\sum_{j=1}^Kc_j\cos(t_jx+\phi_j)\) with real \(c_j,\phi_j\) and distinct \(t_j>0\), so that \(F\) has no constant term. If \(F(\log p)\ge0\) for all but finitely many
primes \(p\), then \(F\equiv0\).

\emph{Proof.} For real \(u\ne0\) the partial sums \(\sum_{p\le x}p^{-1-iu}\) are bounded as \(x\to\infty\); this is the prime number theorem in the form \(\zeta(1+iu)\ne0\) \cite[Ch. III]{T}, \cite{IK}. Since \(\sum_{p\le x}p^{-1}\to\infty\), the
weighted mean \(\langle G\rangle_x=\sum_{p\le x}G(\log p)p^{-1}\big/\sum_{p\le x}p^{-1}\) tends to \(0\) for every \(G(x)=\cos(ux+\phi)\) with \(u\ne0\), and to \(1\) for \(G=1\). Hence \(\langle F\rangle_x\to0\). Expanding the square,
\[F^2=\frac12\sum_jc_j^2+\frac12\sum_jc_j^2\cos(2t_jx+2\phi_j)+\sum_{j<k}c_jc_k\big[\cos((t_j-t_k)x+\phi_j-\phi_k)+\cos((t_j+t_k)x+\phi_j+\phi_k)\big],\] in which every non-constant term has a nonzero frequency, so
\(\langle F^2\rangle_x\to\frac12\sum c_j^2\). If \(F(\log p)\ge0\) for all large \(p\), then \(F(\log p)^2\le\|F\|_\infty F(\log p)\) there, and the finitely many exceptions do not affect the limits; hence
\(\frac12\sum c_j^2\le\|F\|_\infty\lim\langle F\rangle_x=0\). \(\square\)

The proposition explains the term \(a_0>0\) in (4.1) and Proposition 6.4: a combination of the values \(\operatorname{Re}\frac{\zeta'}{\zeta}(\sigma+it_j)\) that is positive prime by prime must contain the point \(t=0\), that is, the pole. The
obstruction is the uniform distribution of the angles \(t\log p\), which follows from the absence of zeros on \(\sigma=1\). Finitely many primes can be polarized: maximizing \(\min_pF(\log p)\) by linear programming over \(80\) frequencies in
\([0.5,40]\) with \(|c_j|\le1\) gives a positive minimum \(12.6\), \(5.5\) and \(1.6\) on the primes up to \(30\), \(100\) and \(1000\), but the optimized \(F\) is then negative on \(57\%\), \(52\%\) and \(59\%\) of the primes from there to \(10^6\),
and its mean over \(x\) is \(0\) to within \(10^{-3}\). A positivity without the pole term can only be quadratic, \(|\sum a_nn^{-s}|^2\ge0\); this is the route of Weil's functional (Section 5), where the margin decreases at least like
\(10^{-6.3L^2}\), and of Selberg's sieve, where it meets the parity barrier (Remark 6.7). Status: the proposition is proved; the optimization is numerical.

\textbf{Remark 6.13} (the wave over a curve and the degree form). The constructions of Section 2 can be carried out for an elliptic curve \(E/\mathbb F_q\), where the missing positivity is known. With \(T=q^{-s}\) one has
\(\zeta_E(s)=Z(T)=(1-aT+qT^2)/((1-T)(1-qT))\), \(a=q+1-N_1\), and the coefficient of \(T^n\) is the number of effective divisors of degree \(n\), \(b_0=1\) and \(b_n=N_1(q^n-1)/(q-1)\) for \(n\ge1\). Define the partial sums
\(X_{N-1}(s)=\sum_{n<N}b_nT^n\) and the wave \(W(N,s)=2X_{N-1}(s)\overline{T^N}\). Summing the geometric tail, \[W(N,s)=2Z(T)\,\overline{T^N}-\frac{2N_1}{q-1}\Big[\frac{q^{N(1-2\sigma)}}{1-qT}-\frac{q^{-2\sigma N}}{1-T}\Big],\] the exact analogue of
the decomposition of Section 2: a centre \(-2N_1q^{N(1-2\sigma)}/((q-1)(1-qT))\) coming from the pole at \(T=1/q\), a term rotating with \(\overline{T^N}\) and proportional to \(\zeta_E(s)\), and a remainder. At a zero \(\rho=\beta+i\gamma\) the
rotating term vanishes and \[\big|W(N,\rho)-\text{centre}\big|=\frac{2N_1}{(q-1)|1-q^{-\rho}|}\,q^{-2\beta N}\] for every \(N\ge1\), so the collapse rate \(n^{-2\beta}\) of Section 2 holds here as an identity, without Euler--Maclaurin corrections.
The identity uses only the values of \(b_n\), and these depend on \(a\) only through \(N_1\). It therefore holds equally for the numerator \(1-25T+101T^2\) of Remark 6.7, whose coefficients \(b_n\) are nonnegative integers but which is not the
numerator of a curve. Its zeros are real, with \(\beta=0.3516\) and \(0.6484\), and the computed slopes of \(\log_q|W-\text{centre}|\) are \(-0.7032\) and \(-1.2968\), against \(-1.0000\) for the curves with \(a=\pm20\) (Figure \ref{fig:curve}b). The
wave detects the zeros and measures \(\beta\), but it does not distinguish a curve from a numerator that is not one.

The positivity that does is geometric. If \(F\) is the Frobenius endomorphism, with roots \(\alpha,\bar\alpha\) of \(X^2-aX+q\), then for integers \(m,n\) \[\deg(m-nF)=(m-n\alpha)(m-n\bar\alpha)=m^2-amn+qn^2,\] and the degree of an isogeny is a
nonnegative integer. The quadratic form is positive semidefinite if and only if \(a^2\le4q\), which is the Riemann hypothesis for \(E\). Among the \(10100\) curves \(y^2=x^3+Ax+B\) over \(\mathbb F_{101}\) the trace satisfies
\(|a|\le20<2\sqrt{101}=20.10\) (Figure \ref{fig:curve}a). For \(a=25\) the form takes negative values, \(m^2-25mn+101n^2<0\) at \(58\) points with \(|m|\le25\), \(|n|\le2\) (Figure \ref{fig:curve}c), and its minimum on the line of slope
\(\frac{25}2\) is \(-\frac{221}4n^2\). The identity \(\deg(m-nF)=|m-n\alpha|^2\) shows where the conjugation comes from: the dual isogeny \(\hat F\) satisfies \(F\hat F=q\), so \(\bar\alpha=q/\alpha\) is supplied by the geometry, and positivity of
the degree, the case \(g=1\) of the Rosati positivity and of the Castelnuovo--Severi inequality used by Weil, contains the product \(w\bar w\) that Remark 6.9 identifies as necessary. Over \(\mathbb Q\) the functional equation provides the inversion
\(w\mapsto1/w\), the Dirichlet series provides the wave and its collapse, and there is no known object whose degree is \(|w|^2\). Status: the identities are proved; the counts are exact computations.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Curve_C2.png}
\caption{The wave over a curve (Remark 6.13), $q=101$. (a) Traces $a=q+1-N_1$ of the $10100$ elliptic curves $y^2=x^3+Ax+B$ over $\mathbb F_{101}$; dashed lines $\pm2\sqrt q$, and the value $a=25$ of the numerator that is not a curve. (b) $|W(N,\rho)-\text{centre}|$ at the zeros of $1-20T+101T^2$ ($\beta=\frac12$) and of $1-25T+101T^2$ ($\beta=0.352$ and $0.648$), computed in $160$-digit arithmetic. (c) Lattice points with $\deg(m-nF)=m^2-amn+qn^2<0$ for $a=20$ (none) and $a=25$.}\label{fig:curve}\end{figure}

\textbf{Remark 6.14} (graphs and Dirichlet \(L\)-functions over \(\mathbb F_q[T]\)). Two further settings separate the roles of the wave and of the positivity.

\begin{enumerate}
\def\labelenumi{(\roman{enumi})}
\item
  \emph{Graphs.} For a connected \((q+1)\)-regular graph \(G\) with adjacency matrix \(A\), \(n\) vertices and \(|E|\) edges, the Ihara zeta function \cite{Ih,Ha} is \(Z_G(u)=\prod_P(1-u^{\ell(P)})^{-1}\) over the primitive closed non-backtracking
  cycles, with \(Z_G(u)^{-1}=(1-u^2)^{r-1}\det(I-Au+qu^2I)\), \(r-1=|E|-n\). Each eigenvalue \(\lambda\) contributes the factor \(1-\lambda u+qu^2\), the numerator of an elliptic curve with \(a=\lambda\), and the analogue of RH, that the nontrivial
  poles satisfy \(|u|=q^{-1/2}\), holds exactly when \(|\lambda|\le2\sqrt q\) for every \(\lambda\ne\pm(q+1)\) (Ramanujan graphs, \cite{LPS}). Unlike the numerator \(1-25T+101T^2\) of Remark 6.7, a graph that is not Ramanujan is a genuine object with
  an Euler product and a functional equation. We took \(q=2\), \(n=40\): a random cubic graph with \(\lambda_2=2.798\), \(\lambda_{\min}=-2.812\), and a dumbbell made of two random cubic graphs on \(20\) vertices joined by exchanging one edge, with
  \(\lambda_2=2.918>2\sqrt2=2.828\). The dumbbell has a pair of real poles off the circle, at \(\beta=0.861\) and \(0.139\) (Figure \ref{fig:graphsFq}a). The numbers \(N_m\) of closed non-backtracking cycles, computed from the Hashimoto matrix, agree
  with \(q^m+1+2(r-1)[m\text{ even}]+\sum(\alpha^m+\bar\alpha^m)\), and the normalized deviation stays bounded for the Ramanujan graph and grows geometrically for the dumbbell (b). The wave built from the partial sums of
  \(\sum_n\operatorname{tr}(A_n)u^n=\operatorname{tr}\,(1-u^2)(I-Au+qu^2I)^{-1}\), where \(\operatorname{tr}A_n\) counts the closed non-backtracking walks of length \(n\), has the centre \(-2(1+q^{-1})q^N|u|^{2N}/(1-qu)\) coming from the trivial
  pole, of constant modulus on \(\sigma=\frac12\) as for \(\zeta\). In \(200\)-digit arithmetic, \(|W-\text{centre}|\) at two points of the critical circle decays with slopes \(-0.50\) and \(-0.47\) in \(\log_q\) per step for the Ramanujan graph, the
  second affected by the beating of the \(78\) nontrivial frequencies, and \(-0.139=\beta-1\) for the dumbbell (c). The Toeplitz matrix \([s_{j-k}]\) built from the primes, \(s_m=q^{-m/2}\big(N_m-q^m-1-2(r-1)[m\text{ even}]\big)\) and \(s_0=2(n-1)\),
  which is the analogue of the Weil matrices of Section 5, is positive definite up to size \(40\) for the Ramanujan graph and has a negative eigenvalue from size \(13\) for the dumbbell (d). The structural positivity of a graph is the symmetry of
  \(A\): the eigenvalues are real, so a nontrivial pole lies either on the circle or on the real axis, and a graph that is not Ramanujan uses the second possibility. Over \(\mathbb Q\) this alternative is closed, since \(\zeta(\sigma)<0\) for
  \(0<\sigma<1\); a self-adjoint operator in the sense of Hilbert and Pólya would therefore suffice for \(\zeta\), while for graphs it does not. The explicit Ramanujan graphs of \cite{LPS} obtain the bound \(|\lambda|\le2\sqrt q\) from the
  Ramanujan--Petersson conjecture, proved by Deligne, that is, from geometry.
\item
  \emph{Dirichlet \(L\)-functions over \(\mathbb F_q[T]\).} For a nonprincipal character \(\chi\) modulo a monic irreducible \(M\) of degree \(d\), \(L(u,\chi)=\sum_f\chi(f)u^{\deg f}\) over monic \(f\) is a polynomial of degree at most \(d-1\), its
  zeros satisfy \(|u|=q^{-1/2}\) by Weil's theorem \cite{Ro}, and it satisfies \(L(u,\chi)=\epsilon(\chi)(\sqrt q\,u)^{d-1}L(1/(qu),\bar\chi)\). The combination \(F=L(\chi)+\epsilon(\chi)L(\bar\chi)\) satisfies \(F(u)=(\sqrt q\,u)^{d-1}F(1/(qu))\),
  the analogue of the Davenport--Heilbronn construction, but its coefficients are not multiplicative. For \(q=3\), \(M=T^7+2T^6+T^5+1\) and the character \(\chi(g)=e^{2\pi i/2186}\) on a generator \(g\), the six zeros of \(L\) lie on the circle,
  while \(F\) has a real pair off it with \(\beta=-0.120\) and \(1.120\), outside the strip, as is possible without an Euler product (Figure \ref{fig:graphsFq}e). The prime sums \(\psi_n=\sum_{\deg P^j=n}\deg P\,\chi(P)^j\), computed by enumerating
  the irreducibles for \(n\le8\), agree with \(-\sum\alpha^n\) to \(10^{-12}\) and satisfy \(|\psi_n|\le6q^{n/2}\), while \(\sum\alpha^n\) for \(F\) grows geometrically (f). Here the wave carries no information: the Dirichlet series is a polynomial,
  so \(W(N,\rho)=2L(\rho)\overline{\rho^N}=0\) for \(N\ge d\) at every zero, of \(L\) and of \(F\) alike (g). The Toeplitz matrix built from \(s_m=q^{-m/2}\sum\alpha^m\) is positive semidefinite for \(L\), with smallest eigenvalue exactly \(0\) (to
  \(10^{-13}\)) from size \(7\) on, the rank being \(d-1=6\), and is indefinite for \(F\) from size \(4\), with smallest eigenvalue \(-5\cdot10^8\) at size \(30\) (h). For \(L\) the positivity is that of a Gram matrix: \(\sqrt q^{-1}\alpha_j\) are
  the eigenvalues of a unitary operator, the normalized Frobenius on the first cohomology of the corresponding curve.
\end{enumerate}

In the three settings of Remarks 6.13 and 6.14 the wave measures \(\beta\) when the Dirichlet series is infinite and is blind when it is finite, and in none of them does it decide the analogue of RH. What decides it is in each case Weil's quadratic
positivity, and where it holds it comes from a unitary or self-adjoint operator: the dual isogeny, the symmetric adjacency matrix together with a bound on its spectrum, or Frobenius on \(H^1\). Status: the identities are classical; the computations
are exact or carried out to \(10^{-12}\).

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Graphs_and_FqT.png}
\caption{Graphs and $\mathbb F_q[T]$ (Remark 6.14). Top, cubic graphs on $40$ vertices ($q=2$), a Ramanujan graph and a dumbbell with $\lambda_2=2.918$: (a) nontrivial poles $\sqrt q\,u$ of $Z_G$; (b) normalized deviation of the counts $N_m$ of closed non-backtracking cycles; (c) distance of the wave to its centre at $\sqrt q\,u=(3-4i)/5$; (d) smallest eigenvalue of the Toeplitz matrix built from the $N_m$. Bottom, $q=3$, $\deg M=7$: (e) zeros $\sqrt q\,u$ of $L(u,\chi)$ and of the Davenport--Heilbronn-type combination; (f) $|\psi_n|/q^{n/2}$; (g) $|W(N,\rho)|$ at the zeros, identically $0$ for $N\ge7$; (h) smallest eigenvalue of the Toeplitz matrix.}\label{fig:graphsFq}\end{figure}

\textbf{Remark 6.15} (the wave as a quantum state). Sample \(W(n,s)\) at \(64\) points with \(\log n\) equally spaced in \([7,9]\), form the \(3\times62\) trajectory matrix \(H_{jk}=W(n_{j+k},s)\) and the density matrix
\(\rho=HH^*/\operatorname{tr}HH^*\). We record the von Neumann entropy \(S(\rho)/\log3\in[0,1]\), the \(\ell_1\)-coherence, and the drift \(\kappa\) of the dominant eigenvector \(v\), defined by \(v_{j+1}/v_j=e^{\kappa h}\) with \(h\) the step in
\(\log n\), so that a single mode \(W\propto n^{\kappa}\) gives a pure state with drift \(\kappa\).

The recursion \(W(n+1,s)=(n/(n+1))^{\bar s}[W(n,s)+2n^{-2\sigma}]\) splits exactly into a transient and a steady part, \[W(n,s)=2\zeta(s)\,n^{-\bar s}-2\zeta(s,n)\,n^{-\bar s},\] with the Hurwitz function \(\zeta(s,n)\) (verified to \(10^{-15}\)).
The steady part is \(-2n^{1-2\sigma}/(1-s)+O(n^{-2\sigma})\), the centre of Section 2, and \(\zeta(s)\) is the amplitude of the transient. At a zero the transient is absent and the state is pure with drift \(\kappa=1-2\beta\); elsewhere the second
eigenvalue of \(\rho\) decays like \(n^{2\sigma-2}\) as the window moves, and at a zero like \(n^{-2}\). Measured slopes of \(\log\lambda_2\) are \(-0.962\) at \(\frac12+20i\) (predicted \(-1\)), \(-0.587\) at \(0.7+i\gamma_1\) (\(-0.6\)) and
\(-2.000\) at \(\rho_1\) (Figure \ref{fig:berry}a).

On \(\sigma=\frac12\) the entropy falls from \(0.1\)--\(0.5\) between zeros to \(10^{-5}\)--\(10^{-3}\) at every zero, with \(\kappa=10^{-4}\) (Figure \ref{fig:qstate}a, b). For the Davenport--Heilbronn function the zeros are instead maximally mixed,
\(S=0.96\)--\(0.99\) at the five zeros on the line with \(80<t<90\) and \(S=0.990\) at \(0.8085+85.699i\) (Figure \ref{fig:qstate}c): without a pole there is no steady part, and at a zero only the periodic remainder is left. The purity at the zeros
of \(\zeta\) comes from the pole, not from the line. To separate the two, take \(\zeta+5f\), which has the pole, no functional equation, and zeros off the line. At its zeros the state is nearly pure (\(S=0.03\)--\(0.05\), the residue of the period
\(5\)), and the drift measures \(\beta\): \(\kappa=-0.2916\), \(+0.1216\), \(+0.1779\), \(-0.0494\) against \(1-2\beta=-0.2966\), \(+0.1200\), \(+0.1765\), \(-0.0526\) at the zeros \(0.648+85.569i\), \(0.440+80.234i\), \(0.412+82.019i\),
\(0.526+89.376i\) (Figure \ref{fig:qstate}d). In this language a zero of a function with a pole is a pure state, stationary exactly when \(\beta=\frac12\), and RH says that every zero of \(\zeta\) is a stationary pure state.

The family of pure states \(s\mapsto W(\cdot,s)/\|W\|\) on \(12\le n\le90\) has a Berry curvature, computed with gauge-invariant plaquettes on a grid of steps \(0.0125\) in \(\sigma\) and \(0.025\) in \(t\) (Figure \ref{fig:berry}b--d). Near a zero
the state passes once around the Bloch sphere between the transient and the steady mode, so each zero carries one unit of flux: the flux\(/2\pi\) through \(0.2\le\sigma\le0.95\), \(10\le t\le50\) is \(10.35\), against \(10\) zeros, and rises in steps
of \(0.88\) to \(1.26\) at the individual zeros. The zero of \(\zeta+5f\) at \(\beta=0.648\) carries its flux off the line. The flux counts zeros, as the argument principle does, but does not place them. Status: the splitting is an identity; the rest
is numerical.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{W_quantum_state.png}
\caption{The wave as a quantum state (Remark 6.15), $7\le\log n\le9$. (a) Entropy $S(\rho)/\log3$ for $\zeta$ in the $(\sigma,t)$ plane; crosses: zeros. (b) Entropy and $2-$coherence on $\sigma=\frac12$. (c) Entropy for the Davenport--Heilbronn function near its zero $0.8085+85.699i$ (circle) and its zeros on the line (crosses), logarithmic scale. (d) Entropy against the drift $\operatorname{Re}\kappa$ at the zeros of $\zeta$, at generic points of the line, at zeros of the Davenport--Heilbronn function (drifts beyond $\pm1$ drawn at the edge), and at the zeros of $\zeta+5f$.}\label{fig:qstate}\end{figure}

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{W_channel_berry.png}
\caption{The recursion as a channel and the Berry curvature (Remark 6.15). (a) Second eigenvalue of $\rho$ on windows of width $1.5$ in $\log n$, at points with and without a zero. (b) Berry curvature of $s\mapsto W(\cdot,s)/\|W\|$, $12\le n\le90$, for $\zeta$. (c) Flux$/2\pi$ through $[0.2,0.95]\times[10,t]$ and the number of zeros. (d) The same curvature for $\zeta+5f$; crosses: its zeros.}\label{fig:berry}\end{figure}

\textbf{Remark 6.16} (coherence of the Euler state and coherence between characters). Let \(L\) be the operator of multiplication by \(\log n\) on \(\ell^2(\mathbb N)\) and, for \(\sigma>\frac12\),
\(\psi_s=\zeta(2\sigma)^{-1/2}\sum_nn^{-s}|n\rangle\). Then \[\psi_s=e^{-itL}\psi_\sigma,\] and \(e^{-itL}\) is diagonal in the basis \(|n\rangle\) and a product of diagonal unitaries over the primes. Hence every coherence measure with respect to the
basis \(|n\rangle\), every entropy of the populations and every entanglement between groups of primes is a function of \(\sigma\) alone; the zeros are invisible to all of them. For the truncation \(n\le4096\) on \(\sigma=\frac12\) the relative
entropy of coherence \(6.066379389410\), the \(\ell_1\)-coherence \(1799.345\) and the entanglement between the prime \(2\) and the odd primes \(0.233336\) coincide to twelve digits at \(t=0\), \(14.13\), \(20\) and \(37.59\). The relative entropy of
coherence of \(\psi_s\) is the entropy of the populations \(n^{-2\sigma}/\zeta(2\sigma)\), \[C(\sigma)=\log\zeta(2\sigma)-2\sigma\frac{\zeta'}{\zeta}(2\sigma)\sim\frac1{2\sigma-1}\qquad(\sigma\to\tfrac12^+),\] the thermal entropy of the gas of primes
\cite{Ju,BC} at inverse temperature \(2\sigma\); \(\psi_s\) is normalizable exactly for \(\sigma>\frac12\), and the critical line is the boundary of the Hilbert space (Figure \ref{fig:cohEuler}a).

The zeros appear in the dynamics. With the alternating state \(|a\rangle=N^{-1/2}\sum_{n\le N}(-1)^{n+1}|n\rangle\), the frequency \(\frac12\) of the additive Fourier basis, one has
\(\langle a|e^{-itL}|\psi_{1/2}\rangle\propto(1-2^{1/2-it})\zeta(\frac12+it)\) up to the truncation, so the zeros on the line are the times at which the evolved state becomes orthogonal to \(|a\rangle\). For \(N=4096\) the fidelity drops to
\(10^{-9}\)--\(10^{-10}\) at the ten zeros with \(t<50\), while at \(\sigma=0.6\) it stays above \(10^{-6}\) (Figure \ref{fig:cohEuler}b). For the other frequencies \(a/q\) the overlap is \(F(s,a/q)=\sum_ne^{2\pi ina/q}n^{-s}\), and every zero found
with \(t<40\) lies off the line, with \(\max|\beta-\frac12|=0.66\), \(0.73\), \(0.79\) for \(q=3,4,6\) and \(0.77\), \(0.78\), \(0.81\) for \(\frac15\), \(\frac25\), \(\frac18\) (Figure \ref{fig:cohEuler}c), in accordance with \cite{DH}. The additive
character \(e^{2\pi ina/q}\) is a superposition of \(\sum_{d\mid q}\#\{\text{primitive characters mod }d\}\) primitive \(L\)-functions, which is \(1\) only for \(q\le2\), \(2\) for \(q=3,4,6\) and \(4\) for \(q=5,8\) (Figure \ref{fig:cohEuler}d).
Measured against a single multiplicative character the orthogonality times lie on the line; measured against a coherent superposition of characters they do not.

The dependence on the amount of coherence can be measured. For the real character \(\chi_5\) modulo \(5\) let \[\Lambda(s,\chi_5)=\tfrac12s(s-1)(5/\pi)^{s/2}\Gamma(\tfrac s2)L(s,\chi_5),\] and \(G_\varepsilon=\xi+\varepsilon\Lambda(\cdot,\chi_5)\),
which satisfies \(G_\varepsilon(s)=G_\varepsilon(1-s)\) and is real on the line for every real \(\varepsilon\). For \(t<100\), \(\xi\) has \(29\) zeros and \(\Lambda(\cdot,\chi_5)\) has \(54\), all on the line. For every \(\varepsilon>0\),
\(G_\varepsilon\) has the larger number, and the \(13\) additional pairs with \(t<100\) lie where the two terms have equal size, at \[\beta\approx\frac{2\log(1/\varepsilon)}{\log5},\] spaced by \(4\pi/\log5=7.81\) in \(t\) (Proposition 6.17): the
median \(\beta\) is \(8.585\), \(5.733\), \(3.795\) for \(\varepsilon=10^{-3}\), \(10^{-2}\), \(0.05\), against \(8.584\), \(5.723\), \(3.723\) (Figure \ref{fig:cohlaw}a, b). As \(\varepsilon\to0\) these zeros recede to infinity, while the zeros of
\(\xi\) stay on the line apart from one pair that leaves it for \(0.1\le\varepsilon\le0.15\). As \(\varepsilon\) grows the distant zeros enter the strip and land on the line in pairs, and the number of zeros on the line increases from \(29\) to
\(54\) (Figure \ref{fig:cohlaw}c). Each landing is a square-root bifurcation: the pair that lands at \(t=57.69\) for \(\varepsilon_c=0.6197\) satisfies \(\beta-\frac12\propto(\varepsilon_c-\varepsilon)^{0.495}\) over three decades (Figure
\ref{fig:cohlaw}d), the same collision law as in the heat flow (Remark 6.8), proved in Proposition 6.18. The two pure functions have their zeros on the line, every superposition has zeros off it, and these come either from infinity, at distance of
order \(\log(1/\varepsilon)\), or from collisions on the line. In this language RH says that \(\zeta\) contains no second component, however small. Status: the invariance and the formula for \(C(\sigma)\) (Proposition 6.19), the location of the
distant zeros (Proposition 6.17) and the collision law (Proposition 6.18) are proved; the rest is numerical.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Coherence_entropy_Euler_state.png}
\caption{Coherence of the Euler state (Remark 6.16). (a) Relative entropy of coherence $C(\sigma)$ of $\psi_s$. (b) $|\langle a|e^{-itL}|\psi_\sigma\rangle|^2$ for the alternating state, $N=4096$; dotted: zeros. (c) Zeros of $\sum e^{2\pi ina/q}n^{-s}$ with $t<40$, $\beta\ge\frac12$ shown, except the zeros of the local factors on $\sigma=1$. (d) Number of primitive $L$-functions in the additive character against $\max|\beta-\frac12|$.}\label{fig:cohEuler}\end{figure}

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Coherence_law.png}
\caption{Superposition of $\xi$ and $\Lambda(\cdot,\chi_5)$ (Remark 6.16). (a) Zeros of $G_\varepsilon$ with $\beta\ge\frac12$, $t<100$, for five values of $\varepsilon$. (b) Median $\beta$ of the distant zeros against $2\log(1/\varepsilon)/\log5$. (c) Number of zeros on the line and in $\frac12<\beta<1$. (d) Landing of one pair: $\beta-\frac12$ against $\varepsilon_c-\varepsilon$.}\label{fig:cohlaw}\end{figure}

\textbf{Proposition 6.17} (distant zeros of a superposition). Let \(\chi_5\) be the real character modulo \(5\), \(G_\varepsilon=\xi+\varepsilon\Lambda(\cdot,\chi_5)\) as in Remark 6.16 with \(0<\varepsilon\le5^{-5/2}\), and put
\[\sigma_\varepsilon=\frac{2\log(1/\varepsilon)}{\log5}\ \ (\ge5),\qquad s_k=\sigma_\varepsilon+\frac{2\pi i(2k+1)}{\log5},\] \[R_k=\Big\{|\sigma-\sigma_\varepsilon|\le1,\ |t-\operatorname{Im}s_k|\le\frac{2\pi}{\log5}\Big\}\quad(k\in\mathbb Z).\]
Then: (i) \(G_\varepsilon\) has no zeros with \(\sigma\ge\frac52\) outside \(\bigcup_kR_k\); (ii) each \(R_k\) contains exactly one zero \(\rho_k\) of \(G_\varepsilon\), and it is simple; (iii) with \(\delta=\zeta(\sigma_\varepsilon-1)^2-1\),
\[\rho_k=s_k-\frac2{\log5}\operatorname{Log}A(\rho_k),\qquad|\rho_k-s_k|\le\frac2{\log5}\,\frac{\delta}{1-\delta},\qquad\rho_k=s_k+\frac4{\log5}\big(2^{-s_k}+3^{-s_k}\big)+O(4^{-\sigma_\varepsilon}),\] where \(A(s)=L(s,\chi_5)/\zeta(s)\). By the
functional equation and \(G_\varepsilon(\bar s)=\overline{G_\varepsilon(s)}\), the points \(1-\rho_k\) are zeros as well.

\emph{Proof.} The factors \(\frac12s(s-1)\Gamma(\frac s2)\) are common to \(\xi\) and \(\Lambda(\cdot,\chi_5)\), so \(G_\varepsilon=\xi\,H\) with \(H(s)=1+\varepsilon5^{s/2}A(s)\), and \(\xi\ne0\) for \(\sigma>1\). The Dirichlet series
\(A(s)=\sum a(n)n^{-s}\) has \(a=\chi_5*\mu\), so \(a(1)=1\), \(a(2)=a(3)=-2\) and \(|a(n)|\le2^{\omega(n)}\le d(n)\); hence \(|A(s)|\le\zeta(\sigma)^2\) and \(|A(s)-1|\le\zeta(\sigma)^2-1\) for \(\sigma>1\). Note
\(|\varepsilon5^{s/2}|=5^{(\sigma-\sigma_\varepsilon)/2}\).

\begin{enumerate}
\def\labelenumi{(\roman{enumi})}
\item
  If \(\frac52\le\sigma\le\sigma_\varepsilon-1\), then \(|\varepsilon5^{s/2}A(s)|\le5^{-1/2}\zeta(\frac52)^2=0.804\), so \(|H|\ge0.196\). If \(\sigma\ge\sigma_\varepsilon+1\ge6\), then \(|\varepsilon5^{s/2}A(s)|\ge5^{1/2}(2-\zeta(6)^2)>2\), so
  \(|H|>1\).
\item
  Let \(H_0(s)=1+\varepsilon5^{s/2}\), whose zeros are the points \(s_k\), all simple, one in each \(R_k\). On the vertical sides of \(R_k\), \(|\varepsilon5^{s/2}|=5^{\mp1/2}\) and \(|H_0|\ge1-5^{-1/2}=0.553\). On the horizontal sides,
  \(\frac t2\log5\equiv0\pmod{2\pi}\), so \(\varepsilon5^{s/2}>0\) and \(H_0\ge1\). On \(R_k\), \(|H-H_0|=|\varepsilon5^{s/2}||A-1|\le5^{1/2}\delta\le5^{1/2}(\zeta(4)^2-1)=0.383<0.553\). By Rouché's theorem \(H\) and \(H_0\) have the same number of
  zeros in \(R_k\), namely one.
\item
  At \(\rho_k\) we have \(\varepsilon5^{\rho_k/2}A(\rho_k)=-1=\varepsilon5^{s_k/2}\), so \(5^{(\rho_k-s_k)/2}A(\rho_k)=1\). Since \(|\operatorname{Im}(\rho_k-s_k)|\le2\pi/\log5\) and \(|A(\rho_k)-1|\le\delta<1\), the principal branch gives the first
  identity, and \(|\operatorname{Log}(1+w)|\le|w|/(1-|w|)\) gives the bound. Finally \(\operatorname{Log}A(\rho)=-2\cdot2^{-\rho}-2\cdot3^{-\rho}+O(4^{-\beta})\), and
  \(2^{-\rho_k}-2^{-s_k}=O(2^{-\sigma_\varepsilon}|\rho_k-s_k|)=O(4^{-\sigma_\varepsilon})\). \(\square\)
\end{enumerate}

The proof applies to any two primitive Dirichlet characters of the same parity and conductors \(q_1<q_2\), with \(5\) replaced by \(q_2/q_1\) and the constants adjusted. The distant zeros, about \(\frac{T\log5}{4\pi}\) with \(0<t<T\) on each side of
the line, account for the difference \(\frac T{2\pi}\log5\) between the counting functions of \(L(s,\chi_5)\) and \(\zeta\). Numerically, with \(\varepsilon=10^{-3}\), \(10^{-4}\), \(10^{-6}\) and \(0\le k\le5\), the zeros obtained by Newton's method
satisfy \(|\rho_k-s_k|\le6.5\cdot10^{-3}\), \(8.9\cdot10^{-4}\), \(1.7\cdot10^{-5}\) (bounds \(1.6\cdot10^{-2}\), \(2.2\cdot10^{-3}\), \(4.1\cdot10^{-5}\)), and after subtracting the correction \(\frac4{\log5}(2^{-s_k}+3^{-s_k})\) the differences are
\(3.1\cdot10^{-5}\), \(5.6\cdot10^{-7}\), \(2.0\cdot10^{-10}\). For \(\varepsilon=5^{-5/2}\) the argument principle gives exactly one zero in each of \(R_{-3},\dots,R_5\).

\textbf{Proposition 6.18} (the line as a level set). Let \(X(t)=\xi(\frac12+it)\) and \(Y(t)=\Lambda(\frac12+it,\chi_5)\), both real for real \(t\), and \(r=-X/Y\), a real meromorphic function of \(t\). For real \(\varepsilon\) and real \(t\) with
\(Y(t)\ne0\):

\begin{enumerate}
\def\labelenumi{(\roman{enumi})}
\item
  \(\frac12+it\) is a zero of \(G_\varepsilon\) if and only if \(r(t)=\varepsilon\), and its multiplicity is the order of vanishing of \(r-\varepsilon\) at \(t\).
\item
  If \(r(t_0)=\varepsilon_0\) and \(r'(t_0)\ne0\), then for \(\varepsilon\) close to \(\varepsilon_0\) the function \(G_\varepsilon\) has exactly one zero near \(\frac12+it_0\), and it lies on the line.
\item
  If \(r'(t_c)=0\ne r''(t_c)\) and \(\varepsilon_c=r(t_c)\), then for \(\varepsilon\) close to \(\varepsilon_c\) the function \(G_\varepsilon\) has exactly two zeros near \(\frac12+it_c\). If \((\varepsilon-\varepsilon_c)/r''(t_c)>0\) they lie on the
  line, at \(t=t_c\pm\sqrt{2(\varepsilon-\varepsilon_c)/r''(t_c)}+O(|\varepsilon-\varepsilon_c|)\); if \((\varepsilon-\varepsilon_c)/r''(t_c)<0\) they are
  \[\rho_\pm=\tfrac12\pm\sqrt{\frac{2|\varepsilon-\varepsilon_c|}{|r''(t_c)|}}+it_c+O(|\varepsilon-\varepsilon_c|).\]
\item
  Let \(K\) be a compact subset of the strip and \(I\) an interval such that no \(G_\varepsilon\), \(\varepsilon\in I\), vanishes on \(\partial K\). Then the number of zeros of \(G_\varepsilon\) in \(K\) off the line is constant on every subinterval
  of \(I\) that contains no critical value \(r(t_c)\) with \(\frac12+it_c\in K\), and it changes by \(2\) at each nondegenerate one.
\end{enumerate}

\emph{Proof.} Near the line, \(G_\varepsilon(\frac12+iz)=X(z)+\varepsilon Y(z)=Y(z)(\varepsilon-r(z))\), with \(X\), \(Y\) entire and real on the real axis, which gives (i). The zeros of \(G_\varepsilon\) are symmetric under \(s\mapsto1-\bar s\) by
the functional equation and \(G_\varepsilon(\bar s)=\overline{G_\varepsilon(s)}\); in the variable \(z\) this is \(z\mapsto\bar z\). In (ii), \(r-\varepsilon\) has a single zero near \(t_0\) by the implicit function theorem; since the zero set is
invariant under conjugation, that zero is real. In (iii), write \(r(t_c+w)-\varepsilon_c=\frac12r''(t_c)w^2u(w)\) with \(u\) analytic and \(u(0)=1\), and \(\phi(w)=w\sqrt{u(w)}\), which is analytic and invertible near \(0\) with \(\phi'(0)=1\). Then
\(r(t_c+w)=\varepsilon\) if and only if \(\phi(w)=\pm c\) with \(c^2=2(\varepsilon-\varepsilon_c)/r''(t_c)\), so \(w=\pm c+O(|c|^2)\). If \(c\) is real the two zeros are real, that is, on the line. If \(c=i|c|\) they are \(t_c\pm i|c|+O(|c|^2)\), and
\(s=\frac12+iz\) gives \(\rho_\pm\). (iv) By the argument principle the number of zeros in \(K\) is constant on \(I\). The number on the line changes only where a zero on the line ceases to be simple, which by (ii) and (iii) happens only at critical
values, where it changes by \(2\). \(\square\)

The proposition reduces the zeros on the line to the graph of the single real function \(r(t)=-\xi(\frac12+it)/\Lambda(\frac12+it,\chi_5)\): a horizontal line at height \(\varepsilon\) meets it at the zeros on the line, a local maximum of \(r\) above
\(0\) is a value of \(\varepsilon\) at which a pair leaves the line, and a local minimum is a value at which a pair lands (Figure \ref{fig:levels}a). For \(0<t<100\) the counts of solutions of \(r(t)=\varepsilon\) coincide with the zeros found
directly for all twenty values of \(\varepsilon\) in Remark 6.16 (Figure \ref{fig:levels}b). The positive critical values below \(1\) are \(0.0931\) (maximum at \(t=60.434\), where \(29\) zeros on the line become \(27\)), \(0.1742\) (minimum at
\(t=3.777\), back to \(29\)), \(0.6197\) (minimum at \(t=57.668\)) and \(0.8747\) (minimum at \(t=11.020\)). For the landing at \(t_c=57.668\), \(r''(t_c)=1.7278\), and (iii) predicts \(\beta-\frac12=1.0759\sqrt{\varepsilon_c-\varepsilon}\); the zero
followed by Newton's method gives \(1.0768\), and the ratio stays at \(1.0759\) for \(10^{-6}<\varepsilon_c-\varepsilon<10^{-3}\) (Figure \ref{fig:levels}c). Together with Proposition 6.17, zeros of \(G_\varepsilon\) reach the strip off the line
either from infinity or through a critical point of \(r\); at no other place can they leave the line.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Level_sets.png}
\caption{The line as a level set (Proposition 6.18). (a) $r(t)=-\xi/\Lambda(\cdot,\chi_5)$ on the critical line, clipped at the poles; dots: positive critical values (green minima, red maxima); dashed: $\varepsilon=0.0931$ and $0.6197$. (b) Number of solutions of $r(t)=\varepsilon$ with $0<t<100$ and the zeros on the line found directly; dotted: critical values. (c) $(\beta-\frac12)/\sqrt{\varepsilon_c-\varepsilon}$ for the pair landing at $t_c=57.668$, against $\sqrt{2/r''(t_c)}$; the departure for $\varepsilon_c-\varepsilon<10^{-6}$ reflects the precision of $\varepsilon_c$.}\label{fig:levels}\end{figure}

\textbf{Proposition 6.19} (the Euler state). Let \(L\) be multiplication by \(\log n\) on \(\ell^2(\mathbb N)\), \(P_N\) the projection onto \(\operatorname{span}\{|n\rangle:n\le N\}\), and for \(\sigma>\frac12\) (respectively \(N<\infty\) and any
\(\sigma\)) let \(\psi_s=\zeta(2\sigma)^{-1/2}\sum_nn^{-s}|n\rangle\) (respectively \(\psi_{s,N}=P_N\psi\) normalized).

\begin{enumerate}
\def\labelenumi{(\roman{enumi})}
\item
  \(\sum_nn^{-s}|n\rangle\in\ell^2(\mathbb N)\) if and only if \(\sigma>\frac12\), and then \(\psi_s=e^{-itL}\psi_\sigma\); likewise \(\psi_{s,N}=e^{-itL}\psi_{\sigma,N}\).
\item
  Let \(\ell^2(\mathbb N)=\bigotimes'_p\ell^2(\mathbb N_0)\) by \(|n\rangle=\bigotimes_p|v_p(n)\rangle\) (restricted product with respect to \(|0\rangle\)). Then \(e^{-itL}=\bigotimes_pe^{-itL_p}\) with \(L_p|k\rangle=k\log p\,|k\rangle\).
  Consequently every function of a state that is invariant under diagonal unitaries in the basis \(|n\rangle\) (populations, every coherence measure of the resource theory of coherence in this basis, the entropy of the populations) and every function
  invariant under local unitaries for a bipartition of the primes (entanglement entropies, Schmidt coefficients) takes the same value on \(\psi_s\) and \(\psi_\sigma\), and on \(\psi_{s,N}\) and \(\psi_{\sigma,N}\), for every \(t\).
\item
  The relative entropy of coherence of \(\psi_s\) is the entropy of the populations \(n^{-2\sigma}/\zeta(2\sigma)\):
  \[C(\sigma)=\log\zeta(2\sigma)-2\sigma\frac{\zeta'}{\zeta}(2\sigma)=\frac1{2\sigma-1}-\log(2\sigma-1)+1-\gamma_0+O(2\sigma-1)\qquad(\sigma\to\tfrac12^+),\] and for the truncation on the line
  \(C_N(\frac12)=\frac12\log N+\log\log N-\frac{\gamma_0}2+O(1/\log N)\).
\item
  For \(\sigma>0\) and the alternating vector \(a_N=N^{-1/2}\sum_{n\le N}(-1)^{n+1}|n\rangle\),
  \[\sqrt{N\textstyle\sum_{n\le N}n^{-2\sigma}}\ \langle a_N|e^{-itL}|\psi_{\sigma,N}\rangle=\sum_{n\le N}(-1)^{n+1}n^{-s}=(1-2^{1-s})\zeta(s)+O_s(N^{-\sigma}),\] uniformly for \(s\) in compact subsets of \(\sigma>0\). In particular the zeros of
  \(\zeta\) in \(0<\sigma<1\) are the points at which the rescaled overlap tends to \(0\).
\end{enumerate}

\emph{Proof.} (i) \(\|\sum n^{-s}|n\rangle\|^2=\sum n^{-2\sigma}\), and \(n^{-s}=e^{-it\log n}n^{-\sigma}\); \(P_N\) is diagonal and commutes with \(L\). (ii) By unique factorization \(\log n=\sum_pv_p(n)\log p\), so
\(e^{-it\log n}=\prod_pe^{-itv_p(n)\log p}\), which is the stated product; for a bipartition \(S\cup S^c\) of the primes it is \(U_S\otimes U_{S^c}\) with diagonal factors, and since \(P_N\) commutes with \(e^{-itL}\), also
\(\psi_{s,N}=(U_S\otimes U_{S^c})\psi_{\sigma,N}\), although \(\psi_{\sigma,N}\) is not a product state. (iii) With \(p_n=n^{-2\sigma}/\zeta(2\sigma)\), \(-\sum p_n\log p_n=\log\zeta(2\sigma)+2\sigma\sum p_n\log n\) and
\(\sum n^{-b}\log n=-\zeta'(b)\). The expansion follows from \(\zeta(b)=\frac1{b-1}+\gamma_0+O(b-1)\) and \(\frac{\zeta'}{\zeta}(b)=-\frac1{b-1}+\gamma_0+O(b-1)\) with \(b=2\sigma\). For the truncation,
\(\sum_{n\le N}n^{-1}=\log N+\gamma_0+O(N^{-1})\) and \(\sum_{n\le N}n^{-1}\log n=\frac12\log^2N+O(1)\). (iv) The left side equals \(\sum_{n\le N}(-1)^{n+1}n^{-s}\) by definition. Grouping consecutive terms,
\(|(2k-1)^{-s}-(2k)^{-s}|\le|s|(2k-1)^{-\sigma-1}\), so the tail beyond \(N\) is \(O(|s|N^{-\sigma}/\sigma)+O(N^{-\sigma})\), and the full series is \((1-2^{1-s})\zeta(s)\) for \(\sigma>0\). \(\square\)

Numerically, \(C(\sigma)\) computed from \(\zeta\) differs from the expansion by \(0.039\), \(0.019\), \(0.0038\), \(0.0004\) at \(\sigma=0.6\), \(0.55\), \(0.51\), \(0.501\), and \(C_{4096}(\frac12)=6.066\) against \(5.988\) from the first three
terms. Part (ii) says that the arithmetic of the zeros cannot be read from any intrinsic property of the Euler state; only overlaps with vectors that are not diagonal in the multiplicative structure, such as \(a_N\), depend on \(t\).

\textbf{Proposition 6.20} (convolution identities do not see \(s\)). Let \(f,g\) be arithmetic functions, \(h=f*g\), \(G_M(s)=\sum_{m\le M}g(m)m^{-s}\) and \(H_N(s)=\sum_{n\le N}h(n)n^{-s}\). Then for every \(N\) and every \(s\in\mathbb C\)
\[\sum_{d\le N}f(d)\,d^{-s}\,G_{\lfloor N/d\rfloor}(s)=H_N(s).\] More generally the identity remains true when \(n^{-s}\) is replaced by \(x^{v(n)}=\prod_px_p^{v_p(n)}\) for an arbitrary sequence \((x_p)\) of complex numbers.

\emph{Proof.} The left side is \(\sum_{dm\le N}f(d)g(m)(dm)^{-s}\), and grouping the terms with \(dm=n\) gives \(H_N(s)\). Only \((dm)^{-s}=d^{-s}m^{-s}\) was used, which also holds for \(x^{v(dm)}=x^{v(d)}x^{v(m)}\). \(\square\)

With \(f=\mu\), \(g=1\) this gives \(\sum_{d\le N}\mu(d)d^{-s}X_{\lfloor N/d\rfloor}(s)=1\); with \(f=\Lambda\), \(g=1\) it gives \(-X'_N(s)=\sum_{d\le N}\Lambda(d)d^{-s}X_{\lfloor N/d\rfloor}(s)\); and for \(\sqrt N<y\le N\) the decomposition by the
largest prime factor gives \(X_N(s)=E_{y,N}(s)+\sum_{y<p\le N}p^{-s}X_{\lfloor N/p\rfloor}(s)\), where \(E_{y,N}\) is the sum over the \(y\)-smooth \(n\le N\). All three hold at every \(s\), at a zero of \(\zeta\) or not, and for every value of
\(\beta\); they are consequences of the Euler product in the sense of unique factorization, and by the proposition they cannot restrict the position of the zeros. In Bohr's correspondence \cite{Bh} the Euler product is the statement that \(X_N\) is
the restriction of a polynomial in the infinitely many variables \(x_p\) to the points \(x_p=p^{-s}\), and as \(t\) varies these points wind densely around the torus \(|x_p|=p^{-\sigma}\). Identities that follow from multiplicativity hold on the
whole space of the \(x_p\). The real part \(\beta\) enters only through the radii \(p^{-\sigma}\) and through the continuation term \(N^{1-s}/(1-s)\) of the Euler--Maclaurin expansion, which is not an identity between Dirichlet polynomials.

The computations confirm this. With the primes up to \(10^6\), the prime sum \[P_N(s)=2\operatorname{Re}\sum_{d<N}\Lambda(d)N^{-\bar s}d^{-s}X_{\lfloor(N-1)/d\rfloor}(s)\] agrees with \(-2\operatorname{Re}[N^{-\bar s}X'_{N-1}(s)]\) to \(10^{-15}\) at
\(\rho_1\), \(\rho_2\) and at \(0.37+20i\), which is not a zero, and the Möbius identity holds to \(10^{-11}\) at the same points for \(N=10^4,10^5,10^6\). At a zero, Euler--Maclaurin and \(\sum_{d<N}\Lambda(d)/d=\log N-\gamma_0+o(1)\) give
\[P_N(\rho)-C_2(N,\rho)\sum_{d<N}\frac{\Lambda(d)}d
=K(\rho)N^{1-2\beta}-2\operatorname{Re}\big[N^{-\bar\rho}\zeta'(\rho)\big]+o(N^{1-2\beta})\] \[K(\rho)=\gamma_0A_\rho-2\operatorname{Re}\frac1{(1-\rho)^2},\] with \(A_\rho=2\operatorname{Re}\frac1{1-\rho}\) the constant of the centre. At \(\rho_1\),
\(K=0.01286\) and the left side is \(0.0133\), \(0.0084\), \(0.0116\) for \(N=10^4\), \(10^5\), \(10^6\), the deviations being of the size \(2|\zeta'(\rho_1)|N^{-1/2}\) of the second term. The leading terms \(A_\rho N^{1-2\beta}\log N\) cancel, but
the term \(N^{1-2\beta}\) remains with the coefficient \(K(\rho)\), whose only arithmetic ingredient is the constant \(\gamma_0\) of Mertens' theorem; the primes reproduce the expansion of \(C_2\) and do not constrain it. Likewise, in the
decomposition by the largest prime factor with \(y=N^\theta\), the main term \(N^{1-\rho}/(1-\rho)\) of \(X_N(\rho)\) is shared by the large primes and the smooth part in the proportions \(-\log\theta\) and \(1+\log\theta\) \cite{Bu}; for
\(\theta=\frac12\) the smooth share at \(\rho_1\) is \(0.245\), \(0.267\), \(0.270\) for \(N=10^4\), \(10^5\), \(10^6\), approaching \(1-\log2=0.307\) slowly. Iterating the decomposition distributes \(N^{1-2\beta}\) over the scales \(N^{\theta^k}\)
with weights summing to \(1\) and does not change the exponent.

A quantity that sees \(\beta\) must compare \(\rho\) with \(1-\bar\rho\), as in Remark 6.9; a product such as \(p^{-\rho}p^{-(1-\bar\rho)}=p^{-1-2i\gamma}\) does not, since its modulus is \(p^{-1}\), whereas the ratio
\(|p^{-\rho}|/|p^{-(1-\rho)}|=p^{1-2\beta}\) does. Summed over the zeros with a test function, the comparisons of this kind form Weil's functional \(\sum_\rho h(\rho)\overline{h(1-\bar\rho)}\) of Section 5. Status: the proposition is proved; the rest
is numerical.

\textbf{Proposition 6.21} (entropy forms and Bochner duality). Let \(T\) be an even real tempered distribution on \(\mathbb R\) and \(Q(f)=\iint f(x)\overline{f(y)}\,T(x-y)\,dx\,dy\) for \(f\in C_c^\infty(\mathbb R)\).

\begin{enumerate}
\def\labelenumi{(\roman{enumi})}
\item
  \(Q(f)\ge0\) for all \(f\) if and only if \(\hat T\) is a positive measure, and then \(Q(f)=\int|\hat f(\xi)|^2\,d\hat T(\xi)\).
\item
  If there is a positive measure \(p\) with \(Q(f)=\int|f(x)|^2\,dp(x)\) for all \(f\), then \(p\) is a constant multiple of Lebesgue measure and \(T=c\,\delta\).
\end{enumerate}

\emph{Proof.} (i) is the Bochner--Schwartz theorem, with Parseval. (ii) By polarization the bilinear forms \(\iint f(x)\overline{g(y)}T(x-y)\) and \(\int f\bar g\,dp\) coincide, so \(T(x-y)=p(x)\delta(x-y)\) as distributions on \(\mathbb R^2\). The
left side is invariant under \((x,y)\mapsto(x+a,y+a)\), hence so is \(p\), which is therefore \(c\,dx\). \(\square\)

For \(\zeta\), Weil's form of Section 5 is \(Q\) with \[T=\text{(pole)}+\text{(archimedean part)}-\sum_n\frac{\Lambda(n)}{\sqrt n}\big(\delta_{\log n}+\delta_{-\log n}\big),\] and \(\hat T=\sum_\rho\delta_{\gamma}\) when the zeros are on the line. A
second-order expansion of a relative entropy \(D(P_\theta\|P_0)\), a variance or a Fisher information, for distributions \(P_\theta\) on the integers or on \(x=\log n\), is a form \(\int|h|^2\,dp\) with \(p\ge0\). By (ii) such a form cannot be
Weil's, since \(T\) is not a multiple of \(\delta\); its masses at the prime powers are negative. By (i) Weil's form is a form of this kind on the spectral side, \(Q(f)=\sum_\gamma|\hat f(\gamma)|^2\), with the zeros as reference measure. A
divergence between positive distributions built from the integers therefore produces positivity on the wrong side of the duality, and on the right side the positive measure is the set of zeros itself. This explains why the entropies of Remarks 6.15
and 6.16, which are positive by construction, carry no information on \(\beta\).

We checked the spectral representation in the basis of cubic B-splines with mesh \(D=0.03\) used in Section 5, where the form is the Toeplitz matrix \([w(j-k)]\). The values \(w(m)\) computed from the primes, the pole and the archimedean term agree
with \(\sum_\gamma2\hat K(\gamma)\cos(\gamma mD)\), \(\hat K(r)=(2\sin(rD/2)/r)^8\ge0\), summed over the \(341\) zeros with \(\gamma<600\) plus the tail from the zero density, to \(10^{-10}\) (\(w(0)=21.0981776757\) from both sides), and to
\(5\cdot10^{-7}\) with the \(341\) zeros alone, for \(0\le m\le180\). In this form the matrix is \(\sum_\gamma2\hat K(\gamma)v_\gamma v_\gamma^*\) with \(v_\gamma=(e^{i\gamma kD})_k\), a sum of positive rank-one terms. For the Davenport--Heilbronn
function the corresponding decomposition has complex \(\gamma\), and the smallest eigenvalue is \(-2.90\) at \(L=4.2\) and \(-7.47\) at \(L=5.4\). Status: the proposition is proved; the comparison is numerical.

\section{Discussion}

Each of the criteria above is equivalent to RH or implied by it, and each was tested on the Davenport--Heilbronn function \(f\). The results are summarized below.

\begin{longtable}[]{@{}lll@{}}
\toprule\noalign{}
quantity & \(\zeta\) & Davenport--Heilbronn \(f\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
limit of \(C_2\) (Thm. A, Cor. 2.1) & trichotomy at \(\sigma=\frac12\) & \(0\) for all \(\sigma>0\) \\
helix crossings to \(T=400\) (\S{}2) & \(202\) of \(202\) & \(287\) of \(303\) \\
spiral of a zero (Prop. 2.3) & rate \(n^{-1/2}\) & rates \(n^{-0.81}\), \(n^{-0.19}\) \\
zeros on prime circles (\S{}2) & bias toward \(\pi\) & spikes of both signs \\
prime-signal energy (Thm. B) & \(\approx C_B\) up to \(10^8\) & grows, rate \(\approx2\beta-1\) \\
local energy (Thm. 3.4) & inside \(C_B\pm B(H)\) & grows from \(0.22\) to \(2.06\) \\
energy slope (Thms. C, D) & \(\min_tS\approx0.39(\sigma-\frac12)\) & one failure interval per zero \\
\(W_L\) (Thm. E) & inside the RH band & negative outside the disc \\
Weil matrices (\S{}5) & margin \(10^{-6.3L^2}\) & negative for \(L>3.6\) \\
Euler product (\S{}6) & converges right of zeros & converges right of zeros \\
Euler helix, pairs \(\frac12\pm\delta\) (Rem. 6.6) & \(\delta_{\min}\approx4\cdot10^{-5}\) at \(x=10^8\) & --- \\
heat flow \(H_t\) (Rem. 6.8) & first collision at \(t_c=-0.47\) (height \(49.7\)) & --- \\
explicit spiral (Prop. 2.3\('\)) & rate \(N^{-3/2}\) & \(M^{-2.81}\), \(M^{-2.19}\) \\
extrema of \(Z\) without crossing & none, \(t<10^5\) & \(8\), at the pairs \\
two-window Weil form (\S{}5) & \(|Y|/D\le0.94\) & --- \\
\end{longtable}

The row of the Euler product is the only one in which \(f\) behaves like \(\zeta\): convergence of a logarithmic Dirichlet series is controlled by the zeros to its right, whether or not there is an Euler product. In every other row the difference
comes from the coefficients. Those of \(\log\zeta\) are \(\Lambda(n)/\log n\ge0\) and live on prime powers; those of \(\log f\) change sign and live mostly on composite integers. Landau's formula (2.3) displays this difference most directly: summed
over the zeros, \(x^\rho\) returns \(-\frac T{2\pi}\Lambda(x)\), a one-signed function supported on prime powers.

The results also show where the Euler product is used and where it is not.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \emph{In linear form the pole cancels positivity.} Any inequality \(\sum a_j\cos j\theta\ge0\) has \(a_0>0\), so its use in the strip pays a correction of size \(x^{1-\sigma}\) from the point \(t=0\) (Section 6). More generally, no combination of
  cosines without a constant term is nonnegative at all \(\log p\), because the angles \(t\log p\) are uniformly distributed (Proposition 6.12). This is why the classical method gives zero-free regions only near \(\sigma=1\), and twisting by
  characters does not change it (Proposition 6.4).
\item
  \emph{In quadratic form the primes create positivity.} The pole enters Weil's form as a rank-two term, and the prime terms move the zeros of the minimizer onto the zeros of \(\zeta\) (Section 5). The margin, however, decreases at least like
  \(10^{-6.3L^2}\), and positivity on all windows is equivalent to RH. The size of the margin is fixed by the density of the zeros alone: points with the same density and no arithmetic content give the same values, and for curves over finite fields,
  whose zeros have constant density, the margin is the constant \(2\log p\) (Proposition 5.2). In a basis of Dirichlet polynomials the collapse of the margin is a counting effect, the same for the Davenport--Heilbronn function.
\item
  \emph{In energy form positivity is automatic and finiteness is the question.} Averaged over \(t\), the square of the cross-energy keeps only its diagonal; this quadratic positivity without a pole gives the theorem of Bohr and Landau that off-line
  zeros have density zero (Proposition 4.5) and, with higher moments, the density theorems, but an average cannot exclude a single zero. With a mollifier the bound improves until it meets the gap in Jensen's inequality, the variance of
  \(\log|\zeta M_y|\), which mollifiers of length at most \(T\) cannot reduce below about \(T^{1-2\sigma}\) (Remark 4.6). Theorem B expresses RH as the finiteness of \(\sum_\rho\lim_nC_2(n,\rho)\), that is, of the energy of the prime signal.
\item
  \emph{Pointwise, the obstruction is local.} By Theorems C and D, a failure of the energy slope at abscissa \(\sigma\) occurs only inside the discs of off-line zeros, and the density theorems, which use the Euler product through mean values of
  Dirichlet polynomials, make the failure set sparse. For functions of Davenport--Heilbronn type it has positive proportion \cite{KK}. A proof along these lines would require a version of these mean-value arguments valid inside a single disc. By
  Theorem E this is Weil positivity along the Poisson family, and the truncated functionals \(W_L\) show where the difficulty lies: they are exact and computable for each \(L\), but the limit \(L\to\infty\) at fixed \(\sigma<1\) is equivalent to
  controlling all zeros with \(\beta>\sigma\).
\item
  \emph{From finite prime data the obstruction is uniformity, not resolution.} The Euler helix fixes the real parts of the zeros near a given height to within \(4\cdot10^{-5}\) with the primes up to \(10^8\), although symmetric off-line pairs enter
  only at second order (Remark 6.6). Combined with the functional equation this can give exact local statements, as in Turing's method, but it requires a list of the zeros and a number of primes that grows with the height.
\item
  \emph{Amplification needs an upper bound for the primes.} Over \(\mathbb Q\) the amplification that proves the analogue of RH for curves becomes a one-sided bound \(\psi(x)\le x+O(x^{1/2}\log^2x)\). Sieves give upper bounds by positivity, but they
  stop at the parity barrier, which we measure as a factor close to \(2\) in Selberg's sieve on short intervals; removing it needs bilinear information of the kind used by Matomäki and Radziwiłł, which the cross-energy does not provide (Remark 6.7).
\item
  \emph{The Laguerre hierarchy is the finiteness of the helix energy.} The properties that force real zeros are the Laguerre inequalities \(L_n\ge0\) for all \(n\). On the heat-flow deformation, \(L_1\) and the energy slope change sign exactly at the
  first collision, while low-degree Jensen polynomials miss it, and wide pairs need higher \(n\). On the helix side, \(L_1\) and \(L_2\) are the mean and half the variance of \(|H_s|^2\), and all \(L_n\) are moments of a sum of circles: nonnegative
  when they exist, infinite when a zero leaves the line (Remark 6.8). The crossing law measures the spectral variable \(\lambda=s(1-s)\): \(n^*=\lambda+\frac1{12}+\frac1{180\lambda}-\frac{53}{5040\lambda^2}+\cdots\), with rational coefficients, and
  so do the \(X\)--\(Y\) energies, \(|X^C_N(\rho)|^2=N/\lambda-\frac1{6N}+\cdots\) (Section 2).
\item
  \emph{What the energy slope proves.} The slope gives the zero-free region of de la Vallée Poussin with the constants of the elementary method (Proposition 4.4), and the cross-energy evaluated at its own crossing reduces to \(Z(t)\cos\varphi(t)\) on
  the line, with the zeros of \(\zeta\) as dislocations of its nodal pattern in the strip (Section 2). Both are proved; neither reaches inside the strip beyond the classical results.
\item
  \emph{Holomorphic sums are blind, energies are expensive.} Sums over the zeros that are holomorphic in \(\rho\) come linearly from the primes and do not see \(\beta\); non-holomorphic ones, such as \(\sum|\rho|^{-2}\) or the crossing points, see
  \(\beta\) and are reached from the primes only through energies. The damped energy has its first singularity at \(2\sup\beta-1\), but detects an off-line zero at height \(T\) only with the primes up to about \(T^{1/\delta}\) (Remark 6.9).
\item
  \emph{The wave and the helix are one object.} Sieving the partial sums by the primes up to \(y\) multiplies the free amplitude of the wave \(W\) by the partial Euler product; after the pole correction is removed, what remains is
  \(\exp(-H_s(\log y)/\log y)\), the Euler helix (Remark 6.10). The two halves of the paper, partial sums and partial products, meet there.
\item
  \emph{The primes act on all waves by the same real operator, and the reflection pairs convergence with divergence.} On the critical line each prime acts on the wave by \(1-p^{-1}T_p\), independently of the height, with spectral form
  \(1/\zeta(2\sigma+\lambda)\); the Davenport--Heilbronn function has no such operator. The functional equation, sieved, keeps modulus \(1\) on the line by symmetry, but maps the half of the strip where the Euler product converges onto the half where
  it always diverges (Remark 6.11). This is where the two structures that RH requires meet, and where finite prime data stop.
\item
  \emph{A single combination of the three structures.} The functional equation, the logarithm of the \(C_2\) energy and the derivative combine into one criterion: RH holds if and only if \(\log|\xi(\frac12+\sqrt v+it)|\) is concave in
  \(v=(\sigma-\frac12)^2\) for every \(t\) (Proposition 4.3). Its slope at the line is the energy of the Euler helix, the Euler product makes it positive for \(\sigma>1\), and one off-line pair breaks the concavity only near its own height, as the
  Davenport--Heilbronn function shows.
\item
  \emph{Scale recursions are neutral.} The decompositions of \(\Lambda-1\) into type I and type II pieces (Vaughan's identity, \(\Lambda-1=\mu*(\log-\tau)\), the recursion \(\sum_{k\le x}M(x/k)=1\)) are covariant under dilations: by Mellin the scale
  operator \(f\mapsto\sum_{n\le x}f(x/n)\) is multiplication by \(\zeta(s)\), a profile \(x^a\) is mapped to \(x^a\), and a bilinear sum inherits the exponent of its factors (for \(\sum_{m\sim U}\mu(m)m^{-s}\sum_{x<mn\le2x}(\Lambda(n)-1)n^{-s}\) the
  ratio to \(|A_U||B_V|\) stays between \(0.3\) and \(0.5\) with no power trend). Such recursions gain only logarithms, which is why elementary methods stop at savings \(\exp(-(\log x)^c)\). Exact periodicity of \(N(x)-cx\) and multiplicativity
  together determine the ordinary primes among Beurling systems up to finitely many primes \cite{Hil}; each alone fails, as the Davenport--Heilbronn function and Beurling systems with large oscillation show \cite{DMV,BDV}. A proof that gains a power
  must use both, in the part of the sums where the sawtooth \(\{x/n\}\) is linear in \(n\); in \(\sum_{n\le x}\mu(n)\{x/n\}=x\sum_{n\le x}\mu(n)/n-1\) the part \(n\le\sqrt x\) is trivially \(O(\sqrt x)\) and the whole size comes from \(n>\sqrt x\).
\item
  \emph{At large height the window is short, and positivity there is rigid.} By Proposition 5.3 an isolated zero with \(\beta=\frac12+\delta\) at height \(\gamma\) is detected by the prime powers up to \((C\log\gamma)^{1/\delta}\). The positivity
  that would exclude it holds for \(\zeta\) with a margin of \(6\) to \(15\%\) up to \(3\cdot10^6\), but fails for a random multiplicative model with the same mean: it is not a property of the distribution of the primes, and an argument for it must
  use the arithmetic that fixes the positions of the zeros.
\end{enumerate}

We list the questions that the computations suggest and that we cannot answer.

\begin{itemize}
\tightlist
\item
  Is there a positive quantity built from the partial Euler products that does not pay the pole correction of item 1, for instance an average over twists in which the \(t=0\) term cancels?
\item
  Can the exceptional set of Theorem D be bounded inside one disc, using only the information in \(\sum_{n\le e^L}\Lambda(n)n^{-s}\) for \(L\) of size \(C/(\sigma-\frac12)\)?
\item
  The one-signed spectrum of (2.3) is a property of the exact positions of the zeros: displacements of a small fraction of the mean spacing destroy it (Section 2). Is there a statement about \(\{\gamma\log p\bmod2\pi\}\) that is equivalent to the
  Euler product and implies a constraint on \(\beta\)?
\end{itemize}

\textbf{Two known structures and a missing one.} The results can be summarized by the role of three ingredients. The functional equation alone does not force the zeros onto the line: the Davenport--Heilbronn function has one of the same type and
off-line zeros, and every criterion of this paper separates it from \(\zeta\) only through its coefficients. The Euler product alone does not force them either: it controls the half of the strip to the right of the zeros and diverges on the other
half, and products without a functional equation need not even continue into the strip. Together the two are expected to imply RH for every function of the Selberg class, but they do not meet directly: the functional equation maps the half where the
partial Euler products converge onto the half where they diverge (Remark 6.11). What is missing is a third ingredient, a positivity that holds for structural reasons. Over function fields it is supplied by the geometry of the curve, through
intersection theory and the cohomology used by Weil and Deligne; for an elliptic curve it is the positivity of the degree \(\deg(m-nF)=|m-n\alpha|^2\), which the wave of Section 2 reproduces in every other respect but does not see (Remark 6.13), and
for graphs and for Dirichlet \(L\)-functions over \(\mathbb F_q[T]\) it is the positivity of a Toeplitz matrix of Weil type coming from a unitary or self-adjoint operator (Remark 6.14). Read as quantum states, the Euler product is a product state
whose coherence and entropy do not depend on \(t\), its zeros are orthogonality times of the evolution \(e^{-it\log n}\), and zeros leave the line exactly when characters are superposed (Remarks 6.15, 6.16); over \(\mathbb Q\) it has been sought as a
self-adjoint operator (Hilbert--Pólya), as the positivity of Weil's functional, or as the real-rootedness of \(\Psi\) (Pólya). In the language of this paper it appears as the finiteness of the energy of the prime signal and of the Euler helix
(Theorem B, Remark 6.5), as the Laguerre inequalities (Remark 6.8), as the energy slope (Theorem 4.1), and as positivity of the Weil matrices (Section 5). Each of these is equivalent to RH, and none is supplied by the partial sums, the partial
products or the explicit formula. Every construction made here from the cross-energy either reduces to one of them or detects zeros without constraining them: the crossing law measures the spectral variable, the wave \(W\) counts zeros wherever it is
applied, the damped energy sees any off-line zero at a cost of primes up to about \(T^{1/\delta}\), and sieving by primes stops at the parity barrier. The contribution of the paper is a description of where the missing positivity would have to act,
from these several directions, with numerical verification and with the Davenport--Heilbronn function as a control throughout.

\textbf{Transport without a closed finite space.} A proof for all zeros needs either a limit at infinity or a compactification that brings infinity into a bounded region, and the computations above show the same obstruction in both: the limits cannot
be reached by computation (Corollary 3.5(c)), and the compactifications of Section 3 and of Propositions 3.5\('\)--3.5\(''\) concentrate the difficulty at a boundary point. Where RH is proved, a third mechanism is used: an operation that transports
the problem from one scale to the next and conserves a norm, so that one verification covers every scale. Over function fields this is Frobenius, unitary on a finite-dimensional cohomology that it maps to itself. Over \(\mathbb Q\) the primes supply
the operations. In the variable \(x=\log u\) the dilation by \(p\) is the translation \(T_pg(x)=g(x-\log p)\), which on the wave is the prime operator \(T_pW(n)=W(n/p)\) of Remark 6.11; the translations by \(\log p\) commute, and on the zero side
\(T_p\) multiplies \(\hat g(\gamma)\) by the phase \(p^{i\gamma}\). Weil's form depends on \(g\) only through \(h=g*\tilde g\), which is unchanged by translation, so \(Q(T_pg)=Q(g)\) exactly, for every \(p\) and every \(g\): the prime operators are
isometries of Weil's form. If \(Q\ge0\), the test functions completed under \(Q\) form a Hilbert space on which the translations act unitarily, and the spectrum of their generator is the set of ordinates \(\gamma\), which are then real; this is the
construction of Weil and Connes, and its positivity is RH. What fails is closure. Weil's form sees \(g\) only through \(h=g*\tilde g\), whose support is the difference set \(S-S\) of the support \(S\) of \(g\), and its margin is governed by the
length of \(S-S\), not by the dimension of the space or by the arithmetic of the translations. With \(50\) digits, on the prime side and in the full basis of sines and cosines, the smallest eigenvalue is \(3.7\cdot10^{-10}\) on a window of length
\(1.25\) (\(24\) functions) and \(3.0\cdot10^{-10}\) on the same window with \(48\) functions; adding one copy of the window translated by \(\log2\) lowers it to \(6.9\cdot10^{-21}\), a translation by \(0.6\), which is not the logarithm of a prime,
gives \(7.2\cdot10^{-21}\), and the full window of length \(1.25+\log2\) gives \(2.5\cdot10^{-26}\). A single translate is enough: it adds the lags \(c\pm L\) to \(S-S\), new prime powers enter the form through them, and positivity has to be
established again with no margin inherited from the smaller set (Section 5, ``The prime powers one at a time''). For a curve over \(\mathbb F_q\) all the translations are multiples of \(\log q\), the difference set of a space closed under them stays
in the lattice \((\log q)\mathbb Z\), the space is closed and of dimension \(2g\), and the margin on windows is the constant \(2\log q\) of Proposition 5.2 (there \(q=p\)). Over \(\mathbb Q\) the numbers \(\log p\) are linearly independent, the
translations generate a dense subgroup, and every translate brings new lags. Nor can a common degree be imposed approximately: the best \(\ell\) with \(\log p\approx k_p\ell\) for all \(p\le P\) leaves an error \(\varepsilon\approx\ell^{1+1/(n-1)}\)
with \(n=\pi(P)\) (for \(p\le13\), \(\varepsilon=0.10\), \(7\cdot10^{-3}\), \(9\cdot10^{-5}\) at \(\ell\approx0.33\), \(0.03\), \(0.001\)), so keeping \(\varepsilon\) below a margin of \(10^{-55}\) would require \(\ell\approx10^{-46}\), that is
\(q=e^\ell\to1\). The difference between \(\mathbb Q\) and function fields can therefore be stated in terms of the objects of this paper: the prime operators and Weil's norm exist and are compatible, and what is missing is a finite set of lags,
closed under the prime translations, on which the norm can be checked once. Status: the invariance is elementary; the computations are numerical (\texttt{anc/transport/}).

We do not prove the Riemann hypothesis. The material of Parts I--V that is not included here (the Fresnel transition law, the monotonicity windows, the Jensen formula for the \(C_2\) wave and the anatomy of individual zeros) is available in
\cite{C1}--\cite{C5}.

\section{Numerical methods and data}

All computations use double precision in Python (NumPy, SciPy), except where a number of digits is stated; those use mpmath. The zeros of \(\zeta\) with \(0<\gamma<600\) (341 ordinates) were computed once and are reused throughout. \(\zeta\) is
evaluated by Euler--Maclaurin summation, and the Davenport--Heilbronn function \(f\) through Hurwitz zeta functions as in \cite{C5}; its eight off-line zeros with \(\gamma<400\) are those of \cite{C5}. \(\Lambda(n)\) is computed by sieve up to
\(10^8\), and the coefficients \(b(n)\) of \(-f'/f\) by Dirichlet convolution up to \(2\cdot10^7\). Every value in the tables was obtained by two independent routes where one was available, from the primes (or coefficients) and from the zeros, and
the agreement is stated in the text.

\begin{itemize}
\item
  \emph{Section 2.} \(Z_n\) for \(n\le2\cdot10^4\) against (2.1); the detector \(\max_n|D_n(t)|\) on a grid of step \(0.002\); the sums \(\sum_{0<\gamma<400}\cos(\gamma\log n)\), their analogues for \(f\), and the displacement and GUE controls
  (directories \texttt{spiral/}, \texttt{landau/}).
\item
  \emph{Section 3.} \(E(u)\) from the prime powers up to \(10^8\); autocorrelations; \(\mathcal J(\delta)\) by quadrature of \(|\zeta'/\zeta+s/(s-1)|^2|s|^{-2}\) on \(|t|\le T\) with a tail estimate; the window energies of \(E_f\) up to
  \(x=2\cdot10^7\) (\texttt{signal/}, \texttt{c2law/}).
\item
  \emph{Section 4.} \(S(\sigma,t)\) by central differences with step \(10^{-5}\) applied to \(\log|\xi|\) and to the completed \(f\), on grids of step \(0.01\) in \(t\) and \(0.005\) in \(\sigma\); GUE spectra of size \(400\), bulk half, unfolded by
  the semicircle law (\texttt{slope/}).
\item
  \emph{Section 5.} \(W_L\) from (5.1) with prime powers or coefficients up to \(e^{14}\) and the archimedean integral over \(|r|\le3000\) with an analytic tail; the Weil matrices in the sine basis with numerical integration over \(|r|\le800\) (step
  \(0.004\)), and in the cubic B-spline basis of mesh \(0.03\) (Toeplitz, archimedean term by Gauss--Legendre quadrature); eigenvalues by \texttt{numpy.linalg.eigh}, and on the zero side by singular values, which resolve values below the floor of the
  explicit side (\texttt{weil/}). The minimiser as an approximate spectrum: the even sector of the same sine basis in double precision, and an independent mpmath implementation in a cosine basis with Gauss--Legendre quadrature, at \(100\) digits for
  \(\zeta\) (\(L=\log13\), \(44\) basis functions) and \(50\) digits for \(f\) (\(L=3.4\), \(67\) basis functions); zeros of \(f\) refined with Hurwitz zeta in mpmath (\texttt{connes/}). Möbius energy and Littlewood's criterion: \(\mu(n)\) up to
  \(10^8\) by a sieve, Dirichlet inverses of the coefficients of \(L(s,\chi)\) and \(f\) up to \(10^6\), \(\zeta'(\rho)\) and \(L'(\rho)\) by central differences (\texttt{mobius\_energy/}). Zero counts in rectangles: argument principle with adaptive
  step (\(|f(b)-f(a)|<\frac12|f(a)|\) between consecutive points), Littlewood sums with composite Gauss--Legendre quadrature, mpmath with \(20\) digits (\texttt{zerocount/}).
\item
  \emph{Sections 2, 4, 5 (twins and Dirichlet polynomials).} Zeros of \(L(s,\chi)\), \(\chi\) mod \(5\), from sign changes of \(W^{-1/2}\Lambda(\frac12+it,\chi)\) on a grid of step \(0.01\), refined by Brent's method; the matrices \(A_{mn}\) from
  (5.1) with prime powers up to \(4000\) and from the zeros (\texttt{twin/}, \texttt{joint/}).
\item
  \emph{Section 6.} Partial products over \(p\le2\cdot10^6\); \(E_1\) from \texttt{scipy.special.exp1}; mode sums over the \(682\) zeros with \(|\gamma|<600\) (\texttt{euler/}). Proposition 6.1\('\): Gaussian weight in \(\log x\), \(K_g\) by the
  trapezoidal rule on \(4000\) nodes, and the \(1517\) zeros below height \(2000\) located from sign changes of Hardy's \(Z\) and refined by Brent's method (\texttt{euler\_local/}); the crossing series by exact rational arithmetic
  (\texttt{crossing/nstar\_series.py}).
\item
  \emph{Remarks 6.6--6.8 and the spectral variable (Section 2).} Euler helix with exact bin averages and Gaussian smoothing (\texttt{rigidity/}); Selberg's sieve, Liouville's function and the explicit formula on \((10^8,10^8+y]\) (\texttt{parity/});
  moments \(b_k\), the series \(\Psi\), Jensen polynomials, the heat flow \(H_t\) and the Laguerre expressions in Python's \texttt{decimal} arithmetic with \(60\) to \(500\) digits (\texttt{spectral/}, \texttt{heat/}).
\item
  \emph{Proposition 3.8, the energy matrix and Remark 3.9.} \(I(X)\) integrated exactly on each interval \([k,k+1)\) from the primes up to \(10^7\); the constant \(K\) from the three sums of Proposition 3.8, with \(\zeta'/\zeta(a)\) from
  \(\Lambda(n)\), \(n\le10^6\), and truncation at \(k\le32000\) extrapolated; \(\Phi\) and \(M(U)\) from the \(682\) zeros \(|\gamma|<600\) (\texttt{K\_constant/}); Cramér's model, independent signs and random multiplicative functions with \(100\)
  realizations each up to \(10^7\), seed \(20261008\) (\texttt{montecarlo/}).
\end{itemize}

\textbf{How this work was produced.} The cross-energy \(C_2\) and the research program are the author's, beginning with his preprints of 2017. The author used Claude (Anthropic), an AI assistant, as a research and writing aid: to derive and check
proofs, to write and run the Python computations, to test claims against the Davenport--Heilbronn control and against counterexamples, to search the literature, and to draft and edit the text and figures; other AI assistants were used for exploratory
discussion. Several claims of the author's earlier preprints were found to be incorrect in this process and are not included as results (Appendix A). All results were checked by the author, who is responsible for the content.

\textbf{Data availability.} The scripts are included in the ancillary directory \texttt{anc/} of the source package. The preprints \cite{C1}--\cite{C8} on which this paper is based, with their own scripts and data, are deposited on Zenodo under the DOIs
listed in the references.

\appendix

\section{Compendium of formulas}

This appendix collects the formulas used in the paper and some related ones, grouped by structure. Each group states its status: an exact identity, an asymptotic result, a criterion equivalent to RH, or a statement that would imply RH and is not
proved. Throughout, \(s=\sigma+it\), \(\rho=\beta+i\gamma\) is a nontrivial zero, \(\rho^*=1-\bar\rho\) is its reflection, and \(X_N(s)=\sum_{n\le N}n^{-s}\).

\subsection{Partial sums}

\emph{Status: exact identities and classical asymptotics.} \[X_N(s)-X_{N-1}(s)=N^{-s},\qquad -X_N'(s)=\sum_{n\le N}\frac{\log n}{n^s}.\qquad\text{(A.1)}\] For fixed \(s\ne1\) with \(0<\sigma<1\), Euler--Maclaurin summation gives
\[X_N(s)=\frac{N^{1-s}}{1-s}+\zeta(s)+\frac12N^{-s}+O_s(N^{-\sigma-1}),\qquad\text{(A.2)}\] and at a zero \[X_N(\rho)=\frac{N^{1-\rho}}{1-\rho}+\frac12N^{-\rho}+O_\rho(N^{-\beta-1}),\]
\[-X_N'(\rho)=N^{1-\rho}\Big[\frac{\log N}{1-\rho}-\frac1{(1-\rho)^2}\Big]-\zeta'(\rho)+O_\rho(N^{-\beta}\log N).\qquad\text{(A.3)}\]

\textbf{The \(X-Y\) decomposition.} Put \(X^C_N(s)=X_N(s)-\frac12N^{-s}\) and \(Y^C_N(s)=N^{1-s}/(1-s)\). By (A.2), for \(0<\sigma<1\),
\[\zeta(s)=\lim_{N\to\infty}\big[X^C_N(s)-Y^C_N(s)\big],\qquad D_N(s):=X^C_N(s)-Y^C_N(s)=\zeta(s)+O_s(N^{-\sigma-1}).\qquad\text{(A.4)}\] The two components diverge separately for \(\sigma<1\); only their difference converges. The continuous
component has \[|Y^C_N(s)|^2=\frac{N^{2-2\sigma}}{(1-\sigma)^2+t^2},\qquad \frac{d}{dN}|Y^C_N(s)|^2=\frac{2(1-\sigma)N^{1-2\sigma}}{(1-\sigma)^2+t^2},\qquad\text{(A.5)}\] which is linear in \(N\) if and only if \(\sigma=\frac12\), with slope
\(1/(t^2+\frac14)\). At a zero, \(D_N(\rho)=O_\rho(N^{-\beta-1})\), hence \[|X^C_N(\rho)|^2-|Y^C_N(\rho)|^2=O_\rho(N^{-2\beta}),\qquad \frac{|X^C_N(\rho)|^2}{|Y^C_N(\rho)|^2}=1+O_\rho(N^{-2}).\qquad\text{(A.6)}\] The two energies agree to leading
order at every zero, on or off the critical line; their comparison therefore does not locate the zeros. More precisely, the first Bernoulli term gives \(X^C_N(\rho)/Y^C_N(\rho)=1-\rho(1-\rho)/(12N^2)+O_\rho(N^{-4})\), so that on the critical line
\(|X^C_N(\rho)|^2/|Y^C_N(\rho)|^2=1-\lambda/(6N^2)+O(N^{-4})\) with \(\lambda=\frac14+\gamma^2\); at \(\rho_1\) and \(N=1600\), \(N^2(X^C_N/Y^C_N-1)=-16.6701+6\cdot10^{-6}i\) against \(-\lambda/12=-16.6700\). The normalised gap reads the abscissa of
a zero (Section 2): for every zero \(\rho\), trivial or not,
\[N^{2\beta}\big(|X^C_N(\rho)|^2-|Y^C_N(\rho)|^2\big)\to\kappa(\rho)=-\frac16\,\frac{\operatorname{Re}\lambda(\rho)}{|1-\rho|^2}=-\frac16-\frac{(1-\beta)(2\beta-1)}{6|1-\rho|^2},\qquad\text{(A.6$'$)}\] so \(\kappa(\rho)=-B_2\) if and only if
\(\beta=\frac12\), and \(\kappa(-2k)=k/(3(2k+1))\). On the critical line, at a zero and to all orders in \(N\),
\[|X^C_N(\rho)|^2=\frac N\lambda-\frac1{6N}+\Big(\frac1{90}+\frac\lambda{240}\Big)\frac1{N^3}+\Big(-\frac1{210}+\frac{19\lambda}{7560}+\frac{\lambda^2}{6048}\Big)\frac1{N^5}+\cdots,\qquad\text{(A.6$''$)}\] every coefficient a rational polynomial in
\(\lambda\); for two zeros \(|X^C_N(\rho_1)|^2-|X^C_N(\rho_2)|^2=N(\lambda_1^{-1}-\lambda_2^{-1})+(\lambda_1-\lambda_2)/(240N^3)+O(N^{-5})\), and \(N(|X^C_N(s)|^2-N/\lambda)\) converges on the line if and only if \(\zeta(s)=0\).

\subsection{The cross-energy}

\emph{Status: exact identities; asymptotics as in Theorem A and Corollary 2.1.} \[C_2(N,s)=|X_N(s)|^2-|X_{N-1}(s)|^2-N^{-2\sigma}=2\operatorname{Re}\big[N^{-\bar s}X_{N-1}(s)\big],\]
\[C_2(N,s)=2N^{-\sigma}\sum_{n<N}n^{-\sigma}\cos\Big(t\log\frac Nn\Big).\qquad\text{(A.7)}\] From (A.2), \[C_2(N,s)=A_sN^{1-2\sigma}+2N^{-\sigma}\operatorname{Re}\big[\zeta(s)e^{it\log N}\big]-N^{-2\sigma}+O_s(N^{-2\sigma-1}),\qquad\text{(A.8)}\]
with \(A_s=2(1-\sigma)/((1-\sigma)^2+t^2)\). At a zero the oscillating term is absent: \[C_2(N,\rho)=A_\rho N^{1-2\beta}-N^{-2\beta}+O_\rho(N^{-2\beta-1}),\qquad\text{(A.9)}\] and on the critical line Corollary 2.1 refines this to
\(C_2(N,\rho)=\frac1{\gamma^2+1/4}-\frac1N-\frac1{12N^2}+\frac{\operatorname{Re}(\rho)_3}{360N^4}+R_N\). Consequently
\[\lim_{N\to\infty}C_2(N,\rho)=\begin{cases}+\infty,&\beta<\frac12,\\ \dfrac1{\gamma^2+1/4},&\beta=\frac12,\\ 0,&\beta>\frac12,\end{cases}\qquad \lim_{N\to\infty}\frac{\log C_2(N,\rho)}{\log N}=1-2\beta,\qquad\text{(A.10)}\] the second for
\(0<\beta<1\), and \[\lim_{N\to\infty}N^{2\beta-1}C_2(N,\rho)=A_\rho=N^{2\beta-1}\frac{d}{dN}|Y^C_N(\rho)|^2,\qquad\text{(A.11)}\] so that at a zero \(C_2\) is asymptotically the growth rate of the continuous energy (A.5). The leading terms of (A.9)
on the critical line vanish at \(N\approx\gamma^2+\frac14\); the crossing point of Proposition 2.2 is \(n^*=\gamma^2+\frac13+\frac1{180\gamma^2}+O(\gamma^{-4})\).

\textbf{Reflected zeros.} \(A_{\rho^*}=2\beta/(\beta^2+\gamma^2)\) and \(C_2(N,\rho^*)=A_{\rho^*}N^{2\beta-1}-N^{2\beta-2}+O(N^{2\beta-3})\). The product and ratio satisfy
\[C_2(N,\rho)C_2(N,\rho^*)=A_\rho A_{\rho^*}-\frac{A_\rho+A_{\rho^*}}N+O_\rho(N^{-2})\ \longrightarrow\ \frac{4\beta(1-\beta)}{|\rho|^2|1-\rho|^2},\qquad\text{(A.12)}\]
\[\frac{C_2(N,\rho)}{C_2(N,\rho^*)}\sim\frac{A_\rho}{A_{\rho^*}}N^{2-4\beta},\qquad \lim_{N\to\infty}\Big[\frac{\log\big(C_2(N,\rho)/C_2(N,\rho^*)\big)}{\log N}\Big]^2=4(1-2\beta)^2.\qquad\text{(A.13)}\] On the critical line the limit in (A.12) is
\((\gamma^2+\frac14)^{-2}\) and the limit in (A.13) is \(0\).

\emph{Criterion (Theorem A).} RH holds if and only if \(0<\lim_NC_2(N,\rho)<\infty\) for every \(\rho\). \emph{Sufficient condition, not proved:} \(C_2(N,\rho)=O_{\rho,\varepsilon}(N^\varepsilon)\) for every \(\rho\) and \(\varepsilon>0\); applied to
\(\rho\) and \(\rho^*\) it forces \(\beta=\frac12\).

\subsection{Functional equation and derivatives}

\emph{Status: exact identities; they hold equally for hypothetical off-line zeros.} With \(h(s)=\frac12s(s-1)\pi^{-s/2}\Gamma(\frac s2)\) and \(\xi(s)=h(s)\zeta(s)\),
\[\xi(s)=\xi(1-s),\qquad \xi^{(k)}(s)=(-1)^k\xi^{(k)}(1-s),\qquad \xi'(\rho^*)=-\overline{\xi'(\rho)},\qquad \xi''(\rho^*)=\overline{\xi''(\rho)}.\qquad\text{(A.14)}\] At a simple zero, \(\xi'(\rho)=h(\rho)\zeta'(\rho)\),
\(\xi''(\rho)=2h'(\rho)\zeta'(\rho)+h(\rho)\zeta''(\rho)\), and
\[\frac{\xi''(\rho)}{\xi'(\rho)}=2\frac{h'(\rho)}{h(\rho)}+\frac{\zeta''(\rho)}{\zeta'(\rho)},\qquad \frac{\xi''(\rho^*)}{\xi'(\rho^*)}=-\overline{\Big(\frac{\xi''(\rho)}{\xi'(\rho)}\Big)}.\qquad\text{(A.15)}\]

\subsection{Primes in the partial sums}

\emph{Status: exact identities, except (A.19), which is asymptotic.} \[\log n=\sum_{d\mid n}\Lambda(d),\qquad -\frac{\zeta'}{\zeta}(s)=\sum_{n\ge1}\frac{\Lambda(n)}{n^s}\ (\sigma>1),\qquad\text{(A.16)}\]
\[-X_N'(s)=\sum_{d\le N}\frac{\Lambda(d)}{d^s}X_{\lfloor N/d\rfloor}(s),\qquad\text{(A.17)}\]
\[\frac{\partial C_2(N,s)}{\partial\sigma}=-(\log N)\,C_2(N,s)-2\operatorname{Re}\Big[N^{-\bar s}\sum_{d<N}\frac{\Lambda(d)}{d^s}X_{\lfloor(N-1)/d\rfloor}(s)\Big].\qquad\text{(A.18)}\] At a zero, inserting (A.3) in (A.17) and using
\(\sum_{d\le N}\Lambda(d)/d=\log N-\gamma_0+o(1)\), \[-X_N'(\rho)-\frac{N^{1-\rho}}{1-\rho}\sum_{d\le N}\frac{\Lambda(d)}{d}=N^{1-\rho}\Big[\frac{\gamma_0}{1-\rho}-\frac1{(1-\rho)^2}+o(1)\Big].\qquad\text{(A.19)}\] The \(o(1)\) comes from the error
in Mertens' formula and the replacement of \(\lfloor N/d\rfloor\) by \(N/d\); it dominates the constant \(-\zeta'(\rho)\) of (A.3), which is therefore not visible at this precision.

\subsection{The prime error and its energy}

\emph{Status: classical identities and criteria; (A.24) is exact; (A.25) is Proposition 3.8, conditional on RH, simple zeros and a spacing condition.} With \(\psi(x)=\sum_{n\le x}\Lambda(n)\) and \(x>1\) not a prime power,
\[\psi(x)=x-\sum_\rho\frac{x^\rho}{\rho}-\log2\pi-\frac12\log(1-x^{-2}),\qquad -\frac{x^\rho}\rho-\frac{x^{\bar\rho}}{\bar\rho}=-\frac{2x^\beta}{|\rho|}\cos(\gamma\log x-\arg\rho),\qquad\text{(A.20)}\] the sum over zeros taken in symmetric order. In
the variable \(u=\log x\) the normalized error of the paper is \(E(u)=e^{-u/2}(\psi(e^u)-e^u)\), and a pair of zeros contributes an oscillation of amplitude \(2e^{(\beta-1/2)u}/|\rho|\) and frequency \(\gamma\). The Mellin transform of \(\psi(x)-x\)
is \[\int_1^\infty(\psi(x)-x)x^{-s-1}\,dx=-\frac{\zeta'(s)}{s\zeta(s)}-\frac1{s-1}\qquad(\sigma>1),\qquad\text{(A.21)}\] and RH holds if and only if this function continues holomorphically to \(\sigma>\frac12\), if and only if
\(\psi(x)-x=O_\varepsilon(x^{1/2+\varepsilon})\) for every \(\varepsilon>0\).

\textbf{Energy.} Put \[I(X)=\int_1^X\frac{(\psi(x)-x)^2}{x^2}\,dx=\int_0^{\log X}E(u)^2\,du,\qquad Q(X)=\frac{I(X)}{\log X}.\qquad\text{(A.22)}\] By Theorem 3.2 and Theorem B, RH holds if and only if \(\sup_{X\ge2}Q(X)<\infty\), and then
\(Q(X)\to\sum_\rho m_\rho^2|\rho|^{-2}\), which equals \(C_B=2+\gamma_0-\log4\pi\) when the zeros are simple. If \(I(X)=O(\log X)\), then \(\int_1^\infty|\psi(x)-x|x^{-\sigma-1}dx<\infty\) for \(\sigma>\frac12\) by the Cauchy--Schwarz inequality on
dyadic intervals, which excludes zeros with \(\beta>\frac12\). Expanding the square, \[\int_1^X\frac{\psi(x)^2}{x^2}\,dx=\sum_{m,n\le X}\Lambda(m)\Lambda(n)\Big(\frac1{\max(m,n)}-\frac1X\Big),\qquad\text{(A.23)}\]
\[I(X)=\sum_{m,n\le X}\Lambda(m)\Lambda(n)\Big(\frac1{\max(m,n)}-\frac1X\Big)-2\sum_{n\le X}\Lambda(n)\log\frac Xn+X-1.\qquad\text{(A.24)}\] The double sum splits into the diagonal
\(D(X)=\sum_{n\le X}\Lambda(n)^2(\frac1n-\frac1X)\sim\frac12(\log X)^2\) and the cross terms \(T(X)=2\sum_{n\le X}\Lambda(n)\psi(n^-)(\frac1n-\frac1X)\). Identity (A.24) expresses the energy through prime powers alone, without reference to \(\zeta\)
or its zeros; the terms on the right are of size \(X\), and the statement \(I(X)=O(\log X)\) asks for their cancellation down to \(O(\log X)\). It is a classical reformulation of the boundedness in Theorem B, not a new constraint.

\textbf{The constant term.} From the primes up to \(10^7\),

\begin{longtable}[]{@{}llllll@{}}
\toprule\noalign{}
\(X\) & \(10^3\) & \(10^4\) & \(10^5\) & \(10^6\) & \(10^7\) \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(Q(X)\) & \(0.40866\) & \(0.31875\) & \(0.26449\) & \(0.22795\) & \(0.20200\) \\
\((Q(X)-C_B)\log X\) & \(2.504\) & \(2.510\) & \(2.513\) & \(2.511\) & \(2.511\) \\
\end{longtable}

in agreement with Proposition 3.8: \[I(X)=C_B\log X+K+\Phi(\log X)+o(1),\] \[K=\frac12\Big(C_B^2-\sum_\rho\frac1{|\rho|^4}\Big)-2\sum_\rho\frac{R(1-\rho)}\rho+\frac1{2\pi}\int_{-\infty}^\infty|R(\tfrac12+it)|^2dt=2.51248\ldots,\qquad\text{(A.25)}\]
with \(R(s)=\frac1s\big(\frac12\frac{\Gamma'}\Gamma(1+\frac s2)+\frac{\gamma_0}2-\log2\pi\big)\) and \(\Phi(u)=\sum_{\rho\ne\rho'}e^{i(\gamma-\gamma')u}/(i(\gamma-\gamma')\rho\bar\rho')\), under RH, simple zeros and
\(\sum_\rho|\rho|^{-2}\delta_\rho^{-1}<\infty\). The decrease of \(Q\) is the approach to \(C_B\) at the rate \(K/\log X\): subtracting \(K/\log X\) from \(Q(10^7)\) gives \(0.0462\). \(K\) is almost entirely the trivial part (the interval
\(1\le x<2\), where \(\psi=0\), contributes exactly \(1\)); the oscillation of \((Q(X)-C_B)\log X\) in the table is \(\Phi\). A finite computation does not establish boundedness.

\subsection{The two factorizations}

\emph{Status: a summary of exact identities of the paper; the last line of the figure is the open step.} In the critical strip \(\zeta\) has an additive factorization, \(\zeta=\lim_N[X^C_N-Y^C_N]\) (A.4), equivalently the C-transform of \(1\), and a
multiplicative one, \(\zeta=E^*_gZ_g\) (Proposition 6.1\('\)), the smoothed continuation of the Euler product. The cross-energy links them: \(X_{N-1}=\frac12N^{\bar s}W_N\) with \(W_N=C_2+iS_2\), and the charges of \(\Phi=\log|X^C-Y^C|\) give \(Z_g\)
(Section 6, the zero factor from \(C_2\)). Figure \ref{fig:eqmap} collects the formulas and the equivalent forms of RH, together with the two controls: the Davenport--Heilbronn function has the additive side and the symmetry without an Euler product,
and the Beurling system of Section 6 has the multiplicative side without the integers \(1,2,3,\dots\); both have zeros off the line.

\begin{figure}[htbp]\centering\includegraphics[width=\textwidth]{Equation_map.png}
\caption{The additive and multiplicative factorizations of $\zeta$ in the critical strip, the bridge $C_2$ between them, and the equivalent forms of RH.}\label{fig:eqmap}\end{figure}

\textbf{Primes minus integers.} Put \(X^\Lambda_N(s)=\sum_{n\le N}\Lambda(n)n^{-s}\) and \(W^\Lambda_N=C^\Lambda_2+iS^\Lambda_2=2N^{-\bar s}X^\Lambda_{N-1}\). Since \(\Lambda\) has mean \(1\), the prime sum carries the same wave of the pole
\(Y_N=N^{1-s}/(1-s)\) as the integers, and the function \[F(s)=1-\zeta(s)-\frac{\zeta'}{\zeta}(s)=\sum_{n\ge2}\frac{\Lambda(n)-1}{n^s}\qquad(\sigma>1)\] has three equivalent forms in which the pole cancels identically:
\[F(s)=1+\lim_{N\to\infty}\big[C_N(s;\Lambda)-C_N(s;1)\big]=1+\lim_{N\to\infty}\big[X^\Lambda_N-X_N\big]=1+\lim_{N\to\infty}\tfrac12N^{\bar s}\big(W^\Lambda_N-W_N\big).\] The limits exist for \(\sigma>\Theta\) and, by Landau's theorem, for no
\(\sigma<\Theta\), so their existence in \(\sigma>\frac12\) is RH (the classical form via \(\psi(x)-x=O(x^{1/2+\varepsilon})\)). The poles of \(-\zeta'/\zeta\) and \(\zeta\) at \(s=1\) cancel, with \(F(1)=1-2\gamma_0\). Read backwards, the last form
gives \(C^\Lambda_2(N,s)-C_2(N,s)=2\operatorname{Re}\big(N^{-\bar s}(F(s)-1)\big)\) plus the waves of the zeros, each of size \(N^{\beta-2\sigma}\): the cross-energies of the primes and of the integers agree asymptotically, and \(F\) measures their
difference. In the multiplicative factorization, \(F=1-E^*_gZ_g-E^{*\prime}_g/E^*_g+\sum_\rho K_g'(s-\rho)\), so each charge of \(Z_g\) is a pole of \(F\). \emph{Status: classical identities, collected here in the notation of the paper.}

\subsection{Finite parts at a zero}

\emph{Status: exact identities from the Hadamard product and the functional equation; they hold for hypothetical off-line zeros.} With \(F=1-\zeta-\zeta'/\zeta\), at a simple zero \(F(s)=-1/(s-\rho)+c_0(\rho)+O(s-\rho)\) with
\(c_0(\rho)=1-\zeta''(\rho)/(2\zeta'(\rho))\). With \(G(s)=\frac1s+\frac1{s-1}-\frac12\log\pi+\frac12\psi(\frac s2)\) and \(\xi'/\xi(s)=\sum_\rho1/(s-\rho)\) in symmetric order,
\[c_0(\rho)=1+G(\rho)-\sum_{\rho'\ne\rho}\frac1{\rho-\rho'}.\qquad\text{(A.28)}\] If \(\beta=\frac12\) the real parts of the sum cancel in pairs, so \(\operatorname{Re}c_0(\rho)=1-\frac12\log\pi+\frac12\operatorname{Re}\psi(\frac14+\frac{i\gamma}2)\)
whether or not RH holds; for an off-line zero the reflection alone contributes \(-1/(2\delta)\) to \(\operatorname{Re}c_0(\rho)-1-\operatorname{Re}G(\rho)\). Numerically the identity holds to \(8\cdot10^{-8}\) at the first \(100\) zeros of \(\zeta\)
and to \(3\cdot10^{-8}\) at \(122\) on-line zeros of \(f\) (with its own gamma factor), and the four off-line zeros of \(f\) below height \(200\) lie below by \(1.88\), \(3.46\), \(6.81\), \(2.51\), against \(1/(2\delta)=1.62\), \(3.32\), \(6.72\),
\(2.23\). On the line the imaginary part is \[\operatorname{Im}c_0(\rho)=\sum_{\gamma'\ne\gamma}\frac1{\gamma-\gamma'}+\operatorname{Im}G(\tfrac12+i\gamma)=\frac{Z''(\gamma)}{2Z'(\gamma)},\qquad\text{(A.29)}\] the force of the other zeros along the
line, which drives the de Bruijn--Newman flow \cite{Pm}; it correlates with \(1/g_--1/g_+\), \(g_\pm\) the gaps to the neighbours, with coefficient \(0.98\) for \(\zeta\) and \(0.96\) for \(f\).

\textbf{A graded form of Theorem C.} For \(0<\eta\le\frac12\), \(\zeta\) has no zeros in \(\sigma>1-\eta\) if and only if \(S(\sigma,t)=\operatorname{Re}\xi'/\xi(s)>0\) there, if and only if
\[\operatorname{Re}F(s)<\Phi(s):=1-\operatorname{Re}\zeta(s)+\operatorname{Re}G(s)\qquad(\sigma>1-\eta),\qquad\text{(A.30)}\] since \(S=\Phi-\operatorname{Re}F\) and \(S=\sum_\rho(\sigma-\beta)/|s-\rho|^2\). On the line \(\operatorname{Re}F=\Phi\);
the right side is explicit, of size \(\frac12\log\frac t{2\pi}\), and the left side is the sum over the primes minus the integers.

\textbf{Jensen moment at a general centre and the Euler--Cáceres mollifier} (Proposition 6.1\('''\)). \emph{Status: (A.31) exact; (A.32) a proved inequality; (A.33) heuristic, checked numerically.} For \(\operatorname{Re}s_0>\frac12\), with
\(P_{s_0}\) the Poisson kernel and \(b_\rho(s)=(s-\rho)/(s-1+\bar\rho)\), \[\int\log|\zeta(\tfrac12+it)|\,P_{s_0}(t)\,dt=\log\Big|\frac{(s_0-1)\zeta(s_0)}{s_0}\Big|+\sum_{\beta>\frac12}\log\frac1{|b_\rho(s_0)|},\qquad\text{(A.31)}\]
\[\sum_{\beta>\frac12}\log\frac1{|b_\rho(s_0)|}\le\frac12\log\int\Big|\frac\zeta{E^*_g}(\tfrac12+it)\Big|^2P_{s_0}(t)\,dt-\log\Big|\frac\zeta{E^*_g}(s_0)\Big|,\qquad\text{(A.32)}\]
\[\text{right side of (A.32)}\approx\frac{\kappa\sum_\rho P_{s_0}(\gamma)}{\log X},\qquad\kappa=\int_0^\infty\big(e^{2\operatorname{Ci}(v)}-1\big)\,dv=1.828\ldots\qquad\text{(A.33)}\] If the real parts of the zeros attain their supremum
\(\Theta>\frac12\), then for \(\operatorname{Re}s_0>\Theta\), \(g_X(u)=g_0(u-\log X)\) and some \(r>0\) (Theorem 6.1\(''''\)),
\[\text{right side of (A.32)}\ \ge\ \tfrac12\operatorname{Ei}\big(r(\log X-a)\big)-C\log\log X\ \ge\ \frac{X^r}{3re^{ra}\log X}.\qquad\text{(A.34)}\] Under RH, with \(\mathcal E(X)=\int|\zeta/E^*_{g_X}(\frac12+it)|^2dt/(1+t^2)\) (Theorem
6.1\(^{(5)}\), Corollary 6.1\(^{(6)}\)), \[\log|Z_{g_X}(\tfrac12+it)|=\sum_\gamma\int g_X(u)\operatorname{Ci}(|t-\gamma|u)\,du\le\varepsilon\log(|t|+3)+C_\varepsilon,\qquad \mathcal E(X)\to\pi,\qquad\text{(A.35)}\] Consequently (Corollary
6.1\(^{(6)}\)), unconditionally RH holds if and only if the right side of (A.32) with \(g=g_X\) tends to \(0\), for any single \(s_0\) with \(\operatorname{Re}s_0>\frac12\), \(\zeta(s_0)\ne0\); and if the supremum of the real parts of the zeros is
attained, RH holds if and only if \(\limsup_X\mathcal E(X)<\infty\).

\subsection{Statements that would imply RH}

\emph{Status: each is equivalent to RH or implies it; none is proved.} For every zero \(\rho\) and every \(\varepsilon>0\):
\[C_2(N,\rho)=O_{\rho,\varepsilon}(N^\varepsilon),\qquad X_N(\rho)=O_{\rho,\varepsilon}(N^{1/2+\varepsilon}),\qquad\text{(A.26)}\] and, for the primes,
\[\psi(x)-x=O_\varepsilon(x^{1/2+\varepsilon}),\qquad I(X)=O(\log X),\qquad \sum_\rho\frac1{|\rho|^2}=2+\gamma_0-\log4\pi.\qquad\text{(A.27)}\] The last is the vanishing of the non-holomorphic gap \(\mathcal Q\) of Section 3. The two energy
structures of the paper, the cross-energy \(C_2(N,\rho)\) of the integers and the energy \(I(X)\) of the prime powers, are linked by Theorem B; what is missing is an inequality, independent of the location of the zeros, that excludes the growth
\(N^{1-2\beta}\) of \(C_2(N,\rho)\) for \(\beta<\frac12\).

\subsection{Statements not included as results}

Two assertions of the author's earlier preprints are not valid in general. First, \(C_2(N,\sigma,t)=0\) does not imply \(\sigma=\frac12\): finite crossings of the cross-energy occur off the critical line. Second, the asymptotic vanishing of
\(X^C_N-Y^C_N\) does not force \(|X^C_N|^2\) and \(|Y^C_N|^2\) to be linear in \(N\); by (A.6) the two energies agree at every zero whatever its abscissa. These points do not affect the exact identities above.

\end{document}